\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=1.1in]{geometry}
\usepackage{amssymb,mathtools,booktabs,enumitem}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Upper bounds for Ramsey multiplicity and local rigidity at seven vertices},pdfauthor={Thomas Shanahan (ORCID 0009-0002-8914-5603)}}

\newcommand{\F}{\mathbb F_2}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\ind}[1]{[#1]}                       
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\e}{\mathbf e}                       
\newcommand{\stabradius}{2^{-22}}                
\newcommand{\insertmass}{2^{-46}}                
\newcommand{\Cstar}{C_\ast}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\tr}{tr}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{construction}[theorem]{Construction}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\title[Upper bounds for Ramsey multiplicity]{Upper bounds for Ramsey multiplicity\\ and local rigidity at seven vertices}
\author{Thomas Shanahan}
\address{Independent. ORCID: \href{https://orcid.org/0009-0002-8914-5603}{0009-0002-8914-5603}}
\date{23 December 2026}

\begin{document}

\begin{abstract}
Let $c_t$ be the limiting minimum density of monochromatic copies of $K_t$ in two-colourings of the edges of $K_n$, and put $C_t=2^{\binom t2-1}c_t$, so that a random colouring gives $C_t\le1$.
We prove new upper bounds for $C_t$ for each $8\le t\le16$.
For $8\le t\le12$ the bounds come from explicit step graphons with rational entries. The bound $C_{12}<0.581747694679922$ uses the Higman--Sims graph.
For $13\le t\le16$ they come from the first moment of a random construction, and no individual colouring is exhibited.
For a family of these constructions we show that replacing two inner labels by a five-cycle at the same edge density strictly decreases the density of monochromatic $K_t$ for $4\le t\le16$.
For $t=7$ we show that Pinho's graphon, taken at the exact minimizer of its one free rate, is a strict local minimizer in the uniform norm with radius $\stabradius$, and that it cannot be improved by small changes of its block masses or by a small mass of new vertices whose rows are each close to one of two fixed rows.
For $t=8$ two step graphons that we met on the way to our bound are shown not to be local minimizers.
We also study large $t$. For several classes of constructions built from quadratic and quartic forms we show that the limiting value is not below a constant $\Cstar\approx0.7430320220$ found earlier by Mitchell. For typical random phases the limiting value is at least one.
All numerical inequalities used in the proofs are checked in exact arithmetic.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

For a two-colouring of the edges of $K_n$ let $k_t$ be the number of $t$-sets of vertices that span a monochromatic clique.
The \emph{Ramsey multiplicity constant} of $K_t$ is
\[
 c_t=\lim_{n\to\infty}\min\frac{k_t}{\binom nt},
\]
the minimum being over all two-colourings of $K_n$.
In the language of graph limits $c_t$ is the minimum of $t(K_t,W)+t(K_t,1-W)$ over symmetric measurable $W\colon[0,1]^2\to[0,1]$.
A uniformly random colouring gives $c_t\le 2^{1-\binom t2}$, and we normalize
\begin{equation}\label{eq:norm}
 C_t=2^{\binom t2-1}c_t .
\end{equation}
Erd\H os \cite{Erd1962} conjectured $C_t=1$. This holds for $t=3$ by Goodman's formula \cite{Goo1959}, and Thomason \cite{Tho1989} disproved it for every $t\ge4$.
Jagger, \v S\v tov\'\i\v cek and Thomason \cite{JST1996} obtained $C_t<0.835$ for all large $t$. Explicit bounds for particular $t$ were given in \cite{Fra2002,DFL2012,PPSS2024,EZF2026}.

Since the end of November 2026 several authors have improved the bounds for $t\ge7$ with colourings of elementary abelian $2$-groups that come from quadratic forms, from bent functions of degree four and from random phases \cite{Dem2026,VH2026,Pinho2026,Kaw2026,Eri2026K8,EriARR9,EriARR10,EriARRcross,EriARR10line,EriARR11,EriARR12,Mit2026}. Tanaka \cite{Tan2026} proved $C_t<0.76962364$ for all $t\ge6$. Mitchell \cite{Mit2026} gives $C_t\le0.75586$ for all $t\ge6$ and $C_t\le0.74843$ for all $t\ge15$. Eriksson \cite{EriARRunif,EriARRunif2} gives uniform bounds for large $t$, among them $C_t<0.74648$ for all $t\ge14$ and $C_t<0.74342$ for all $t\ge100$.
The present paper continues that line. Table~\ref{tab:bounds} lists the bounds proved here next to the best public values that we found on the date of this draft.

\begin{table}[ht]
\centering
\begin{tabular}{@{}rlllll@{}}
\toprule
$t$ & upper bound for $C_t$ & type & earlier value & source & parts\\
\midrule
8 & $0.630994008288546$ & fixed & $0.631508243012$ & \cite{Mit2026} & $2^{13}$\\
9 & $0.601682574750180$ & fixed & $0.601686369269$ & \cite{EriARR9} & $2^{15}$\\
10 & $0.598665887475410$ & fixed & $0.598674247646$ & \cite{EriARR10line} & $2^{16}$\\
11 & $0.595243915824987$ & fixed & $0.596155831755$ & \cite{EriARR11} & $2^{17}$\\
12 & $0.581747694679922$ & fixed & $0.589287472669$ & \cite{EriARR12} & $2^{18}\cdot100$\\
13 & $0.626518466160660$ & mean & $0.626717359034$ & \cite{EriARR12} & \\
14 & $0.622142941570348$ & mean & $0.622408135262$ & \cite{EriARR12} & \\
15 & $0.668558769719768$ & mean & $0.668782795681$ & \cite{EriARR12} & \\
16 & $0.706506331122268$ & mean & $0.706871560559$ & \cite{EriARR12} & \\
\bottomrule
\end{tabular}
\smallskip
\caption{Upper bounds for the normalized constants. Our values are rounded up from exact rational numbers. For $t=12$ and $14\le t\le16$ these rational numbers are themselves upper bounds for the density or for its mean. ``Fixed'' means that the normalized density of one explicit step graphon with rational entries is below the bound. ``Mean'' means that the average over a random phase table is below the bound, so that some table has density below it, but we do not exhibit one. The earlier values are quoted from their sources and were not recomputed. For $t=10$ the value $0.598679054142$ was published a few hours before the one listed, in \cite{EriARR10} and, with a corrected description of the hyperplane, in \cite{EriARRcross}. The earlier values for $12\le t\le16$ are also averages over random phases. For $t=7$ the best bound known to us is $0.661372438711$ \cite{Pinho2026,Kaw2026}, which we do not improve.}
\label{tab:bounds}
\end{table}

\begin{theorem}[Upper bounds]\label{thm:bounds}
The normalized constants $C_t$, $8\le t\le16$, satisfy the bounds in the second column of Table~\ref{tab:bounds}. For $8\le t\le12$ each bound holds for the normalized density of one explicit step graphon with equal parts and rational entries.
\end{theorem}

The value for $t=12$ is the smallest among the upper bounds for $C_t$, $4\le t\le16$, that are known to us. This does not say which $C_t$ is smallest, since no lower bounds of comparable size are known.
All constructions are described in Section~\ref{sec:model}, and the inner labels are studied in Section~\ref{sec:inner}. Theorem~\ref{thm:bounds} is the combination of Corollary~\ref{cor:k8:value} for $t=8$, Theorem~\ref{thm:k9k11} for $9\le t\le11$, Theorem~\ref{thm:HS} for $t=12$ and Theorem~\ref{thm:high} for $13\le t\le16$.

\subsection*{Classification of phases}
Let $h\colon\F^d\to\F$ with $h(0)=0$. On the vertex set $\F^d\times\F^d\times\F^2$ colour a pair at difference $(u,z,t)$ blue if
\begin{equation}\label{eq:phase}
 f_h(u,z,t)=u\cdot z+\ind{t\neq0}+h(z)
\end{equation}
equals one and red otherwise, with the diagonal red. A \emph{Seidel switch} adds $\beta(v)+\beta(w)$ to the colour of each pair $vw$, for some function $\beta$ with values in $\F$.
The step graphon of the colouring has one part for each vertex, all of equal measure, and its value on a pair of parts is the probability that the pair is red. Two graphons are \emph{weakly isomorphic} if every finite graph has the same homomorphism density in both.
Here $t$ is a label. For this reason the clique size is called $k$ in Sections~\ref{sec:model}--\ref{sec:high} and~\ref{sec:randomphase}, and it is $t$ again in Sections~\ref{sec:asym}--\ref{sec:quartic}.

\begin{maintheorem}\label{thm:A}
For $h,h'\colon\F^d\to\F$ with $h(0)=h'(0)=0$ the following are equivalent.
\begin{enumerate}[label=(\roman*)]
\item The two step graphons are weakly isomorphic.
\item The two colourings, diagonal included, are isomorphic up to Seidel switching.
\item There is $L\in\GL(d,2)$ such that $h+h'\circ L$ has degree at most three.
\item There are $L\in\GL(d,2)$ and $T\colon\F^d\to\F^d$ such that $(u,z,t)\mapsto(L^{-T}(u+T(z)),Lz,t)$ is an isomorphism of the two colourings.
\end{enumerate}
Let in addition $\ell,\ell'\ne0$ be linear functionals on $\F^d$ and $0<p<1$, and recolour red, with probability $p$, the blue pairs with $\ell(z)=1$ in the first colouring and those with $\ell'(z)=1$ in the second. Then weak isomorphism of the weighted graphons is equivalent to \textup{(iii)} with the further condition $\ell'\circ L=\ell$.
\end{maintheorem}

Mitchell \cite[Theorem 2(a)]{Mit2026} proved that changes of $h$ of degree at most three do not affect the clique densities, with an explicit isomorphism for the linear part. Kawane \cite{Kaw2026} classified the case of $\F^{10}$, and cubic cancellation in the clique count appears in Eriksson \cite[Section 6]{EriARRinv}. We make no priority claim for the converse.

\subsection*{Inner labels}
Theorem~\ref{thm:B} gives an exact formula for the effect of splitting each part into $c$ clones and recolouring, on a given set of pairs, only the pairs of vertices from different clones, and a sufficient condition for this to beat a whole reference family.
A second kind of splitting assigns to each vertex an additional label and recolours pairs inside a cell according to a graph on the labels. Proposition~\ref{prop:blueinv} shows that the density of blue cliques depends only on the edge density of that graph as long as it is triangle-free.

\begin{theorem}\label{thm:pentagon}
Let $4\le t\le16$ and $0<q\le4/5$. In the models of Corollary~\ref{cor:inner:models}, replacing two inner labels joined at rate $q$ by the five-cycle joined at rate $5q/4$ leaves the density of blue $K_t$ unchanged and strictly decreases the density of red $K_t$.
\end{theorem}

A more general statement with its precise hypotheses is Theorem~\ref{thm:C5}. For $t=12$ we use the Higman--Sims graph \cite{HS1968} instead of the five-cycle. Theorem~\ref{thm:HS} shows that it is better than two inner labels. We do not compare it with the five-cycle.

\subsection*{Seven vertices}
Let $W_\ast$ be Pinho's graphon with its free rate at the exact minimizer $p_\ast$ of the density polynomial.

\setcounter{maintheorem}{2}
\begin{maintheorem}\label{thm:C}
For every symmetric measurable $V$ with $0\le W_\ast+V\le1$ and $0<\norm V_\infty\le\stabradius$ the monochromatic $K_7$ density of $W_\ast+V$ is strictly larger than that of $W_\ast$.
\end{maintheorem}

The norm is the essential supremum on a fixed probability space. The theorem does not give a neighbourhood in the cut distance, and it is not a lower bound for $c_7$. Floating-point evidence for local stability of this graphon was reported earlier by Kawane \cite[Section 5]{Kaw2026}.
Section~\ref{sec:k7insert} treats two other kinds of perturbation. Theorem~\ref{thm:coercive} concerns the cliques through one new vertex. It is global in the 256 coordinates in which the row of $W_\ast$ is fractional and local in the other 768. Theorem~\ref{thm:insert} deduces that adding new vertices of total mass at most $\insertmass$, each with a row that is close in this sense to one of two fixed rows of $W_\ast$, increases the density. Theorem~\ref{thm:mass} shows that small changes of the 1,024 block masses also increase it.

\subsection*{Eight vertices}
The corresponding statement fails for two graphons on the way to our bound for $C_8$, and for all graphons of the same form whose rates are within $10^{-8}$ of theirs. Theorem~\ref{thm:k8instab} shows that the graphon on $4096$ parts from which we started is improved by a perturbation of its split into $8192$ parts whose linear and quadratic terms vanish, and separately to second order by a perturbation on its original parts, and that the graphon on $8192$ parts with two equal cut rates has a negative second derivative in the direction that makes the rates unequal. In the second case the set where the graphon is fractional contains no triangle, so triangle-freeness of that set does not imply local optimality. We make no claim of local optimality for the graphon in Table~\ref{tab:bounds}.

\subsection*{Large cliques}
The remaining sections study classes of constructions as $t\to\infty$. Mitchell \cite[Theorem 1(b)]{Mit2026} proved $\limsup C_t\le\Cstar$ for the constant $\Cstar$ in the next theorem, by thinning the edges of a colouring from an elliptic quadric. The bound $0.760439$ for all $t\ge64$, from the same colouring without thinning, was proved first by Tanaka \cite{Tan2026}.

\begin{maintheorem}\label{thm:D}
There is a constant $\Cstar$ with
\[
0.74303202202999694325<\Cstar<0.74303202202999694327
\]
such that $\limsup_{t\to\infty}C_t\le\Cstar$, and $C_t<\Cstar-0.005/t$ for all $t\ge12500$. Moreover no sequence of product constructions in the class of Definition~\ref{def:product} has limiting value below $\Cstar$.
\end{maintheorem}

We add the expansion in $1/t$ and the last statement. Section~\ref{sec:cycle} compares different ways of placing the recoloured edges at the common rate $\lambda_\ast$ of Theorem~\ref{thm:asymfull}. It shows that the gain over a balanced cut is at most $(D_4+o(1))t^{-4}$ with an explicit constant $D_4\approx0.0024766$, for weights that have the same mean at every vertex and whose maximum is $o(\log t)$, and that $D_4$ is sharp. Theorem~\ref{thm:E} proves the same lower bound $\Cstar$ for constructions with $o(t)$ independent quadratic cores, each in at least $2(t-c)$ variables for a constant $c$, over rings from a fixed finite list. The list may contain $\mathbb Z/4$ and finite fields other than the field with four elements. The local rules are arbitrary except that their means are $\frac12+O(t^{-2})$. Theorem~\ref{thm:F} concerns two families of quartic forms on $\F^d$ with $d\ge t-1-\sqrt{t-1}/64$, and recolouring rates of order $t^{-2}$ that may depend on the $z$-labels but not on the label $u$. It determines the normalized density up to $o(1)$, and it follows that the lower limit of this density is at least one. Theorem~\ref{thm:G} shows that for $t\ge1024$ and every $d$ the following holds for a random phase on $\F^d$ with probability at least $1-2^{-t/16}$. If the red pairs with different $z$-labels are recoloured blue with a common probability $p$, then the normalized density is at least $1-2^{1-t/16}$, simultaneously for all $p\in[0,1]$. Section~\ref{sec:randomphase} also treats some rules with several rates.
These theorems concern only the stated classes of constructions. They do not bound $C_t$ from below for general colourings, and Theorem~\ref{thm:G} does not apply to the values $13\le t\le16$ in Table~\ref{tab:bounds}.

\subsection*{Exact arithmetic and use of AI tools}
Every numerical inequality used in a proof was checked with integers or rational numbers. Section~\ref{sec:repro} lists the programs, says which counts were repeated by a second method, and says what those methods share.
The constructions, proofs, programs and text were developed with substantial help from AI systems, as described in Section~\ref{sec:ai}. The paper has not been peer reviewed.

\section{The model and the constructions}\label{sec:model}

\subsection{Densities of step graphons}
A \emph{graphon} is a symmetric measurable $W\colon\Omega^2\to[0,1]$ on a probability space $\Omega$. We read $W(x,y)$ as the probability that the pair $xy$ is red. The normalized monochromatic density of $W$ is
\[
 F_k(W)=2^{\binom k2-1}\,\E\Bigl[\prod_{i<j}W(x_i,x_j)+\prod_{i<j}\bigl(1-W(x_i,x_j)\bigr)\Bigr],
\]
where $x_1,\dots,x_k$ are independent points of $\Omega$. In Sections~\ref{sec:model}--\ref{sec:high} the clique size is written $k$, because the letter $t$ is used there for a label and for homomorphism densities. The constant $C_k$ is the one defined in \eqref{eq:norm}. In formulas about graphs, such as $V(C_5)$ or $t(C_4,U)$, the symbols $C_4$ and $C_5$ denote cycles and not these constants. All graphons constructed in this section are step functions with finitely many parts of equal measure. The parts are indexed by \emph{labels}, and the expectation then runs over independent uniform labels, with repetitions allowed.

\begin{lemma}\label{lem:upper}
$C_k\le F_k(W)$ for every graphon $W$.
\end{lemma}
\begin{proof}
Let $n\ge k$. Choose $x_1,\dots,x_n$ independently and then colour each pair $ij$ red with probability $W(x_i,x_j)$ and blue otherwise, independently given the points. For every $k$-set of vertices the probability that it is monochromatic is $2^{1-\binom k2}F_k(W)$. Hence some colouring of $K_n$ has at most $2^{1-\binom k2}F_k(W)\binom nk$ monochromatic $k$-sets. Divide by $\binom nk$ and let $n\to\infty$.
\end{proof}

\subsection{Phases}
Addition of labels is addition over $\F$, and $dx$ denotes the sum (equivalently the difference) of the two $x$-labels of a pair. For $b\ge1$ let
\begin{equation}\label{eq:Qb}
 Q_b(t)=\ind{(t_1,t_2)\ne0}+t_3t_4+\dots+t_{2b-1}t_{2b}\qquad(t\in\F^{2b}),
\end{equation}
the nonsingular quadratic form of minus type. For $h\colon\F^d\to\F$ with $h(0)=0$ the \emph{base colouring} with phase $h$ has labels $(u,z,t)\in\F^d\times\F^d\times\F^{2b}$ and colours a pair blue if
\[
 f=du\cdot dz+Q_b(dt)+h(dz)
\]
equals one, red if $f=0$. A pair of equal labels is red. Further labels may be added. They do not affect the base colouring.

Only the part of $h$ of degree at least four matters.

\begin{lemma}[Shears]\label{lem:shear}
For $T\colon\F^d\to\F^d$ put $D_T(x,y)=(x+y)\cdot(T(x)+T(y))$. A function $b\colon\F^d\to\F$ satisfies $b(x+y)=D_T(x,y)$ for some $T$ if and only if $b(0)=0$ and $\deg b\le3$.
\end{lemma}
\begin{proof}
Suppose $b(x+y)=D_T(x,y)$. Setting $x=y$ gives $b(0)=0$. In the algebraic normal form of $D_T$ in the $2d$ variables $x,y$, the monomials involving both $x$ and $y$ come from $x\cdot T(y)+y\cdot T(x)$, so they have degree one in $x$ or in $y$. If $b$ contained a monomial $z_S$ with $\abs S\ge4$, split $S=P\cup R$ into disjoint sets with $\abs P,\abs R\ge2$. In $b(x+y)$ the monomial $x_Py_R$ arises only from $z_S$, so its coefficient is one, a contradiction.

Conversely, $D_T$ is additive in $T$, so it suffices to treat monomials. Let $e_i$ be the unit vectors. For $z_i$ take $T(z)=z_ie_i$. For $z_iz_j$ take $T(z)=z_je_i$. For $z_iz_jz_k$ take $T(z)=z_jz_ke_i+z_iz_ke_j+z_iz_je_k$. In the last case each of $x_ix_jx_k$ and $y_iy_jy_k$ occurs three times in $D_T$ and each mixed product once, so $D_T(x,y)=(x_i+y_i)(x_j+y_j)(x_k+y_k)$.
\end{proof}

The bijection $(u,z,t)\mapsto(u+T(z),z,t)$ changes $f$ by $D_T$. It fixes $z$, $t$ and all further labels, and it fixes $du$ whenever $dz=0$. It follows that replacing $h$ by $h+b$ with $b(0)=0$ and $\deg b\le3$ gives an isomorphic colouring. Recolouring rules which depend only on $f$, on $z$, $t$ and further labels, and on $du$ for pairs with $dz=0$, are carried along. Similarly the bijection $z\mapsto Lz$, $u\mapsto L^{-T}u$ with $L\in\GL(d,2)$ preserves $du\cdot dz$ and replaces $h$ by $h\circ L^{-1}$. A recolouring rule that involves $z$ or $u$ has to be rewritten in the new labels. That a change of $h$ of degree at most three does not affect the clique densities was proved by Mitchell \cite[Theorem 2(a)]{Mit2026}.

For example $\ind{z\ne0}$ on $\F^4$ equals $z_1z_2z_3z_4$ plus terms of lower degree and vanishes at zero, so it may be used in place of that monomial.

\subsection{The constructions for $8\le k\le12$}\label{ssec:constructions}
In each case we start from a base colouring and then recolour some pairs with the stated probabilities. The coins for different pairs are independent given the labels. Every rule below is symmetric in the two endpoints, and no pair falls under two rules. All other pairs keep their colour.

For $k=8$ the elliptic part has dimension four. We realize it on the space $\mathcal E$ of even-weight words in $\F^5$. There $t\mapsto\ind{\abs t=2}$ is a quadratic form, since it is $\binom{\abs t}2$ modulo two. It is nonsingular and vanishes exactly at $0$ and at the five words of weight four, so it is equivalent to $Q_2$.

\begin{construction}[$k=8$, $2^{13}$ parts]\label{con:8}
Labels $(u,z,t,c)\in\F^4\times\F^4\times\mathcal E\times\F$ and
\[
 f=du\cdot dz+\ind{\abs{dt}=2}+\ind{dz\ne0}.
\]
Write $z=(z_0,z_1,z_2,z_3)$. Call $z_0,z_1,z_2$ low and $z_3$ high. For a pair whose high coordinates differ let $a=(a_0,a_1,a_2)$ be the low part of $z$ at the endpoint with high coordinate $0$, let $b=(b_0,b_1,b_2)$ be the low part at the other endpoint, and put
\begin{equation}\label{eq:bilinear}
 \Lambda(a,b)=a_0(b_1+b_2)+a_1b_1+a_2b_0 .
\end{equation}
A blue pair whose high coordinates differ and with $dc=\Lambda(a,b)$ becomes red, with probability
\[
 q=\frac{33233}{836031}\ \text{ if }a_1\ne b_1,\qquad s=\frac{11472}{983047}\ \text{ if }a_1=b_1 .
\]
A pair with $dz=0$, $\abs{dt}=4$ and $dc=1$ is red in the base colouring and becomes blue with probability $R=100924/985293$.
\end{construction}
The endpoints are told apart by their high coordinates, so \eqref{eq:bilinear} does not depend on the order in which the pair is read. We call $q$ and $s$ the \emph{cut rates} and $R$ the \emph{singular rate}. By Lemma~\ref{lem:shear} the base colouring is, in other coordinates, the one that Mitchell \cite[Theorem 2(d)]{Mit2026} obtains from the single monomial $z_0z_1z_2z_3$. He recolours all blue pairs whose high coordinates differ with one common probability. The bit $c$, the condition $dc=\Lambda(a,b)$ and the recolouring of red pairs are changes made here.

\begin{construction}[$k=9$, $2^{15}$ parts]\label{con:9}
Labels $(u,z,t,a)\in\F^6\times\F^6\times\F^2\times\F$ and $h=P_0P_1+P_0P_2+P_1P_2$ with $P_i=z_{2i}z_{2i+1}$, $0\le i\le2$, where $z=(z_0,\dots,z_5)$. Let $\e=(1,1,1,1,1,1)$.
A blue pair with $\e\cdot dz=1$ becomes red with probability $331/86097$.
A pair with $dz=dt=0$, $du\notin\{0,\e\}$ and $da=1$ is red in the base colouring and becomes blue with probability $15671/948997$.
\end{construction}
The phase and the first rule are those of Eriksson \cite{EriARR9} in other coordinates and with a different probability. The second rule is a split in the sense of Theorem~\ref{thm:B}, and its effect is examined in the example at the end of Section~\ref{sec:split}.

For $k=10$ and $k=11$ write $z=(A,B,C,D,E,F,H)\in\F^7$ and use the quartic
\begin{equation}\label{eq:gold}
 g(z)=ABCD+H\bigl(E(BD+AC)+F(CD+AC+AB)\bigr),
\end{equation}
which is the quartic printed by Eriksson \cite{EriARR11} up to the names of the coordinates. It also underlies his graphon for $k=10$ in \cite{EriARR10,EriARRcross}. For a pair, $E(dz)$ and $H(dz)$ denote the corresponding coordinates of $dz$.

\begin{construction}[$k=10$, $2^{16}$ parts]\label{con:10}
Labels $(u,z,t)\in\F^7\times\F^7\times\F^2$ and $h=g$. A blue pair with $H(dz)=1$ becomes red with probability $16/12105$.
\end{construction}

\begin{construction}[$k=11$, $2^{17}$ parts]\label{con:11}
Labels $(u,z,t,a)\in\F^7\times\F^7\times\F^2\times\F$ and $h=g$. A red pair with $E(dz)=1$ becomes blue with probability $2411/942339$. A pair with $dz=dt=0$, $du\ne0$ and $da=1$ is red in the base colouring and becomes blue with probability $139003/571230$.
\end{construction}

For $k=12$ the additional label is a vertex of the Higman--Sims graph \cite{HS1968}. This is a strongly regular graph on $100$ vertices. Each vertex has $22$ neighbours, adjacent vertices have no common neighbour, and two distinct nonadjacent vertices have six. It can be built from the $77$ blocks of the Steiner system $S(3,6,22)$, which are $6$-subsets of a set of $22$ points such that every three points lie in exactly one block. The vertices are one special vertex, the $22$ points and the $77$ blocks. The special vertex is joined to all points, a point is joined to the blocks containing it, and two blocks are joined if they are disjoint.

\begin{construction}[$k=12$, $2^{18}\cdot100$ parts]\label{con:12}
Labels $(u,z,t,c)\in\F^8\times\F^8\times\F^2\times V(\mathcal H)$, where $\mathcal H$ is the Higman--Sims graph. Write $z=(X,Y)$ with $X=(z_1,\dots,z_4)$ and $Y=(z_5,\dots,z_8)$, and for $x\in\F^4$ let
\[
 \alpha(x)=x_1x_3+x_2x_4,\qquad \beta(x)=x_1x_2+x_1x_3+x_3x_4,\qquad \delta(x)=x_1x_2x_3x_4 .
\]
The phase is $h(z)=\delta(X)+\delta(Y)+\alpha(X)\alpha(Y)+\beta(X)\beta(Y)$. With $z_{ijkl}=z_iz_jz_kz_l$ its expansion is
\begin{equation}\label{eq:model:phase12}
\begin{split}
 h={}&z_{1234}+z_{5678}+z_{1256}+z_{1356}+z_{3456}+z_{1257}+z_{2457}\\
 &+z_{3457}+z_{1368}+z_{2468}+z_{1278}+z_{1378}+z_{3478}.
\end{split}
\end{equation}
A red pair with $dz_8=1$ becomes blue with probability $p=517/571972$. A pair with $dz=dt=0$, $du\ne0$ and labels $c$ adjacent in $\mathcal H$ is red in the base colouring and becomes blue with probability $4498350/7401119$.
\end{construction}
The monomial $z_{1357}$ occurs in both $\alpha(X)\alpha(Y)$ and $\beta(X)\beta(Y)$ and cancels, which leaves the thirteen monomials in \eqref{eq:model:phase12}. We refer to $z_8$ as the high coordinate of $z$. The second probability is $\frac{25}{11}\cdot\frac{179934}{672829}$. Since $\mathcal H$ has edge density $22/100$, two independent uniform labels $c$ then give a recolouring with mean probability $\frac12\cdot\frac{179934}{672829}$. This is the same mean as for one binary label $a$ with the condition $da=1$ and rate $179934/672829$. Section~\ref{sec:k12} compares the two choices.

\begin{remark}\label{rem:model:rational}
The graphons of Constructions~\ref{con:8}--\ref{con:12} are fixed step graphons. In each of them the labels are uniform, so all parts have the same measure, and the numbers of parts are $2^{13}$, $2^{15}$, $2^{16}$, $2^{17}$ and $2^{18}\cdot100$. Every entry is zero, one, or one of the printed probabilities or its complement, so all entries are rational and $F_k(W)$ is a rational number. Pairs of equal labels are red, so the diagonal entries equal one.
\end{remark}

\subsection{A random phase for $13\le k\le16$}
For larger $k$ we do not fix the phase. The next construction gives one graphon for each function $h$, and we average over $h$.

\begin{construction}[$13\le k\le16$, random phase]\label{con:random}
Let $h\colon\F^d\to\F$ have $h(0)=0$, and let its values at the $2^d-1$ nonzero points be independent fair bits. The table $h$ is drawn once and is used for all pairs. The graphon $W_h$ has labels $(u,z,t,c)\in\F^d\times\F^d\times\F^2\times V(C_5)$, where $C_5$ is the five-cycle, and $5\cdot2^{2d+2}$ equal parts. Start from the base colouring with phase $h$. A red pair with $dz\ne0$ becomes blue with probability $p$. A pair with $dz=dt=0$, $du\ne0$ and labels $c$ adjacent in $C_5$ is red in the base colouring and becomes blue with probability $5q/4$. The parameters are as follows.
\begin{center}
\begin{tabular}{@{}rrlll@{}}
\toprule
$k$ & $d$ & $p$ & $q$ & $5q/4$\\
\midrule
13 & 9 & $0$ & $12831/38873$ & $64155/155492$\\
14 & 9 & $1/636$ & $329/1000$ & $329/800$\\
15 & 10 & $1/1217$ & $211/500$ & $211/400$\\
16 & 10 & $24019/10^7$ & $6407/25000$ & $6407/20000$\\
\bottomrule
\end{tabular}
\end{center}
\end{construction}
No blue pair is recoloured here. The number $q$ is the rate in the corresponding model in which $c$ is replaced by one bit $a$ and adjacency by $da=1$. Both models recolour a pair with $dz=dt=0$ and $du\ne0$ with mean probability $q/2$. They are compared in Section~\ref{sec:inner}.

There are finitely many tables $h$, and some $h$ satisfies $F_k(W_h)\le\E_hF_k(W_h)$. Lemma~\ref{lem:upper} therefore gives
\begin{equation}\label{eq:model:mean}
 C_k\le\min_hF_k(W_h)\le\E_h F_k(W_h).
\end{equation}
For each $h$ the graphon $W_h$ also has equal parts and rational entries. The certificates concern only the mean in \eqref{eq:model:mean}. They do not identify a table $h$, and the tables for different $k$ need not be related.

\subsection{Averaging over $u$ and $t$}
The clique probabilities are computed by expanding products of edge factors in signs $(-1)^f$. For a set $S$ of pairs on $\{1,\dots,k\}$ let $L_S$ be its Laplacian over $\F$: the off-diagonal entries are the indicators of $S$ and each row sums to zero.

\begin{lemma}\label{lem:signs}
Fix $z_1,\dots,z_k\in\F^d$ and let $u_i\in\F^d$, $t_i\in\F^{2b}$ be independent and uniform. Let $du_{ij}=u_i+u_j$, and similarly for $z$ and $t$.
\begin{enumerate}[label=(\alph*)]
\item $\E(-1)^{\sum_{ij\in S}du_{ij}\cdot dz_{ij}}$ equals one if $\sum_{j:ij\in S}(z_i+z_j)=0$ for every $i$, and zero otherwise.
\item $\E(-1)^{\sum_{ij\in S}Q_b(dt_{ij})}=(-2^{-b})^{r}$ with $r=\rk L_S$.
\end{enumerate}
\end{lemma}
\begin{proof}
In (a) the coefficient of $u_i$ in the exponent is $\sum_{j:ij\in S}(z_i+z_j)$. The $u_i$ are independent and uniform, so the average is one if all these coefficients vanish and zero otherwise.

For (b), the exponent splits over the $b$ planes of $Q_b$. If $x,y\in\F^k$ list the two coordinates of the $k$ labels in one plane, then $\sum_{ij\in S}dx_{ij}\,dy_{ij}=x^TL_Sy$. A plane with form $xy$ therefore contributes $\Pr(L_Sy=0)=2^{-r}$.

In the first plane the form is $xy+x+y$ and the exponent is $x^TL_Sy+\lambda\cdot x+\lambda\cdot y$, where $\lambda$ is the diagonal of $L_S$. Averaging over $y$ gives zero unless $L_Sx=\lambda$. This equation is solvable, because $w^TL_Sw=\lambda\cdot w$ for all $w$, so $\lambda$ is orthogonal to $\ker L_S$, which is the orthogonal complement of the image of the symmetric matrix $L_S$. The solutions form a coset of $\ker L_S$, on which $\lambda\cdot x$ is constant. The plane therefore contributes $2^{-r}(-1)^{\lambda\cdot x}$ for any solution $x$.

It remains to show that $\lambda\cdot x\equiv r\pmod2$. We have $\lambda\cdot x=x^TL_Sx$. If $L'=P^TL_SP$ with $P$ invertible, then $L'$ has diagonal $\lambda'=P^T\lambda$, the vector $x'=P^{-1}x$ solves $L'x'=\lambda'$, and $\lambda'\cdot x'=\lambda\cdot x$. So this number is a congruence invariant. Over $\F$ a symmetric matrix is congruent to an orthogonal sum of blocks $(1)$, hyperbolic $2\times2$ blocks with zero diagonal, and a zero matrix. A block $(1)$ contributes one to $\lambda\cdot x$ and to the rank, and a hyperbolic block contributes zero to $\lambda\cdot x$ and two to the rank. Hence the first plane contributes $(-1)^r2^{-r}$, and the product over the $b$ planes is $(-1)^r2^{-br}$.
\end{proof}

\section{Classification of the base colourings}\label{sec:classification}

In this section $b=1$ and $Q=Q_1$, so $f_h(u,z,t)=u\cdot z+Q(t)+h(z)$ on $G=\F^{2d+2}$ with $h(0)=0$. Let $A_h(v,w)=f_h(v+w)$ be the adjacency matrix of the blue graph, diagonal included; the diagonal is zero. Let $B(s,t)=Q(s+t)+Q(s)+Q(t)$, which is a nondegenerate alternating form. For a function $h$ on $\F^d$ write
\[
 \partial h(x,y)=h(x+y)+h(x)+h(y),\qquad \Delta_xh(y)=h(x+y)+h(y).
\]
Degrees are those of the algebraic normal form. We prove Theorem~\ref{thm:A} in the order (iii), (iv), (i), (ii), (iii), where each statement implies the next one.

\subsection*{\textup{(iii)}$\Rightarrow$\textup{(iv)}$\Rightarrow$\textup{(i)}}
Let $b=h+h'\circ L$ have degree at most three. Then $b(0)=0$, and Lemma~\ref{lem:shear} gives $T$ with $D_T(x,y)=b(x+y)$. Let $\pi(u,z,t)=(L^{-T}(u+T(z)),Lz,t)$. For $v=(u,x,s)$ and $w=(u',y,t)$ we get
\[
 f_{h'}(\pi v+\pi w)=(u+u')\cdot(x+y)+D_T(x,y)+Q(s+t)+h'(L(x+y))=f_h(v+w).
\]
So the bijection $\pi$ is an isomorphism, which is (iv). It permutes parts of equal measure, so the graphons are weakly isomorphic.

\subsection*{\textup{(i)}$\Rightarrow$\textup{(ii)}}
Put $F_h(v,w)=A_h(v,w)+A_h(v,0)+A_h(0,w)$. For $v=(u,x,s)$ and $w=(u',y,t)$,
\begin{equation}\label{eq:A:F}
 F_h(v,w)=u\cdot y+u'\cdot x+B(s,t)+\partial h(x,y).
\end{equation}
Let $R(v)=F_h(v,\cdot)$. Its values at the points $(u',0,0)$ determine $x$, its values at $(0,0,t)$ determine $s$, and then its values at $(0,y,0)$ determine $u$. So the rows $R(v)$ are distinct. If two rows of $A_h$ were equal, their values at $0$ would agree and the rows of $F_h$ would be equal as well. Hence the rows of $A_h$ are distinct.

Suppose the graphons $W,W'$ of $h,h'$ are weakly isomorphic. By \cite{BCL2010} there are measure-preserving maps $\varphi,\psi$ of $[0,1]$ to itself with $W(\varphi(a),\varphi(b))=W'(\psi(a),\psi(b))$ for almost all $(a,b)$. Relate a part $i$ of $W$ to a part $j$ of $W'$ if $\varphi^{-1}(i)\cap\psi^{-1}(j)$ has positive measure. Every part is related to some part. If $i$ is related to $j$ and $k$ to $l$, then $A_h(i,k)=A_{h'}(j,l)$, because both graphons are constant on products of parts. Let $i$ and $i'$ both be related to $j$. For each $k$ choose $l$ related to $k$. Then $A_h(i,k)=A_{h'}(j,l)=A_h(i',k)$, so $i=i'$ since the rows are distinct. By symmetry the relation is a bijection. It is an isomorphism of the colourings, diagonal included, and no switch is needed.

\subsection*{\textup{(ii)}$\Rightarrow$\textup{(iii)}}
Condition (ii) means that there are a bijection $\pi\colon G\to G$ and a function $\beta\colon G\to\F$ with $A_{h'}(\pi v,\pi w)=A_h(v,w)+\beta(v)+\beta(w)$ for all $v,w$, including $v=w$. Translations of $G$ are automorphisms, so we may assume $\pi(0)=0$. In the normalized matrix each of $\beta(v),\beta(w),\beta(0)$ occurs twice, so
\begin{equation}\label{eq:A:normiso}
 F_{h'}(\pi v,\pi w)=F_h(v,w).
\end{equation}

\emph{The pairing.} Let $X=\{R(v)\}$ and let $V$ be its span in the space of functions $G\to\F$. Put $\langle R(v),R(w)\rangle=F_h(v,w)$. If $\sum_iR(v_i)=0$ then $\sum_iF_h(v_i,w)=0$ for each $w$. Since $F_h$ is symmetric, this extends to a well-defined symmetric bilinear form on $V$. It is nondegenerate, because $\langle a,R(w)\rangle=a(w)$ for $a\in V$. Primes denote the corresponding objects for $h'$. By \eqref{eq:A:normiso} the map $R(v)\mapsto R'(\pi v)$ extends to a linear isometry $V\to V'$ that carries $X$ onto $X'$.

\emph{Periods.} Let $P=\{a\in V:X+a=X\}$. This is a subspace. Since $h(0)=0$ we have $R(0)=0$, so $0\in X$ and $P\subseteq X$. Put
\[
 N_h=\{x\in\F^d:\deg\Delta_xh\le2\}.
\]
The identity $\Delta_{x+x'}h=\Delta_xh+\Delta_{x'}h+\Delta_x\Delta_{x'}h$ shows that $N_h$ is a subspace. We claim that
\begin{equation}\label{eq:A:periods}
 R(u,x,s)\in P\iff x\in N_h .
\end{equation}
Since $X$ is finite, $R(u,x,s)\in P$ if and only if $R(u,x,s)+R(u',y,t)$ is a row for all $(u',y,t)$. If this sum is a row, testing as above shows that its last two labels are $x+y$ and $s+t$. By \eqref{eq:A:F} the sum is therefore a row if and only if the function
\[
 \partial h(x,w)+\partial h(y,w)+\partial h(x+y,w)=\Delta_y\Delta_xh(w)+\Delta_y\Delta_xh(0)
\]
is linear in $w\in\F^d$, since a linear function can be absorbed in the first label. The equality uses $h(0)=0$. The function vanishes at $w=0$, so it is linear if and only if $\deg\Delta_y\Delta_xh\le1$. This holds for all $y$ if $\deg\Delta_xh\le2$. If $\deg\Delta_xh=k\ge3$, choose a variable $w_i$ in a monomial of degree $k$. Then $\Delta_{e_i}\Delta_xh$ has degree $k-1\ge2$. This proves \eqref{eq:A:periods}.

\emph{Reduction.} Let $m=d-\dim N_h$ and choose coordinates in which $N_h$ is spanned by the last $d-m$ unit vectors. For such a unit vector $e_i$ the function $\Delta_{e_i}h$ is the formal derivative of $h$ in $z_i$, so every monomial of $h$ containing $z_i$ has degree at most three. By Lemma~\ref{lem:shear} a shear removes all these monomials. The reduced $h$ depends only on the first $m$ coordinates of $z$, which we call active. Adding a polynomial of degree at most three does not change $N_h$, so $N_h$ is still the span of the last $d-m$ unit vectors. We reduce $h'$ in the same way, with $m'$ active coordinates. The shears and the linear changes of $z$, with the corresponding changes of $u$, are isomorphisms. They fix the origin, because the maps $T$ constructed in the proof of Lemma~\ref{lem:shear} vanish at zero. So we may compose $\pi$ with them and assume that both phases are reduced and still $\pi(0)=0$.

Let $S$ be the space formed by $t$ and the $d-m$ discarded pairs of coordinates of $u$ and $z$. The part of $f_h$ on $S$ is a quadratic form with nondegenerate polar form, again written $B$. Labels are now $(u,x,s)\in\F^m\times\F^m\times S$, and \eqref{eq:A:F} holds with $h$ regarded as a function on $\F^m$. By \eqref{eq:A:periods} $P$ consists of the rows $R(u,0,s)$, and $R(u,0,s)$ is linear in $(u,s)$.

\emph{The active coordinate.} The isometry carries $P$ onto $P'$. By \eqref{eq:A:F} we have $\langle R(u,0,s),\allowbreak R(u',0,s')\rangle=B(s,s')$, so the radical of the form on $P$ is $\{R(u,0,0)\}$, of size $2^m$. Hence $m=m'$, and $\pi(u,0,0)=(Mu,0,0)$ for some $M\in\GL(m,2)$. For every row, $\langle R(u,0,0),\allowbreak R(v,y,t)\rangle=u\cdot y$. So if $\pi(v,y,t)$ has active coordinate $y'$ then $u\cdot y=Mu\cdot y'$ for all $u$, which means
\begin{equation}\label{eq:A:L0}
 y'=L_0y,\qquad L_0=M^{-T}.
\end{equation}

\emph{A section.} Write $\pi(0,x,0)=(U(x),L_0x,\sigma(x))$. Any element $R'(v,0,t)$ of $P'$ is the image of some $R(v_0,0,t_0)\in P$, whose pairing with $R(0,x,0)$ is $v_0\cdot x$. Hence $v\cdot L_0x+B(\sigma(x),t)=v_0\cdot x$, and $B(\sigma(x),t)$ is linear in $x$ for each $t$. As $B$ is nondegenerate, $\sigma$ is linear. Put $\kappa=h+h'\circ L_0$. Comparing the pairing of $R(0,x,0)$ and $R(0,y,0)$ with that of their images gives
\begin{equation}\label{eq:A:mixed}
 \partial\kappa(x,y)=U(x)\cdot L_0y+U(y)\cdot L_0x+B(\sigma(x),\sigma(y)).
\end{equation}
Every monomial on the right has degree at most one in $x$ or in $y$. As in the proof of Lemma~\ref{lem:shear}, a monomial of $\kappa$ of degree at least four would give a monomial on the left of degree at least two in $x$ and in $y$. So $\deg\kappa\le3$.

\emph{Conclusion.} The discarded parts of the two $z$-spaces have the same dimension $d-m$. Let $L$ act as $L_0$ on the active part and as any isomorphism between the discarded parts. Then $h+h'\circ L$ has degree at most three for the reduced phases. Undoing the reductions composes $L$ with linear isomorphisms and adds polynomials of degree at most three, so (iii) holds for the original phases. This proves that (i)--(iv) are equivalent. In particular, base colourings that are isomorphic up to switching are isomorphic.

\subsection*{Marked colourings}
Let $0<p<1$, let $\ell,\ell'\ne0$ be linear functionals on $\F^d$, and recolour blue pairs with $\ell(dz)=1$, respectively $\ell'(dz)=1$, red with probability $p$. If $h+h'\circ L$ has degree at most three and $\ell'\circ L=\ell$, then the isomorphism in (iv) preserves the marks, so the weighted graphons are weakly isomorphic.

Conversely, let the weighted graphons be weakly isomorphic. The blue density of a pair is $0$, $1$ or $1-p$, and these are distinct. It is positive exactly when $f_h=1$, so two equal rows of the weighted matrix would give equal rows of $A_h$. The argument for (i)$\Rightarrow$(ii) therefore yields a bijection $\pi$ that preserves blue densities, and after a translation $\pi(0)=0$. It is an isomorphism of the base colourings, and it preserves the mark on every blue pair.

Summing over $u$ first gives $\sum_v(-1)^{f_h(v)}=2^d\sum_t(-1)^{Q(t)}=-2^{d+1}$, so $f_h=1$ on a proportion $\frac12+2^{-d-2}$ of $G$. A set of more than half the elements generates $G$, so the blue graph is connected. Along a blue path from $0$ to $v$ and its image under $\pi$, the values of $\ell$ and $\ell'$ on the $z$-labels change in the same steps, and both vanish at the origin. Therefore $\ell'(\pi v)=\ell(v)$ for all $v$, where the functionals are applied to the $z$-labels.

We reduce the phases as before. The functionals are transported by the linear changes of $z$, and shears do not change $z$. So the relation $\ell'(\pi v)=\ell(v)$ persists. Write $\ell=(\lambda,\mu)$ and $\ell'=(\lambda',\mu')$ according to active and discarded coordinates. On $P$ the active coordinate is zero and $\ell$ takes the values of $\mu$. Since $\pi$ maps $P$ onto $P'$, we have $\mu=0$ if and only if $\mu'=0$. If both vanish, \eqref{eq:A:L0} gives $\lambda=\lambda'L_0$, and the map $L$ above satisfies $\ell'\circ L=\ell$. Otherwise choose an isomorphism $E$ of the discarded parts with $\mu'E=\mu$, and a linear map $C$ from the active to the discarded part with $\mu'C=\lambda+\lambda'L_0$. Both exist because $\mu,\mu'\ne0$. The map $L(x,n)=(L_0x,Cx+En)$ is invertible and satisfies $\ell'\circ L=\ell$. The reduced phase $h'$ does not involve discarded coordinates, so $h+h'\circ L$ still has degree at most three. Undoing the reductions as before completes the proof of Theorem~\ref{thm:A}.\qed

\begin{remark}
If $h(0)=1$ is allowed, the value $h(0)$ is a further invariant of isomorphism up to switching with the diagonal included. The matrix $\bigl((-1)^{f_h(v+w)}\bigr)$ has constant diagonal $(-1)^{h(0)}$, and a switch does not change the diagonal, because it conjugates the matrix by a diagonal matrix of signs.
\end{remark}

\section{Balanced splitting}\label{sec:split}

Several of our constructions recolour a pair only if the two endpoints carry different values of an extra label. This section gives the exact effect of such a rule. Fix $k\ge3$ and put $M=\binom k2$ and $D=2^{M-1}$, so that $F=F_k$ is $D$ times the monochromatic density.

Let $W$ be a graphon and let $S$ be a symmetric measurable set of pairs of positive measure $\rho$ such that $W=1$ almost everywhere on $S$. We also write $S$ for its indicator. Let $c\ge2$ be an integer. Give each vertex an independent uniform colour $a\in\{1,\dots,c\}$, independent of its label, put $K_{ij}=\frac c{c-1}\ind{a_i\ne a_j}$, and let
\begin{equation}\label{eq:split:Ws}
 W_s=W-s\,S\,K,\qquad 0\le s\le 1-\tfrac1c .
\end{equation}
We call such $s$ admissible. Since $\E K_{ij}=1$, the number $s$ is the average change on $S$, and pairs in $S$ with different colours change by $sc/(c-1)$. The restriction on $s$ guarantees $0\le W_s\le1$. If $W=0$ on $S$, everything below applies to $1-W$, since $F(W)=F(1-W)$. For a set $J$ of edges of $K_k$ write
\[
 R_{-J}=\prod_{ij\notin J}W_{ij},\qquad B_{-J}=\prod_{ij\notin J}(1-W_{ij}),\qquad S_J=\prod_{ij\in J}S_{ij},
\]
where $W_{ij}=W(x_i,x_j)$ and $S_{ij}=S(x_i,x_j)$. Finally put
\[
 \Delta=\E\bigl[R_{-12}-B_{-12}\bigm|S_{12}=1\bigr],\qquad \eta=\E[S_{12}S_{13}] .
\]

\setcounter{maintheorem}{1}
\begin{maintheorem}\label{thm:B}
Let $k\ge3$ and $c\ge2$, and let $W$, $S$ and $W_s$ be as above.
\begin{enumerate}[label=(\alph*)]
\item Let $\chi_J(c)$ be the number of proper $c$-colourings of the graph $J$ on $k$ vertices. Then
\begin{equation}\label{eq:split:chrom}
 F(W_s)=D\sum_{J\subseteq E(K_k)}s^{\abs J}\,\frac{\chi_J(c)}{c^k}\Bigl(\frac c{c-1}\Bigr)^{\abs J}\,\E\bigl[S_J\bigl((-1)^{\abs J}R_{-J}+B_{-J}\bigr)\bigr].
\end{equation}
\item With $A=DM\rho\Delta$ and $C=DM(M-1)\eta$ we have $F(W_s)\le F(W)-As+\tfrac12Cs^2$ for all admissible $s$, and $s\mapsto F(W_s)$ is convex. Hence $F(W_s)<F(W)$ for some admissible $s$ if and only if $\Delta>0$.
\item Let $\mathcal P$ be a family of graphons with $W\in\mathcal P$ and $F\ge L$ on $\mathcal P$. If $As-\frac12Cs^2>F(W)-L$ for some admissible $s$, then $F(W_s)<F(V)$ for every $V\in\mathcal P$.
\end{enumerate}
\end{maintheorem}
\begin{proof}
Expand both products in $F(W_s)$ over the set $J$ of edges from which the term with $s$ is taken. This term is $-sS_{ij}K_{ij}$ in the red product and $+sS_{ij}K_{ij}$ in the blue one. Colours and labels are independent, and $\E\prod_{ij\in J}K_{ij}=\bigl(\frac c{c-1}\bigr)^{\abs J}c^{-k}\chi_J(c)$. This is (a).

If $J$ is a forest then $\chi_J(c)=c^{k-\abs J}(c-1)^{\abs J}$, so $\E\prod_{ij\in J}K_{ij}=1$. In particular the linear term of $F(W_s)$ has coefficient $-DM\,\E[S_{12}(R_{-12}-B_{-12})]=-A$. The second derivative is
\[
 F''(s)=D\sum_{e\ne f}\E\Bigl[S_eS_fK_eK_f\Bigl(\prod_{g\ne e,f}(W_s)_g+\prod_{g\ne e,f}(1-(W_s)_g)\Bigr)\Bigr],
\]
summed over ordered pairs of distinct edges. It is nonnegative because $K\ge0$. Since $k\ge3$ there is at least one other edge $g$, so the inner bracket is at most $(W_s)_g+1-(W_s)_g=1$. Also $\E K_eK_f=1$, because $\{e,f\}$ is a forest. So each summand is at most $\E[S_eS_f]$, which is $\rho^2$ for disjoint edges and $\eta$ for edges that share a vertex, and $\eta\ge\rho^2$ by the Cauchy--Schwarz inequality. This gives $0\le F''\le C$.

Integrating twice gives the upper bound in (b). If $\Delta>0$ then $A>0$ and the bound is below $F(W)$ for small $s>0$. If $\Delta\le0$ then $F(W_s)\ge F(W)-As\ge F(W)$ by convexity. In (c) the hypothesis and (b) give $F(W_s)<L\le F(V)$.
\end{proof}

The test in (c) uses a crude bound for the second derivative, so it is useful only when $F(W)-L$ is known to be tiny. It is often simpler to compute the polynomial $F(W_s)$ and to compare it with $L$ directly. The example at the end of this section is treated in that way.

\subsection{Comparison with a constant change}
Parts (b) and (c) of Theorem~\ref{thm:B} hold in the same form for the graphon $W-sS$, in which all pairs in $S$ change by $s$, with the same proof and $K$ replaced by one. The next statement isolates the effect of the split itself. For a graph $J$ let $\varphi_J(c)$ be its flow polynomial, that is, the number of nowhere-zero flows on $J$ with values in $\mathbb Z/c$. It is zero if $J$ has a bridge.

\begin{corollary}\label{cor:split:cycle}
Let $c\ge2$, let $s$ be admissible, and put $W'=W-sS$. Then
\begin{equation}\label{eq:split:flow}
 F(W_s)-F(W')=D\sum_{J\ne\emptyset}\frac{s^{\abs J}\varphi_J(c)}{(c-1)^{\abs J}}\,\E\Bigl[S_J\Bigl(\prod_{ij\notin J}W'_{ij}+(-1)^{\abs J}\prod_{ij\notin J}(1-W'_{ij})\Bigr)\Bigr].
\end{equation}
In particular, as $s\to0$,
\begin{equation}\label{eq:split:triangle}
 F(W_s)-F(W')=\frac{D\binom k3}{(c-1)^2}\,s^3\,\E\bigl[S_{12}S_{23}S_{13}(R_{-\triangle}-B_{-\triangle})\bigr]+O(s^4),
\end{equation}
where $\triangle=\{12,13,23\}$.
\end{corollary}
\begin{proof}
We have $W_s=W'-sS(K-1)$ and $K_{ij}-1=(1-c\ind{a_i=a_j})/(c-1)$. Let $\omega$ be a primitive $c$-th root of unity. Then $1-c\ind{a_i=a_j}=-\sum_{r\ne0}\omega^{r(a_i-a_j)}$, where $r$ runs over the nonzero residues modulo $c$. Orient the edges of $J$, multiply these sums over $J$ and average over the colours. A choice of nonzero residues on the edges contributes one if it is a flow and zero otherwise. Hence
\[
 \E\prod_{ij\in J}(K_{ij}-1)=\frac{(-1)^{\abs J}\varphi_J(c)}{(c-1)^{\abs J}} .
\]
Now expand as in the proof of Theorem~\ref{thm:B}(a), with $W'$ and $K-1$ in place of $W$ and $K$. The term $J=\emptyset$ is $F(W')$, and this gives \eqref{eq:split:flow}.

The only nonempty graphs without bridges and with at most three edges are the triangles, and $\varphi_\triangle(c)=c-1$. All other terms in \eqref{eq:split:flow} are $O(s^4)$. Replacing $W'$ by $W$ in the triangle terms changes them by $O(s^4)$. This gives \eqref{eq:split:triangle}.
\end{proof}

So the split and the constant change have the same derivatives of order one and two at $s=0$. In \eqref{eq:split:flow} all red terms are nonnegative, and a split can beat the constant change only through blue terms with $\abs J$ odd. If the coefficient of $s^3$ in \eqref{eq:split:triangle} is negative, then the leading gain is largest for $c=2$. This is a statement about small $s$ only, and the admissible range $s\le1-\frac1c$ is also shortest for $c=2$.

For $c=2$ the number $\varphi_J(2)$ is one if all degrees of $J$ are even and zero otherwise. Suppose in addition that $S$ is bipartite, that is, $S\subseteq(X\times Y)\cup(Y\times X)$ for some disjoint sets $X$ and $Y$. A graph with all degrees even and an odd number of edges is an edge-disjoint union of cycles, one of which is odd, so $S_J=0$ for such $J$. Hence $F(W_s)\ge F(W-sS)$ for every admissible $s$. This argument needs $c=2$. For $c\ge3$ there are bipartite graphs with an odd number of edges and $\varphi_J(c)>0$. An example is the hexagon with one long diagonal, which has seven edges and $\varphi_J(c)=(c-1)(c-2)$. We make no claim for bipartite $S$ and $c\ge3$.

\subsection{A split is not a relabelling}
The next lemma holds for every $c\ge2$.

\begin{lemma}\label{lem:split:rows}
Let $W$ be a step graphon with $N$ parts of positive measure and no two equal rows. Let $S$ be a union of products of two parts, and suppose that for every part $x$ there is a part $y$ with $x\times y\subseteq S$. If $s>0$ is admissible and
\[
 \frac{sc}{c-1}<\min_{x\ne x'}\max_y\,\abs{W(x,y)-W(x',y)},
\]
then $W_s$ has exactly $cN$ distinct rows, and it is not weakly isomorphic to a step graphon with $N$ parts.
\end{lemma}
\begin{proof}
The parts of $W_s$ are the pairs $(x,a)$ of a part $x$ of $W$ and a colour $a$. Let $x\ne x'$ and choose $y$ that attains the maximum. The entries of $W_s$ at $((x,a),(y,b))$ and $((x',a'),(y,b))$ arise from $W(x,y)$ and $W(x',y)$ by subtracting $0$ or $sc/(c-1)$ each. By hypothesis they differ.

Now let $a\ne a'$ be two colours on the same part $x$, and choose $y$ with $x\times y\subseteq S$. Compare the two rows at the part $(y,a)$. The row of $(x,a)$ has the entry $W(x,y)$ there, and the row of $(x,a')$ has the entry $W(x,y)-sc/(c-1)$. So the rows differ. The comparison has to be made at one of the colours $a$, $a'$, since at $(y,b)$ with $b\ne a,a'$ the two entries agree.

Weakly isomorphic step graphons have the same number of distinct rows, where only parts of positive measure are counted. A step graphon with $N$ parts has at most $N$ distinct rows.
\end{proof}

\subsection{An example for nine vertices}
Take the base colouring of Construction~\ref{con:9} and let $S$ be the set of pairs with $dz=dt=0$ and $du\notin\{0,\e\}$. These pairs are red, and $\rho=62/2^{14}$. We compare three families.
\begin{enumerate}[label=(\roman*)]
\item Blue pairs with $\e\cdot dz=1$ become red with probability $p$.
\item In addition, every pair in $S$ becomes blue with probability $q$.
\item As in (ii), but only pairs in $S$ with $da=1$ become blue, with probability $q$.
\end{enumerate}
Family (iii) is the split of the graphons in (i) with $c=2$ and $s=q/2$, and it contains Construction~\ref{con:9}. In each family $F_9$ is a polynomial with rational coefficients in the rates. If all Bernstein coefficients of a polynomial on a box are larger than $L$, then the polynomial is larger than $L$ on the box. By an exact computation of this kind with repeated bisection of the boxes (Section~\ref{sec:repro}), the numbers
\[
 0.60168636926851,\qquad 0.60168257489652,\qquad 0.60168257475017
\]
are lower bounds for $F_9$ on the families (i), (ii) and (iii), for all rates in $[0,1]$. Construction~\ref{con:9} has $F_9<0.601682574750180$, which is below the first two numbers. So Construction~\ref{con:9} is strictly better than every member of the unsplit families (i) and (ii). The certified margin over family (ii) is only about $1.46\cdot10^{-10}$. The comparison concerns this base colouring, this cut and this set $S$. It gives no lower bound for $C_9$.

\subsection{Related work}
For $c=2$ the kernel $K-1$ is minus a product of two signs, one for each endpoint. Splittings of this kind over a factor with two elements, and the resulting triangle terms, appear in Even-Zohar and Feinstein \cite{EZF2026}. The bilinear refinement of Eriksson, dated 4 December 2026 (Theorem 3.2(i) at \url{https://github.com/lluiseriksson/c89c-ramsey-k6-bilinear-refinement}), uses the same mechanism, in which only graphs with all degrees even contribute. We make no priority claim for these observations or for the expansions \eqref{eq:split:chrom} and \eqref{eq:split:flow}.

\section{Inner labels}\label{sec:inner}

Several of our constructions contain a bit that is used only to recolour red pairs whose other labels nearly agree. In this section we replace that bit by a label from another graph. We show that the blue clique density does not notice the change if both graphs are triangle-free and have the same weighted edge density, we compute the effect on the red density, and we prove that the five-cycle is better than two labels for cliques of order between $4$ and $16$.

\subsection{Set-up}\label{ssec:inner:setup}
Each vertex carries an \emph{outer label} from a finite probability space $X$ and an \emph{inner label} from a probability space $\Omega$. The two are independent, and different vertices are independent. The outer label determines the \emph{cell} of the vertex and its \emph{bin} inside the cell. Let $U\colon\Omega^2\to[0,1]$ be symmetric and measurable. Given all labels, the pairs are coloured by independent coins according to the following rules.
\begin{enumerate}[label=(\roman*)]
\item A pair in different cells is blue with a probability that depends only on the two outer labels.
\item A pair in the same cell and the same bin is red.
\item A pair in the same cell and in different bins is blue with probability $U(c,c')$, where $c,c'$ are the two inner labels, and red otherwise.
\end{enumerate}
We call $U$ the \emph{inner kernel}. For a graph $F$ on $\{1,\dots,m\}$ write $t(F,U)=\E\prod_{ij\in F}U(c_i,c_j)$ with independent inner labels $c_i$. We say that $U$ is \emph{regular of degree $\alpha$} if $\E_{c'}U(c,c')=\alpha$ for almost every $c$. We compare two kernels.
\begin{itemize}
\item $U_2$ lives on two equally likely labels. It equals $q$ on unlike labels and $0$ on equal labels.
\item $U_5$ lives on $\mathbb Z/5$ with the uniform measure. It equals $5q/4$ if $c-c'=\pm1$ and $0$ otherwise.
\end{itemize}
Here $0<q\le4/5$, so that $5q/4\le1$. Both kernels are regular of degree $q/2$, because $\frac12q=\frac25\cdot\frac{5q}4$, and $t(K_3,U_2)=t(K_3,U_5)=0$, because $K_2$ and the five-cycle contain no triangle.

\subsection{Blue cliques}

\begin{proposition}\label{prop:blueinv}
Let $t(K_3,U)=0$ and let $\alpha=\E U(c,c')$ be the mean of $U$. For every $k$, the conditional probability, given all outer labels, that $k$ random vertices span a blue clique depends on $U$ only through $\alpha$. In particular the density of blue $K_k$ depends on $U$ only through $\alpha$.
\end{proposition}
\begin{proof}
Fix the outer labels. Suppose first that some cell contains three of the vertices, say with inner labels $c_1,c_2,c_3$. The conditional probability that these three span a blue triangle is at most $\E\,U(c_1,c_2)U(c_2,c_3)U(c_1,c_3)=t(K_3,U)=0$. Hence the blue clique probability is zero.

Otherwise each cell contains at most two of the vertices. If the two vertices of some cell lie in the same bin, the probability is again zero. In the remaining case the pairs inside cells are disjoint. Their inner labels and coins are therefore independent, and each of these pairs is blue with probability $\alpha$. The pairs in different cells are blue with probabilities that do not involve the inner labels, and their coins are independent of everything else. So the conditional probability is $\alpha^s$ times the product of the blue probabilities of the pairs in different cells, where $s$ is the number of cells with two vertices.
\end{proof}

Since the identity holds before the outer labels are averaged, every estimate for the blue density that is obtained by summing or bounding over outer labels stays valid when $U$ is replaced by another triangle-free kernel with the same mean.

\subsection{The red factor of a cell}
Let $m,N\ge1$. Let $\beta_1,\dots,\beta_m$ be independent uniform elements of a set of $N$ bins and let $c_1,\dots,c_m$ be independent inner labels, independent of the bins. Define
\begin{equation}\label{eq:inner:Pm}
 P_m(U,N)=\E\prod_{1\le i<j\le m}\bigl(1-\ind{\beta_i\ne\beta_j}U(c_i,c_j)\bigr).
\end{equation}
This is the probability that $m$ vertices in one cell with independent uniform bins span a red clique. For a graph $F$ on $\{1,\dots,m\}$ let $\chi_F(N)$ be the number of proper colourings of $F$ with $N$ colours.

\begin{lemma}\label{lem:inner:red}
For every inner kernel $U$,
\begin{equation}\label{eq:inner:expand}
 P_m(U,N)=\sum_{F\subseteq K_m}(-1)^{e(F)}\,t(F,U)\,\frac{\chi_F(N)}{N^m}.
\end{equation}
Let $U$ and $U'$ be regular of the same degree $\alpha$ with $t(K_3,U)=t(K_3,U')=0$. Then $P_m(U,N)=P_m(U',N)$ for $m\le3$, and
\begin{equation}\label{eq:inner:four}
 P_4(U,N)-P_4(U',N)=3\bigl(t(C_4,U)-t(C_4,U')\bigr)\frac{(N-1)^4+(N-1)}{N^4}.
\end{equation}
\end{lemma}
\begin{proof}
Expand the product in \eqref{eq:inner:Pm} over the set $F$ of pairs from which the second term is taken. The bins and the inner labels are independent, and the probability that $\beta_i\ne\beta_j$ for all $ij\in F$ is $\chi_F(N)/N^m$. This gives \eqref{eq:inner:expand}.

If $F$ is a forest, then integrating over the inner label of a leaf gives a factor $\alpha$, and by induction $t(F,U)=\alpha^{e(F)}$. If $F$ contains a triangle, then $0\le t(F,U)\le t(K_3,U)=0$. The same holds for $U'$. So only graphs $F$ that contain a cycle and no triangle can contribute to the difference. There are none on at most three vertices. On four vertices such a graph is a four-cycle without a chord, and there are three of them. Finally $\chi_{C_4}(N)=(N-1)^4+(N-1)$.
\end{proof}

For the two kernels above, $t(C_4,U)$ is the sum of the fourth powers of the eigenvalues of the integral operator with kernel $U$. The eigenvalues of $U_2$ are $\pm q/2$, and those of $U_5$ are $\frac q2\cos(2\pi j/5)$ for $0\le j\le4$. Hence $t(C_4,U_2)=\frac{q^4}8$ and $t(C_4,U_5)=\frac{q^4}{16}\cdot\frac{15}8=\frac{15q^4}{128}$, and
\[
 P_4(U_2,N)-P_4(U_5,N)=\frac{3q^4}{128}\cdot\frac{(N-1)^4+(N-1)}{N^4}.
\]
This is positive for $N\ge2$. For larger cells we need the following comparison.

\begin{lemma}\label{lem:inner:cell}
Let $0<q\le4/5$, $1\le m\le16$ and $N\ge1$. Then $P_m(U_5,N)\le P_m(U_2,N)$, with strict inequality if and only if $m\ge4$ and $N\ge2$.
\end{lemma}

The proof occupies Section~\ref{ssec:inner:cell}. We first state the consequence for clique densities.

\subsection{Five-cycle against two labels}
For $k$ random vertices with outer labels $x=(x_1,\dots,x_k)$ let $\rho(x)$ be the conditional probability that all pairs in different cells are red. This number does not depend on the inner labels. Let $\Pr_\rho$ be the law of $x$ weighted by $\rho$, that is, $\Pr_\rho(x)=\Pr(x)\rho(x)/\E\rho$. We have $\E\rho>0$, because with positive probability all $k$ outer labels are equal and then $\rho=1$. The hypothesis for the red density is the following.

\begin{enumerate}[label=(R)]
\item\label{it:inner:R} There is a function $G$ of the outer labels $x$ that determines the partition of the $k$ vertices into cells and for which the following holds under $\Pr_\rho$, conditionally on $G$. For each occupied cell $C$ there is a set $B_C$ of bins, determined by $G$, with $N_C\ge1$ elements. The bin of each vertex of $C$ is uniformly distributed on $B_C$, and the bins of all $k$ vertices are independent.
\end{enumerate}

So all vertices in one cell choose from one common set of bins, and the choices are both independent and uniform. The number $N_C$ may depend on $G$ and on the cell.

\begin{theorem}\label{thm:C5}
Let $0<q\le4/5$, and consider two models as in Section~\textup{\ref{ssec:inner:setup}} that have the same outer labels, cells, bins and rules for pairs in different cells, one with inner kernel $U_2$ and the other with inner kernel $U_5$.
\begin{enumerate}[label=(\alph*)]
\item For every $k$ the densities of blue $K_k$ in the two models are equal. This is true even conditionally on all outer labels.
\item Let $4\le k\le16$ and assume \textup{\ref{it:inner:R}}. Then the density of red $K_k$ for $U_5$ is at most the density for $U_2$. It is strictly smaller if and only if, with positive $\Pr_\rho$-probability, some cell $C$ contains at least four of the $k$ vertices and has $N_C\ge2$.
\end{enumerate}
\end{theorem}
\begin{proof}
Part (a) is Proposition~\ref{prop:blueinv}, since both kernels have mean $q/2$ and no triangles.

For (b), let $U$ be one of the two kernels. Given the outer labels, the pairs in different cells are all red with probability $\rho(x)$, and inner labels and coins in different cells are independent. By \ref{it:inner:R} the density of red $K_k$ is therefore
\begin{equation}\label{eq:inner:red}
 \E\rho\cdot\E_{\rho}\prod_C P_{\abs C}(U,N_C),
\end{equation}
where $\E_\rho$ is the expectation under $\Pr_\rho$, the product runs over the occupied cells, and $\abs C$ is the number of the $k$ vertices in $C$. All factors are positive, since with positive probability all inner labels in a cell are equal, and then no pair in the cell is recoloured. By Lemma~\ref{lem:inner:cell} each factor for $U_5$ is at most the corresponding factor for $U_2$, with strict inequality exactly if $\abs C\ge4$ and $N_C\ge2$. The product is strictly smaller if and only if at least one factor is. The claim follows by taking expectations.
\end{proof}

For $k\le3$ the argument gives equality of the red densities. We make no statement for $k>16$.

\begin{remark}
In the comparison of single cells it is not enough that the bins are independent. The common uniform distribution in \ref{it:inner:R} is also needed. Take $q=4/5$ and seven vertices in one cell whose bins are fixed, five vertices in one bin and two in another. The probability that they span a red clique is $187209/9765625$ for $U_2$ and $309/15625=193125/9765625$ for $U_5$, so here the five-cycle is worse.
\end{remark}

\subsection{The models of this paper}
We now verify hypothesis \ref{it:inner:R} for a family of models with quadratic and arbitrary phases.

\begin{corollary}\label{cor:inner:models}
Let $d\ge1$, let $h\colon\F^d\to\F$ satisfy $h(0)=0$, and let $p\colon\F^d\setminus\{0\}\to[0,1]$. Take uniform outer labels $(u,z,t)\in\F^d\times\F^d\times\F^2$ and the base colouring in which a pair is blue if $du\cdot dz+\ind{dt\ne0}+h(dz)=1$ and red otherwise. Recolour a red pair with $dz\ne0$ blue with probability $p(dz)$, and recolour a pair with $dz=dt=0$ and $du\ne0$ blue with probability $U(c,c')$. Let $0<q\le4/5$ and $4\le k\le16$. Then the densities of blue $K_k$ for $U=U_2$ and $U=U_5$ are equal, and the density of red $K_k$ is strictly smaller for $U_5$. The same holds for the averages of these densities over any probability distribution on the functions $h$ with $h(0)=0$.
\end{corollary}
\begin{proof}
Let the cell of a vertex be $(z,t)$ and let its bin be $u$. A pair in one cell is red in the base colouring, since $h(0)=0$. So the model is of the kind described in Section~\ref{ssec:inner:setup}, and the statement on blue cliques follows from Theorem~\ref{thm:C5}(a).

For red cliques fix $z_1,\dots,z_k$ and $t_1,\dots,t_k$. Let $D$ be the span of the vectors $z_i+z_j$, let $r=\dim D$, and let $D^\perp=\{v\in\F^d: v\cdot w=0\text{ for all }w\in D\}$. Let $G$ consist of all $z_i$, all $t_i$ and all cosets $u_i+D^\perp$. It determines the cells. No blue pair is ever recoloured red. Hence $\rho$ is the product, over the pairs $ij$ in different cells, of the indicator of
\begin{equation}\label{eq:inner:base}
 (u_i+u_j)\cdot(z_i+z_j)+\ind{t_i\ne t_j}+h(z_i+z_j)=0
\end{equation}
and, if $z_i\ne z_j$, of the factor $1-p(z_i+z_j)$. This product does not change if a single $u_i$ is moved by an element of $D^\perp$. So $\rho$ is a function of $G$. Under the uniform law, conditionally on $G$, the $u_i$ are independent and $u_i$ is uniform on its coset $u_i+D^\perp$. Weighting by a function of $G$ does not affect this conditional law.

It remains to show that the vertices of one cell have the same coset if $\rho>0$. Let $z_i=z_{i'}$ and $t_i=t_{i'}$. If $z_j\ne z_i$, then \eqref{eq:inner:base} holds for the pairs $ij$ and $i'j$. Adding the two equations gives $(u_i+u_{i'})\cdot(z_i+z_j)=0$. If $z_j=z_i$ this is trivially true. For fixed $i$ the vectors $z_i+z_j$ with $1\le j\le k$ span $D$. Hence $u_i+u_{i'}\in D^\perp$. This proves \ref{it:inner:R} with $B_C$ the common coset and $N_C=\abs{D^\perp}=2^{d-r}$ for every cell.

Finally, all $(z_i,t_i)$ are equal with probability $2^{-(d+2)(k-1)}>0$. In this case there is one cell, $\rho=1$, $r=0$ and $N_C=2^d\ge2$. Since $k\ge4$, the inequality is strict by Theorem~\ref{thm:C5}(b). The statement for averages over $h$ follows, since the inequality is strict for each of the finitely many $h$.
\end{proof}

The proof also covers recolouring probabilities for red pairs with $dz\ne0$ that depend on the labels $z$ and $t$ of the two endpoints and on further outer labels that are independent of $(u,z,t)$ and of the inner labels. One adds the further labels to $G$. Then $\rho$ is still a function of $G$, and the $u_i$ are still independent and uniform on their cosets given $G$.

Corollary~\ref{cor:inner:models} applies to Construction~\ref{con:11}, where $q=139003/571230$, to the variant of Construction~\ref{con:12} with one binary label and $q=179934/672829$, and to Construction~\ref{con:random}, where the inner kernel is $U_5$ and all values of $q$ are below $4/5$. In particular the density of Construction~\ref{con:11} becomes strictly smaller if its bit is replaced by the five-cycle with rate $5q/4$. We have not computed the new value, and Table~\ref{tab:bounds} does not use it. The corollary does not compare the five-cycle with the Higman--Sims graph. It does not apply to all constructions of Section~\ref{ssec:constructions}. In Construction~\ref{con:9} some blue pairs are recoloured red. If the cell is $(z,t)$ and the bin is the class of $u$ modulo $\{0,\e\}$, then Theorem~\ref{thm:C5}(a) applies. However, a red clique no longer forces all equations \eqref{eq:inner:base}, and our verification of \ref{it:inner:R} fails. In Construction~\ref{con:8} the extra bit also enters the rule for pairs with different $z$, so the set-up of this section does not cover it. Construction~\ref{con:10} has no inner label.

\subsection{Proof of Lemma~\ref{lem:inner:cell}}\label{ssec:inner:cell}
Let $w=5q/4$, so $0<w\le1$. Write $C_2$ for the graph consisting of one edge on two vertices, let $C_5$ be the five-cycle, and let $J\in\{2,5\}$. For $1\le b\le m$ consider all pairs $(\beta,c)$ where $\beta$ maps $\{1,\dots,m\}$ onto $\{1,\dots,b\}$ and $c$ is any map from $\{1,\dots,m\}$ to the vertices of $C_J$. We call a pair $i<j$ \emph{enabled} if $\beta_i\ne\beta_j$ and $c_i,c_j$ are adjacent in $C_J$. Let $a_{J,e}=a_{J,e}(m,b)$ be the number of $(\beta,c)$ with exactly $e$ enabled pairs. The next formula defines the difference of the contributions of a fixed set of $b$ occupied bins,
\begin{equation}\label{eq:inner:Delta}
 \Delta_{m,b}(w)=2^{-m}\sum_e a_{2,e}\Bigl(1-\frac{4w}5\Bigr)^e-5^{-m}\sum_e a_{5,e}(1-w)^e .
\end{equation}
The kernel $U_2$ has the rate $q=4w/5$ on unlike labels and $U_5$ has the rate $w$ on adjacent labels. Grouping the bin choices in \eqref{eq:inner:Pm} by the set of occupied bins gives
\begin{equation}\label{eq:inner:group}
 P_m(U_2,N)-P_m(U_5,N)=N^{-m}\sum_{b=1}^m\binom Nb\Delta_{m,b}(w).
\end{equation}
Here $\binom Nb=0$ for $b>N$.

\begin{lemma}\label{lem:inner:structure}
Let $1\le b\le m$.
\begin{enumerate}[label=(\alph*)]
\item If $b=1$ or $m\le3$, then $\Delta_{m,b}$ is the zero polynomial.
\item In all cases $\Delta_{m,b}(w)$ is divisible by $w^4$.
\item If $b\ge2$, then for both values of $J$ the largest $e$ with $a_{J,e}\ne0$ is $\lfloor m^2/4\rfloor$.
\end{enumerate}
\end{lemma}
\begin{proof}
For $b=1$ there are no enabled pairs, and both terms of \eqref{eq:inner:Delta} are equal to one. For general $b$ expand $\prod(1-\ind{\beta_i\ne\beta_j}U(c_i,c_j))$ over sets $F$ of pairs, as in the proof of Lemma~\ref{lem:inner:red}, but with $\beta$ summed over the maps onto $\{1,\dots,b\}$. The contribution of $F$ is $(-1)^{e(F)}t(F,U)$ times the number of such $\beta$ that are proper colourings of $F$. Forests contribute equally to both terms and graphs with a triangle contribute zero. Every other graph has a cycle of length at least four. It needs $m\ge4$, and since $t(F,U_2)$ and $t(F,U_5)$ are multiples of $w^{e(F)}$ with $e(F)\ge4$, its contribution is divisible by $w^4$. This proves (a) and (b).

For (c), the map $c$ sends the graph of enabled pairs homomorphically to the triangle-free graph $C_J$. So the graph of enabled pairs is triangle-free, and by Mantel's theorem it has at most $\lfloor m^2/4\rfloor$ edges. For $b\ge2$ equality is attained. Split the vertices into two sets of sizes $\lfloor m/2\rfloor$ and $\lceil m/2\rceil$, give the two sets two adjacent labels, and let them occupy disjoint nonempty sets of bins that together are all $b$ bins.
\end{proof}

Let $b\ge2$ and $D=\lfloor m^2/4\rfloor$. Substitute $w=x/(1+x)$ with $x>0$, which covers $0<w<1$. Then $1-w=1/(1+x)$ and $1-4w/5=(5+x)/(5(1+x))$. Multiplying \eqref{eq:inner:Delta} by $10^m5^D(1+x)^D$ gives the integer polynomial
\begin{equation}\label{eq:inner:H}
 H_{m,b}(x)=5^m\sum_e a_{2,e}(5+x)^e(5+5x)^{D-e}-2^m5^D\sum_e a_{5,e}(1+x)^{D-e}.
\end{equation}
By Lemma~\ref{lem:inner:structure}(b) the polynomial $\Delta_{m,b}(w)$ is a combination of $w^i$ with $4\le i\le D$. Each $w^i$ becomes $x^i(1+x)^{D-i}$ after multiplication by $(1+x)^D$. Hence the coefficients of $H_{m,b}$ in degrees $0,1,2,3$ vanish. The signs of the others are given by the only computer-assisted step of the proof.

\begin{lemma}\label{lem:inner:comp}
For all $4\le m\le16$ and $2\le b\le m$, the coefficients of $x^4,x^5,\dots,x^D$ in $H_{m,b}$ are positive, where $D=\lfloor m^2/4\rfloor$.
\end{lemma}
\begin{proof}
This is a finite computation with integers. It concerns
\[
 \sum_{m=4}^{16}(m-1)\Bigl(\Bigl\lfloor\frac{m^2}4\Bigr\rfloor-3\Bigr)=3880
\]
coefficients. The numbers $a_{J,e}$ are found as follows. For a vector $v=(v_i)$ of nonnegative integers indexed by the vertices of $C_J$ let $T_b(v;y)$ be the sum of $y^e$ over all ways to distribute $v_i$ distinguishable vertices with inner label $i$, for all $i$, onto $b$ bins with no bin empty, where $e$ is the number of enabled pairs. Then $T_0(0;y)=1$, $T_0(v;y)=0$ for $v\ne0$, and by choosing the content $s$ of the first bin
\[
 T_b(v;y)=\sum_{0\ne s\le v}\ \prod_i\binom{v_i}{s_i}\ y^{\sum_i s_i\sum_{j\sim i}(v_j-s_j)}\ T_{b-1}(v-s;y),
\]
where $j\sim i$ means that $j$ and $i$ are adjacent in $C_J$. The required numbers are given by
\[
 \sum_e a_{J,e}(m,b)\,y^e=\sum_{\sum_i v_i=m}\frac{m!}{\prod_iv_i!}\,T_b(v;y).
\]
We computed these polynomials exactly for all $m\le16$, inserted them in \eqref{eq:inner:H}, and found all $3880$ coefficients to be positive. As a check, for each $m$ and $b$ the sum $\sum_ea_{J,e}(m,b)$ was compared with $J^m$ times the number of maps from an $m$-set onto a $b$-set. The signs were confirmed by two further programs that compute the numbers $a_{J,e}$ in different ways, one of them by running over the partitions of $m$ into bin sizes. The programs are described in Section~\ref{sec:repro}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:inner:cell}]
If $m\le3$, all $\Delta_{m,b}$ vanish, and if $N=1$, only $b=1$ occurs in \eqref{eq:inner:group}. In both cases the two probabilities are equal by Lemma~\ref{lem:inner:structure}(a).

Let $m\ge4$ and $2\le b\le m$. For $0<w<1$ we have $x>0$, and $\Delta_{m,b}(w)=H_{m,b}(x)/(10^m5^D(1+x)^D)>0$ by Lemma~\ref{lem:inner:comp}. For $w=1$ let $x\to\infty$. Since $H_{m,b}$ has degree at most $D$, the number $10^m5^D\Delta_{m,b}(1)$ is the coefficient of $x^D$ in $H_{m,b}$. It is positive by the same lemma, because $D\ge4$. So $\Delta_{m,b}(w)>0$ for all $0<w\le1$ and $2\le b\le m$, while $\Delta_{m,1}=0$. By \eqref{eq:inner:group} the difference $P_m(U_2,N)-P_m(U_5,N)$ is nonnegative, and for $N\ge2$ the term with $b=2$ makes it positive.
\end{proof}

The coefficient of degree four can also be found by hand, because only the sets $F$ that form a four-cycle contribute to it. The positivity of the coefficients of degree at least five is known to us only through this computation. We have no argument that covers all $m$, and this is the reason for the restriction $k\le16$.

\section{Eight vertices}\label{sec:k8}

In this section we explain how the bound for $C_8$ is computed, and we show that two graphons met on the way to it are not local minimizers.

\subsection{Two families}\label{ssec:k8:families}
We use the labels $(u,z,t,c)\in\F^4\times\F^4\times\mathcal E\times\F$ and the function $f$ of Construction~\ref{con:8}. Write $Q(t)=\ind{\abs t=2}$ for $t\in\mathcal E$, and $z=(x,h)$ with low part $x=(x_0,x_1,x_2)\in\F^3$ and high coordinate $h\in\F$. The function $f$ is
\[
 f=du\cdot dz+Q(dt)+\ind{dz\ne0}.
\]
Let $A$ be the set of pairs with $dh=1$ and $f=1$, and let $B$ be the set of pairs with $dz=0$ and $\abs{dt}=4$. Pairs in $A$ are blue and pairs in $B$ are red in the base colouring. For a pair with $dh=1$ let $a$ and $b$ be the low parts of $z$ at the endpoints with $h=0$ and $h=1$. Recall from \eqref{eq:bilinear} that
\[
 \Lambda(a,b)=a_0(b_1+b_2)+a_1b_1+a_2b_0 .
\]

\begin{definition}\label{def:k8:families}
Let $p,r,q,s,R\in[0,1]$.
\begin{enumerate}[label=(\roman*)]
\item $U_{p,r}$ is the step graphon with the $4096$ labels $(u,z,t)$ in which pairs in $A$ are red with probability $p$, pairs in $B$ are blue with probability $r$, and every other pair is blue if $f=1$ and red if $f=0$.
\item $W_{q,s,R}$ is the step graphon with the $8192$ labels $(u,z,t,c)$ in which a pair in $A$ with $dc=\Lambda(a,b)$ is red with probability $q$ if $a_1\ne b_1$ and with probability $s$ if $a_1=b_1$, a pair in $B$ with $dc=1$ is blue with probability $R$, and every other pair is blue if $f=1$ and red if $f=0$.
\end{enumerate}
\end{definition}

As in Section~\ref{sec:model} we call $q$ and $s$ the cut rates. Construction~\ref{con:8} is the graphon $W_{q,s,R}$ with the unequal cut rates $q$ and $s$ and the singular rate $R$ given by
\begin{equation}\label{eq:k8:rates}
 q=\frac{33233}{836031},\qquad s=\frac{11472}{983047},\qquad R=\frac{100924}{985293}.
\end{equation}

\subsection{Symmetries}
We say that a bijection of the labels is an automorphism if it preserves the red probability of every pair.

\begin{lemma}\label{lem:k8:sym}
\begin{enumerate}[label=(\alph*)]
\item Let $S\colon\F^4\to\mathcal E$ be linear. There are a linear map $S^*\colon\mathcal E\to\F^4$ and a $4\times4$ matrix $K$ over $\F$ such that $(u,z,t,c)\mapsto(u+S^*t+Kz,\,z,\,t+Sz,\,c)$ is an automorphism of $W_{q,s,R}$. The same map without $c$ is an automorphism of $U_{p,r}$. For $S=0$ one may take $S^*=0$ and for $K$ any alternating matrix, that is, any symmetric matrix with zero diagonal.
\item Let $M\in\GL(3,2)$ and $m_0,m_1\in\F^3$. There are functions $\varphi_0,\varphi_1\colon\F^3\to\F$ and a matrix $N\in\GL(4,2)$ such that the bijection
\[
 (u,(x,h),t,c)\mapsto\bigl(N^{-T}u,\,(Mx+m_h,h),\,t,\,c+\varphi_h(x)\bigr)
\]
preserves $f$, $dt$, $dh$, the condition $dz=0$, and $dc$ for pairs with $dz=0$. The image of a pair with $dh=1$ satisfies $dc=\Lambda$ if and only if the original pair satisfies $dc=\Lambda(Ma,Mb)$, and the condition $a_1\ne b_1$ for the image reads $(M(a+b))_1+(m_0+m_1)_1=1$ in terms of the original pair.
\item $W_{q,s,R}$ and $W_{s,q,R}$ are isomorphic.
\item The linear map $D(x_0,x_1,x_2)=(x_0,x_1,x_1+x_2)$ satisfies
\begin{equation}\label{eq:k8:swap}
 \Lambda(Dx,Dy)=\Lambda(y,x),\qquad (Dx)_1=x_1 .
\end{equation}
With $N$ the matrix of $(x,h)\mapsto(Dx,h)$, the map $(u,(x,h),t,c)\mapsto(N^{-T}u,(Dx,h+1),t,c)$ is an automorphism of $W_{q,s,R}$ that exchanges the two values of $h$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) For even words $\abs{t+t'}=\abs t+\abs{t'}-2\abs{t\cap t'}$, and $Q(t)\equiv\abs t/2\pmod 2$. Hence $Q(t+t')=Q(t)+Q(t')+\beta(t,t')$ with the bilinear form $\beta(t,t')=\abs{t\cap t'}\bmod2$. Define $S^*$ by $S^*t\cdot z=\beta(t,Sz)$. The function $z\mapsto Q(Sz)$ is a quadratic form, so it equals $z\cdot Kz$ for a triangular matrix $K$. The map changes $du\cdot dz$ by $\beta(dt,S\,dz)+Q(S\,dz)$, and it changes $Q(dt)$ by the same amount. So $f$ is preserved. The labels $z$ and $c$ do not move, and $dt$ is preserved when $dz=0$. If $S=0$, then $S^*=0$ and the only condition on $K$ is $z\cdot Kz=0$ for all $z$.

(b) The map on $z$ is affine and invertible. Let $N$ be its linear part. Then $N^{-T}du\cdot N\,dz=du\cdot dz$, and $dz=0$ holds before the map if and only if it holds after it, so $f$ is preserved. By bilinearity
\[
 \Lambda(Ma+m_0,Mb+m_1)=\Lambda(Ma,Mb)+\varphi_0(a)+\varphi_1(b)
\]
with $\varphi_0(a)=\Lambda(Ma,m_1)$ and $\varphi_1(b)=\Lambda(m_0,Mb)+\Lambda(m_0,m_1)$. For a pair with $dh=1$ the map adds $\varphi_0(a)+\varphi_1(b)$ to $dc$, which gives the statement about $dc=\Lambda$. If $dz=0$, both endpoints receive the same summand, so $dc$ is unchanged. The last statement is clear.

(c) In (b) take $M=I$, $m_1=0$ and let $m_0$ be the unit vector of the coordinate $x_1$. Then $A$, $B$ and the condition $dc=\Lambda(a,b)$ are preserved, and the condition $a_1\ne b_1$ is replaced by its negation.

(d) We compute
\[
 \Lambda(Dx,Dy)=x_0(y_1+y_1+y_2)+x_1y_1+(x_1+x_2)y_0=y_0(x_1+x_2)+y_1x_1+y_2x_0=\Lambda(y,x).
\]
The map preserves $f$, $dt$, $dc$ and the condition $dz=0$ as in (b). For a pair with $dh=1$ the image has low part $Db$ at its endpoint with $h=0$ and $Da$ at the other one. Since $\Lambda(Db,Da)=\Lambda(a,b)$ and $(Da)_1+(Db)_1=a_1+b_1$, the rules for $A$ are preserved.
\end{proof}

\subsection{The density as a polynomial in the rates}
\begin{proposition}\label{prop:k8:count}
There are finite lists of positive rational numbers $\rho_{ijk}$ and $\sigma_{ijk}$, with $374$ and $302$ entries respectively and with $0\le i\le j$, $k\ge0$, $i+j+k\le16$, such that for all $q,s,R\in[0,1]$
\begin{equation}\label{eq:k8:poly}
\begin{aligned}
 F_8(W_{q,s,R})={}&\sum_{i,j,k}\rho_{ijk}\,\frac{q^is^j+q^js^i}2\,(1-R)^k\\
 &+\sum_{i,j,k}\sigma_{ijk}\,\frac{(1-q)^i(1-s)^j+(1-q)^j(1-s)^i}2\,R^k .
\end{aligned}
\end{equation}
The first sum is the contribution of red cliques and the second that of blue cliques.
\end{proposition}
\begin{proof}
We reduce the density to a finite count and then say how the count was made.

\emph{Step 1: averaging over $u$.} Fix $z_i,t_i,c_i$ for $1\le i\le8$. Let $G$ be the set of pairs $ij$ with $dz_{ij}\ne0$, and let $L\subseteq G$ be the set of pairs with $dh=1$ and $dc=\Lambda(a,b)$. Let $H$ be the set of pairs with $dz=0$ and $\abs{dt}=4$, and let $C$ be the set of pairs with $dc=1$. The pairs outside $G\cup H$ have $dz=0$, and they are always red if $dt=0$ and always blue if $\abs{dt}=2$.

For a red clique no pair with $dz=0$ may have $\abs{dt}=2$, and we assume this now. All pairs in $G\setminus L$ must have $f=0$. A pair in $L$ may have $f=1$, and it is then red with probability $q$ or $s$. Expanding over the set $T\subseteq L$ of pairs with $f=1$, we see that the conditional probability of a red clique is
\begin{equation}\label{eq:k8:red}
 \sum_{T\subseteq L}q^{i(T)}s^{j(T)}(1-R)^{\abs{H\cap C}}\,\Pr_u\bigl(f=1\text{ on }T,\ f=0\text{ on }G\setminus T\bigr),
\end{equation}
where $i(T)$ and $j(T)$ count the pairs in $T$ with $a_1\ne b_1$ and with $a_1=b_1$. For a blue clique no pair may have $dz=dt=0$, all pairs in $H$ must lie in $C$, and all pairs in $G$ must have $f=1$. If no pair has $dz=dt=0$, the conditional probability is
\begin{equation}\label{eq:k8:blue}
 \ind{H\subseteq C}\,R^{\abs H}(1-q)^{i(L)}(1-s)^{j(L)}\,\Pr_u\bigl(f=1\text{ on }G\bigr).
\end{equation}

Both probabilities over $u$ prescribe the vector $(du_{ij}\cdot dz_{ij})_{ij\in G}$, since $z$ and $t$ are fixed. Let $\tau\in\F^G$ be the prescribed vector. Expanding the indicator of the event in characters gives
\[
 \Pr_u\bigl(du\cdot dz=\tau\text{ on }G\bigr)=2^{-\abs G}\sum_{S\subseteq G}(-1)^{\sum_{ij\in S}\tau_{ij}}\;\E_u(-1)^{\sum_{ij\in S}du_{ij}\cdot dz_{ij}} .
\]
By Lemma~\ref{lem:signs}(a) the last expectation is one if $S$ belongs to
\[
 \mathcal M(z)=\Bigl\{S\subseteq G:\ \sum_{j:ij\in S}(z_i+z_j)=0\text{ for every }i\Bigr\},
\]
and zero otherwise. The set $\mathcal M(z)$ is a linear subspace of $\F^G$. Hence the probability is $2^{-(\abs G-\dim\mathcal M(z))}$ if $\sum_{ij\in S}\tau_{ij}=0$ for all $S\in\mathcal M(z)$, and it is zero otherwise. This is decided by linear algebra over $\F$. At this point the density is a finite sum over the labels $z_i,t_i,c_i$ of monomials in $q,s,1-R$ and in $1-q,1-s,R$ with nonnegative rational weights.

\emph{Step 2: reduction of $z$.} A tuple $(z_i)$ is given by the partition of the vertices by the value of $h$ and by the low parts. By Lemma~\ref{lem:k8:sym}(b) the average of \eqref{eq:k8:red} and \eqref{eq:k8:blue} over $t,c$ for the tuple with low parts $Mx_i+m_{h_i}$ equals the average for the tuple $(x_i,h_i)$ with $\Lambda(a,b)$ replaced by $\Lambda(Ma,Mb)$ and the condition $a_1\ne b_1$ replaced by $(M(a+b))_1+(m_0+m_1)_1=1$. When $z$ is uniform we may take $M\in\GL(3,2)$ and $m_0,m_1\in\F^3$ uniform. It therefore suffices to treat tuples in which the low parts on each of the two sides start at $0$ and the new independent directions are successive unit vectors, to weight each of them by the number of tuples that it represents, and to average over the $168$ matrices $M$. If the low directions span a proper subspace, each injective linear map on the span has the same number of extensions to $\GL(3,2)$, so the average over $M$ is still correct. The bit $(m_0+m_1)_1$ is uniform and independent of the other data, and it exchanges the roles of $q$ and $s$ for all pairs at once. This gives the symmetrized monomials in \eqref{eq:k8:poly}. For given $(z_i)$ the average over the other labels does not change if the vertices are permuted, so one tuple from each orbit suffices. By Lemma~\ref{lem:k8:sym}(d) it also does not change if every $z_i=(x_i,h_i)$ is replaced by $(Dx_i,h_i+1)$, so we may assume that at least four vertices have $h=0$.

\emph{Step 3: reduction of $t$.} By a translation of $t$ and Lemma~\ref{lem:k8:sym}(a) we may assume that $t_i=0$ for a set of indices $i$ for which the points $z_i$ form an affine basis of the affine span of $z_1,\dots,z_8$. The translation and the map $S$ depend only on the values $t_i$ at these indices, so the other values remain independent and uniform on $\mathcal E$. The symmetric group on the five positions of the words in $\mathcal E$ preserves $\abs{dt}$, so the remaining tuples are enumerated up to this group, with multiplicities.

\emph{Step 4: reduction of $c$.} Only the partition of the eight vertices by the value of $c$ is used, so there are $2^7$ equally likely cases.

The count was carried out exactly with integers. The tuples $(z_i)$ with at least four vertices on the side $h=0$ fall into $218$ classes under the maps of Lemma~\ref{lem:k8:sym}(b) and permutations of the vertices. With the weights that account for the exchange of the two sides, their total weight is $16^8$. The result is \eqref{eq:k8:poly} with the stated numbers of terms.
\end{proof}

The coefficients were computed a second time by a program that shares no code with the first one, and all of them agree. The second program fixes the last vertex, enumerates the possible row spaces of the $4\times7$ matrix of differences of $z$ up to permutations of the eight vertices, which gives $49$ classes, and uses another test for solvability and another enumeration of the values of $t$. It always gives the last vertex the high coordinate $0$. This needs a justification, because permutations of the vertices can move the last vertex to the other side and $\Lambda$ is not symmetric.

The justification is Lemma~\ref{lem:k8:sym}(d). The automorphism given there exchanges the values of $h$, and its linear part permutes the tuples with a given row space of differences. So the average over all tuples with a given row space is the same for either value of $h$ at the last vertex, and each of the two equals the average without a condition on $h$. The latter is symmetric in the eight vertices, so one representative of each class suffices. In terms of the matrices $M$ this says that the substitution $M\mapsto DM$, which is a bijection of $\GL(3,2)$, turns $\Lambda(Mx,My)$ into $\Lambda(My,Mx)$ and preserves $(M(x+y))_1$.

Both programs use the reductions proved in Lemma~\ref{lem:k8:sym} and in Steps 2 to 4, so their agreement tests the enumeration and not these reductions. As a further test the clique size $8$ was replaced by smaller values. The two programs agree for sizes $3$ to $6$. For sizes $3$, $4$ and $5$ they also agree, at $q=1/4$, $s=1/8$, $R=1/2$, with sums over the $8192$ labels made directly from Definition~\ref{def:k8:families}, in which symmetry was used only to fix one label and, for size $5$, to reduce the choices of a second one. The programs are listed in the documentation described in Section~\ref{sec:repro}.

\begin{corollary}\label{cor:k8:value}
For the rates \eqref{eq:k8:rates} the red and blue parts of \eqref{eq:k8:poly} are $0.33186270635\ldots$ and $0.29913130193\ldots$, and
\[
 C_8\le F_8(W_{q,s,R})=0.630994008288545851866\ldots<0.630994008288546 .
\]
\end{corollary}
\begin{proof}
The inequality on the left is Lemma~\ref{lem:upper}. The value is obtained by inserting the rational numbers \eqref{eq:k8:rates} in \eqref{eq:k8:poly}, and the last inequality is a comparison of two rational numbers.
\end{proof}

For comparison, with equal cut rates one has
\begin{equation}\label{eq:k8:equal}
 F_8(W_{P_0,P_0,R_0})=0.63099404483265\ldots,\qquad P_0=\frac{23027}{895678},\quad R_0=\frac{99226}{968521},
\end{equation}
and before the introduction of the bit $c$
\begin{equation}\label{eq:k8:old}
 F_8(U_{p_0,r_0})=0.63099477825\ldots,\qquad p_0=\frac{12592}{979757},\quad r_0=\frac{11400}{222721}.
\end{equation}
These are the two graphons that we now examine.

\subsection{Two instabilities}
Call a pair of labels \emph{fractional} for a step graphon if its red probability is neither $0$ nor $1$. The \emph{fractional set} is the graph formed by these pairs.

\begin{theorem}\label{thm:k8instab}
\begin{enumerate}[label=(\Alph*)]
\item\label{it:k8:A} Let $\abs{p-p_0}\le10^{-8}$ and $\abs{r-r_0}\le10^{-8}$.
\begin{enumerate}[label=(\roman*)]
\item\label{it:k8:Ai} Split each part of $U_{p,r}$ into two halves of equal measure, labelled by a bit $c$. For small $\varepsilon>0$ let $U^{\varepsilon}$ be the graphon on these $8192$ parts in which a pair in $A$ is red with probability $p+\varepsilon(-1)^{dc}$, a pair in $B$ is blue with probability $r-\varepsilon(-1)^{dc}$, and all other pairs are as in $U_{p,r}$. The averages of $U^\varepsilon$ over pairs of the original parts are those of $U_{p,r}$, and
\[
 F_8(U^\varepsilon)=F_8(U_{p,r})-\kappa\varepsilon^3+O(\varepsilon^4),\qquad 0.15285049<\kappa<0.15285107,
\]
where $\kappa$ depends on $p$ and $r$. In particular the linear and quadratic terms vanish.
\item\label{it:k8:Aii} For small $\varepsilon>0$ there are step graphons $V^\varepsilon$ on the original $4096$ parts with $\norm{V^\varepsilon-U_{p,r}}_\infty=\varepsilon$ and
\[
 F_8(V^\varepsilon)=F_8(U_{p,r})-\lambda\varepsilon^2+O(\varepsilon^3),\qquad 0.067013<\lambda<0.067014 ,
\]
where $\lambda$ depends on $p$ and $r$.
\end{enumerate}
\item\label{it:k8:B} Let $\abs{P-P_0}\le10^{-8}$ and $\abs{R-R_0}\le10^{-8}$, and put $\Phi(v)=F_8(W_{P+v,P-v,R})$ for $\abs v<P$.
\begin{enumerate}[label=(\roman*)]
\item\label{it:k8:Bi} The fractional set of $W_{P+v,P-v,R}$ does not depend on $v$ and contains no triangle.
\item\label{it:k8:Bii} $\Phi$ is an even polynomial, and
\[
 -0.0007422<\Phi''(0)<-0.0007407 .
\]
Moreover $\Phi(v)\le\Phi(0)-v^2/4000$ for $0<\abs v\le1/100$.
\item\label{it:k8:Biii} The function $g(P,R)=F_8(W_{P,P,R})$ has exactly one stationary point $(P_*,R_*)$ with $\abs{P_*-P_0}\le10^{-8}$ and $\abs{R_*-R_0}\le10^{-8}$, and this point is a strict local minimizer of $g$.
\end{enumerate}
\end{enumerate}
Consequently, for all parameters in the stated ranges, neither $U_{p,r}$ nor $W_{P,P,R}$ is a local minimizer of $F_8$ in the uniform norm, the $L^1$ norm, the cut norm or the cut distance.
\end{theorem}

The theorem says nothing about the graphon of Corollary~\ref{cor:k8:value}. We do not know whether that graphon is a local minimizer.

\begin{proof}[Proof of part \ref{it:k8:A}\ref{it:k8:Ai}]
The two values of $(-1)^{dc}$ are equally likely for every pair of original parts, so the averages do not change. Let $\Psi(x,y)$ be the value of $F_8$ when pairs in $A$ are red with probability $p+x(-1)^{dc}$ and pairs in $B$ are blue with probability $r+y(-1)^{dc}$. Thus $F_8(U^\varepsilon)=\Psi(\varepsilon,-\varepsilon)$.

Each of the $28$ edge factors is affine in $x$ or in $y$. A monomial of positive degree in the expansion of the product therefore selects a nonempty set $S$ of distinct edges of $K_8$, and it carries the factor $\prod_{ij\in S}(-1)^{c_i+c_j}$. The bits of different vertices of the clique are independent, also when the vertices have the same label $(u,z,t)$. The mean of the factor over the bits is one if every vertex has even degree in $S$, and zero otherwise. A nonempty set of edges of a simple graph in which all degrees are even has at least three edges, and if it has three edges it is a triangle. So $\Psi$ has no linear or quadratic terms, for any $p$ and $r$.

We determine the triangles that can occur in the cubic terms. A pair in $A$ has $dh=1$, so no triangle has three pairs in $A$. Two pairs of a triangle in $B$ give the same $z$ to all three vertices, so the third pair is not in $A$. In a triangle with three pairs in $B$, the third difference $dt$ would be the sum of two words of weight four in $\mathcal E$. Such a sum has weight zero or two, so this is impossible. Only triangles with two pairs in $A$ and one pair in $B$ remain. Hence the cubic part of $\Psi$ is $\kappa x^2y$ for some $\kappa$, and $\Psi(\varepsilon,-\varepsilon)=\Psi(0,0)-\kappa\varepsilon^3+O(\varepsilon^4)$.

It remains to bound $\kappa$. For eight independent labels of $U_{p,r}$ let $m$ and $n$ be the numbers of pairs in $A$ and in $B$, and let $\Delta$ be the number of triangles with two pairs in $A$ and one in $B$. Let $I_b$ be the indicator that all pairs outside $A\cup B$ are blue, and $I_r$ the indicator that they are all red. The product of the three signs around a triangle is one. The factors for a red clique are $p+x(-1)^{dc}$ on $A$ and $1-r-y(-1)^{dc}$ on $B$, and those for a blue clique are $1-p-x(-1)^{dc}$ and $r+y(-1)^{dc}$. Therefore
\[
 \kappa=2^{27}\,\E\Bigl[\Delta\bigl(I_b(1-p)^{m-2}r^{n-1}-I_r\,p^{m-2}(1-r)^{n-1}\bigr)\Bigr].
\]
Only terms with $\Delta>0$ contribute, and then $m\ge2$ and $n\ge1$. The expectation is a finite sum of the same type as in Proposition~\ref{prop:k8:count}, without the bit $c$ and the form $\Lambda$. It was computed exactly as the difference of a polynomial in $1-p,r$ and a polynomial in $p,1-r$, both with nonnegative coefficients. Each monomial is nondecreasing in both of its arguments, so on the range of $(p,r)$ its extreme values are taken where both arguments are smallest or both are largest. Adding these bounds gives $0.1528504913<\kappa<0.1528510663$. A second program, with a separately written count and the same final step from the count to the interval, gave the same interval.
\end{proof}

\begin{proof}[Proof of part \ref{it:k8:A}\ref{it:k8:Aii}]
Fix $w\in\F^4$ with high coordinate $1$ and a word $T\in\mathcal E$ of weight four, and let $\beta(t,t')=\abs{t\cap t'}\bmod2$. Let $V_{x,y}$ be obtained from $U_{p,r}$ by changing the red probability of the pairs in $A$ with $dz=w$ to $p+x(-1)^{\beta(dt,T)}$ and the blue probability of the pairs with $dz=0$, $dt=T$ to $r+y(-1)^{du\cdot w}$. These rules depend only on the differences of the labels $(u,z,t)$, so $V_{x,y}$ is a symmetric step function on the original parts. Put $V^\varepsilon=V_{\varepsilon,\varepsilon}$.

We first show that the linear terms of $F_8(V_{x,y})$ vanish. The first variation of $F_8$ at $U_{p,r}$ is given by a kernel on pairs of labels, and this kernel is constant on the orbits of the automorphisms of $U_{p,r}$ on pairs. Translations of the labels are automorphisms, so we may speak of orbits on differences $(du,dz,dt)$.
\begin{itemize}
\item The differences in $A$ with $dz=w$ are those with $du\cdot w=Q(dt)$. By Lemma~\ref{lem:k8:sym}(a) with a suitable $S$ we can add any element of $\mathcal E$ to $dt$. With $S=0$ and $K$ alternating we can then add any vector $Kw$ to $du$, and these vectors fill the space orthogonal to $w$. So these differences form one orbit. For each $dt$ there are eight values of $du$, and $t\mapsto(-1)^{\beta(t,T)}$ has mean zero on $\mathcal E$, since $T$ is neither empty nor the set of all five positions.
\item For the differences with $dz=0$, $dt=T$, Lemma~\ref{lem:k8:sym}(a) adds $S^*T$ to $du$. Since $\beta(T,\cdot)$ is a nonzero functional on $\mathcal E$, every vector of $\F^4$ is of the form $S^*T$. So these differences form one orbit. The sign $(-1)^{du\cdot w}$ has mean zero on it, since $w\ne0$.
\end{itemize}
In both cases a constant is multiplied by a sign of mean zero, so the linear terms vanish.

The second derivatives of $F_8(V_{x,y})$ at $x=y=0$ are again finite sums that were computed exactly, by two separately written programs. At $(p_0,r_0)$ they are
\[
 \partial_x^2=0.021008\ldots,\qquad\partial_x\partial_y=-0.123219\ldots,\qquad\partial_y^2=0.091402\ldots,
\]
and on the whole range of $(p,r)$, by bounds of the same kind as in the preceding proof,
\[
 -0.1340273<\partial_x^2+2\partial_x\partial_y+\partial_y^2<-0.1340271 .
\]
Since $\lambda$ is $-\frac12$ times the quantity in the middle, the claim follows.
\end{proof}

\begin{proof}[Proof of part \ref{it:k8:B}]
\ref{it:k8:Bi} For $\abs v<P$ the numbers $P\pm v$ lie strictly between $0$ and $1$. So the fractional pairs are the pairs in $A$ with $dc=\Lambda(a,b)$ and the pairs in $B$ with $dc=1$, for every $v$. The coordinate $h$ changes along the pairs in $A$ and is constant along the pairs in $B$. A triangle therefore contains no pair or two pairs in $A$. In the first case $dc=1$ on all three pairs, which is impossible because the three values of $dc$ sum to zero. In the second case let $y,y'$ be the endpoints of the pair in $B$ and let $y''$ be the third vertex. The labels $y$ and $y'$ have the same $z$, so the condition $dc=\Lambda(a,b)$ prescribes the same value of $dc$ for the pairs $yy''$ and $y'y''$. Hence $y$ and $y'$ have the same bit $c$, contrary to $dc=1$ on $yy'$.

\ref{it:k8:Bii} By Lemma~\ref{lem:k8:sym}(c), or directly from \eqref{eq:k8:poly}, $\Phi$ is even. In particular the linear term vanishes for all $P$ and $R$, not only at a stationary point of $g$. For red terms put $X=P$ and $Z=1-R$, and for blue terms put $X=1-P$ and $Z=R$. The first two arguments of the monomials are then $X+v$ and $X-v$, in some order. The second derivative of $(X+v)^i(X-v)^j$ at $v=0$ is
\[
 \bigl(i(i-1)-2ij+j(j-1)\bigr)X^{i+j-2}=\bigl((i-j)^2-i-j\bigr)X^{i+j-2},
\]
which is symmetric in $i,j$ and is zero for $i+j\le1$. Hence
\[
 \Phi''(0)=\sum_{i,j,k}\bigl((i-j)^2-i-j\bigr)\bigl(\rho_{ijk}P^{i+j-2}(1-R)^k+\sigma_{ijk}(1-P)^{i+j-2}R^k\bigr),
\]
where the terms with $i+j\le1$ are omitted. Each term is a constant times a product of powers of $X$ and $Z$ that is nondecreasing in both, so its extreme values on the range of $(P,R)$ are taken where $X$ and $Z$ are both smallest or both largest. Adding these bounds in rational arithmetic gives
\[
 -0.00074212099<\Phi''(0)<-0.00074079336 .
\]
The coefficients of $v^4,v^6,\dots,v^{16}$ in $\Phi$ are bounded from above in the same way. The bounds for the first two are $0.943988$ and $0.529483$. The coefficient of $v^2$ is less than $-0.000370396$. For $0<\abs v\le1/100$ we divide $\Phi(v)-\Phi(0)$ by $v^2$, use $v^2\le10^{-4}$ in the terms with positive bounds, and obtain
\[
 \Phi(v)-\Phi(0)\le-0.00027599\,v^2<-\frac{v^2}{4000}.
\]

\ref{it:k8:Biii} Let $\mathcal Q$ be the square $\abs{P-P_0}\le10^{-8}$, $\abs{R-R_0}\le10^{-8}$. The same method gives on $\mathcal Q$
\[
 28.67594<g_{PP}<28.67596,\qquad -2.29061<g_{PR}<-2.29060,\qquad 0.277965<g_{RR}<0.277966 .
\]
Since $(28.67594-0.09)(0.277965-0.09)>5.3>2.29061^2$, the Hessian of $g$ minus $0.09$ times the identity is positive definite on $\mathcal Q$. At the centre exact evaluation gives $\abs{g_P}+\abs{g_R}<10^{-11}$. On the circle of radius $10^{-8}$ about the centre the outward derivative of $g$ is therefore at least $0.09\cdot10^{-8}-10^{-11}>0$. So the minimum of $g$ on the closed disc is attained in the interior, at a stationary point. Since $g$ is strictly convex on $\mathcal Q$, this is the only stationary point in $\mathcal Q$, and it is a strict local minimizer.
\end{proof}

\begin{proof}[End of the proof of Theorem~\ref{thm:k8instab}]
In part \ref{it:k8:A} the perturbed graphons $U^\varepsilon$ and $V^\varepsilon$ are at uniform distance $\varepsilon$ from $U_{p,r}$, and for small $\varepsilon>0$ they have a smaller value of $F_8$. In part \ref{it:k8:B} the uniform distance of $W_{P+v,P-v,R}$ from $W_{P,P,R}$ is $\abs v$. The $L^1$ norm is at most the uniform norm, the cut norm is at most the $L^1$ norm, and the cut distance is at most the cut norm of the difference. So there are graphons with a smaller value of $F_8$ at arbitrarily small distance in each of these senses.
\end{proof}

\subsection{Triangle-free fractional sets}
We explain what part \ref{it:k8:B} of the theorem adds to part \ref{it:k8:A}. Let $W$ be a step graphon, and let $V$ be a perturbation supported on the fractional set and constant on the pairs of some refinement of the parts of $W$. Write a point as $(\xi,\eta)$, where $\xi$ is its part and $\eta$ its position inside the part. Decompose $V=V_0+V_1+V_2$, where $V_0$ is the average of $V$ over pairs of parts, $V_1$ is a sum of two functions that depend on the two parts and on the position of one endpoint only and have mean zero in that position, and $V_2$ has mean zero in the position of each endpoint separately.

The function $V_2$ contributes neither to the first nor to the second variation. For the first this holds because $W$ is constant on pairs of parts. For the second, two distinct edges of $K_k$ share at most one vertex, so an edge that carries $V_2$ has an endpoint that is not on the other edge. Since $W$ is constant on pairs of parts, averaging over the position of this endpoint gives zero. If $V=V_2$, then by the same argument the cubic term is a sum over triangles of $K_k$ all of whose edges are fractional. It is an odd function of $V$. If it is not zero for some $V$, then small positive multiples of $V$ or of $-V$ decrease the density to third order. This happens for $U_{p,r}$, where the perturbation in part \ref{it:k8:A}\ref{it:k8:Ai} is of the form $V_2$ and the triangles have two pairs in $A$ and one in $B$. The negative quadratic direction in part \ref{it:k8:A}\ref{it:k8:Aii} is of the form $V_0$ and lives on the original parts. The two are separate instabilities of the same graphon.

If the fractional set contains no triangle, the cubic term in $V_2$ vanishes. One may then ask whether a triangle-free fractional set forces the graphon to be a local minimizer, at least when its rates are a strict local minimizer within the family. Part \ref{it:k8:B} shows that the answer is no. The graphon $W_{P_*,P_*,R_*}$ has a triangle-free fractional set, and its rates are a strict local minimizer of $g$. Nevertheless $\Phi''(0)<0$ there. The perturbation that separates the two cut rates is constant on pairs of the $8192$ parts, so it is of the form $V_0$. The absence of triangles gives no information about the quadratic form on such perturbations.

The rates \eqref{eq:k8:rates} make use of this direction. Their cut rates have mean $0.02571\ldots$ and half-difference $0.01404\ldots$, and the value in Corollary~\ref{cor:k8:value} is smaller than \eqref{eq:k8:equal} by $3.654\ldots\cdot10^{-8}$.

\section{Nine, ten and eleven vertices}\label{sec:k9k11}

In this section we evaluate $F_k$ exactly for Constructions~\ref{con:9}, \ref{con:10} and~\ref{con:11}. Write $W_9$, $W_{10}$, $W_{11}$ for the three graphons with the rates printed there.

\begin{theorem}\label{thm:k9k11}
The numbers $F_9(W_9)$, $F_{10}(W_{10})$ and $F_{11}(W_{11})$ are rational and satisfy
\begin{align*}
 0.601682574750179&<F_9(W_9)<0.601682574750180,\\
 0.598665887475409&<F_{10}(W_{10})<0.598665887475410,\\
 0.595243915824986&<F_{11}(W_{11})<0.595243915824987 .
\end{align*}
\end{theorem}

With Lemma~\ref{lem:upper} this proves Theorem~\ref{thm:bounds} for $k=9,10,11$. The theorem concerns the printed rates only. We do not claim that these rates are optimal, or that the constructions are.

The proof has two parts. First we reduce the clique probability to a finite sum over integer tables. Then the sum is evaluated in exact arithmetic. The first part is given in full below, and it contains what is needed to repeat the second.

The phases are not ours. The first rule of Construction~\ref{con:9}, without the second, is a family of Eriksson \cite{EriARR9}. The quartic \eqref{eq:gold} is, in other coordinates, a quartic used by Eriksson; compare \cite{EriARR10,EriARRcross,EriARR11}. Random recolouring across a hyperplane is also used for ten vertices in \cite{EriARR10,EriARRcross}.

\subsection{Parity checks}\label{ssec:k9k11:checks}
Let $d$ be the dimension of the $z$-space, so $d=6$ for $k=9$ and $d=7$ for $k=10,11$. Put $K=\binom k2$ and $Q(t)=\ind{t\ne0}$ for $t\in\F^2$, which is the form $Q_1$ of \eqref{eq:Qb}. We write $dx_{ij}=x_i+x_j$. A \emph{pattern} is a vector $c\in\F^K$ indexed by the pairs $ij$. We identify sets of pairs with their indicator patterns, and write $\mathbf 1$ for the set of all pairs.

Fix $z=(z_1,\dots,z_k)$. Let $V$ be the span of all $dz_{ij}$, let $r=\dim V$, and put $m=k-1-r$. The space of even dependencies
\[
 \Lambda=\Bigl\{\lambda\in\F^k:\ \sum_i\lambda_i=0,\ \sum_i\lambda_iz_i=0\Bigr\}
\]
has dimension $m$. Choose a basis $\lambda^1,\dots,\lambda^m$ and let $\mathcal C$ consist of the $s=m(m+1)/2$ vectors $\lambda^a$ and $\lambda^a+\lambda^b$ with $a<b$. The \emph{syndrome} of a pattern $c$ is the vector $\sigma(c)\in\F^{\mathcal C}$ with entries
\[
 \sigma(c)_\lambda=\sum_{i<j}\lambda_i\lambda_jc_{ij}\qquad(\lambda\in\mathcal C).
\]

\begin{lemma}\label{lem:k9k11:checks}
Let $u_1,\dots,u_k\in\F^d$ be independent and uniform.
\begin{enumerate}[label=(\alph*)]
\item For every pattern $c$, the probability that $du_{ij}\cdot dz_{ij}=c_{ij}$ for all $i<j$ is $2^{s-K}$ if $\sigma(c)=0$ and zero otherwise.
\item For $t_1,\dots,t_k\in\F^2$ and $\lambda\in\mathcal C$ we have $\sigma(Q(dt))_\lambda=Q(\sum_i\lambda_it_i)$.
\item If $b\colon\F^d\to\F$ has $b(0)=0$ and degree at most three, then $\sigma(b(dz))=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The pattern $(du_{ij}\cdot dz_{ij})$ is a linear function of $(u_1,\dots,u_k)$, so it is uniform on a subspace of $\F^K$. By Lemma~\ref{lem:signs}(a) a set $S$ of pairs is orthogonal to this subspace if and only if $\sum_{j:ij\in S}(z_i+z_j)=0$ for all $i$. The left side is $\sum_j(L_S)_{ij}z_j$, and the rows of $L_S$ have sum zero. So the condition says that all rows of $L_S$ lie in $\Lambda$. The map $S\mapsto L_S$ is a linear bijection onto the symmetric matrices with zero row sums. Hence the orthogonal sets correspond to the matrices $BMB^T$, where $B$ has columns $\lambda^1,\dots,\lambda^m$ and $M$ is a symmetric $m\times m$ matrix. They form a space of dimension $s$. The matrices $xx^T$, where $x$ is a basis vector of $\F^m$ or a sum of two of them, form a basis of the symmetric matrices. So the matrices $\lambda\lambda^T$ with $\lambda\in\mathcal C$ form a basis of the space of all $BMB^T$. The set of pairs belonging to $\lambda\lambda^T$ is the set of $ij$ with $\lambda_i\lambda_j=1$, because $\lambda$ has even weight and so $\lambda\lambda^T$ has zero row sums. This is (a).

(b) Let $S$ be the support of $\lambda$ and let $\beta$ be the polar form of $Q$, so $Q(x+y)=Q(x)+Q(y)+\beta(x,y)$. Then
\[
 \sum_{\{i,j\}\subseteq S}Q(t_i+t_j)=(\abs S-1)\sum_{i\in S}Q(t_i)+\sum_{\{i,j\}\subseteq S}\beta(t_i,t_j).
\]
Since $\abs S$ is even this equals $Q(\sum_{i\in S}t_i)$.

(c) By Lemma~\ref{lem:shear} there is $T$ with $b(z_i+z_j)=(z_i+z_j)\cdot(T(z_i)+T(z_j))$. For an orthogonal set $S$ of pairs the sum of this over $ij\in S$ is $\sum_iT(z_i)\cdot\sum_{j:ij\in S}(z_i+z_j)=0$.
\end{proof}

For independent uniform $t_i$ the sums $\tau_a=\sum_i\lambda^a_it_i$, $1\le a\le m$, are independent and uniform in $\F^2$, because the $\lambda^a$ are linearly independent. By (b) the syndrome of $Q(dt)$ has entries $\ind{\tau_a\ne0}$ and $\ind{\tau_a\ne\tau_b}$. For $v\in\F^{\mathcal C}$ let
\begin{equation}\label{eq:k9k11:N}
 N(v)=\Pr_t\bigl[\sigma(Q(dt))+\sigma(h(dz))=v\bigr],
\end{equation}
which is $4^{-m}$ times the number of $(\tau_1,\dots,\tau_m)$ with this property. By (c) only the part of $h$ of degree four matters. By (a), applied for fixed $t$, the pattern of $f$ is $c$ with probability $2^{s-K}N(\sigma(c))$ for given $z$. If $z_i=z_j$ with $i\ne j$, then the vector $\lambda$ with support $\{i,j\}$ lies in $\Lambda$. The matrices $\lambda\lambda^T$ with $\lambda\in\mathcal C$ span all matrices $BMB^T$, so the condition on the syndrome contains the condition $c_{ij}=Q(dt_{ij})$.

The second rules in Constructions~\ref{con:9} and~\ref{con:11} depend on $du$ for pairs with $dz=dt=0$. Let $V^\perp\subseteq\F^d$ be the set of $w$ with $w\cdot x=0$ for all $x\in V$, and put $\mu=\abs{V^\perp}=2^{d-r}$.

\begin{lemma}\label{lem:k9k11:bins}
Condition on $z$, on $t$ and on the event that $f$ has the pattern $c$, assumed to have positive probability.
\begin{enumerate}[label=(\alph*)]
\item If $z_i=z_{i'}$ and $t_i=t_{i'}$ then $(u_i+u_{i'})\cdot dz_{ij}=c_{ij}+c_{i'j}$ for every $j\ne i,i'$.
\item Given the cosets $u_i+V^\perp$ for all $i$, the $u_i$ are independent and uniform in their cosets.
\end{enumerate}
\end{lemma}
\begin{proof}
For (a), the contributions of $Q(dt)$ and $h(dz)$ to $f_{ij}$ and $f_{i'j}$ are equal, and $dz_{ij}=dz_{i'j}$. For (b), replacing each $u_i$ by $u_i+w_i$ with $w_i\in V^\perp$ does not change $f$.
\end{proof}

\subsection{The count for fixed points}\label{ssec:k9k11:fixed}
Let $L$ be the linear functional in the first rule of the construction, so $L(z)=\e\cdot z$ for $k=9$, $L=H$ for $k=10$ and $L=E$ for $k=11$. A pair $ij$ is a \emph{cut pair} if $L(dz_{ij})=1$. Let $J$ be the set of cut pairs and $h_z=\abs J$. A \emph{group} is a maximal set of indices with equal $z_i$. No pair inside a group is a cut pair. Let $\mathcal M$ be the set of matchings, including the empty one, that consist of pairs inside groups.

The red counts need the following averages. Let $n=(n_1,\dots,n_c)$ be a list of class sizes and let $M\ge1$ be an integer. Each point of class $j$ chooses independently and uniformly one of $M$ bins that belong to class $j$, and one bit. Bins of different classes are different. Put
\begin{equation}\label{eq:k9k11:G}
 G_M(n)=\E\,(1-q)^X,
\end{equation}
where $X$ is the number of pairs of points with different bins and different bits. This is a polynomial in $q$ with rational coefficients, given by a finite sum.

For given $z$ let $2^{s-K}R(z)$ and $2^{s-K}B(z)$ be the probabilities that all pairs are red and that all pairs are blue. Thus
\begin{equation}\label{eq:k9k11:F}
 F_k=\E_z\bigl[2^{s-1}\bigl(R(z)+B(z)\bigr)\bigr].
\end{equation}

\begin{proposition}\label{prop:k9k11:counts}
The numbers $R=R(z)$ and $B=B(z)$ are as follows.
\begin{enumerate}[label=(\alph*)]
\item For $k=10$,
\[
 R=\sum_{U\subseteq J}p^{\abs U}N(\sigma(U)),\qquad B=(1-p)^{h_z}N(\sigma(\mathbf 1)).
\]
\item For $k=9$ let $M=\mu$ if $J\ne\emptyset$ and $M=\mu/2$ if $J=\emptyset$. For $U\subseteq J$ call two indices $i,i'$ of one group equivalent if the sum $\ind{ij\in U}+\ind{i'j\in U}$ modulo two is either zero for all $j$ outside the group or equal to $\ind{ij\in J}$ for all such $j$. For a group $g$ let $n_g(U)$ be the list of sizes of its equivalence classes. Then
\[
 R=\sum_{U\subseteq J}p^{\abs U}N(\sigma(U))\prod_gG_M(n_g(U)),\qquad
 B=(1-p)^{h_z}\sum_{A\in\mathcal M}\Bigl(\frac{q(M-1)}{2M}\Bigr)^{\abs A}N(\sigma(\mathbf 1+A)).
\]
\item For $k=11$ let $n_g$ be the size of the group $g$. For $U\subseteq J$ and $ii'\in A$ put $\rho_{ii'}(U)=1$ if $ij\in U\Leftrightarrow i'j\in U$ for all $j$ outside the group of $i$, and $\rho_{ii'}(U)=0$ otherwise. Then
\begin{align*}
 R&=(1-p)^{h_z}N(0)\prod_gG_\mu(n_g),\\
 B&=\sum_{A\in\mathcal M}\Bigl(\frac q2\Bigr)^{\abs A}\sum_{U\subseteq J}p^{\abs U}\,N(\sigma(\mathbf 1+A+U))\prod_{ii'\in A}\bigl(1-\rho_{ii'}(U)/\mu\bigr).
\end{align*}
\end{enumerate}
\end{proposition}
\begin{proof}
In each case we sum over the possible patterns of $f$ and use that a pattern $c$ has probability $2^{s-K}N(\sigma(c))$.

(a) In a red clique the pairs with $f=1$ are cut pairs, and each was recoloured. They form a set $U\subseteq J$, which contributes $p^{\abs U}$. In a blue clique $f=1$ everywhere and no cut pair was recoloured.

(b) Consider a red clique and let $U$ be the set of pairs with $f=1$. As before $U\subseteq J$, with factor $p^{\abs U}$. Two vertices in one group have $f=Q(dt)=0$, so $t$ is constant on each group. By Lemma~\ref{lem:k9k11:bins}(a), $du_{ii'}$ is orthogonal to $V$ if $U$ has equal rows at $i$ and $i'$ outside the group. It has the same products with $V$ as $\e$ if the rows differ exactly in the cut pairs, because $\e\cdot dz_{ij}=\ind{ij\in J}$. Since the $dz_{ij}$, with $i$ fixed and $j$ outside the group, span $V$, the indices $i,i'$ are equivalent if and only if $du_{ii'}\in V^\perp+\langle\e\rangle$. This is an equivalence relation. The second rule applies to $ii'$ if $du_{ii'}\notin\{0,\e\}$ and $da=1$, that is, if $u_i$ and $u_{i'}$ have different images in $\F^6/\langle\e\rangle$ and the bits differ. The image of $V^\perp$ in this quotient has $\mu$ elements if $\e\notin V^\perp$ and $\mu/2$ if $\e\in V^\perp$. We have $\e\in V^\perp$ exactly when $J=\emptyset$. By Lemma~\ref{lem:k9k11:bins}(b) the images of the $u_i$ in one equivalence class are independent and uniform in $M$ bins, and different classes have different bins. Every pair to which the second rule applies stays red with probability $1-q$. The factor is therefore $\prod_gG_M(n_g(U))$.

In a blue clique every pair outside the groups has $f=1$ and is not recoloured, which gives $(1-p)^{h_z}$. A pair inside a group has $f=Q(dt)$. Let $A$ be the set of pairs with $f=0$. These have $dz=dt=0$, and each must be recoloured by the second rule. If three vertices had equal $z$ and equal $t$, two of them would have equal bits. So $A$ is a matching. The pattern is $\mathbf 1+A$, and its rows outside the group agree at the two ends of a pair of $A$. So $du$ is uniform in $V^\perp$ for each pair in $A$, independently for different pairs. It avoids $\{0,\e\}$ with probability $1-1/\mu$ if $\e\notin V^\perp$ and $1-2/\mu$ otherwise, which is $(M-1)/M$ in both cases. The bits differ with probability $\frac12$ and the coin has probability $q$.

(c) In a red clique $f=0$ everywhere, and no cut pair was recoloured. As in (b), $t$ is constant on each group. By Lemma~\ref{lem:k9k11:bins} all $u_i$ in a group lie in one coset of $V^\perp$ and are independent and uniform there. A pair in a group stays red with probability $1-q$ if the $u_i$ and the bits differ, and with probability one otherwise. This gives $R$.

In a blue clique let $U$ be the set of cut pairs with $f=0$. Each was recoloured by the first rule. Let $A$ be the set of pairs inside groups with $f=0$. As in (b) it is a matching, and each of its pairs must have different bits, $du\ne0$ and a successful coin. No other pair has $f=0$. So the pattern is $\mathbf 1+A+U$. If the rows of $U$ at $i$ and $i'$ differ then $du_{ii'}\ne0$ by Lemma~\ref{lem:k9k11:bins}(a). If they agree then $du_{ii'}$ is uniform in $V^\perp$ and vanishes with probability $1/\mu$. These events are independent for different pairs of $A$ because $A$ is a matching.
\end{proof}

\subsection{Averaging over the points}\label{ssec:k9k11:points}
There are $2^{dk}$ choices of $z$, too many to list. We use symmetry. By translation we may take $z_1=0$. Call two $k$-tuples in vector spaces over $\F$ \emph{equivalent} if one arises from the other by a permutation of the indices, a translation, and a linear isomorphism between the spans of the differences. Let $y$ be a representative of a class $\kappa$, with $y_1=0$ and $y_1,\dots,y_k$ spanning $\F^r$. Every $z$ with $z_1=0$ in this class is, after a permutation of the indices and a translation, of the form $z=\varphi(y)$ with $\varphi\colon\F^r\to\F^d$ linear and injective. Let $w_\kappa$ be the number of $z$ with $z_1=0$ in $\kappa$. If $\mathrm{Aut}(y)$ is the group of permutations of the indices that are induced by affine bijections of $\F^r$, then
\begin{equation}\label{eq:k9k11:weight}
 w_\kappa=\frac{k!}{\abs{\mathrm{Aut}(y)}}\prod_{i<r}(2^d-2^i),\qquad\sum_\kappa w_\kappa=2^{d(k-1)} .
\end{equation}
Here permutations of indices with equal $y_i$ are included in $\mathrm{Aut}(y)$. The second identity is a check that a list of classes is complete. Table~\ref{tab:k9k11:types} gives the number of classes.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
$r$ & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & total\\
\midrule
$k=9$, $d=6$ & 1 & 4 & 13 & 26 & 35 & 26 & 13 & & 118\\
$k=10$, $d=7$ & 1 & 5 & 17 & 43 & 72 & 72 & 43 & 17 & 270\\
$k=11$, $d=7$ & 1 & 5 & 21 & 63 & 135 & 174 & 135 & 63 & 597\\
\bottomrule
\end{tabular}
\smallskip
\caption{Classes of point configurations by the dimension $r$ of the span of the differences.}
\label{tab:k9k11:types}
\end{table}

For fixed $y$ the numbers $R$ and $B$ depend on $\varphi$ only through the functional $\ell=L\circ\varphi$ on $\F^r$, which determines the cut pairs, and through the part $\psi$ of degree four of $h\circ\varphi$, which determines $\sigma(h(dz))$. For uniform injective $\varphi$ and $L\ne0$, the functional $\ell$ has the law
\begin{equation}\label{eq:k9k11:ell}
 \Pr(\ell)=\frac{2^{d-r}-\ind{\ell=0}}{2^d-1},
\end{equation}
because $\varphi$ is the restriction of a uniform element $\gamma$ of $\GL(d,2)$ to a fixed $r$-dimensional subspace, $L\circ\gamma$ is a uniform nonzero functional, and $\ell$ has $2^{d-r}$ extensions to $\F^d$. Let $R(y,\ell)$ and $B(y,\ell)$ be the expressions of Proposition~\ref{prop:k9k11:counts} with $N$ replaced by its average over $\psi$ conditional on $\ell$. This is allowed since $R$ and $B$ are linear in $N$ and the other factors depend only on $y$ and $\ell$. If $r=d$ then $\ell=0$ has probability zero, and this term is omitted. Then \eqref{eq:k9k11:F} becomes
\begin{equation}\label{eq:k9k11:master}
 F_k=\sum_\kappa\frac{w_\kappa}{2^{d(k-1)}}\sum_{\ell}\frac{2^{d-r}-\ind{\ell=0}}{2^d-1}\,2^{s-1}\bigl(R(y,\ell)+B(y,\ell)\bigr).
\end{equation}
It remains to describe the conditional law of $\psi$. We regard $\psi$ as an alternating four-form, that is, as an element of the fourth exterior power of the dual space. This is possible because polynomial functions of degree at most four modulo those of degree at most three are spanned by products of four independent linear forms, with the relations of the exterior product.

\subsection{The law of the quartic for nine vertices}
Let $\omega$ be the symplectic form on $\F^6$ that pairs the coordinates $z_{2i},z_{2i+1}$. The four-form of $P_0P_1+P_0P_2+P_1P_2$ is
\begin{equation}\label{eq:k9k11:pf}
 \Psi(v_1,v_2,v_3,v_4)=\omega_{12}\omega_{34}+\omega_{13}\omega_{24}+\omega_{14}\omega_{23},\qquad\omega_{ij}=\omega(v_i,v_j).
\end{equation}
Indeed the right side is alternating, and on four different coordinate vectors it is one exactly when they form two of the three pairs. So every symplectic map $\gamma$ preserves the quartic part of $h$. By Lemma~\ref{lem:shear} and the remarks after it, the construction with $\e$ is isomorphic to the one with $\e$ replaced by $\gamma^T\e$, where $\e$ is replaced in both rules. The symplectic group is transitive on nonzero vectors. Hence $F_9$ has the same value for all $63$ choices of the functional $L\ne0$. We may therefore take $L$ uniform among them and independent of $\varphi$. Given $\varphi$, the restriction $\ell=L\circ\varphi$ then has the law \eqref{eq:k9k11:ell}, which does not depend on $\varphi$. So in \eqref{eq:k9k11:master} we may take $\psi$ to be independent of $\ell$.

\begin{lemma}\label{lem:k9k11:nine}
Let $\varphi\colon\F^r\to\F^6$ be a uniform injective linear map and let $\psi$ be the pullback of $\Psi$.
\begin{enumerate}[label=(\alph*)]
\item If $r\le3$ then $\psi=0$. If $r=4$ then $\psi$ is the nonzero four-form with probability $16/31$.
\item If $r=5$ then $\psi$ is uniform on the $31$ nonzero four-forms.
\item If $r=6$ then $\psi$ is uniform on a set of $13888$ four-forms. These are the forms $\sum_{i<j}M_{ij}\prod_{l\ne i,j}x_l$, where $M$ runs over the nonsingular alternating $6\times6$ matrices.
\end{enumerate}
\end{lemma}
\begin{proof}
A four-form on a space of dimension at most three is zero. For $r=4$ the value of $\Psi$ on a basis is the Pfaffian of its Gram matrix, so $\psi\ne0$ if and only if the image of $\varphi$ is nondegenerate. Taking orthogonal complements, there are as many nondegenerate four-spaces as nondegenerate planes. There are $63\cdot32/6=336$ of these among $63\cdot62/6=651$ planes, and $336/651=16/31$.

For $r=5$ the image is $x^\perp$ for some $x\ne0$, and $x^\perp$ contains a complement of $x$ on which $\omega$ is nondegenerate. So $\psi\ne0$. The law of $\psi$ is invariant under $\GL(5,2)$, which is transitive on nonzero four-forms on $\F^5$, since these correspond to nonzero vectors by contraction with the volume form.

For $r=6$, $\psi$ is uniform on the orbit of $\Psi$ under $\GL(6,2)$. Contraction with the invariant volume form identifies four-forms with alternating matrices as stated, and $\Psi$ corresponds to the matrix with ones at the three coordinate pairs, which is nonsingular. All nonsingular alternating matrices are congruent. Their number is $\abs{\GL(6,2)}/\abs{\mathrm{Sp}(6,2)}=20158709760/1451520=13888$.
\end{proof}

\subsection{The law of the quartic for ten and eleven vertices}
Let $V_7$ be the dual space of $\F^7$, with basis $A,B,C,D,E,F,H$. The four-form of \eqref{eq:gold} is
\[
 \Gamma=A\wedge B\wedge C\wedge D+H\wedge(E\wedge\alpha_0+F\wedge\beta_0),
\]
where $\alpha_0=B\wedge D+A\wedge C$ and $\beta_0=C\wedge D+A\wedge C+A\wedge B$. For a four-dimensional space $S$ let $\mathcal O(S)$ be the set of ordered pairs $(\alpha,\beta)$ of elements of $\bigwedge^2S$ such that $\alpha$, $\beta$ and $\alpha+\beta$ are nondegenerate. In a basis of $S$ with coordinates $x_{ij}$ on $\bigwedge^2S$, nondegeneracy means that the Pfaffian $x_{12}x_{34}+x_{13}x_{24}+x_{14}x_{23}$ is one. A direct check gives $(\alpha_0,\beta_0)\in\mathcal O(\langle A,B,C,D\rangle)$. Listing the $20160$ ordered bases of $S$ shows that $\mathcal O(S)$ has $336$ elements and is a single orbit of $\GL(S)$.

\begin{lemma}\label{lem:k9k11:gold}
Fix a nonzero $L_0\in V_7$. Let $A,\dots,H$ be a uniform random basis of $V_7$ subject to $H=L_0$ in case \textup{(i)} and to $E=L_0$ in case \textup{(ii)}. Let $S$ be the span of the images of $A,B,C,D$ in $V_7/\langle H\rangle$. For each possible pair $(H,S)$ choose elements $a_1,\dots,a_4$ of $V_7$ whose images form a basis of $S$, and $e,f$ that complete them and $H$ to a basis of $V_7$. Then $\Gamma$ has the law of
\begin{equation}\label{eq:k9k11:goldlaw}
 a_1\wedge a_2\wedge a_3\wedge a_4+H\wedge(e\wedge\alpha+f\wedge\beta+\theta),
\end{equation}
where, given $(H,S)$, the pair $(\alpha,\beta)$ is uniform in $\mathcal O(S)$ and $\theta$ is uniform in $\bigwedge^3S$, independently. In case \textup{(i)}, $S$ is uniform among the $651$ four-dimensional subspaces of $V_7/\langle L_0\rangle$. In case \textup{(ii)}, $(H,S)$ is uniform among the $126\cdot496$ pairs for which $H\ne0,L_0$ and $S$ does not contain the image of $L_0$.
\end{lemma}
Elements of $\bigwedge^2S$ and $\bigwedge^3S$ are lifted here by means of $a_1,\dots,a_4$. After the product with $H$ the choice of the lift does not matter.
\begin{proof}
The statements on $H$ and $S$ hold by symmetry. A six-dimensional space has $651$ subspaces of dimension four. A given nonzero vector lies in $651\cdot15/63=155$ of them, which leaves $496$.

Fix $(H,S)$. The images $\bar A,\dots,\bar D$ form a uniform ordered basis of $S$. Given these images and $E,F$, the elements $A,\dots,D$ are independent and uniform in their cosets of $\langle H\rangle$. Writing $A=A'+\varepsilon_1H$ and so on with fixed lifts $A',\dots,D'$, we get
\[
 A\wedge B\wedge C\wedge D=A'\wedge B'\wedge C'\wedge D'+H\wedge\theta',
\]
where $\theta'$ is the combination with coefficients $\varepsilon_i$ of the four products of three of $A',\dots,D'$. These four products form a basis of $\bigwedge^3S$, so $\theta'$ is uniform. The first term may be replaced by $a_1\wedge\dots\wedge a_4$ in the same way, since the volume form of $S$ is unique. This changes $\theta'$ by a fixed element.

Modulo $\langle H\rangle$ write $E=c_{11}e+c_{12}f+x$ and $F=c_{21}e+c_{22}f+x'$ with $x,x'\in S$ and an invertible matrix $(c_{ij})$. Then $E\wedge\alpha_0+F\wedge\beta_0$ equals $e\wedge\alpha+f\wedge\beta$ plus an element of $\bigwedge^3S$, where $\alpha=c_{11}\alpha_0+c_{21}\beta_0$ and $\beta=c_{12}\alpha_0+c_{22}\beta_0$. The extra element is absorbed by $\theta'$, which is uniform and independent of it. Given $E$ and $F$, the basis $\bar A,\dots,\bar D$ is still uniform. So $(\alpha_0,\beta_0)$ is uniform in the orbit $\mathcal O(S)$. An invertible matrix permutes $\mathcal O(S)$, since it permutes the three nonzero combinations of $\alpha_0$ and $\beta_0$. Hence $(\alpha,\beta)$ is uniform in $\mathcal O(S)$.
\end{proof}

To use the lemma, fix $y$ and a functional $\ell$ of positive probability in \eqref{eq:k9k11:ell}, and choose one injective map $\varphi_\ell\colon\F^r\to\F^7$ with $L_0\circ\varphi_\ell=\ell$. Any two injective maps with the same pullback of $L_0$ differ by an element of the stabilizer of $L_0$ in $\GL(7,2)$. So the conditional law of $\psi$ given $\ell$ is the law of the pullback of \eqref{eq:k9k11:goldlaw} under $\varphi_\ell$, in case (i) for $k=10$ and in case (ii) for $k=11$.

\subsection{Evaluation}\label{ssec:k9k11:eval}
All ingredients of \eqref{eq:k9k11:master} are now finite. If $m\le5$, the sums over $U$ are evaluated by characters of $\F^{\mathcal C}$. For $\chi\in\F^{\mathcal C}$ let $M_\chi=\sum_{\lambda\in\mathcal C}\chi_\lambda\,x_\lambda x_\lambda^T$, where $x_\lambda\in\F^m$ is the coordinate vector of $\lambda$ in the basis $\lambda^1,\dots,\lambda^m$. By Lemma~\ref{lem:signs}(b) with $b=1$ the transform of $N$, averaged over $\psi$, is
\begin{equation}\label{eq:k9k11:hat}
 \widehat N(\chi)=\sum_vN(v)(-1)^{\chi\cdot v}=\bigl(-\tfrac12\bigr)^{\rk M_\chi}\,\E_\psi(-1)^{\chi\cdot\sigma(\psi(dy))} ,
\end{equation}
and for every $v$
\begin{equation}\label{eq:k9k11:walsh}
 \sum_{U\subseteq J}p^{\abs U}N(v+\sigma(U))=2^{-s}\sum_\chi(-1)^{\chi\cdot v}\,\widehat N(\chi)\prod_{ij\in J}\bigl(1+p(-1)^{\chi\cdot\sigma(ij)}\bigr).
\end{equation}
Here $s\le15$. For $k=10,11$ the average over $\theta$ in \eqref{eq:k9k11:goldlaw} vanishes unless the character is trivial on $H\wedge\bigwedge^3S$, and the average over $(\alpha,\beta)$ is read from the transform of the indicator of $\mathcal O(S)$, a table with $4096$ entries. If $m\ge6$ then $r\le4$, so $\psi$ has at most one coefficient. For $k=9$ and $k=10$ it has none, since then $r\le3$. There are $4^m\le4^{10}$ values of $(\tau_1,\dots,\tau_m)$, and the sets $U$ with a given syndrome are found by linear algebra over $\F$.

For $k=9$ the weights $G_M(n_g(U))$ depend on more than the syndrome of $U$. The syndrome is then recorded together with, for each group, the differences of the rows of $U$ to the first row of the group, taken up to complementation on the cut pairs. For $k=11$ the product over $A$ in Proposition~\ref{prop:k9k11:counts}(c) is expanded. A subset $A'\subseteq A$ contributes $(-1/\mu)^{\abs{A'}}$ and forces the rows of $U$ to agree at the two ends of each pair in $A'$. The cut pairs then fall into cells of size $1$, $2$ or $4$ that are contained in $U$ or disjoint from it, and in \eqref{eq:k9k11:walsh} a cell of size $j$ has a factor $1\pm p^j$.

Grouping \eqref{eq:k9k11:master} by the exponents gives the density as a polynomial in the rates. For $k=9$ and $k=11$ it has the forms
\begin{align*}
 F_9&=\sum_{i,j}\rho_{ij}\,p^i(1-q)^j+\sum_{i,j}\beta_{ij}\,(1-p)^iq^j,\\
 F_{11}&=\sum_{i,j}\rho'_{ij}\,(1-p)^i(1-q)^j+\sum_{i,j}\beta'_{ij}\,p^iq^j
\end{align*}
with nonnegative rational coefficients that do not depend on $p$ and $q$. For $k=11$ there are $131$ nonzero coefficients $\rho'_{ij}$ and $186$ nonzero coefficients $\beta'_{ij}$. For $k=10$ the polynomial has degree $25$, and
\begin{equation}\label{eq:k9k11:ten}
 F_{10}=2^{-50}\sum_{i=0}^{25}\pi_ip^i
\end{equation}
with the integers $\pi_i$ in Table~\ref{tab:k9k11:ten}. With all rates equal to zero the three values are
\begin{align*}
 F_9&=\frac{1326029352481}{2^{41}}=0.60300833\ldots,\\
 F_{10}&=\frac{674339500591605}{2^{50}}=0.59893379\ldots,\\
 F_{11}&=\frac{43165112008558321}{2^{56}}=0.59903626\ldots .
\end{align*}

\begin{table}[ht]
\centering
\begin{tabular}{@{}rr@{\qquad}rr@{}}
\toprule
$i$ & $\pi_i$ & $i$ & $\pi_i$\\
\midrule
0 & 674339500591605 & 13 & 235453801876156984680\\
1 & $-$456286740199200 & 14 & 1487556627541174028880\\
2 & 172477134390098880 & 15 & 142500927123927212400\\
3 & 52585194853968000 & 16 & 626740627140374415210\\
4 & 6676603439472756720 & 17 & 44599358737590723990\\
5 & 2531765866015244880 & 18 & 134219839505970354360\\
6 & 85729102438404551280 & 19 & 6201984722069019240\\
7 & 26161814281719594960 & 20 & 13125562701070794660\\
8 & 475629673212289802700 & 21 & 282689852269460700\\
9 & 106697801769732483460 & 22 & 480887500715322120\\
10 & 1303866252755489228400 & 23 & 1718096754651480\\
11 & 214738937431416714960 & 24 & 4284155410699710\\
12 & 1891241780998524779160 & 25 & $-$3744740670174\\
\bottomrule
\end{tabular}
\smallskip
\caption{The integers $\pi_i$ in \eqref{eq:k9k11:ten}.}
\label{tab:k9k11:ten}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:k9k11}]
We insert the rates of the constructions, namely
\[
 (p,q)=\Bigl(\frac{331}{86097},\frac{15671}{948997}\Bigr),\qquad p=\frac{16}{12105},\qquad (p,q)=\Bigl(\frac{2411}{942339},\frac{139003}{571230}\Bigr)
\]
for $k=9,10,11$. The sum \eqref{eq:k9k11:master} was evaluated in integer and rational arithmetic by the programs described in Section~\ref{sec:repro}. The results are rational numbers whose decimal expansions begin
\begin{align*}
 F_9(W_9)&=0.601682574750179683102\ldots,\\
 F_{10}(W_{10})&=0.598665887475409277099\ldots,\\
 F_{11}(W_{11})&=0.595243915824986811014\ldots .
\end{align*}
The comparisons with the bounds in the theorem were made between rational numbers. The full numerators and denominators are in the supplementary data.
\end{proof}

For $k=10$ the reader can check the last step from Table~\ref{tab:k9k11:ten} alone. For comparison of intermediate results, Table~\ref{tab:k9k11:ranks} splits the value for $k=11$ by the dimension $r$.

\begin{table}[ht]
\centering
\begin{tabular}{@{}rll@{}}
\toprule
$r$ & red & blue\\
\midrule
0 & $0.000000000000$ & $0$\\
1 & $0.000000000265$ & $0.000000000000$\\
2 & $0.000000229496$ & $0.000000000228$\\
3 & $0.000037446629$ & $0.000000140477$\\
4 & $0.001094185469$ & $0.000072450701$\\
5 & $0.009415759918$ & $0.002885440928$\\
6 & $0.060295104909$ & $0.042053991494$\\
7 & $0.232171010149$ & $0.247218155162$\\
\midrule
sum & $0.303013736835$ & $0.292230178990$\\
\bottomrule
\end{tabular}
\smallskip
\caption{Contributions to $F_{11}(W_{11})$ by the dimension $r$, rounded to the nearest unit in the twelfth decimal. The entry $0$ is exact.}
\label{tab:k9k11:ranks}
\end{table}

The rates were found by numerical minimization of the polynomials and then replaced by nearby rational numbers. The numerical search is not part of the proof. It only explains the choice of the fractions.

\subsection{A second formula for ten vertices}\label{ssec:k9k11:second}
For $k=10$ there is a different expansion that avoids patterns and syndromes. Write each edge factor as a combination of $1$ and $(-1)^f$. A red cut pair has the factor $\frac12\bigl((1+p)+(1-p)(-1)^f\bigr)$, any other red pair has $\frac12(1+(-1)^f)$, and a blue pair has $\frac12(1-(-1)^f)$, times $1-p$ for a cut pair. Expand over the set $S$ of pairs from which the term with $(-1)^f$ is taken and use Lemma~\ref{lem:signs}. With $J=J(z)$ as before, this gives
\begin{align*}
 2^{45}\Pr(\text{red})&=\E_z\sum_S\ind{L_Sz=0}\bigl(-\tfrac12\bigr)^{\rk L_S}(1+p)^{\abs{J\setminus S}}(1-p)^{\abs{J\cap S}}(-1)^{\sum_{ij\in S}g(dz_{ij})},\\
 2^{45}\Pr(\text{blue})&=\E_z(1-p)^{\abs J}\sum_S(-1)^{\abs S}\ind{L_Sz=0}\bigl(-\tfrac12\bigr)^{\rk L_S}(-1)^{\sum_{ij\in S}g(dz_{ij})} .
\end{align*}
Here $L_Sz=0$ means that $\sum_j(L_S)_{ij}z_j=0$ for all $i$, and $F_{10}=2^{44}(\Pr(\text{red})+\Pr(\text{blue}))$. The sums run over all graphs on ten vertices, and graphs that differ by a permutation of the vertices can be treated together. A separate program based on these two formulas reproduced all $26$ integers in Table~\ref{tab:k9k11:ten}. We did not carry out this second expansion for $k=9$ and $k=11$. For these values the two programs that we ran both rest on the reduction in Sections~\ref{ssec:k9k11:checks}--\ref{ssec:k9k11:points}.

\section{Twelve vertices}\label{sec:k12}

This section proves the bound for $C_{12}$. The graphon is that of Construction~\ref{con:12}. We do not compute its value exactly. We enclose it in a short interval, and the upper end of the interval is our bound. We also compare the graphon with a simpler one that has a single bit in place of the vertex of the Higman--Sims graph.

\subsection{The graphons and the theorem}\label{ssec:k12:model}
Throughout this section $h$ is the phase of Construction~\ref{con:12}. It is a homogeneous polynomial of degree four in $z_1,\dots,z_8$ with the thirteen monomials in \eqref{eq:model:phase12}. Let $\ell_0(z)=z_8$ and
\begin{equation}\label{eq:k12:rates}
 p=\frac{517}{571972},\qquad q=\frac{179934}{672829},\qquad s=\frac{25}{11}\,q=\frac{4498350}{7401119}.
\end{equation}

Let $I$ be a finite set with the uniform measure and let $U\colon I^2\to[0,1]$ be symmetric. The model with \emph{inner kernel} $U$ has labels $(u,z,t,c)\in\F^8\times\F^8\times\F^2\times I$. The base colour of a pair is blue if
\[
 f=du\cdot dz+\ind{dt\ne0}+h(dz)
\]
equals one and red if $f=0$. Then two rules are applied, with independent coins.
\begin{enumerate}[label=(\roman*)]
\item\label{it:k12:cut} A pair with $f=0$ and $\ell_0(dz)=1$ becomes blue with probability $p$.
\item\label{it:k12:inner} A pair with $dz=dt=0$ and $du\ne0$ becomes blue with probability $U(c,c')$, where $c,c'$ are its inner labels.
\end{enumerate}
A pair as in \ref{it:k12:inner} has $f=0$, since $h(0)=0$, and it has $\ell_0(dz)=0$. So the two rules concern disjoint sets of base red pairs, and base blue pairs are never recoloured.

We use two inner kernels. The first is the kernel $U_2$ of Section~\ref{sec:inner}, with $I=\F$ and $U_2(c,c')=q\ind{c\ne c'}$. For the second let $I$ be the vertex set of the Higman--Sims graph $\mathcal H$ \cite{HS1968} and
\[
 U_{\mathcal H}(c,c')=s\ind{c\sim c'},
\]
where $\sim$ is adjacency in $\mathcal H$. We use only that $\mathcal H$ is strongly regular with parameters $(100,22,0,6)$. This was checked directly on an adjacency matrix, which is obtained from the description before Construction~\ref{con:12} by taking for the $77$ blocks the words of weight seven through a fixed coordinate in the binary Golay code of length $23$, with this coordinate deleted.

Both kernels are regular of degree $q/2$, since $\frac{22}{100}s=\frac q2$, and both satisfy $t(K_3,U)=0$. Let $W_2$ and $W_{\mathcal H}$ be the two graphons. They have $2^{19}$ and $2^{18}\cdot100=26{,}214{,}400$ parts of equal measure, and all their entries are rational. The graphon $W_{\mathcal H}$ is that of Construction~\ref{con:12}.

\begin{theorem}\label{thm:HS}
The graphon $W_{\mathcal H}$ of Construction~\textup{\ref{con:12}} satisfies
\begin{equation}\label{eq:k12:interval}
 0.58174762314961056392\le F_{12}(W_{\mathcal H})<0.58174769467992148574 .
\end{equation}
In particular $C_{12}<0.58174769467992148574$. Moreover
\begin{equation}\label{eq:k12:gain}
 F_{12}(W_2)-F_{12}(W_{\mathcal H})>2.348483508656\cdot10^{-8}.
\end{equation}
\end{theorem}

The bound for $C_{12}$ is the upper end of the interval, by Lemma~\ref{lem:upper}. The lower end concerns only the graphon $W_{\mathcal H}$. It is not a lower bound for $C_{12}$. We do not claim that the rates in \eqref{eq:k12:rates} are optimal.

The proof has the following steps. We write the clique probabilities as sums over classes of twelve-tuples $z$ and averages over the group $\GL(8,2)$ (Section~\ref{ssec:k12:avg}). For a fixed class we find the exact distribution of the base colouring (Sections~\ref{ssec:k12:masks} and~\ref{ssec:k12:gl}). From this we obtain an exact formula for the red cliques and an enclosure for the blue cliques (Sections~\ref{ssec:k12:red} and~\ref{ssec:k12:blue}). The finite computations are listed in Section~\ref{ssec:k12:eval}, and the kernel $U_{\mathcal H}$ is treated in Section~\ref{ssec:k12:HS}.

\subsection{Classes of tuples, the cut and the phase}\label{ssec:k12:avg}
Let $U$ be $U_2$ or $U_{\mathcal H}$. Consider twelve vertices with independent uniform labels $(u_i,z_i,t_i,c_i)$. The law of the colouring does not change if all $z_i$ are translated by the same vector, so we may assume $z_1=0$. We call $z=(z_1,\dots,z_{12})$ with $z_1=0$ an \emph{anchored tuple}. There are $2^{88}$ of them. Let $D$ be the span of $z_1,\dots,z_{12}$. This is also the span of all differences $z_i+z_j$. Put $r=\dim D$. Two anchored tuples are \emph{equivalent} if one is obtained from the other by a permutation of the indices, the translation that makes the first entry zero again, and an invertible linear map.

\begin{lemma}\label{lem:k12:weight}
Let $\mathrm{aut}(z)$ be the number of permutations $\pi$ of the indices such that some invertible affine map takes $z_i$ to $z_{\pi(i)}$ for all $i$. The class of $z$ has
\begin{equation}\label{eq:k12:weight}
 w(z)=\frac{12!}{\mathrm{aut}(z)}\prod_{i=0}^{r-1}(2^8-2^i)
\end{equation}
elements.
\end{lemma}
\begin{proof}
The orbit of $z$ under $\GL(8,2)$ corresponds to the injective linear maps $D\to\F^8$, so it has $\prod_{i<r}(2^8-2^i)$ elements. The same holds for every tuple equivalent to $z$. The symmetric group permutes the $\GL(8,2)$-orbits in the class of $z$ transitively. The stabilizer of the orbit of $z$ consists of the permutations counted by $\mathrm{aut}(z)$.
\end{proof}

Let $\Pr(\,\cdot\mid z)$ be the probability with the $z$-labels fixed. The probability that all pairs are red, or that all are blue, is invariant under permutations of the vertices. A uniform element of the class of $z$ is, up to a permutation and a translation, of the form $gz=(gz_1,\dots,gz_{12})$ with $g$ uniform in $\GL(8,2)$. Since $F_{12}$ carries the factor $2^{65}$, we get for the graphon $W$ of the model
\begin{equation}\label{eq:k12:classes}
 F_{12}(W)=2^{65-88}\sum_{z}w(z)\,\E_g\Pr(\text{monochromatic}\mid gz),
\end{equation}
where $z$ runs over representatives of the classes. The average over $g$ is a way of evaluating a fixed graphon. The construction itself contains no random phase.

We next move $g$ from the tuple to the phase. Substitute $u_i\mapsto g^{-T}u_i$. We have $(g^{-T}du)\cdot(g\,dz)=du\cdot dz$, and the conditions $dz=0$ and $du\ne0$ are preserved. So the tuple $gz$ in the model with phase $h$ and cut form $\ell_0$ has the same colouring law as the tuple $z$ in the model with phase $h\circ g$ and cut form $\ell_0\circ g$.

\begin{lemma}\label{lem:k12:sep}
Fix an anchored tuple $z$, let $g$ be uniform in $\GL(8,2)$, and let $\lambda$ be uniform among the $255$ nonzero linear forms on $\F^8$ and independent of $g$. Then $\E_g\Pr(\,\cdot\mid gz)$ equals the average over $(g,\lambda)$ of the law of the colouring of $z$ in the model with phase $h\circ g$ and cut form $\lambda$.
\end{lemma}
\begin{proof}
Let $b\colon\F^8\to\F$ satisfy $b(0)=0$ and $\deg b\le3$. By Lemma~\ref{lem:shear} there is $T\colon\F^8\to\F^8$ with $b(z_i+z_j)=(z_i+z_j)\cdot(T(z_i)+T(z_j))$ for all $i,j$. The shift $u_i\mapsto u_i+T(z_i)$ therefore changes the phase by $b$. It does not change $du$ for pairs with $dz=0$, so rules \ref{it:k12:cut} and \ref{it:k12:inner} are carried along. Hence the law of the colouring of $z$ depends on the phase only modulo polynomials of degree at most three.

Let $\Gamma$ be the group of all $\tau\in\GL(8,2)$ such that $h\circ\tau+h$ has degree at most three. We claim that $\Gamma$ acts transitively on the $255$ nonzero linear forms by $\ell\mapsto\ell\circ\tau$. Encode a vector $z\in\F^8$ by the integer $\sum_i2^{i-1}z_i$. Let $\tau_1$ and $\tau_2$ be the linear maps that send the eight unit vectors, in their natural order, to the vectors with codes
\[
 191,\,50,\,228,\,197,\,97,\,30,\,157,\,73\qquad\text{and}\qquad 88,\,98,\,38,\,161,\,81,\,100,\,70,\,248 .
\]
A direct check shows that both maps are invertible, that $h\circ\tau_i+h$ has degree three for $i=1,2$, and that the orbit of $\ell_0$ under the group generated by $\tau_1$ and $\tau_2$ has $255$ elements.

Let $\tau$ be uniform in $\Gamma$ and independent of $g$. Then $\tau g$ is uniform in $\GL(8,2)$. The phase $h\circ\tau\circ g$ agrees with $h\circ g$ modulo polynomials of degree at most three, while for fixed $g$ the form $\ell_0\circ\tau\circ g$ is uniform among the nonzero forms. So we may replace the pair $(h\circ g,\ell_0\circ g)$ by $(h\circ g,\lambda)$.
\end{proof}

The next count will be used for the pairs that are recoloured by rule \ref{it:k12:cut}.

\begin{lemma}\label{lem:k12:cutcount}
Let $1\le j\le3$, and let $d_1,\dots,d_j\in\F^8$ be nonzero, not necessarily distinct, with span of dimension $b$. The probability that $\lambda(d_i)=1$ for all $i$ is $2^{8-b}/255$, unless $j=3$ and $d_1+d_2+d_3=0$, when it is zero.
\end{lemma}
\begin{proof}
The system $\lambda(d_i)=1$ is solvable if and only if no odd number of the $d_i$ sums to zero, and then it has $2^{8-b}$ solutions, all nonzero. Each single $d_i$ is nonzero, so the only possible obstruction is $d_1+d_2+d_3=0$.
\end{proof}

\subsection{The distribution of the base colouring}\label{ssec:k12:masks}
Fix an anchored tuple $z$ with span $D$ of dimension $r$. A \emph{mask} is a function on the $66$ pairs of vertices with values in $\F$. We need the distribution of the mask $f$ of base colours. Expressions such as $\ind{dt\ne0}$ and $h(dz)$ also denote the masks with these entries.

Let $\mathcal E$ be the space of subsets of even size of the twelve vertices, with symmetric difference as addition. It has dimension $11$. To a mask $m$ we assign the function
\[
 \widehat m(A)=\sum_{\{i,j\}\subseteq A}m_{ij}\qquad(A\in\mathcal E).
\]
This is a polynomial of degree at most two on $\mathcal E$ with $\widehat m(\emptyset)=0$. The map $m\mapsto\widehat m$ is linear, and it is injective because $\widehat m(\{i,j\})=m_{ij}$. Masks and polynomials of degree at most two without constant term on $\mathcal E$ both form spaces of dimension $66=11+\binom{11}2$. So $m\mapsto\widehat m$ is an isomorphism.

For $A\in\mathcal E$ put $\bar z(A)=\sum_{i\in A}z_i$, and define $\bar u(A)$ and $\bar t(A)$ in the same way. The map $\bar z\colon\mathcal E\to D$ is linear and onto, so its kernel $\mathcal K$ has dimension $11-r$. Fix a basis $A_1,\dots,A_{11-r}$ of $\mathcal K$ and put
\[
 \nu=(11-r)+\binom{11-r}2=\binom{12-r}2 .
\]
The \emph{syndrome} $\sigma(m)\in\F^\nu$ of a mask $m$ is the list of the values of $\widehat m$ at the $A_i$ and at the sums $A_i+A_j$, $i<j$. A polynomial of degree at most two without constant term on $\mathcal K$ is determined by these values, and the values can be prescribed arbitrarily. Hence $\sigma$ is linear and onto, and $\sigma(m)=0$ if and only if $\widehat m$ vanishes on $\mathcal K$.

\begin{lemma}\label{lem:k12:masks}
\begin{enumerate}[label=(\alph*)]
\item If the $u_i$ are independent and uniform, the mask $du\cdot dz$ is uniformly distributed on the kernel of $\sigma$.
\item Let the $t_i$ be independent and uniform. Then $\sigma(\ind{dt\ne0})$ is distributed as the coordinatewise maximum of two independent copies of the random vector whose entry is $x_i$ at the check $A_i$ and $x_i+x_j$ at the check $A_i+A_j$, where $x_1,\dots,x_{11-r}$ are independent uniform bits.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) For $A\in\mathcal E$ we have
\[
 \sum_{\{i,j\}\subseteq A}(u_i+u_j)\cdot(z_i+z_j)=(\abs A-1)\sum_{i\in A}u_i\cdot z_i+\sum_{\substack{i,j\in A\\ i\ne j}}u_i\cdot z_j=\bar u(A)\cdot\bar z(A),
\]
since $\abs A$ is even. Let $w_1,\dots,w_r$ be a basis of $D$ and write $\bar z=\sum_k\varphi_kw_k$. The linear forms $\varphi_1,\dots,\varphi_r$ on $\mathcal E$ are independent because $\bar z$ is onto $D$. So the polynomial of the mask is $\sum_k\varphi_k\mu_k$ with $\mu_k(A)=w_k\cdot\bar u(A)$. For uniform $u$ the map $\bar u$ is a uniform linear map $\mathcal E\to\F^8$, and since the $w_k$ are independent, $\mu_1,\dots,\mu_r$ are independent uniform linear forms on $\mathcal E$. Extend $\varphi_1,\dots,\varphi_r$ to a basis $\varphi_1,\dots,\varphi_{11}$ of the linear forms. Since $\varphi_k^2=\varphi_k$ as functions, the sums $\sum_{k\le r}\varphi_k\mu_k$ are exactly the polynomials of degree at most two in which every monomial contains some $\varphi_k$ with $k\le r$. These are the polynomials that vanish on $\mathcal K=\{\varphi_1=\dots=\varphi_r=0\}$. So the mask $du\cdot dz$ is a linear image of a uniform vector, and the image is the kernel of $\sigma$.

(b) Let $Q(t)=\ind{t\ne0}$ on $\F^2$. This is a quadratic form, and we write $\langle t,t'\rangle=Q(t+t')+Q(t)+Q(t')$ for its polar form. For $A\in\mathcal E$,
\[
 \sum_{\{i,j\}\subseteq A}Q(t_i+t_j)=(\abs A-1)\sum_{i\in A}Q(t_i)+\sum_{\{i,j\}\subseteq A}\langle t_i,t_j\rangle=Q(\bar t(A)).
\]
The vectors $\bar t(A_i)$ are independent and uniform in $\F^2$, and $\bar t$ is linear. The indicator of a nonzero vector in $\F^2$ is the maximum of its two coordinates.
\end{proof}

Let $\rho_z$ be the distribution on $\F^\nu$ of
\begin{equation}\label{eq:k12:rho}
 \sigma\bigl(\ind{dt\ne0}\bigr)+\sigma\bigl(h(g\,dz)\bigr)
\end{equation}
for independent uniform $t_1,\dots,t_{12}$ and $g\in\GL(8,2)$. In the model with phase $h\circ g$ we have $f=m$ if and only if the mask $du\cdot dz$ equals $m+\ind{dt\ne0}+h(g\,dz)$. The kernel of $\sigma$ has $2^{66-\nu}$ elements. So Lemma~\ref{lem:k12:masks}(a) shows that every fixed mask $m$ occurs with probability
\begin{equation}\label{eq:k12:maskprob}
 \Pr(f=m)=2^{\nu-66}\rho_z(\sigma(m)).
\end{equation}
The cut form $\lambda$ of Lemma~\ref{lem:k12:sep} is independent of $f$, so \eqref{eq:k12:maskprob} also holds conditionally on $\lambda$.

It remains to find the distribution of the second term in \eqref{eq:k12:rho}. Let $y\in\F^\nu$. The number $y\cdot\sigma(m)$ is the sum of $m_{ij}$ over a set $E_y$ of pairs, namely the pairs that are contained in an odd number of the sets $A_i$ and $A_i+A_j$ selected by $y$. Let $S_y\subseteq\F^8$ be the set of nonzero vectors that occur an odd number of times among the differences $z_i+z_j$ with $\{i,j\}\in E_y$. If $\abs{S_y}$ is odd, add the zero vector to $S_y$. We call $S_y$ a \emph{support}. Since $h(0)=0$, the character of the second term is
\begin{equation}\label{eq:k12:char}
 \E_g(-1)^{y\cdot\sigma(h(g\,dz))}=\Phi(S_y),\qquad \Phi(S)=\E_g(-1)^{\sum_{x\in S}h(gx)} .
\end{equation}
Once the numbers $\Phi(S_y)$ are known, Fourier inversion over $\F^\nu$ gives the distribution of the second term. A convolution with the distribution in Lemma~\ref{lem:k12:masks}(b) gives $\rho_z$.

\begin{lemma}\label{lem:k12:vanish}
Every support $S_y$ satisfies $\sum_{x\in S_y}b(x)=0$ for all polynomials $b\colon\F^8\to\F$ of degree at most three.
\end{lemma}
\begin{proof}
For constant $b$ this holds because $\abs{S_y}$ is even. Let $b(0)=0$. By Lemma~\ref{lem:shear} the mask $b(dz)$ has the form $du\cdot dz$ with $u_i=T(z_i)$. So its syndrome is zero, by Lemma~\ref{lem:k12:masks}(a). Hence $0=y\cdot\sigma(b(dz))=\sum_{\{i,j\}\in E_y}b(z_i+z_j)=\sum_{x\in S_y}b(x)$.
\end{proof}

\subsection{\texorpdfstring{Averages over $\GL(8,2)$}{Averages over GL(8,2)}}\label{ssec:k12:gl}
We now explain how the averages $\Phi(S)$ are computed. Let $V=\F^8$ with unit vectors $e_1,\dots,e_8$ and dual basis $e_1^*,\dots,e_8^*$. For $J\subseteq\{1,\dots,8\}$ with $\abs J=4$ let $e_J\in\bigwedge^4V$ be the corresponding basis vector and $x_J=\prod_{j\in J}x_j$. Let $h_4\in\bigwedge^4V^*$ be obtained from $h$ by replacing each monomial by the wedge product of its variables. For a support $S$ put
\[
 \xi_S=\sum_{\abs J=4}\Bigl(\sum_{x\in S}x_J\Bigr)e_J\in\textstyle\bigwedge^4V .
\]

\begin{lemma}\label{lem:k12:ext}
Let $S$ satisfy the conclusion of Lemma~\textup{\ref{lem:k12:vanish}}. Then $\sum_{x\in S}h(gx)=\langle h_4,\bigwedge^4(g)\,\xi_S\rangle$ for all $g\in\GL(8,2)$, and $\Phi(S)$ depends only on the orbit of $S$ under invertible affine maps.
\end{lemma}
\begin{proof}
Under a linear substitution a product of four variables becomes $\sum_J\Delta_Jx_J$ plus terms of degree at most three. Here $\Delta_J$ is the $4\times4$ minor of the four rows involved in the columns $J$, since permanents and determinants agree over $\F$. The terms of lower degree arise from $x_j^2=x_j$, and they sum to zero over $S$. This is the first claim. For the second claim, a linear map applied to $S$ can be absorbed in $g$, and a translation of $S$ changes $h\circ g$ by a polynomial of degree at most three.
\end{proof}

Write $V=V'\oplus\langle e_8\rangle$ with $V'=\F^7$ and decompose
\[
 \xi_S=Y+e_8\wedge Z,\qquad h_4=\eta+e_8^*\wedge\zeta
\]
with $Y\in\bigwedge^4V'$, $Z\in\bigwedge^3V'$, $\eta\in\bigwedge^4V'^*$ and $\zeta\in\bigwedge^3V'^*$. We let $\GL(7,2)$ act on the exterior powers of $V'$.

\begin{proposition}\label{prop:k12:gl}
Let $\mathcal O$ be the orbit of $Y$ under $\GL(7,2)$, and for $Y'\in\mathcal O$ let $G_{Y'}\in\GL(7,2)$ be any element that takes $Y$ to $Y'$. Let $\omega$ be uniform in the stabilizer of $Y$ in $\GL(7,2)$. Then
\begin{equation}\label{eq:k12:gl}
 \Phi(S)=\frac1{\abs{\mathcal O}}\sum_{Y'}(-1)^{\langle\eta,Y'\rangle}\;\E_\omega(-1)^{\langle\zeta,\,G_{Y'}\omega Z\rangle},
\end{equation}
where the sum runs over those $Y'\in\mathcal O$ with $\langle e_i^*\wedge\zeta,Y'\rangle=0$ for $1\le i\le7$.
\end{proposition}
\begin{proof}
The group $\Gamma$ of the proof of Lemma~\ref{lem:k12:sep} fixes $h_4$. It is transitive on the $255$ nonzero vectors of $V$. This was also checked directly with $\tau_1$ and $\tau_2$. For each nonzero $v$ choose $\tau_v\in\Gamma$ with $\tau_vv=e_8$. If $g$ is uniform in $\GL(8,2)$, then $\tau_{ge_8}g$ is uniform in the stabilizer of $e_8$, and the pairing of $h_4$ with the image of $\xi_S$ is the same for both maps. So we may take $g$ uniform among the maps with $ge_8=e_8$. Such a map is given by $gv=Gv+\theta(Gv)e_8$ for $v\in V'$, where $G\in\GL(7,2)$ and the linear form $\theta$ on $V'$ are independent and uniform. With $Y'=GY$ the exponent of the sign is
\[
 \langle h_4,\textstyle\bigwedge^4(g)\,\xi_S\rangle=\langle\eta,Y'\rangle+\langle\theta\wedge\zeta,Y'\rangle+\langle\zeta,GZ\rangle .
\]
The average of $(-1)^{\langle\theta\wedge\zeta,Y'\rangle}$ over $\theta$ is one if $\langle e_i^*\wedge\zeta,Y'\rangle=0$ for all $i\le7$, and zero otherwise. The vector $Y'$ is uniform in $\mathcal O$. Given $GY=Y'$ we may write $G=G_{Y'}\omega$ with $\omega$ uniform in the stabilizer of $Y$.
\end{proof}

For the evaluation of \eqref{eq:k12:gl} the vectors $Y'$ can be grouped. Let $\tau\in\Gamma$ fix $e_8$ and let $\bar\tau$ be the map that it induces on $V/\langle e_8\rangle=V'$. Left multiplication by $\tau$ preserves the sign $(-1)^{\langle h_4,\bigwedge^4(g)\xi_S\rangle}$. It takes the uniform measure on the maps $g$ with $GY=Y'$ to the uniform measure on those with $GY=\bar\tau Y'$, and it takes the set of all maps $g$ with a given $G$ to the set of all maps with $\bar\tau G$ in place of $G$. Hence $Y'$ satisfies the seven conditions if and only if $\bar\tau Y'$ does, and the terms of \eqref{eq:k12:gl} for $Y'$ and $\bar\tau Y'$ are equal. Moreover $\langle\zeta,G_{Y'}\omega Z\rangle=\langle\zeta',Z\rangle$, where $\zeta'\in\bigwedge^3V'^*$ is the pullback of $\zeta$ under $G_{Y'}\omega$. So the average over $\omega$ is an average over the orbit of the pullback of $\zeta$ under $G_{Y'}$, for the action of the stabilizer of $Y$. This orbit is enumerated completely.

\subsection{Red cliques}\label{ssec:k12:red}
Let $D^\perp=\{v\in\F^8:v\cdot w=0\text{ for all }w\in D\}$ and $N=\abs{D^\perp}=2^{8-r}$. Fix a complement of $D^\perp$ in $\F^8$ and call the component of $u_i$ in $D^\perp$ the \emph{offset} of the vertex $i$.

\begin{lemma}\label{lem:k12:offsets}
Fix $z$, $g$ and $\lambda$, and consider the model with phase $h\circ g$.
\begin{enumerate}[label=(\alph*)]
\item Conditionally on all $t_i$, all inner labels and all classes $u_i+D^\perp$, the twelve offsets are independent and uniform in $D^\perp$. These data determine the base mask $f$.
\item If $z_i=z_j$ and $t_i=t_j$, then $u_i+u_j\in D^\perp$ if and only if $f_{ik}=f_{jk}$ for all $k\ne i,j$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The labels $u_i$ are independent and uniform and independent of all other labels, which gives the first statement. The products $du\cdot dz$ depend only on the classes $u_i+D^\perp$, and $f$ depends on $u$ only through these products.

(b) For every $k$ we have
\[
 (u_i+u_k)\cdot(z_i+z_k)+(u_j+u_k)\cdot(z_j+z_k)=(u_i+u_j)\cdot(z_i+z_k),
\]
and the vectors $z_i+z_k$ span $D$. For $k=i$ and $k=j$ the right side is zero. So $u_i+u_j\in D^\perp$ if and only if the mask $du\cdot dz$ has equal entries at $ik$ and $jk$ for all $k\ne i,j$. The other two terms of $f$ agree at $ik$ and $jk$, since $(z_i,t_i)=(z_j,t_j)$.
\end{proof}

A \emph{group} of $z$ is the set of all indices $i$ with a given value of $z_i$. Let $P_m(U,N)$ be the function defined in \eqref{eq:inner:Pm}. We have $P_1=1$.

\begin{proposition}\label{prop:k12:red}
Let $R(U)$ be the contribution of the red cliques to $F_{12}$. Then
\begin{equation}\label{eq:k12:red}
 R(U)=\sum_z2^{\nu-89}\,w(z)\,\rho_z(0)\;\E_\lambda(1-p)^{a(12-a)}\;\prod_CP_{\abs C}(U,N),
\end{equation}
where $z$ runs over representatives of the classes, $a$ is the number of indices $i$ with $\lambda(z_i)=1$, and $C$ runs over the groups of $z$.
\end{proposition}
\begin{proof}
Base blue pairs stay blue. So a red clique has $f=0$, and by \eqref{eq:k12:maskprob} this event has probability $2^{\nu-66}\rho_z(0)$. Together with the factor $2^{65-88}$ in \eqref{eq:k12:classes} this gives $2^{\nu-89}$. Assume $f=0$. Two vertices in the same group have equal $t$, since $f=\ind{dt\ne0}$ on this pair. By Lemma~\ref{lem:k12:offsets}(b) their $u$-labels differ by an element of $D^\perp$, so $du\ne0$ if and only if the offsets differ. By part (a) the offsets are independent uniform elements of a set with $N$ elements. So the pairs inside a group of $m$ vertices all escape rule \ref{it:k12:inner} with probability $P_m(U,N)$, independently for different groups. Exactly $a(12-a)$ pairs have $\lambda(dz)=1$, and each of them escapes rule \ref{it:k12:cut} with probability $1-p$. The form $\lambda$ is independent of all other data.
\end{proof}

The restriction of $\lambda$ to $D$ is a given nonzero form with probability $N/255$ and the zero form with probability $(N-1)/255$. So the average over $\lambda$ is a sum over the $2^r$ linear forms on $D$. For $r=0$ all $t_i$ must be equal, and \eqref{eq:k12:red} gives the term $2^{-45}P_{12}(U,256)$.

\subsection{Blue cliques}\label{ssec:k12:blue}
For a pair $e$ let $\sigma_e$ be the syndrome of the mask that is one at $e$ and zero elsewhere, and let $\sigma_{\mathrm{all}}$ be the sum of all $66$ vectors $\sigma_e$. In this subsection $M$ denotes a set of pairwise disjoint pairs $\{i,j\}$ with $z_i=z_j$, and $S$ denotes a set of pairs with $z_i\ne z_j$. We call $M$ \emph{admissible} if $n-\beta\le4$ for every group of $n$ vertices that contains $\beta$ pairs of $M$. Let $\epsilon(M,S)$ be the number of pairs $\{i,j\}\in M$ for which there is $k$ such that exactly one of $\{i,k\}$, $\{j,k\}$ lies in $S$. We use the convention $0^0=1$.

\begin{proposition}\label{prop:k12:blue}
Let $U$ be $U_2$ or $U_{\mathcal H}$. The contribution $B$ of the blue cliques to $F_{12}$ is
\begin{equation}\label{eq:k12:blue}
 B=\sum_z2^{\nu-89}w(z)\sum_{M,S}\rho_z(\sigma_{M,S})\Bigl(\frac q2\Bigr)^{\abs M}\Bigl(1-\frac1N\Bigr)^{\abs M-\epsilon(M,S)}p^{\abs S}\,\pi(S)
\end{equation}
with $\sigma_{M,S}=\sigma_{\mathrm{all}}+\sum_{e\in M\cup S}\sigma_e$ and $\pi(S)=\Pr_\lambda\bigl(\lambda(z_i+z_j)=1\text{ for all }\{i,j\}\in S\bigr)$. Here $z$ runs over representatives of the classes, $M$ over the admissible sets for $z$, and $S$ over all sets of pairs with $z_i\ne z_j$. In particular $B$ is the same number for $W_2$ and for $W_{\mathcal H}$.
\end{proposition}
\begin{proof}
Fix $z$ and consider a blue clique. Let $M$ be the set of pairs with equal $(z,t)$ and let $S$ be the set of base red pairs with $dz\ne0$. The pairs in $M$ are base red, so they have been recoloured by rule \ref{it:k12:inner}. If three vertices had the same $(z,t)$, their inner labels would satisfy $U(c_1,c_2)U(c_2,c_3)U(c_1,c_3)>0$. This is impossible, because $t(K_3,U)=0$ and all inner labels have positive probability. So the pairs in $M$ are disjoint. A group of $n$ vertices with $\beta$ pairs of $M$ uses $n-\beta$ different values of $t$, hence $n-\beta\le4$. The pairs with $dz=0$ and $dt\ne0$ are base blue. The pairs in $S$ have been recoloured by rule \ref{it:k12:cut}, so $\lambda(dz)=1$ on $S$. Base blue pairs with $\lambda(dz)=1$ are not affected by any rule, so there is no factor $1-p$.

Conversely fix $M$ and $S$. Since $f=\ind{dt\ne0}$ on pairs with $dz=0$, the following two events are equal. In the first, $M$ is the set of pairs with equal $(z,t)$ and $S$ is the set of base red pairs with $dz\ne0$. In the second, $f$ is zero on $M\cup S$ and one elsewhere. The syndrome of the mask in the second event is $\sigma_{M,S}$, so by \eqref{eq:k12:maskprob} the event has probability $2^{\nu-66}\rho_z(\sigma_{M,S})$. Assume that it occurs. Each pair in $S$ must satisfy $\lambda(dz)=1$ and its coin must succeed. This gives the last two factors, since $\lambda$ is independent of $f$. A pair $\{i,j\}\in M$ must satisfy $u_i\ne u_j$ and must be recoloured. Let $k\ne i,j$. Since the pairs of $M$ are disjoint, neither $\{i,k\}$ nor $\{j,k\}$ is in $M$, so $f_{ik}\ne f_{jk}$ if and only if exactly one of these two pairs is in $S$. If this happens for some $k$, then $u_i+u_j\notin D^\perp$ by Lemma~\ref{lem:k12:offsets}(b), so $u_i\ne u_j$. Otherwise $u_i+u_j\in D^\perp$, and $u_i\ne u_j$ if and only if the two offsets differ. By Lemma~\ref{lem:k12:offsets}(a) this has probability $1-1/N$, independently for the disjoint pairs. Finally the inner labels of different pairs in $M$ are independent, and each pair is recoloured with probability $\E\,U(c,c')=q/2$.
\end{proof}

That $B$ depends on $U$ only through its mean is an instance of Proposition~\ref{prop:blueinv}. For $r=0$ all twelve vertices are in one group with $\beta\le6$, so no $M$ is admissible.

A permutation of vertices with equal $z$ preserves all differences $dz$. It acts linearly on syndromes and preserves $\rho_z$, and it maps each pair $(M,S)$ to a pair with the same values of all factors in \eqref{eq:k12:blue}. So the sum over $S$ needs to be computed only once for each choice of the numbers of pairs of $M$ in the groups. A group of $n$ vertices has $n!/((n-2\beta)!\,2^\beta\beta!)$ sets of $\beta$ disjoint pairs.

The sum over all $S$ is too large to be evaluated directly, but $p$ is small. Let $B_{\le3}$ be the part of \eqref{eq:k12:blue} with $\abs S\le3$. With $z$ and $M$ running over the same sets as in \eqref{eq:k12:blue}, put
\begin{equation}\label{eq:k12:tail}
 \Theta=\Bigl(\sum_z2^{\nu-89}w(z)\,(\max\rho_z)\sum_M\Bigl(\frac q2\Bigr)^{\abs M}\Bigr)\sum_{i=4}^{36}\binom{36}ip^i .
\end{equation}

\begin{lemma}\label{lem:k12:tail}
$B_{\le3}\le B\le B_{\le3}+\Theta$.
\end{lemma}
\begin{proof}
All terms in \eqref{eq:k12:blue} are nonnegative. Fix $z$, $M$ and $\lambda$. If $a$ of the $z_i$ satisfy $\lambda(z_i)=1$, then $a(12-a)\le36$ pairs have $\lambda(dz)=1$, and only sets $S$ of such pairs contribute. We bound $\rho_z(\sigma_{M,S})$ by $\max\rho_z$ and the power of $1-1/N$ by one. The sets $S$ with $\abs S\ge4$ then contribute at most the term of \eqref{eq:k12:tail} that belongs to $z$ and $M$. This holds for every $\lambda$ and hence for the average.
\end{proof}

In $B_{\le3}$ the probabilities $\pi(S)$ are given by Lemma~\ref{lem:k12:cutcount} for $S\ne\emptyset$, and $\pi(\emptyset)=1$.

\subsection{The finite computations for two inner labels}\label{ssec:k12:eval}
The following computations use integers and rational numbers only. The programs are described in Section~\ref{sec:repro}.

\begin{enumerate}[label=(C\arabic*)]
\item\label{it:k12:c1} \emph{Classes.} The input is a list of $1618$ anchored tuples. For each of them the program computes $\mathrm{aut}(z)$ and a canonical form. It checks that no two tuples of the same rank $r$ have the same canonical form and that
\begin{equation}\label{eq:k12:mass}
 \sum_zw(z)=2^{88}.
\end{equation}
Since there are $2^{88}$ anchored tuples, every class occurs exactly once. The list is the part of rank at most eight of a list of $1645$ tuples in $\F^9$, for which the program makes the same check with the total $2^{99}$.

The method is as follows. A permutation is counted by $\mathrm{aut}(z)$ if and only if it preserves the row space of the matrix with columns $(1,z_i)$, or equivalently the orthogonal space. The program takes one of the two spaces, depending on $r$, and a matrix whose rows are a basis of it. It considers the multiset of the twelve columns and builds ordered bases of their span from columns. At each step it branches over all columns for which a certain score is largest. The score of a column is defined from its multiplicity and from the multiplicities of its translates by the other columns and by the elements of the span of the columns already chosen. It is invariant under linear maps. Each complete branch expresses the multiset in coordinates. The least sorted list obtained in this way is the canonical form. The branches that attain it correspond bijectively to the linear automorphisms of the multiset. Multiplying their number by the factorials of the multiplicities gives $\mathrm{aut}(z)$.

\item\label{it:k12:c2} \emph{Reduction of supports.} The program has a list of $22{,}965$ nonempty supports. For each of them it checks the conclusion of Lemma~\ref{lem:k12:vanish} and an explicit affine equivalence with one of $88$ representatives. We do not need that the representatives are inequivalent. In step \ref{it:k12:c4} every nonempty support that arises from the classes in \ref{it:k12:c1} is formed and looked up in the list, and the program stops if one is missing. So the list contains all supports that are needed. For the empty support $\Phi(\emptyset)=1$.

\item\label{it:k12:c3} \emph{Averages.} The program returns the $88$ rational numbers $\Phi(S)$ by Proposition~\ref{prop:k12:gl}. For one representative $\xi_S=0$ and $\Phi(S)=1$. For the other $87$ it first applies an explicit linear map that makes $Y$ one of three fixed nonzero vectors. Their orbits under $\GL(7,2)$ have $11{,}811$, $2{,}314{,}956$ and $1{,}763{,}776$ elements. The numbers of $Y'$ that satisfy the seven conditions in Proposition~\ref{prop:k12:gl} are $531$, $30{,}588$ and $32{,}128$, and they fall into $6$, $28$ and $20$ orbits under the group generated by some explicit maps $\bar\tau$ as above. The stabilizers of the three vectors are given by generators, and the program checks that each generator fixes its vector. To see that the generators suffice, the program finds, for each position in a basis of $\F^7$, elements of the generated group that fix the earlier basis vectors and take the current one to different images. Ordered products with one factor for each position are distinct, so the product of the numbers of images is a lower bound for the order of the generated group. In all three cases this bound times the length of the orbit is $\abs{\GL(7,2)}$, so the generated group is the whole stabilizer.

\item\label{it:k12:c4} \emph{Densities.} For each class the program computes $\rho_z$ as described after \eqref{eq:k12:char}, checks that the distribution from the Fourier inversion is nonnegative with sum one, and evaluates $R(U_2)$, $B_{\le3}$ and $\Theta$ from \eqref{eq:k12:red}, \eqref{eq:k12:blue} and \eqref{eq:k12:tail}. The numbers $P_m(U_2,N)$ are found from the distribution of the number of pairs with unlike inner labels that share a bin.
\end{enumerate}

The result of \ref{it:k12:c4} consists of three rational numbers with
\begin{equation}\label{eq:k12:numbers}
\begin{aligned}
 0.3018205186637570871&<R(U_2)<0.3018205186637570872,\\
 0.2799271286720144729&<B_{\le3}<0.2799271286720144730,\\
 0&<\Theta<7.0828985013\cdot10^{-8}.
\end{aligned}
\end{equation}
With $L_2=R(U_2)+B_{\le3}$ we have $L_2\le F_{12}(W_2)\le L_2+\Theta$, and the exact fractions give
\begin{equation}\label{eq:k12:two}
 0.58174764733577156009\le F_{12}(W_2)<0.58174771816475657231 .
\end{equation}

A second program computes $R(U_2)$, $B_{\le3}$ and $\Theta$ in a different way. It eliminates the $96$ bits of the $u$-labels directly, and it treats the pairs in $M$ by inclusion and exclusion over the event $du=0$. It shares with the first program the list of classes, the reduction to $88$ representatives and the $88$ averages. A third program recomputes the averages. It replaces Proposition~\ref{prop:k12:gl} by an explicit enumeration of frames of $\F^7$, and it shares with \ref{it:k12:c3} the representatives, their coordinates and the maps $\tau_1,\tau_2$. All results agree.

\subsection{The Higman--Sims graph}\label{ssec:k12:HS}
By Proposition~\ref{prop:k12:blue} the blue contribution $B$ is the same for $W_2$ and $W_{\mathcal H}$. The red contributions are given by \eqref{eq:k12:red}, and they differ only in the factors $P_{\abs C}(U,N)$. Both kernels are regular of degree $q/2$ with $t(K_3,U)=0$, so by Lemma~\ref{lem:inner:red} these factors agree for $\abs C\le3$. For groups of four vertices the difference is governed by the four-cycle. The number of homomorphisms from the four-cycle to $\mathcal H$ is
\[
 100\,(22^2+77\cdot6^2)=325600 ,
\]
because a vertex has $22$ common neighbours with itself, none with its $22$ neighbours and six with each of the other $77$ vertices. Therefore
\[
 \frac{t(C_4,U_{\mathcal H})}{(q/2)^4}=\frac{325600}{22^4}=\frac{1850}{1331}<2=\frac{t(C_4,U_2)}{(q/2)^4},
\]
and by \eqref{eq:inner:four} we have $P_4(U_{\mathcal H},N)<P_4(U_2,N)$ for $N\ge2$.

For groups of at most six vertices we use \eqref{eq:inner:expand}. Graphs $F$ with a triangle do not contribute. The numbers of triangle-free graphs on the vertex set $\{1,\dots,m\}$ for $m=1,\dots,6$ are $1,2,7,41,388,5789$. For each of these graphs the program computes $t(F,U_{\mathcal H})$ and $\chi_F(N)$ exactly. The number of homomorphisms from $F$ to $\mathcal H$ is found by eliminating vertices. An isolated vertex gives a factor $100$ and a leaf a factor $22$. A vertex of degree two whose neighbours are mapped to $x$ and $y$ gives the factor $6+16\ind{x=y}-6\ind{x\sim y}$, by the parameters of $\mathcal H$. A triangle-free graph on $m\le6$ vertices with minimum degree at least three has at least $3m/2$ and, by Mantel's theorem, at most $m^2/4$ edges, so $m=6$ and it is $K_{3,3}$. In this case the program sums the cube of the number of common neighbours over all ordered triples of vertices of $\mathcal H$. A second program obtains the same red contributions without this recursion. It chooses a set of three vertices that meets all edges of $F$ and runs over the images of these three vertices. Such a set exists for $3\le m\le6$, because a triangle-free graph on six vertices has three independent vertices. The second program shares with the first the list of classes, the reduction to $88$ representatives and the $88$ averages.

For $m\ge7$ we do not compute $P_m(U_{\mathcal H},N)$. If we keep in \eqref{eq:inner:Pm} only the factors for pairs among six fixed vertices, we see that
\begin{equation}\label{eq:k12:P6}
 0\le P_m(U_{\mathcal H},N)\le P_6(U_{\mathcal H},N)\qquad(m\ge7).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:HS}]
Let $R^*$ be the right side of \eqref{eq:k12:red} for $U=U_{\mathcal H}$ with $P_m(U_{\mathcal H},N)$ replaced by $P_6(U_{\mathcal H},N)$ for all groups of $m\ge7$ vertices. Let $T^*$ be the part of $R^*$ that comes from classes with at least one such group. By \eqref{eq:k12:P6},
\[
 R^*-T^*\le R(U_{\mathcal H})\le R^* .
\]
Put $\gamma=R(U_2)-R^*$. The exact evaluation of $R^*$ and $T^*$, with the numbers $w(z)$ and $\rho_z(0)$ from Section~\ref{ssec:k12:eval}, gives two rational numbers with
\[
 \gamma>2.348483508656\cdot10^{-8},\qquad 0<T^*<7.0132590961\cdot10^{-10}.
\]
The blue contributions of the two graphons are equal by Proposition~\ref{prop:k12:blue}. Hence
\[
 F_{12}(W_2)-F_{12}(W_{\mathcal H})=R(U_2)-R(U_{\mathcal H})\ge\gamma,
\]
which gives \eqref{eq:k12:gain}. The unknown number $B$ cancels here. This is why the gain is certain although the intervals \eqref{eq:k12:interval} and \eqref{eq:k12:two} overlap.

Lemma~\ref{lem:k12:tail} and the bounds for $R(U_{\mathcal H})$ give
\[
 L_2-\gamma-T^*\;\le\;F_{12}(W_{\mathcal H})\;\le\;L_2+\Theta-\gamma .
\]
The two sides are rational numbers, and evaluating them gives \eqref{eq:k12:interval}. The length of this enclosure is $\Theta+T^*$. The bound for $C_{12}$ follows from Lemma~\ref{lem:upper}.
\end{proof}

\section{Thirteen to sixteen vertices}\label{sec:high}

For $13\le k\le16$ we do not evaluate one colouring. We compute, or bound from above, the average of $F_k$ over all phases $h\colon\F^d\to\F$ with $h(0)=0$. At least one phase does as well as the average, but we do not find one.

The method is not ours. Eriksson \cite{EriARR12}, after earlier work for $k=12$ in \cite{EriARR12mean}, obtained the previous bounds for $12\le k\le16$ by averaging over random functions $g$ on $\F^m$ subject to $g(x)+g(x+(1,\dots,1))=1$, with one recolouring rate for the pairs of nonzero difference and one for the pairs of zero difference. Averages over phases also occur in Mitchell \cite[Theorem 3]{Mit2026}. We use a different family, in which $h$ is arbitrary apart from $h(0)=0$ and an elliptic plane and inner labels are added.

\subsection{The model and the averaging lemma}
Let $\Gamma_2=K_2$ be a single edge and let $\Gamma_5$ be the five-cycle. Fix $d\ge1$, $0\le p\le1$ and $0<q\le4/5$, and put
\[
 q_2=q,\qquad q_5=\tfrac54q\le1 .
\]
For $j\in\{2,5\}$ and a phase $h$ let $W_{h,j}$ be the following step graphon. Its $2^{2d+2}j$ equal parts have labels $(u,z,t,a)\in\F^d\times\F^d\times\F^2\times V(\Gamma_j)$. A pair is \emph{initially blue} if
\begin{equation}\label{eq:high:f}
 f=du\cdot dz+\ind{dt\ne0}+h(dz)
\end{equation}
equals one, and \emph{initially red} if $f=0$. Initially blue pairs stay blue. An initially red pair becomes blue
\begin{itemize}
\item with probability $p$ if $dz\ne0$,
\item with probability $q_j$ if $dz=dt=0$, $du\ne0$ and the two inner labels $a$ are adjacent in $\Gamma_j$.
\end{itemize}
All other initially red pairs stay red. As before, $W_{h,j}$ is the probability of red, and the coins of different pairs are independent given the labels.

Let $\E_h$ be the average over the $2^{2^d-1}$ phases with $h(0)=0$. Equivalently, the values $h(x)$, $x\ne0$, are independent fair bits. Put
\[
 S_j=\E_h F_k(W_{h,j}).
\]
One phase is drawn and used for all pairs of a clique.

\begin{lemma}[Averaging]\label{lem:high:mean}
For each $j$ there is a phase $h$ with $C_k\le F_k(W_{h,j})\le S_j$.
\end{lemma}
\begin{proof}
The average is over a finite set, so some $h$ has $F_k(W_{h,j})\le S_j$. For this $h$ apply Lemma~\ref{lem:upper} to the graphon $W_{h,j}$.
\end{proof}

\begin{theorem}\label{thm:high}
Let $k,d,p,q$ be as in one row of the following table.
\begin{center}
\begin{tabular}{@{}rrllll@{}}
\toprule
$k$ & $d$ & $p$ & $q$ & parts & upper bound for $S_5$\\
\midrule
$13$ & $9$ & $0$ & $12831/38873$ & $5\cdot2^{20}$ & $0.626518466160659581908$\\
$14$ & $9$ & $1/636$ & $329/1000$ & $5\cdot2^{20}$ & $0.622142941570347138452$\\
$15$ & $10$ & $1/1217$ & $211/500$ & $5\cdot2^{22}$ & $0.668558769719767800458$\\
$16$ & $10$ & $24019/10^7$ & $6407/25000$ & $5\cdot2^{22}$ & $0.706506331122267602363$\\
\bottomrule
\end{tabular}
\end{center}
Then the mean $S_5$ for these parameters is strictly smaller than the number in the last column. Hence $C_k$ is smaller than this number, and some phase $h$ has $F_k(W_{h,5})\le S_5$.
\end{theorem}

For $k=13$ the last column is $S_5$ itself, computed as a rational number and rounded up. For $k=14,15,16$ it is a rational upper bound for $S_5$, rounded up. We do not exhibit a phase that satisfies the conclusion, and we do not claim that the parameters are optimal.

The rest of the section proves the theorem. We first give exact formulas for the red and the blue parts of $S_j$, then the difference $S_2-S_5$, and then the estimates for $S_2$.

\subsection{The initial colours}
Put $M=\binom k2$ and let $x_i=(u_i,z_i,t_i,a_i)$, $1\le i\le k$, be independent uniform labels. The rules depend only on differences and on the $a_i$, so we may condition on $z_1=0$. Each tuple $z=(z_1,\dots,z_k)$ with $z_1=0$ then has probability $2^{-d(k-1)}$. Let $V$ be the span of the $z_i$, let $r=\dim V$ and let $V^\perp\subset\F^d$ be its annihilator, so that $\abs{V^\perp}=2^{d-r}$. We call $r$ the \emph{rank} of $z$. Let $E_0$ be the set of pairs with $z_i=z_j$, let $E_1$ be the set of the other pairs, and put $e=\abs{E_0}$.

Fix $z$. For a pair $ij$ put
\[
 c_{ij}=(u_i+u_j)\cdot(z_i+z_j)+h(z_i+z_j),\qquad \tau_{ij}=\ind{t_i\ne t_j}.
\]
The vector $c\in\F^M$ is a linear function of the uniform bits in $u$ and $h$. Hence it is uniform on a subspace $\mathcal C_z\subset\F^M$. Let $D$ be a matrix whose rows form a basis of $\mathcal C_z^\perp$, and let $b$ be the number of rows. Then
\begin{equation}\label{eq:high:unif}
 \Pr(c=c^0)=2^{b-M}\,\ind{Dc^0=0}\qquad(c^0\in\F^M).
\end{equation}
Explicitly, a set $S$ of pairs belongs to $\mathcal C_z^\perp$ if and only if $\sum_{j:ij\in S}(z_i+z_j)=0$ for each $i$ and each nonzero element of $\F^d$ is the difference $z_i+z_j$ of an even number of pairs in $S$. In particular $c_{ij}=0$ for $ij\in E_0$, and the unit vectors of the pairs in $E_0$ lie in $\mathcal C_z^\perp$.

A pair is initially red exactly when $c_{ij}=\tau_{ij}$. So the set of initially red pairs is $R$ if and only if $c=\mathbf1+\tau+\mathbf1_R$, where $\mathbf 1$ is the all-one vector and $\mathbf1_R$ is the indicator of $R$. By \eqref{eq:high:unif}, given $z$ and $t$ this has probability
\begin{equation}\label{eq:high:pattern}
 2^{b-M}\,\ind{D\mathbf1_R=D(\mathbf1+\tau)} .
\end{equation}

We also need the part of $u$ that $c$ does not see. If one $u_i$ is replaced by $u_i+v$ with $v\in V^\perp$, then $c$ does not change. Therefore, given $z$, $t$, $h$ and the cosets $u_i+V^\perp$, which determine $c$, the labels $u_1,\dots,u_k$ are independent and uniform in their cosets.

\subsection{The red part}
For a partition $\mathbf n=(n_1,\dots,n_\ell)$ of $k$ let $A_{\mathbf n}$ be the number of set partitions of $\{1,\dots,k\}$ with these block sizes, that is
\[
 A_{\mathbf n}=\frac{k!}{\prod_i n_i!\,\prod_{s\ge1}\abs{\{i:n_i=s\}}!} ,
\]
and put $e(\mathbf n)=\sum_i\binom{n_i}2$.
Let $B_{\ell,r}$ be the sum, over all ordered $\ell$-tuples of distinct points of $\F^d$ whose first point is $0$ and whose span has dimension $r$, of the probability over $u$, $t$ and $h$ that all $\binom\ell2$ pairs are initially red.
For $m,N\ge1$ take $m$ independent uniform elements of $\{1,\dots,N\}\times V(\Gamma_j)$, let $X$ be the number of pairs among them with different first coordinates and adjacent second coordinates, and put
\[
 P_j(m,N)=\E(1-q_j)^X .
\]

\begin{proposition}\label{prop:high:red}
The contribution of red cliques to $S_j$ is
\begin{equation}\label{eq:high:red}
 \sum_{\mathbf n}\sum_{r=0}^{d}2^{M-1-d(k-1)}A_{\mathbf n}(1-p)^{M-e(\mathbf n)}B_{\ell,r}\,2^{-(r+2)(k-\ell)}\prod_{i=1}^\ell P_j(n_i,2^{d-r}),
\end{equation}
where $\mathbf n$ runs over the partitions of $k$ and $\ell$ is the number of parts of $\mathbf n$.
\end{proposition}
\begin{proof}
A tuple $z$ with $z_1=0$ is given by the partition of the indices into classes of equal $z$ and by the ordered tuple of the distinct values, where classes are ordered by their first index. There are $A_{\mathbf n}$ set partitions with block sizes $\mathbf n$.

Fix $z$ and choose the first index of each class as its representative. A red clique has only initially red pairs. Suppose that all pairs are initially red. For two indices $i,i'$ of one class $f=\ind{t_i\ne t_{i'}}$, so $t_i=t_{i'}$. If $z_j\ne z_i$, adding the equations $f=0$ of the pairs $ij$ and $i'j$ gives $(u_i+u_{i'})\cdot(z_i+z_j)=0$. For fixed $i$ the vectors $z_i+z_j$ span $V$, so $u_i+u_{i'}\in V^\perp$. Conversely, if the pairs of representatives are initially red and each further vertex has the $t$-label of its representative and a $u$-label in the same coset of $V^\perp$, then all pairs are initially red. The conditions on one further vertex have probability $2^{-2}\cdot2^{-r}$, independently of the representatives and of the other vertices. This gives the factor $2^{-(r+2)(k-\ell)}$ and, after summation over the tuples of distinct values, the factor $B_{\ell,r}$.

Given that all pairs are initially red, the $u$-labels are independent and uniform in their cosets of $V^\perp$, and the members of one class lie in the same coset. So the positions inside a class are independent uniform choices from $2^{d-r}$ points, independently for different classes. The inner labels are independent of all this. Each pair in $E_0$ has $dt=0$ and stays red with probability $1-q_j$ if its positions differ and its inner labels are adjacent, and with probability one otherwise. This gives the product of the $P_j(n_i,2^{d-r})$. Each of the $M-e(\mathbf n)$ pairs in $E_1$ stays red with probability $1-p$. The factor $2^{-d(k-1)}$ is the probability of $z$, and $2^{M-1}$ is the normalization in $F_k$.
\end{proof}

\subsection{The blue part}
Fix $z$ and $t$, and let $\mu$ be the set of pairs with equal $z$ and equal $t$. In a blue clique all pairs in $\mu$ must have been recoloured. Three vertices with the same $z$ and $t$ would have pairwise adjacent inner labels, which is impossible since $\Gamma_2$ and $\Gamma_5$ have no triangle. So a blue clique can occur only if $\mu$ is a matching, and we assume this from now on. Let $I\subset E_1$ be the set of initially red pairs with $dz\ne0$. Pairs in $E_0\setminus\mu$ have different $t$ and are initially blue, so the set of all initially red pairs is $\mu\cup I$. We call a pair $ii'\in\mu$ \emph{separated by $I$} if there is an index $s$ such that exactly one of $is$, $i's$ lies in $I$. Let $\nu(\mu,I)$ be the number of separated pairs, and put $\alpha=1-2^{r-d}$, with $0^0=1$ below.

\begin{proposition}\label{prop:high:blue}
Given $z$, the probability of a blue clique, averaged over $h$, is
\begin{equation}\label{eq:high:blue}
 2^{b-M}\sum_{\mu}\sum_{I\subset E_1}\Pr_t\bigl(D\tau=D(\mathbf1+\mathbf1_{\mu\cup I})\bigr)\,\Bigl(\frac q2\Bigr)^{\abs\mu}p^{\abs I}\,\alpha^{\abs\mu-\nu(\mu,I)},
\end{equation}
where $\mu$ runs over the matchings contained in $E_0$. In particular the contributions of blue cliques to $S_2$ and $S_5$ are equal.
\end{proposition}
\begin{proof}
By \eqref{eq:high:pattern} the initially red set is $\mu\cup I$ with probability $2^{b-M}\Pr_t(D\tau=D(\mathbf1+\mathbf1_{\mu\cup I}))$. The unit vectors of the pairs in $E_0$ lie in the row space of $D$, so this event contains the condition that $\mu$ is exactly the set of pairs with equal $z$ and $t$.

On this event all pairs outside $\mu\cup I$ are blue, and each pair of $I$ is recoloured with probability $p$. A pair $ii'\in\mu$ becomes blue if $u_i\ne u_{i'}$, the inner labels are adjacent and the coin succeeds. The pairs in $\mu$ are disjoint, so the inner labels and coins give independent factors $\frac12q$ for $j=2$ and $\frac25\cdot\frac54q$ for $j=5$. Both are equal to $q/2$. It remains to find the probability that $u_i\ne u_{i'}$ for all $ii'\in\mu$. If $s$ is an index with $z_s\ne z_i$, then $\tau_{is}=\tau_{i's}$ because $t_i=t_{i'}$, and therefore
\[
 (u_i+u_{i'})\cdot(z_i+z_s)=c_{is}+c_{i's}=\ind{is\in I}+\ind{i's\in I}.
\]
If $ii'$ is separated, the right side equals one for some $s$, and $u_i\ne u_{i'}$. If $ii'$ is not separated, then $u_i+u_{i'}\in V^\perp$. In this case $u_i$ and $u_{i'}$ are independent and uniform in one coset of $V^\perp$, so they differ with probability $\alpha$. Different pairs in $\mu$ involve different vertices, so these events are independent. This proves \eqref{eq:high:blue}. The formula does not depend on $j$.
\end{proof}

The last statement is a special case of Proposition~\ref{prop:blueinv}.

\subsection{The gain from the five-cycle}
Propositions~\ref{prop:high:red} and \ref{prop:high:blue} give the exact effect of replacing two inner labels by the five-cycle.

\begin{corollary}\label{cor:high:gain}
$S_5=S_2-G$, where
\begin{equation}\label{eq:high:gain}
\begin{split}
 G=\sum_{\mathbf n}\sum_{r=0}^{d}{}&2^{M-1-d(k-1)}A_{\mathbf n}(1-p)^{M-e(\mathbf n)}B_{\ell,r}\,2^{-(r+2)(k-\ell)}\\
 &\times\Bigl(\prod_iP_2(n_i,2^{d-r})-\prod_iP_5(n_i,2^{d-r})\Bigr).
\end{split}
\end{equation}
The terms with $r=d$ and the terms in which all $n_i\le3$ are zero. If $S_2\le U$ then $S_5\le U-G$.
\end{corollary}
\begin{proof}
The formula is the difference of \eqref{eq:high:red} for $j=2$ and $j=5$, since the blue parts agree. If $r=d$, all positions coincide and $P_2=P_5=1$. For $m\le3$ expand
\[
 P_j(m,N)=\sum_{Y}(-q_j)^{\abs Y}\,\pi(Y)\,\sigma_j(Y),
\]
where $Y$ runs over the sets of pairs of an $m$-set, $\pi(Y)$ is the probability that the positions differ on each pair in $Y$, and $\sigma_j(Y)$ is the probability that the inner labels are adjacent on each pair in $Y$. If $Y$ is a forest, then $\sigma_2(Y)=(1/2)^{\abs Y}$ and $\sigma_5(Y)=(2/5)^{\abs Y}$, because $\Gamma_2$ and $\Gamma_5$ are regular. So the term is $(-q/2)^{\abs Y}\pi(Y)$ in both cases. The only other possibility is a triangle, and then $\sigma_j(Y)=0$. Hence $P_2(m,N)=P_5(m,N)$. The final statement follows from $S_5=S_2-G$.
\end{proof}

Only the exactness of $G$ is used, not that of $U$. By Theorem~\ref{thm:C5} and Corollary~\ref{cor:inner:models} the gain is positive in the four cases, as the computed values below also show.

\subsection{Reduction to finitely many arrangements}
The sums over $z$ have $2^{d(k-1)}$ terms. For $L\in\GL(d,2)$ the substitution $z\mapsto Lz$, $u\mapsto L^{-T}u$ replaces $h$ by $h\circ L^{-1}$. This permutes the independent bits $h(x)$, $x\ne0$. So the contribution of a tuple $z$ to the average over $h$ depends only on its class under affine bijections of $\F^d$ and permutations of the indices. This is false for a fixed $h$. We call such a class an \emph{arrangement}. If $w$ is $k!$ divided by the number of permutations of the indices that are induced on $z$ by affine bijections, then the arrangement of $z$ contains
\begin{equation}\label{eq:high:weight}
 w\prod_{i=0}^{r-1}(2^d-2^i)
\end{equation}
tuples with first entry $0$: there are $w$ classes of tuples under affine bijections alone, and in each of them the tuples with first entry $0$ correspond to the injective linear maps $V\to\F^d$.
We use a list of pairwise inequivalent representatives with their weights $w$. The list is complete for rank at most $d$ because the numbers \eqref{eq:high:weight} add up to $2^{d(k-1)}$.

The $t$-labels can be normalized as well. Write $Q(t)=\ind{t\ne0}=t_1t_2+t_1+t_2$, let $J$ be the matrix of its polar form $Q(s+t)+Q(s)+Q(t)=s^TJt$, and let $A$ be a $2\times d$ matrix over $\F$ and $y\in\F^2$. Since $Q(Az)$ is a quadratic form in $z$, there is a $d\times d$ matrix $K$ with $z\cdot Kz=Q(Az)$ for all $z$. The bijection
\[
 (u,z,t)\mapsto(u+A^TJt+Kz,\;z,\;t+Az+y)
\]
changes $f$ by $dz\cdot A^TJdt+Q(A\,dz)+Q(dt+A\,dz)+Q(dt)=0$. It fixes $dt$ when $dz=0$, and fixes $du$ when $dz=dt=0$. So all recolouring rules are preserved, and we may assume that $t_i=0$ for the indices $i$ of an affine basis of $z_1,\dots,z_k$. There remain $4^{k-1-r}$ equally likely assignments of $t$.

\subsection{Thirteen vertices: the exact mean}
For $k=13$ we have $p=0$, so only $I=\emptyset$ contributes to \eqref{eq:high:blue}. No pair in $\mu$ is separated, and the sum over $\mu$ can be simplified by deleting one vertex of each pair in $\mu$. The remaining $13-m$ vertices, $m=\abs\mu$, form an initially blue clique. By the proof of Proposition~\ref{prop:high:blue}, a deleted vertex has the same $z$ and $t$ as its partner and a different $u$ in the same coset of $V^\perp$. Given the remaining vertices, this has probability $(2^{d-r}-1)2^{-2d-2}$. Conversely, its pairs with all vertices other than its partner are then initially blue. The pair with its partner is recoloured with probability $q/2$, averaged over the inner labels. Let $\beta_{n,r}$ be the probability that $n$ random vertices span an initially blue clique and that their $z$-labels span an affine space of dimension $r$, averaged over $h$. There are $13!/(2^m\,m!\,(13-2m)!)$ matchings with $m$ pairs, and $2d+3=21$, so the blue part of $S_j$ is
\begin{equation}\label{eq:high:13}
 2^{77}\sum_{m=0}^{6}\frac{13!}{2^m\,m!\,(13-2m)!}\sum_{r}\beta_{13-m,r}\Bigl(\frac{(2^{9-r}-1)\,q}{2^{21}}\Bigr)^m .
\end{equation}
By \eqref{eq:high:pattern} with $R=\emptyset$, each $\beta_{n,r}$ is found by counting the $t$ with $D\tau=D\mathbf1$ for each arrangement of $n$ points. The numbers $B_{\ell,r}$ are found by counting the $t$ with $D\tau=0$ for each arrangement of $\ell$ distinct points. Both are finite exact counts, and no term is estimated. This is why the value for $k=13$ is the mean itself. The result is
\[
 S_2=0.626518468267767878706\ldots .
\]

\subsection{Fourteen and fifteen vertices: an upper bound for the mean}
The red part is again computed exactly from \eqref{eq:high:red}. In the blue part we have $p>0$, and the sum over $I$ in \eqref{eq:high:blue} is too long to evaluate for each arrangement. All its terms are nonnegative, so we may enlarge the set of admissible $I$. The next lemma does this with a character sum. Eriksson \cite{EriARR12} uses an exact identity of this kind, which he calls a MacWilliams identity, for the blue cliques in his model.

\begin{lemma}\label{lem:high:project}
Fix $z$ and $t$ such that $\mu$ is a matching, and put $m=\abs{E_1}$ and $x=D(\mathbf1+\tau+\mathbf1_\mu)$. Let $\Pi$ be any matrix over $\F$ with $a$ rows for which $D'=\Pi D$ is defined, and put $x'=\Pi x$. For $v\in\F^a$ let $\gamma(v)$ be the number of pairs of $E_1$ at which $v^TD'$ is one. Then
\begin{equation}\label{eq:high:project}
 \sum_{\substack{I\subset E_1,\ \abs I\ge2\\ D\mathbf1_I=x}}p^{\abs I}\alpha^{\abs\mu-\nu(\mu,I)}
 \le 2^{-a}\sum_{v\in\F^a}(-1)^{v\cdot x'}\Bigl[(1+p)^{m-\gamma(v)}(1-p)^{\gamma(v)}-1-\bigl(m-2\gamma(v)\bigr)p\Bigr].
\end{equation}
\end{lemma}
\begin{proof}
Since $0\le\alpha\le1$, the factor $\alpha^{\abs\mu-\nu}$ is at most one. If $D\mathbf1_I=x$ then $D'\mathbf1_I=x'$. So the left side is at most the sum of $p^{\abs I}$ over all $I\subset E_1$ with $\abs I\ge2$ and $D'\mathbf1_I=x'$. Write the indicator of the last condition as $2^{-a}\sum_v(-1)^{v\cdot(D'\mathbf1_I+x')}$. For fixed $v$ the sum of $(-1)^{v\cdot D'\mathbf1_I}p^{\abs I}$ over all $I\subset E_1$ is $(1+p)^{m-\gamma(v)}(1-p)^{\gamma(v)}$. The set $I=\emptyset$ contributes $1$ to it and the sets of size one contribute $(m-2\gamma(v))p$.
\end{proof}

The rows of $D'$ need not be independent, and the bound holds for each $\Pi$. We use the lemma for ranks $r\ge3$ when $k=14$ and $r\ge4$ when $k=15$. In these ranks the terms of \eqref{eq:high:blue} with $\abs I\le1$ are computed exactly, and the terms with $\abs I\ge2$ are bounded by \eqref{eq:high:project}. The matrix $\Pi$ is fixed for each arrangement by a deterministic rule in the program. We choose the basis so that the unit vectors of the pairs in $E_0$ are rows of $D$ and the other rows are supported on $E_1$. The unit vectors put no condition on $I$. All other rows are kept if there are at most $a_0$ of them, and otherwise $a_0$ combinations of them are used. Here $a_0=2$ for $r=3$ and $a_0=9$ for $4\le r\le9$ when $k=14$, and $a_0=4$ for $r=4,5$ and $a_0=8$ for $6\le r\le10$ when $k=15$.

In the remaining low ranks we drop the condition on $I$ altogether. By \eqref{eq:high:pattern}, given $z$ and $t$ each set is the set of initially red pairs with probability at most $2^{b-M}$. Moreover $\alpha\le1$ and $\sum_{I\subset E_1}p^{\abs I}=(1+p)^m$ with $m=\abs{E_1}$. Hence \eqref{eq:high:blue} is at most
\begin{equation}\label{eq:high:low}
 2^{b-M}(1+p)^m\prod_i\ \sum_{s=0}^{\lfloor n_i/2\rfloor}\Bigl(\frac q2\Bigr)^s\frac{n_i!}{2^s\,s!\,(n_i-2s)!}\cdot\frac{4\cdot3\cdots(4-n_i+s+1)}{4^{n_i}},
\end{equation}
where the $n_i$ are the sizes of the classes of equal $z$. The product is the expectation over $t$ of $(q/2)^{\abs\mu}$ on the event that $\mu$ is a matching: in a class of size $n_i$ with $s$ pairs in $\mu$ we choose the pairs and then different values of $t$ for the $n_i-s$ blocks. The last numerator is zero if $n_i-s>4$.

Summing over the arrangements with the weights \eqref{eq:high:weight} gives $S_2\le U$ with
\[
 U=0.622142947981486197131\ldots\quad(k=14),\qquad U=0.668558772648431057200\ldots\quad(k=15).
\]

\subsection{Sixteen vertices}
For $k=16$ we use one more estimate, which bounds the probability of an arbitrary initial colouring.

\begin{lemma}\label{lem:high:six}
Let $z$ have rank $r$, and put $a=k-1-r$ and $g=\binom{a+1}2$. Then $b\le g$, and for each $x\in\F^b$
\[
 \Pr_t(D\tau=x)\le6\cdot2^{g-b-2a}.
\]
Consequently, given $z$, each set of pairs is the set of initially red pairs with probability at most $6\cdot2^{g-2a-M}$.
\end{lemma}
\begin{proof}
Let $\mathcal E$ be the space of subsets of $\{1,\dots,k\}$ of even size, of dimension $k-1$. For $c\in\F^M$ and $s\in\mathcal E$ let $\varphi_c(s)$ be the sum of $c_{ij}$ over the pairs $ij$ contained in $s$. This is a polynomial of degree at most two on $\mathcal E$ with $\varphi_c(\emptyset)=0$. The map $c\mapsto\varphi_c$ is injective since $\varphi_c(\{i,j\})=c_{ij}$. The space of such polynomials has dimension $(k-1)+\binom{k-1}2=M$, so the map is bijective.

Write $u(s)=\sum_{i\in s}u_i$, and similarly for $z$ and $t$. Expanding the products, and using that $\abs s$ is even, we get
\begin{equation}\label{eq:high:even}
 \sum_{ij\subset s}(u_i+u_j)\cdot(z_i+z_j)=u(s)\cdot z(s),\qquad \sum_{ij\subset s}Q(t_i+t_j)=Q(t(s)).
\end{equation}
Let $\mathcal K$ be the kernel of $s\mapsto z(s)$ on $\mathcal E$. The image of this map is $V$, so $\dim\mathcal K=a$. When $u$ varies, $s\mapsto u(s)$ runs over all linear maps $\mathcal E\to\F^d$. In coordinates of $\mathcal E$ in which $z(s)$ is given by $r$ independent linear forms $y_1,\dots,y_r$, the polynomials $u(s)\cdot z(s)$ are exactly the sums $\sum_i y_i\lambda_i$ with arbitrary linear forms $\lambda_i$. Since $y_i^2=y_i$, these are all polynomials of degree at most two that vanish on $\mathcal K$. So the vectors $c$ that arise with $h=0$ are exactly those for which $\varphi_c$ vanishes on $\mathcal K$. They form a subspace of $\mathcal C_z$ of codimension $g=a+\binom a2$ in $\F^M$. It follows that $b\le g$, and that $Dc$ depends only on the restriction of $\varphi_c$ to $\mathcal K$. Thus $D$ induces a linear map from the $g$-dimensional space of polynomials of degree at most two on $\mathcal K$ without constant term to $\F^b$. This map is surjective, and each of its fibres has $2^{g-b}$ elements.

By \eqref{eq:high:even} the vector $\tau$ corresponds on $\mathcal K$ to the polynomial $Q\circ\lambda$, where $\lambda(s)=t(s)$ is a uniformly random linear map $\mathcal K\to\F^2$. The zero set of $Q\circ\lambda$ is $\ker\lambda$. Given the kernel, of codimension $\rho\le2$, the number of possible $\lambda$ is the number of injective linear maps from a space of dimension $\rho$ to $\F^2$, which is $1$, $3$ or $6$. So each polynomial equals $Q\circ\lambda$ for at most six of the $4^a$ maps $\lambda$. This gives the first bound. The second follows from \eqref{eq:high:pattern}.
\end{proof}

Now let $k=16$, $d=10$, $M=120$. Write $N_1=\abs{E_1}=120-e$ and
\[
 H_{\max}=\max_x\Pr_t(D\tau=x).
\]

\emph{Rank at most four.} By Lemma~\ref{lem:high:six}, given $z$ the probability of a red clique is at most $6\cdot2^{g-2a-120}$, and by \eqref{eq:high:blue} the probability of a blue clique is at most
\[
 6\cdot2^{g-2a-120}\,(1+p)^{120}\sum_{\mu}\Bigl(\frac q2\Bigr)^{\abs\mu},
\]
where $\mu$ runs over the matchings in $E_0$.

\emph{Red cliques of rank at least five.} Their contribution to $S_2$ is computed exactly from \eqref{eq:high:red}.

\emph{Blue cliques of rank at least five.} We split the terms of \eqref{eq:high:blue} according to $\abs\mu$ and $\abs I$ as follows.
\begin{enumerate}[label=(\alph*)]
\item If $\abs\mu\le1$ and $b\le16$, the terms with $\abs I\le2$ are computed exactly. In the terms with $\abs I\ge3$ the factor $\alpha^{\abs\mu-\nu}$ is replaced by one, and their sum is then computed exactly by the character identity in the proof of Lemma~\ref{lem:high:project}, with $\Pi$ the identity matrix and with the terms $\abs I\le2$ removed. The overcount is a sum of terms with the nonnegative factor $1-\alpha^{\abs\mu-\nu}$.
\item If $\abs\mu\le1$ and $b>16$, the terms with $\abs I\le2$ are computed exactly.
\item If $\abs\mu=2$, the terms with $\abs I\le2$ are computed exactly for $r\ge9$, and those with $\abs I\le1$ for $5\le r\le8$.
\item If $\abs\mu\ge3$, no term is computed exactly.
\end{enumerate}
In cases (b), (c) and (d) the sum of the remaining terms with given $\mu$ and $\abs I=i$ is at most
\[
 2^{b-120}\,H_{\max}\Bigl(\frac q2\Bigr)^{\abs\mu}\binom{N_1}i p^i .
\]
Each pair $(\abs\mu,\abs I)$ is covered exactly once. Rank larger than ten does not occur, since $d=10$. Summation over the arrangements gives $S_2\le U$ with
\[
 U=0.706506332530216169853\ldots .
\]

In the computation this number was obtained in two steps. In the first step the product in \eqref{eq:high:red} for the red cliques of rank at least five was replaced by the upper bound in
\[
 \prod_iP_2(n_i,2^{d-r})\le1-ey+\binom e2y^2,\qquad y=\frac{\alpha q}2 .
\]
It holds because, given that all pairs are initially red, the events that the pairs in $E_0$ are recoloured have probability $y$ each and are pairwise independent. This is clear for disjoint pairs. For two pairs with a common vertex, condition on the position and the inner label of that vertex: the two events are then independent, and each has conditional probability $y$. The second Bonferroni inequality then applies. This gave the bound $0.706511826000968500779$. The second step subtracted the exact excess of this estimate, which is $5.49347\ldots\cdot10^{-6}$.

\subsection{Conclusion}
The sum \eqref{eq:high:gain} was evaluated exactly in the four cases, from the numbers $B_{\ell,r}$ and from an exact recursion for $P_j(m,N)$. Subtracting $G$ from the value or bound for $S_2$ gives the last column of the next table.
\begin{center}
\begin{tabular}{@{}rllll@{}}
\toprule
$k$ & value or bound for $S_2$ & status & $G$ & bound for $S_5$\\
\midrule
$13$ & $0.626518468267767878707$ & mean & $2.10710\cdot10^{-9}$ & $0.626518466160659581908$\\
$14$ & $0.622142947981486197132$ & bound & $6.41113\cdot10^{-9}$ & $0.622142941570347138452$\\
$15$ & $0.668558772648431057201$ & bound & $2.92866\cdot10^{-9}$ & $0.668558769719767800458$\\
$16$ & $0.706506332530216169854$ & bound & $1.40794\cdot10^{-9}$ & $0.706506331122267602363$\\
\bottomrule
\end{tabular}
\end{center}
In this table the values for $S_2$ and $S_5$ are rounded up and those for $G$ are rounded down. The subtraction was done with the exact rational numbers. With Corollary~\ref{cor:high:gain} and Lemma~\ref{lem:high:mean} this proves Theorem~\ref{thm:high}. The programs and the extent to which the counts were repeated are described in Section~\ref{sec:repro}.

\begin{remark}
The five-cycle lowers the bounds by less than $7\cdot10^{-9}$. For $k=14,15,16$ the bound may exceed the true mean $S_5$ because of the estimates above, and we did not determine by how much. A single phase may do better than the mean, but we make no claim about any particular phase.
\end{remark}

\section{Seven vertices: a strict local minimum}\label{sec:k7local}

In this section we define the graphon $W_\ast$ and prove Theorem~\ref{thm:C}. We write $N=1024$ and use $F_7(W)$ as in Section~\ref{sec:model}, that is, $2^{20}$ times the monochromatic $K_7$ density of $W$.

\subsection{The graphon}
Labels are $(w,h,\sigma)$ with $w=(u,z,t)\in\F^3\times\F^3\times\F^2$ and $h,\sigma\in\F$. There are $N$ of them, and each part has measure $1/N$. We call $w$ the \emph{low word} of the label. Put
\begin{equation}\label{eq:k7local:Q}
 Q(w)=u\cdot z+\ind{t\ne0},\qquad B(w,w')=Q(w+w')+Q(w)+Q(w').
\end{equation}
Then $Q$ is a quadratic form on $\F^8$ and $B$ is a nondegenerate alternating bilinear form. For a label $x=(w,h,\sigma)$ let
\begin{equation}\label{eq:k7local:f}
 f(x)=Q(w)+h\sigma+\ind{(z,\sigma)\ne0}.
\end{equation}
This is a base colouring in the sense of Section~\ref{sec:model}, with $d=4$, $b=1$ and $u$- and $z$-labels $(u,h)$ and $(z,\sigma)$. For $0\le p\le1$ the graphon $W_p$ takes the following value on a pair of parts whose labels differ by $x$:
\begin{equation}\label{eq:k7local:W}
 W_p=\begin{cases}1&\text{if }f(x)=0,\\ p&\text{if }f(x)=1\text{ and }\sigma=1,\\ 0&\text{if }f(x)=1\text{ and }\sigma=0.\end{cases}
\end{equation}
We call a pair of parts, or a difference $x$, \emph{fractional} in the second case and \emph{hard} in the other two. A part paired with itself has difference $0$, so it is hard with $W_p=1$. The two values of $\sigma$ at a part are its two \emph{sides}. A fractional pair joins the two sides.

The construction has several authors. Demirbas \cite{Dem2026} introduced a step graphon on $\F^{10}$ given by an elliptic quadratic form. Van Horn \cite{VH2026} replaced the form by a bent function of degree four on the same parts. Pinho \cite{Pinho2026} then used one fractional rate on the $256$ differences with $f=1$, $\sigma=1$, with the value $17163/957296$. Kawane \cite{Kaw2026} showed that the density polynomial has a unique minimizer, computed it to 35 digits, and gave the rational approximation $19598171/1093121873$.
In the original description a label consists of four pairs $(A_i,B_i)$ of bits and two more bits $c_1,c_2$. Put $u_i=A_i$, $y_i=A_i+B_i+c_1$ and $t=(A_1+A_2+A_3+A_4+c_2,\,c_1)$. In these coordinates of the difference the blue bit is $u\cdot y+\ind{t\ne0}+y_1y_2y_3y_4$, and the fractional differences are the blue ones with $y_1+y_2+y_3+y_4=1$. The function $y_1y_2y_3y_4+\ind{y\ne0}$ has degree at most three and vanishes at $0$, so Lemma~\ref{lem:shear} and a change of basis which makes $y_1+\dots+y_4$ the last coordinate lead to \eqref{eq:k7local:f}. We also checked the resulting bijection of labels on all $2^{20}$ pairs.

An exact count of the monochromatic $7$-tuples gives the density polynomial. It has the form
\begin{equation}\label{eq:k7local:poly}
 F_7(W_p)=\rho(p)+\beta(1-p),
\end{equation}
where $\rho$ and $\beta$ come from the red and the blue cliques, and
\begin{align*}
 2^{22}\rho(r)={}&1296604+10745280r+57748320r^2+183625680r^3+388528560r^4\\
 &+584425380r^5+646456230r^6+537351360r^7+332259060r^8\\
 &+145029780r^9+40892250r^{10}+6638520r^{11}+679770r^{12},\\
 2^{22}\beta(s)={}&16065+224910s^6+604170s^{10}+674730s^{12}.
\end{align*}
All coefficients are nonnegative, so $F_7(W_p)$ is strictly convex on $[0,1]$. Its derivative changes sign in this interval, and the unique zero is
\begin{equation}\label{eq:k7local:p}
 p_\ast=0.01792862395682754813\ldots .
\end{equation}
We put $W_\ast=W_{p_\ast}$. Its value is $F_7(W_\ast)=0.66137243871097207223\ldots$, and the second derivative of \eqref{eq:k7local:poly} at $p_\ast$ is $63.0539\ldots$.
The number $p_\ast$ is irrational: after multiplication by $2^{22}$ the derivative is a polynomial with integer coefficients whose leading coefficient is not divisible by $13$, and it has no zero modulo $13$. The exact root is needed. At any other rate $p$ in $(0,1)$ the derivative of \eqref{eq:k7local:poly} is not zero, so arbitrarily small changes of the rate decrease the density. So Theorem~\ref{thm:C} would be false with one of the rational rates above in place of $p_\ast$.

\subsection{Symmetries}
Translations of the label group preserve $W_\ast$. For $d\in\F^8$ let
\begin{equation}\label{eq:k7local:tau}
 \tau_d(w,h,\sigma)=(w+\sigma d,\;h+B(d,w)+\sigma Q(d),\;\sigma).
\end{equation}
This map is linear. It preserves $f$: for $\sigma=0$ neither $w$ nor $h\sigma$ changes, and for $\sigma=1$ the change $Q(w+d)+Q(w)$ is cancelled by $B(d,w)+Q(d)$, while $\ind{(z,\sigma)\ne0}=1$ before and after. It is an involution since $B(d,d)=0$. A linear map $L$ of $\F^8$ that preserves $Q$ and $\ind{z\ne0}$ also acts on labels, by $(w,h,\sigma)\mapsto(Lw,h,\sigma)$, and preserves $f$. Let $\Gamma$ be the group generated by all these maps and the translations. Its elements preserve $W_\ast$, and also the relation of being on the same side.

A difference $(w,h,1)$ is fractional exactly when $h=Q(w)$. Hence the fractional differences are the $256$ vectors
\begin{equation}\label{eq:k7local:D}
 (D,Q(D),1)=\tau_D(0,0,1),\qquad D\in\F^8,
\end{equation}
and $\Gamma$ is transitive on ordered fractional pairs of labels. Each label is in $256$ fractional pairs, one for each low word $w$ of the other label. So the fractional pairs occupy a quarter of the measure of $\Omega^2$.

\subsection{Decomposition of a perturbation}
Let $V$ be symmetric and measurable with $0\le W_\ast+V\le1$ and $\delta=\norm V_\infty$. Write $V=E+G$, where $E$ is the restriction of $V$ to hard pairs and $G$ its restriction to fractional pairs. For a point $x$ in part $i$ and a fractional pair $(i,j)$ let $\mu_{ij}$ be the mean of $V$ over the rectangle of the parts $i$ and $j$, and let $\mu_{ij}+\alpha(x,j)$ be the mean of $V(x,\cdot)$ over part $j$. For $y$ in part $j$ we then have
\begin{equation}\label{eq:k7local:dec}
 G(x,y)=A(x,y)+R(x,y),\qquad A(x,y)=\mu_{ij}+\alpha(x,j)+\alpha(y,i),
\end{equation}
where $\alpha(\cdot,j)$ has mean zero on part $i$ and $R$ has mean zero in each variable separately, within each part. On hard pairs we put $A=R=0$.
Since $A$ is the sum of $\mu_{ij}+\alpha(x,j)$, which is at most $\delta$ in absolute value, and of $\alpha(y,i)$, which is at most $2\delta$, we have
\begin{equation}\label{eq:k7local:sup}
 \abs A\le3\delta,\qquad \abs R\le4\delta,\qquad \abs A+\abs R\le7\delta .
\end{equation}
Let $R_{ij}$ be the restriction of $R$ to the parts $i,j$. We regard it as the kernel of an operator from $L^2$ of part $j$ to $L^2$ of part $i$, where both parts carry their normalized measure. Let $\norm{\cdot}_{S_4}$ be the Schatten norm, so $\norm{R_{ij}}_{S_4}^4=\tr\bigl((R_{ij}R_{ij}^*)^2\bigr)$. We measure the three parts of $V$ by
\begin{equation}\label{eq:k7local:norms}
 e=\norm E_1,\qquad a^2=\norm A_2^2=\norm\mu_2^2+2\norm\alpha_2^2,\qquad b=\sum\norm{R_{ij}}_{S_4}^4 .
\end{equation}
Here $\mu$ and $\alpha$ are extended by zero to $\Omega^2$, with $\alpha(x,y)=\alpha(x,j)$ for $y$ in part $j$. The sum in $b$ is over fractional pairs with $i$ on the side $\sigma=0$ and $j$ on the side $\sigma=1$. The second formula for $a^2$ holds since $\mu_{ij}$, $\alpha(x,j)$ and $\alpha(y,i)$ are orthogonal on each rectangle.

\begin{proposition}\label{prop:k7local}
Let $V$ be symmetric and measurable with $0\le W_\ast+V\le1$ and $\norm V_\infty\le\stabradius$, and let $e$, $a$, $b$ be defined by \eqref{eq:k7local:norms}. Then
\[
 F_7(W_\ast+V)-F_7(W_\ast)\ \ge\ 0.0029\,e+0.10\,a^2+2^{-28}\,b .
\]
\end{proposition}

This implies Theorem~\ref{thm:C}. The right side is nonnegative. If it is zero, then $E=0$ and $A=0$ almost everywhere, and every $R_{ij}$ has Schatten norm zero, so that $R=0$ almost everywhere. Hence $V=0$ almost everywhere, which is excluded in the theorem.

The rest of the section proves the proposition. We expand the two products over the $21$ edges of $K_7$. In such products, and in the estimates of their factors, $w$ denotes the base weight of an edge and not a low word. The base weight is $W_\ast$ in the red product and $1-W_\ast$ in the blue one. In the red product each factor is $w+V$, and in the blue product it is $w-V$. We write $V=E+A+R$ on every edge. A \emph{term} chooses for each edge one of $w,\pm E,\pm A,\pm R$, not $w$ for every edge. An edge is \emph{selected} if the choice is not $w$, and the \emph{degree} of a term is the number of selected edges. Every term belongs to exactly one of three classes:
\begin{enumerate}
\item[(I)] it has at least one factor $E$,
\item[(II)] it has no factor $E$ and at least two factors $A$,
\item[(III)] it has no factor $E$ and at most one factor $A$.
\end{enumerate}
We show that the three classes contribute at least $0.0029e$, $0.10a^2$ and $2^{-28}b$. Base weights depend only on the labels. We use this fact throughout. Different vertices of the clique may have the same label, and their coordinates inside the part are still independent.

\subsection{Hard pairs}\label{ssec:k7local:hard}
For a pair of points $(x,y)$ let $r(x,y)$ and $s(x,y)$ be the integrals over the five other vertices of the product of the $20$ base weights of $K_7$ other than that of the edge $xy$, in red and in blue. They depend only on the difference of the two labels. The $768$ hard differences fall into the seven classes of Table~\ref{tab:k7local}. The numbers $r$ and $s$ are constant on each class: a group generated by explicit maps in $\Gamma$ has these classes as orbits. An exact count of the completions over all $N^5$ label tuples gives $r$ and $s$ as polynomials in $p$, and hence lower bounds for
\begin{equation}\label{eq:k7local:c}
 c=21\cdot2^{20}\,\abs{r-s}
\end{equation}
at $p_\ast$. The count also shows that $r>s$ on the two classes with $W_\ast=0$ and $r<s$ on the five classes with $W_\ast=1$.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lrclll@{}}
\toprule
class of the difference $(u,z,t,h,\sigma)$ & size & $W_\ast$ & $c\ge$ & $\Phi_6(0)\le$ & error$/c\le$\\
\midrule
$0$ & $1$ & $1$ & $161.52$ & $0.0016816$ & $0.0011$\\
$z=t=0$, $\sigma=0$, $u\ne0$ & $14$ & $1$ & $2.305$ & $0.0001075$ & $0.0049$\\
$z=t=0$, $\sigma=0$, $u=0$, $h=1$ & $1$ & $1$ & $5.239$ & $0.0001177$ & $0.0024$\\
$z=0$, $t\ne0$, $\sigma=0$ & $48$ & $0$ & $0.7219$ & $0.0000966$ & $0.0141$\\
$z\ne0$, $\sigma=0$, $f=1$ & $224$ & $0$ & $0.012871$ & $0.0000944$ & $0.7701$\\
$z\ne0$, $\sigma=0$, $f=0$ & $224$ & $1$ & $3.014$ & $0.0001097$ & $0.0039$\\
$\sigma=1$, $f=0$ & $256$ & $1$ & $2.849$ & $0.0001090$ & $0.0041$\\
\bottomrule
\end{tabular}
\smallskip
\caption{The hard differences. The column $c$ is the first-order coefficient \eqref{eq:k7local:c} at $p_\ast$. The last two columns refer to \eqref{eq:k7local:Phi} and to the quotient of \eqref{eq:k7local:harderr} by $c\,e_c$ at $\delta=2^{-22}$.}
\label{tab:k7local}
\end{table}

Number the edges from $1$ to $21$. In the red product, the sum of all terms with a factor $E$ is
\begin{equation}\label{eq:k7local:tele}
 \prod_j(w+V)_j-\prod_j(w+G)_j=\sum_{k=1}^{21}E_k\prod_{j<k}(w+V)_j\prod_{j>k}(w+G)_j .
\end{equation}
The blue product satisfies the same identity with $V,G,E$ replaced by $-V,-G,-E$. So products of $E$ with $A$ and $R$ are included here, and we only use $\abs V,\abs G\le\delta$ for them.

First replace the twenty other factors on the right of \eqref{eq:k7local:tele} by $w$. Both colours together give $21\cdot2^{20}\int E\,(r-s)$. The condition $0\le W_\ast+V\le1$ forces $E\ge0$ where $W_\ast=0$ and $E\le0$ where $W_\ast=1$. By the signs of $r-s$ and \eqref{eq:k7local:c} the contribution of both colours is therefore $\sum_c c\,e_c$, where the classes of Table~\ref{tab:k7local} are indexed by their coefficients $c$, and $e_c$ is the integral of $\abs E$ over the class with coefficient $c$.

Next we bound the error of this replacement. If $w_j\ge0$ and $\abs{x_j}\le\delta$, then expanding the products gives
\begin{equation}\label{eq:k7local:elem}
 \Bigl|\prod_j(w_j+x_j)-\prod_jw_j\Bigr|\le\prod_j(w_j+\delta)-\prod_jw_j .
\end{equation}
For a fixed hard pair $xy$ and $m\ge2$ define
\begin{equation}\label{eq:k7local:Phi}
 \Phi_m(\delta)=\sum_{\text{colours}}\int\prod_{ij\ne xy}(w_{ij}+\delta),
\end{equation}
where the product is over the $\binom m2-1$ edges other than $xy$ of a $K_m$ containing $x$ and $y$, and the integral is over the $m-2$ other vertices. It depends only on the class of $xy$, and $\Phi_2=2$. By \eqref{eq:k7local:elem} the error for the class $c$ is at most
\begin{equation}\label{eq:k7local:harderr}
 21\cdot2^{20}\bigl(\Phi_7(\delta)-\Phi_7(0)\bigr)e_c .
\end{equation}
The function $\Phi_m$ satisfies the recursion
\begin{equation}\label{eq:k7local:rec}
 \Phi_m(\delta)\le\Phi_m(0)+\Bigl(\tbinom m2-1\Bigr)\delta(1+\delta)^{m-2}\,\Phi_{m-1}(\delta)\qquad(m\ge3).
\end{equation}
To see this, telescope the difference of the two products as in \eqref{eq:k7local:tele} and replace each remaining $w$ by $w+\delta$. This gives at most $\delta\sum_j\prod_{i\ne j}(w_i+\delta)$. The edge $j$ is not $xy$, so it has an end $v$ different from $x$ and $y$. The other $m-2$ edges at $v$ have weights at most $1+\delta$. After they are removed, integration over $v$ leaves $\Phi_{m-1}(\delta)$ for the same pair $xy$.

We counted the completions for $3\le m\le6$ in each class and inserted the exact values $\Phi_m(0)$ in \eqref{eq:k7local:rec}. This bounds $\Phi_7(\delta)-\Phi_7(0)$ by a polynomial in $\delta$ with nonnegative coefficients and no constant term. At $\delta=2^{-22}$ the quotients of \eqref{eq:k7local:harderr} by $c\,e_c$ are at most the numbers in the last column of Table~\ref{tab:k7local}, and for smaller $\delta$ they are smaller. The largest is less than $0.77001$, for the class $z\ne0$, $\sigma=0$, $f=1$. By the table this class also has the smallest difference between $c$ and the error coefficient. Class (I) therefore contributes at least
\[
 \sum_c\bigl(c-21\cdot2^{20}(\Phi_7(\delta)-\Phi_7(0))\bigr)e_c\ \ge\ (1-0.77001)\cdot0.012871\,e\ \ge\ 0.0029\,e .
\]

\subsection{First and second order on fractional pairs}\label{ssec:k7local:hess}
By transitivity the difference $r-s$ has the same value on all fractional pairs. The derivative of \eqref{eq:k7local:poly} is $21\cdot2^{20}\cdot\frac14(r-s)$, which vanishes at $p_\ast$. So the terms of degree one with a factor $A$ or $R$ add up to $21\cdot2^{20}\int G\,(r-s)=0$.

Consider now the terms of degree two with two factors $A$. Both colours have positive sign. Let $\eta\ne\eta'$ be the selected edges, and insert $A=\mu_{ij}+\alpha(x,j)+\alpha(y,i)$ on each. A piece $\alpha$ on one edge has mean zero in the coordinate of one end $v$ inside its part. Its product with a piece on the other edge integrates to zero unless the other piece also depends on that coordinate. This leaves two cases: two factors $\mu$, or two factors $\alpha$ that depend on the coordinate of a common end of $\eta$ and $\eta'$. There are $105$ pairs of disjoint edges and $105$ pairs of adjacent edges in $K_7$.

\begin{lemma}\label{lem:k7local:hess}
The terms of degree two with two factors $A$ contribute at least $0.1026\,a^2$.
\end{lemma}
\begin{proof}
\emph{Block means.} Index the $2^{17}$ fractional pairs with first label on the side $\sigma=0$ by $P=(w,h,D)\in\F^8\times\F\times\F^8$: the labels are $(w,h,0)$ and $(w+D,h+Q(D),1)$. Put $\phi(P)=\mu_P$. For two such pairs $P,P'$ let $k(P,P')$ be the sum, over the ordered pairs of distinct edges of $K_7$, over the two ways to place $P$ on the first edge and the two ways to place $P'$ on the second, over all labels of the remaining vertices, and over both colours, of the product of the other $19$ base weights. If the two edges have a common vertex, placements that give it two different labels are omitted.
The terms with two factors $\mu$ then add up to
\begin{equation}\label{eq:k7local:quad}
 \tfrac12\,2^{20}N^{-7}\sum_{P,P'}k(P,P')\phi(P)\phi(P')=\tfrac12\langle H\phi,\phi\rangle,\qquad (H\phi)(P)=2^{-33}\sum_{P'}k(P,P')\phi(P'),
\end{equation}
where $\langle\cdot,\cdot\rangle$ is the average over the $2^{17}$ pairs $P$. Fractional pairs, in both orders, occupy a quarter of $\Omega^2$, so $\langle\phi,\phi\rangle=4\norm\mu_2^2$. The function $k$ is symmetric and invariant under $\Gamma$, so its row sums are equal. With $\phi=1$ we see that each row sum of $2^{-33}k$ is the second derivative of \eqref{eq:k7local:poly} at $p_\ast$.

Translate the first label of $P$ to $0$ and apply $\tau_D$. This moves $P$ to the pair of labels $0,(0,0,1)$, and it moves the first label of $P'=(w',h',D')$ to $(S,a,0)$, with
\[
 S=w+w',\qquad a=h+h'+B(D,S),\qquad \Delta=D+D' .
\]
The low word of its second label becomes $S+\Delta$, and $h$ is then determined because the pair is fractional. So $k(P,P')$ depends only on $(\Delta,S,a)$. Write $\kappa(\Delta,S,a)=2^{-33}k(P,P')$. Then
\[
 (H\phi)(w,h,D)=\sum_{\Delta,S,a}\kappa(\Delta,S,a)\,\phi\bigl(w+S,\;h+a+B(D,S),\;D+\Delta\bigr).
\]
The operator $H$ preserves the spaces of functions that are even and odd in $h$.

On functions $\psi(w,D)$ that do not depend on $h$, $H$ is the convolution on $\F^{16}$ with $\sum_a\kappa(\Delta,S,a)$. Its eigenvalues are the $2^{16}$ Walsh coefficients of this function. An exact computation at $p_\ast$ shows that the least of them exceeds $0.0513129$. It has multiplicity seven.

On functions $(-1)^h\psi(w,D)$ put $\kappa_-(\Delta,S)=\sum_a(-1)^a\kappa(\Delta,S,a)$. For $\psi(w,D)=(-1)^{B(\lambda,w)}\theta(D)$ the operator $H$ acts on $\theta$ by the matrix
\[
 M_\lambda(D,D')=\sum_S(-1)^{B(D+\lambda,S)}\kappa_-(D+D',S).
\]
Since $B$ is nondegenerate, these $\psi$ span all functions of $(w,D)$ as $\lambda$ runs over $\F^8$. The matrix $M_\lambda$ is $M=M_0$ with rows and columns reindexed by $D\mapsto D+\lambda$, and $M$ is symmetric because $k$ is. An exact computation shows that the largest absolute row sum of the matrix
\begin{equation}\label{eq:k7local:odd}
 I-\tfrac{19}{34}M+\tfrac1{34}M^2
\end{equation}
at $p_\ast$ is less than $4/5$. So every eigenvalue $x$ of $M$ satisfies $\abs{1-19x/34+x^2/34}<4/5$. The polynomial $1-19x/34+x^2/34$ is decreasing for $x\le19/2$ and its value at $0.3$ exceeds $0.83$. Hence $x>0.3$.

Together, $\langle H\phi,\phi\rangle\ge0.0513129\,\langle\phi,\phi\rangle$, and the terms with two factors $\mu$ contribute at least $\frac12\cdot0.0513129\cdot4\norm\mu_2^2\ge0.1026\norm\mu_2^2$.

\emph{Centred parts.} Let $x$ be a point in part $i$. Its fractional neighbours are the parts $j$ with difference $(D,Q(D),1)$, and $\tau_D$ moves the difference $(D',Q(D'),1)$ to $(\Delta,Q(\Delta),1)$ with $\Delta=D+D'$. So the sum, over the labels of the four other vertices and over both colours, of the products of the $19$ base weights other than those of the edges $x j$ and $x j'$ is a function $\pi(\Delta)$. The terms with two factors $\alpha$ at a common vertex add up to
\begin{equation}\label{eq:k7local:unary}
 105\cdot2^{20}N^{-6}\int_\Omega\sum_{D,D'}\pi(D+D')\,\alpha(x,j_D)\,\alpha(x,j_{D'})\,dx .
\end{equation}
An exact computation at $p_\ast$ shows that every Walsh coefficient of $105\cdot2^{-31}\,\pi$ on $\F^8$ exceeds $1.942$. Since $\int_\Omega\sum_D\alpha(x,j_D)^2\,dx=N\norm\alpha_2^2$, the quantity \eqref{eq:k7local:unary} is at least $1.942\cdot2\norm\alpha_2^2$. The factor $2$ is the one in \eqref{eq:k7local:norms}. The lemma follows by adding the two bounds.
\end{proof}

For the computation of $\kappa$ we used the linear maps $L$ of $\F^8$ that preserve $Q$ and $\ind{z\ne0}$. A group generated by $17$ such maps has $50$ orbits on the pairs $(\Delta,S)$. So $\kappa$ is determined by $100$ counts for disjoint edges and by five values of $\pi$ for adjacent edges. The five classes for $\pi$ are described before Lemma~\ref{lem:k7local:four}.

The following bound treats the remaining terms of class (II).

\begin{lemma}\label{lem:k7local:two}
For $\delta\le2^{-22}$ the terms of class \textup{(II)} of degree at least three add up to at most $0.0020\,a^2$ in absolute value.
\end{lemma}
\begin{proof}
Assign each term to its first two factors $A$ in the numbering of the edges, and let $\eta,\eta'$ be their edges. On each of the other $19$ edges the absolute values of the possible choices add up to at most $w+\abs A+\abs R$. This is at most $w+7\delta$ on a fractional pair, and it equals $w$ on a hard pair. At least one more edge is selected. So the terms assigned to $\eta,\eta'$ add up to at most
\[
 2^{20}\sum_{\text{colours}}\int\abs{A_{\eta}}\abs{A_{\eta'}}\,U,\qquad U=\prod(w+7\delta\,\ind{\text{fractional}})-\prod w,
\]
with products over the other $19$ edges. The factor $U$ depends only on labels. For fixed labels let $P,P'$ be the pairs of parts at $\eta,\eta'$, and let $n_P$ be the $L^2$ norm of $A$ on the rectangle $P$ with normalized measure. By the Cauchy--Schwarz inequality the integral of $\abs{A_{\eta}}\abs{A_{\eta'}}$ over the coordinates inside the parts is at most $n_Pn_{P'}$, also when the edges have a common vertex.

Let $k_\delta$ be defined like $k$, with $7\delta$ added to every fractional base weight. As in \eqref{eq:k7local:quad}, the sum over all $\eta,\eta'$ is at most
\[
 \tfrac12\,2^{20}N^{-7}\sum_{P,P'}(k_\delta-k)(P,P')\,n_Pn_{P'} .
\]
The kernel $k_\delta-k$ is nonnegative and symmetric. It is invariant under $\Gamma$, so its row sums are equal. By $2n_Pn_{P'}\le n_P^2+n_{P'}^2$ the bound is at most half the row sum of $2^{-33}(k_\delta-k)$ times the average of $n_P^2$, and this average is $4a^2$. The row sums of $2^{-33}k$ are $\rho''(p_\ast)+\beta''(1-p_\ast)$, and those of $2^{-33}k_\delta$ are the same expression with $7\delta$ added to both arguments. So the terms in question add up to at most
\[
 2\bigl[\rho''(p_\ast+7\delta)-\rho''(p_\ast)+\beta''(1-p_\ast+7\delta)-\beta''(1-p_\ast)\bigr]a^2 .
\]
The bracket increases with $\delta$. At $\delta=2^{-22}$ the whole coefficient of $a^2$ is less than $0.00195$.
\end{proof}

By the two lemmas, class (II) contributes at least $(0.1026-0.0020)a^2\ge0.10\,a^2$.

\subsection{At most one factor \texorpdfstring{$A$}{A}: vanishing terms}
The terms of degree one were treated above. Consider a term of class (III) of degree at least two. It has at least one factor $R$. Let $T$ be the graph formed by the edges with factor $R$. We split $A$ into the two functions $\mu_{ij}+\alpha(x,j)$ and $\alpha(y,i)$, each of which depends on the coordinate of only one end.

If $T$ is a forest, it has at least two leaves. One of them is a vertex $v$ whose coordinate inside its part does not occur in the chosen piece of $A$. This coordinate occurs only in the factor $R$ on the edge of $T$ at $v$, and integration over it gives zero. So all terms for which $T$ is a forest vanish. This includes the products $AR$ in degree two.

In the other terms $T$ contains a cycle. All edges of $T$ must be fractional pairs, and these join the two sides. So the cycles have length four or six. We distinguish two cases, which exclude each other:
\begin{enumerate}[label=(\alph*)]
\item $T$ contains a four-cycle,
\item $T$ contains a six-cycle but no four-cycle.
\end{enumerate}
The main contribution comes from the terms whose selected edges are the four edges of one four-cycle, all with factor $R$.

\subsection{The four-cycle form}
Let $i,k$ be labels with $\sigma=0$ and $j,l$ labels with $\sigma=1$ such that $ij$, $kj$, $kl$, $il$ are fractional, repetitions being allowed. The integral of the four factors is
\begin{equation}\label{eq:k7local:I}
 I(i,j,k,l)=\int R_{ij}(x,y)R_{kj}(x',y)R_{kl}(x',y')R_{il}(x,y')\,dx\,dx'\,dy\,dy' .
\end{equation}
Let $X$ be the sum of the low words $w$ of $i$ and $k$, and $Y$ the sum of those of $j$ and $l$. Translate $i$ to $0$ and apply $\tau_D$ with $D$ the low word of the difference of $i$ and $j$. The four labels become
\[
 i\to0,\qquad j\to(0,0,1),\qquad k\to(X,Q(X),0),\qquad l\to(Y,Q(Y),1),
\]
since $jk$ and $il$ are fractional. The pair $kl$ is fractional exactly when $Q(X)+Q(Y)=Q(X+Y)$, that is, when $B(X,Y)=0$. We call $(X,Y)$ \emph{orthogonal} in this case. There are $32896$ orthogonal ordered pairs.

For an orthogonal pair let $\omega(X,Y)$ be the sum, over the labels of the three remaining vertices and over both colours, of the product of the $17$ other base weights of $K_7$. Translation by $(0,0,1)$ exchanges the sides, so $\omega(X,Y)=\omega(Y,X)$. All $105$ four-cycles of $K_7$, with both choices of the pair of opposite vertices on the side $\sigma=0$, give the same weight. Both colours have positive sign because the degree is four. The terms given by a single four-cycle therefore add up to
\begin{equation}\label{eq:k7local:four}
 210\cdot2^{20}N^{-7}\sum_{i,j,k,l}\omega(X,Y)\,I(i,j,k,l).
\end{equation}

The weight $\omega$ alone does not define a positive semidefinite form in the way needed below. We add a skew term. For $x=(u,z,t)\in\F^8$ let $g(x)$ be $0$ if $x=0$, $1$ if $z=t=0$ and $u\ne0$, $2$ if $z=0$ and $t\ne0$, $3$ if $z\ne0$ and $Q(x)=0$, and $4$ if $z\ne0$ and $Q(x)=1$. The function $\pi$ in the proof of Lemma~\ref{lem:k7local:hess} depends only on $g(\Delta)$. Let $\nu(X,Y)$ be the integer given by the triple $(g(X),g(Y),g(X+Y))$ in the following list, and zero for all other triples:
\begin{equation}\label{eq:k7local:skew}
\begin{array}{@{}r@{\;:\;}rr@{\;:\;}rr@{\;:\;}rr@{\;:\;}r@{}}
 011&-162654,&\quad022&-71424,&\quad033&-101658,&\quad044&-77614,\\
 122&-14138,&\quad133&-1354,&\quad144&-17704,&\quad234&689,\\
 243&14791,&\quad342&16821,&\quad344&9830.&&
\end{array}
\end{equation}
For orthogonal pairs put
\begin{equation}\label{eq:k7local:J}
 J(X,Y)=\omega(X,Y)+\nu(X,Y)-\nu(Y,X),
\end{equation}
and put $J(X,Y)=0$ for all other pairs. Then $\omega(X,Y)=\frac12\bigl(J(X,Y)+J(Y,X)\bigr)$ for orthogonal pairs. The integers in \eqref{eq:k7local:skew} were found by a numerical search. Only the following inequality is used.

\begin{lemma}\label{lem:k7local:four}
For every $X\in\F^8$ all Walsh coefficients of the function $Y\mapsto J(X,Y)$ at $p_\ast$ are greater than $38388$. Consequently
\[
 \sum_{i,j,k,l}\omega(X,Y)\,I(i,j,k,l)\ge38388\,b .
\]
\end{lemma}
\begin{proof}
The first statement is a finite exact computation. The function $\omega$ depends only on $(g(X),g(Y),g(X+Y))$. This triple takes $33$ values on orthogonal pairs, and $\omega$ was found by counting the ordered triples of remaining labels.

Let $\Theta_j=R_{ij}R_{kj}^*$ and $\Xi_i=R_{ij}^*R_{il}$. In the Hilbert--Schmidt inner product, \eqref{eq:k7local:I} equals both $\langle \Theta_j,\Theta_l\rangle$ for fixed $i,k$ and $\langle \Xi_i,\Xi_k\rangle$ for fixed $j,l$. The sum in the lemma is therefore
\begin{equation}\label{eq:k7local:halves}
 \tfrac12\sum_{i,k}\Bigl[\sum_{j,l}J(X,Y)\langle \Theta_j,\Theta_l\rangle\Bigr]+\tfrac12\sum_{j,l}\Bigl[\sum_{i,k}J(Y,X)\langle \Xi_i,\Xi_k\rangle\Bigr].
\end{equation}
In the first bracket $i$ and $k$ are fixed and $j,l$ run over the common fractional neighbours of $i$ and $k$. A fractional neighbour of $i$ is determined by its low word, so the common neighbours have distinct low words. Any two of them give an orthogonal pair $(X,Y)$. If $i\ne k$ have the same low word, there is no common neighbour, because the $h$-coordinate of $i$ is determined by the low word of $i$ and the label of a fractional neighbour. So the matrix with entries $J(X,Y)$, for fixed $X$, is a principal submatrix of the matrix of a convolution on $\F^8$. The eigenvalues of the latter are the Walsh coefficients of $J(X,\cdot)$. It is symmetric, and thus the bracket is at least
\[
 38388\sum_j\norm{\Theta_j}_{\mathrm{HS}}^2\ge0 .
\]
We drop the brackets with $i\ne k$. For $i=k$ we have $\norm{R_{ij}R_{ij}^*}_{\mathrm{HS}}^2=\norm{R_{ij}}_{S_4}^4$, so the first half of \eqref{eq:k7local:halves} is at least $\frac12\cdot38388\,b$. The second half is treated in the same way, with $Y$ as the fixed argument of $J$ and with $j=l$ retained.
\end{proof}

By \eqref{eq:k7local:four} the terms given by one four-cycle contribute at least
\begin{equation}\label{eq:k7local:main4}
 \gamma b,\qquad\gamma=210\cdot38388\cdot2^{-50}>2^{-27.058} .
\end{equation}

\subsection{The remaining terms}
We need an inequality for cyclic integrals. Fix a cycle $C$ of length $\ell\in\{4,6\}$ in $T$, the labels of all vertices, and the coordinates of the vertices outside $C$. Suppose that every factor on an edge outside $C$ is then a constant or a bounded function of the coordinate of one vertex of $C$. The integral over the coordinates of $C$ is the trace of a cyclic product of the $\ell$ operators $R_{ij}$ or $R_{ij}^*$, with multiplication operators between them. By H\"older's inequality for Schatten norms its absolute value is at most the product of the $S_4$ norms of four of the operators $R_{ij}$, the operator norms of the other $\ell-4$, and the suprema of the multipliers and constants. The operator norm of $R_{ij}$ is at most its Hilbert--Schmidt norm, which is at most $4\delta$. We also bound the product of four $S_4$ norms by a quarter of the sum of their fourth powers.

\begin{lemma}\label{lem:k7local:rest}
For $\delta\le2^{-22}$ the terms of class \textup{(III)} that are not given by a single four-cycle add up to at most $0.3136\,\gamma b$ in absolute value.
\end{lemma}
\begin{proof}
\emph{Case} (a). Assign each term to the first four-cycle $C$ in $T$, in a fixed order of the $105$ four-cycles of $K_7$. The two diagonals of $C$ join labels on the same side, so they are hard pairs and are never selected. Every other edge outside $C$ has at most one end on $C$, so the assumption above holds. On each of the $17$ edges outside $C$ the suprema of the possible choices add up to at most $w+7\delta$ on a fractional pair and to $w$ on a hard pair. At least one of these edges is selected. Let $\omega_\delta(X,Y)$ be defined like $\omega(X,Y)$, with $7\delta$ added to every fractional base weight. For fixed labels on $C$ the terms assigned to $C$, summed over the labels of the other vertices, are at most $\omega_\delta(X,Y)-\omega(X,Y)$ times the product of the four $S_4$ norms, before scaling.

Now sum over the labels on $C$. For each of the four fractional pairs on $C$, if its two labels are fixed, then the other two labels are determined by $(X,Y)$, and every orthogonal pair $(X,Y)$ occurs once. So the four fourth powers contribute equally, and with $105$ cycles and two choices of sides the terms of case (a) add up to at most
\[
 210\cdot2^{-50}\sum_{(X,Y)\text{ orthogonal}}\bigl(\omega_\delta(X,Y)-\omega(X,Y)\bigr)\,b .
\]
The sum was evaluated exactly from the counts in the proof of Lemma~\ref{lem:k7local:four}. It increases with $\delta$, and at $\delta=2^{-22}$ the bound is less than $0.1001\,\gamma b$.

\emph{Case} (b). Assign each term to the first six-cycle $C$ in $T$, in a fixed order of the $420$ six-cycles of $K_7$. There are $15$ edges outside $C$. The chords of $C$ that join vertices at distance two join labels on the same side and are not selected. A long diagonal of $C$ divides it into two four-cycles, so it is not in $T$. It may carry the factor $A$. In that case we use the two pieces of $A$, which are functions of one coordinate with suprema at most $\delta$ and $2\delta$, in total $3\delta$. The other edges have an end at the seventh vertex, whose coordinate is fixed. So the inequality for cyclic integrals applies. The suprema of the choices on each of the $15$ edges add up to at most $1+7\delta$. Two of the six operators are estimated by $4\delta$ and four in $S_4$. The average of $\norm{R_{ij}}_{S_4}^4$ over two independent labels, with value zero on hard pairs, is $2b/N^2=2^{-19}b$, where the factor two accounts for the two orders. With two colours, the terms of case (b) add up to at most
\begin{equation}\label{eq:k7local:six}
 2^{20}\cdot2\cdot420\cdot2^{-19}\cdot16\delta^2(1+7\delta)^{15}\,b=26880\,\delta^2(1+7\delta)^{15}\,b .
\end{equation}
This increases with $\delta$, and at $\delta=2^{-22}$ it is less than $0.2135\,\gamma b$.
\end{proof}

By \eqref{eq:k7local:main4} and Lemma~\ref{lem:k7local:rest}, class (III) contributes at least $(1-0.3136)\gamma b>2^{-28}b$. This completes the proof of Proposition~\ref{prop:k7local} and of Theorem~\ref{thm:C}.

\begin{remark}\label{rem:k7local}
The radius $2^{-22}$ is what these estimates give without much refinement. The binding one is \eqref{eq:k7local:rec} for the class $z\ne0$, $\sigma=0$, $f=1$. At $\delta=2^{-21}$ our error bounds for this class and for $b$ exceed the main terms. This is a limit of the method and does not show that the statement fails there. We did not try to determine the largest radius for which the statement holds.
Kawane \cite[Section 5]{Kaw2026} reported floating-point tests of first- and second-order conditions and of some subdivisions of the parts. Those tests are consistent with Theorem~\ref{thm:C}, and we do not use them.
\end{remark}

The finite computations used in this section are the coefficients of \eqref{eq:k7local:poly}, the rooted counts behind Table~\ref{tab:k7local}, the three spectral bounds in Lemma~\ref{lem:k7local:hess}, and the weights $\omega$ with the Walsh bound in Lemma~\ref{lem:k7local:four}. They use integers and rational numbers, with $p_\ast$ enclosed between rational bounds. Section~\ref{sec:repro} describes the programs.

\section{Seven vertices: new vertices and block masses}\label{sec:k7insert}

Let $W_\ast$ be the graphon on $1024$ equal blocks from Section~\ref{sec:k7local}. We write $p=p_\ast$ for its fractional red density and $F=F_7(W_\ast)$ for its normalized density. In Theorem~\ref{thm:C} the blocks and their masses are kept and the values of the graphon change by a small amount in the uniform norm. In this section we change $W_\ast$ in two other ways. We add new vertices, and we change the masses of the blocks.

\subsection{Statements}
We use the labels in $\F^{10}$ from Section~\ref{sec:k7local} for the blocks and recall the notation. The low parts of $u$ and $z$ are written $u'$ and $z'$ here, and $u$ and $z$ there. A label is a triple $(w,h,\sigma)$ with $w=(u',z',t)\in\F^3\times\F^3\times\F^2$ and $h,\sigma\in\F$. Here $u=(u',h)$ and $z=(z',\sigma)$ are the two vectors of length four, and $h$ and $\sigma$ are their high coordinates. Put
\begin{equation}\label{eq:k7insert:f}
 Q(w)=u'\cdot z'+\ind{t\ne0},\qquad f(w,h,\sigma)=Q(w)+h\sigma+\ind{(z',\sigma)\ne0}\in\F .
\end{equation}
For two labels $i,j$ let $d=i+j$. By the definition in Section~\ref{sec:k7local} we have $W_\ast(i,j)=1$ if $f(d)=0$. If $f(d)=1$, then $W_\ast(i,j)=p$ when $\sigma(d)=1$ and $W_\ast(i,j)=0$ when $\sigma(d)=0$. The rule includes $d=0$, where $f=0$, so every block is red inside. We call a label or a difference \emph{cut} if $\sigma=1$ and \emph{uncut} if $\sigma=0$. A pair with $f=1$ and $\sigma=1$ is called \emph{fractional}. All other pairs are \emph{hard}.

The number $p$ is the unique zero in $[0,1]$ of the derivative of the density as a function of the fractional rate, and
\begin{equation}\label{eq:k7insert:p}
 p_-<p<p_+,\qquad p_-=\frac{17928623956827548}{10^{18}},\qquad p_+=p_-+10^{-18}.
\end{equation}

Consider a new vertex that is joined to the points of $W_\ast$ by a measurable function $g$ with values in $[0,1]$, read as red probabilities. Let $x_i$ be the mean of $g$ over block $i$, and let $P$ be $2^{20}$ times the probability that the new vertex and six independent points of $W_\ast$ span a monochromatic $K_7$. Given the labels of the six points, the values of $W_\ast$ between them are fixed and their positions inside the blocks are independent. Hence $P$ depends only on the vector $x=(x_i)\in[0,1]^{1024}$, and
\begin{equation}\label{eq:k7insert:P}
 P(x)=2^{20}\,\E\Bigl[\prod_{a=1}^6x_{i_a}\prod_{a<c}W_\ast(i_a,i_c)+\prod_{a=1}^6(1-x_{i_a})\prod_{a<c}\bigl(1-W_\ast(i_a,i_c)\bigr)\Bigr],
\end{equation}
where $i_1,\dots,i_6$ are independent uniform labels. The \emph{anchor} $a\in\F^{10}$ has the row $x^{(a)}_i=W_\ast(a,i)$. Translation of the labels preserves $W_\ast$, so $P(x^{(a)})$ does not depend on $a$. The average over $a$ is $F$, and therefore $P(x^{(a)})=F$ for every $a$.

For an anchor $a$ let $\mathcal J_a$ be the set of the $256$ labels $i$ with $x^{(a)}_i=p$, and let $\mathcal H_a$ be the set of the other $768$ labels, where $x_i^{(a)}\in\{0,1\}$. For $x\in[0,1]^{1024}$ define
\begin{equation}\label{eq:k7insert:EV}
 E_a(x)=\frac1{1024}\sum_{i\in\mathcal H_a}\abs{x_i-x_i^{(a)}},\qquad V_a(x)=\frac1{256}\sum_{i\in\mathcal J_a}(x_i-p)^2 .
\end{equation}

\begin{theorem}\label{thm:coercive}
Let $a$ be an anchor and let $x\in[0,1]^{1024}$ satisfy $E_a(x)\le2^{-24}$. Then
\[
 P(x)-F\ \ge\ \frac{V_a(x)}{128}+\frac{E_a(x)}{500}.
\]
If $E_a(x)=0$, then $P(x)-F\ge V_a(x)/64$.
\end{theorem}

In particular $P(x)>F$ unless $x=x^{(a)}$. The $256$ coordinates in $\mathcal J_a$ are arbitrary numbers in $[0,1]$. The $768$ coordinates in $\mathcal H_a$ may all move, but their total absolute change $1024E_a$ is at most $2^{-14}$. Nothing is claimed about a row with $E_a(x)>2^{-24}$ for every anchor $a$, so the theorem does not exclude that some row far from all rows of $W_\ast$ has $P(x)<F$.

Let $e$ be the label with $w=0$, $h=1$, $\sigma=0$.

\begin{theorem}\label{thm:insert}
Let $0<\varepsilon\le\insertmass$. Let $U$ be a graphon on the disjoint union of a part $A$ of mass $1-\varepsilon$ and a part $B$ of mass $\varepsilon$, such that $U$ restricted to $A$ is the rescaled copy of $W_\ast$. The values of $U$ on $(A\times B)\cup(B\times A)\cup(B\times B)$ are arbitrary. For $y\in B$ let $x(y)\in[0,1]^{1024}$ be the vector of the means of $U(y,\cdot)$ over the blocks of $A$. Suppose that for almost every $y\in B$ there is an anchor $a(y)\in\{0,e\}$ with $E_{a(y)}(x(y))\le2^{-24}$. Then $F_7(U)>F$.
\end{theorem}

No condition is imposed on $U$ inside $B$, on the entries of $x(y)$ in $\mathcal J_{a(y)}$, or on the variation of $U(y,\cdot)$ inside a block. Different points $y$ may use different anchors from the pair. By translation the pair $\{0,e\}$ may be replaced by any one pair $\{b,b+e\}$. It cannot be replaced by the set of all labels. Indeed, let $B$ be a second copy of $W_\ast$, joined to $A$ by the values of $W_\ast$ on the corresponding labels. Then every $y\in B$ has $E_a(x(y))=V_a(x(y))=0$ for its own label $a$, and $U$ is again $W_\ast$ up to a measure preserving map, so $F_7(U)=F$. Points $y$ with $E_0(x(y))>2^{-24}$ and $E_e(x(y))>2^{-24}$ are not covered.

\begin{theorem}\label{thm:mass}
Let $v\in\R^{1024}$ be nonzero with $\sum_iv_i=0$ and $\max_i\abs{v_i}\le\frac1{80\cdot1024}$. Let $W_v$ be the step graphon in which block $i$ has mass $\frac1{1024}+v_i$ and all values, including those inside the blocks and the number $p$, are those of $W_\ast$. Then
\[
 F_7(W_v)-F>46\sum_iv_i^2 .
\]
\end{theorem}

This theorem changes only the masses of the blocks. We do not treat simultaneous changes of masses and values.

For rows with a special structure we also have a global statement, Proposition~\ref{prop:k7insert:eight} below.

\subsection{Symmetries}\label{ssec:k7insert:sym}
Let $B(w,w')=Q(w+w')+Q(w)+Q(w')$ be the polar form of $Q$. It is always written with two arguments, and is not to be confused with the part $B$ of Theorem~\ref{thm:insert}. It is a nondegenerate alternating bilinear form on $\F^8$. We divide the words $w\in\F^8$ into five \emph{types}. Type $0$ is $w=0$. Type $1$ is $z'=0$, $t=0$, $u'\ne0$. Type $2$ is $z'=0$, $t\ne0$. Types $3$ and $4$ consist of the words with $z'\ne0$ and $Q(w)=0$ or $Q(w)=1$, respectively. The types have $1,7,24,112,112$ elements.

We divide the labels into eight \emph{classes}. The entries of the row $x^{(0)}$ are constant on each class.
\begin{center}
\begin{tabular}{@{}rlrl@{}}
\toprule
class & labels $(u,z,t)$ & size & entry of $x^{(0)}$\\
\midrule
0 & the label $0$ & 1 & 1\\
1 & the label $e$ & 1 & 1\\
2 & $z=0$, $t=0$, other $u$ & 14 & 1\\
3 & $z=0$, $t\ne0$ & 48 & 0\\
4 & $z\ne0$, $\sigma=0$, $f=0$ & 224 & 1\\
5 & $z\ne0$, $\sigma=0$, $f=1$ & 224 & 0\\
6 & $\sigma=1$, $f=0$ & 256 & 1\\
7 & $\sigma=1$, $f=1$ & 256 & $p$\\
\bottomrule
\end{tabular}
\end{center}

\begin{lemma}\label{lem:k7insert:sym}
\begin{enumerate}[label=(\alph*)]
\item For $a\in\F^8$ the \emph{shift}
\[
 \tau_a(w,h,\sigma)=(w+\sigma a,\ h+B(a,w)+\sigma Q(a),\ \sigma)
\]
is a linear bijection of $\F^{10}$ that preserves $f$ and $\sigma$. It therefore preserves $W_\ast$ and fixes the label $0$. We have $\mathcal J_0=\{(w,Q(w),1):w\in\F^8\}$, and $\tau_a$ maps $(w,Q(w),1)$ to $(w+a,Q(w+a),1)$.
\item If a linear bijection $M$ of $\F^8$ preserves $Q$ and the condition $z'\ne0$, then $(w,h,\sigma)\mapsto(Mw,h,\sigma)$ preserves $f$ and $\sigma$. The group of these $M$ is transitive on each of the five types.
\item The group generated by the maps in \textup{(a)} and \textup{(b)} is transitive on each of the eight classes.
\item Translation by $e$ preserves $W_\ast$. It interchanges class $0$ with class $1$ and class $6$ with class $7$, and it maps each of the classes $2,3,4,5$ to itself.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The map is linear, because $\sigma$ is a single bit and $B(a,\cdot)$ is linear. Since $B(a,a)=0$, applying it twice gives the identity. If $\sigma=0$, then $w$ is unchanged, and $f$ does not depend on $h$. If $\sigma=1$, then $\ind{(z',\sigma)\ne0}=1$ before and after, and the new value of $f$ is
\[
 Q(w+a)+h+B(a,w)+Q(a)+1=Q(w)+h+1,
\]
which is the old value. A linear bijection that preserves $f$ and $\sigma$ preserves the values of $W_\ast$, because these depend only on $f$ and $\sigma$ of the difference. The elements of $\mathcal J_0$ have $\sigma=1$ and $Q(w)+h+1=1$, that is, $h=Q(w)$. The image of $(w,Q(w),1)$ has second coordinate $Q(w)+B(a,w)+Q(a)=Q(w+a)$.

(b) The first statement is clear from \eqref{eq:k7insert:f}. For the second we use four kinds of maps: $z'\mapsto Lz'$, $u'\mapsto L^{-T}u'$ with $L\in\GL(3,2)$; $t\mapsto Nt$ with $N\in\GL(2,2)$; $u'\mapsto u'+Sz'$ with $S$ alternating; and
\begin{equation}\label{eq:k7insert:shear}
 z'\mapsto z',\qquad t\mapsto t+Dz',\qquad u'\mapsto u'+D^TJt+Kz' .
\end{equation}
In \eqref{eq:k7insert:shear} $D$ is any $2\times3$ matrix, $J=\begin{pmatrix}0&1\\1&0\end{pmatrix}$ is the matrix of the polar form of $\ind{t\ne0}$, and $K$ is a matrix with $z'^TKz'=\ind{Dz'\ne0}$. Such a $K$ exists because the right-hand side is a quadratic form in $z'$. The first three kinds clearly preserve $Q$. The last one does so because $\ind{t+Dz'\ne0}=\ind{t\ne0}+\ind{Dz'\ne0}+t^TJDz'$ and $(D^TJt)\cdot z'=t^TJDz'$. All four preserve the condition $z'\ne0$.

Type $1$ is one orbit under the first kind. On type $2$ the map \eqref{eq:k7insert:shear} adds $D^TJt$ to $u'$, and for $t\ne0$ this is an arbitrary vector, so with the second kind we get one orbit. For $z'\ne0$ the first kind moves $z'$ to the first unit vector, and \eqref{eq:k7insert:shear} moves $t$ to $0$. Then the first coordinate of $u'$ is $Q(w)$. If $S$ is alternating, the image of the first unit vector under $S$ is any prescribed vector with first coordinate zero. Hence the other two coordinates of $u'$ can be moved to $0$, and types $3$ and $4$ are orbits.

(c) If $\sigma=0$ and $w\ne0$, there is $a$ with $B(a,w)=1$, and $\tau_a$ changes $h$ and fixes $w$. Hence for $\sigma=0$ the orbits are $\{0\}$, $\{e\}$ and the four sets on which $w$ has a fixed nonzero type. These are the classes $2$, $3$, $5$ and $4$ for the types $1$, $2$, $3$ and $4$. For $\sigma=1$ the shifts are transitive on $w$ and preserve $h+Q(w)$, which equals $f+1$.

(d) Adding $e$ changes $h$, hence changes $f$ by $\sigma$ and interchanges $u=0$ with $u=e$ where $z=0$, $t=0$.
\end{proof}

We identify $\mathcal J_0$ with $\F^8$ via the map $w\mapsto(w,Q(w),1)$. Two elements $w,w'$ of $\mathcal J_0$ have the uncut difference $(w+w',Q(w)+Q(w'),0)$, so the pair is hard. It is blue exactly if $Q(w+w')+\ind{z'(w+w')\ne0}=1$, that is, if the type of $w+w'$ is $2$ or $3$. Let $\mathcal A(w,w')$ be the indicator of this event.

\begin{lemma}\label{lem:k7insert:A}
As a matrix on $\F^8$, $\mathcal A$ has the eigenvalue $136$ on constants, and all other eigenvalues are $\pm8$.
\end{lemma}
\begin{proof}
$\mathcal A(w,w')=(1-(-1)^{G(w+w')})/2$ with $G(w)=u'\cdot z'+\ind{z'\ne0}+\ind{t\ne0}$. For a character $\chi$ the sum $\sum_w(-1)^{G(w)}\chi(w)$ is the product of a sum over $(u',z')$ and a sum over $t$. The sum over $u'$ in the first factor is $8$ for exactly one $z'$ and zero for the others, so the first factor is $\pm8$. The second factor is $\pm2$, because $\ind{t\ne0}$ is a nonsingular quadratic form in two variables. Hence the product is $\pm16$, and the eigenvalues of $\mathcal A$ on nonconstant characters are $\pm8$. The row sum of $\mathcal A$ is $24+112=136$.
\end{proof}

A \emph{blue triple} is an ordered triple of elements of $\mathcal J_0$ whose three pairs are blue. Its class $l\in\{1,2,3\}$ is the number of distinct vectors $z'$ among its three elements. After a translation of $\F^8$ the first element is $0$. The number of blue triples of class $l$ with first element $0$ is
\begin{equation}\label{eq:k7insert:n}
 n_1=384,\qquad n_2=4032,\qquad n_3=5376 .
\end{equation}
The ordered pairs $(w,w')$ for which $(0,w,w')$ is a blue triple form five orbits under the maps in Lemma~\ref{lem:k7insert:sym}(b), one for each possible triple of types of $w$, $w'$ and $w+w'$. If all three types are $3$ we get $5376$ pairs of class $3$. If all three are $2$ we get $384$ pairs of class $1$. If exactly one of them is $2$ we get $1344$ pairs of class $2$, for each of its three positions. This was checked by listing the orbits. It follows that a probability distribution on blue triples that is invariant under the maps of Lemma~\ref{lem:k7insert:sym}(a), (b) and under permutations of the three entries gives the same probability to each of the $256n_l$ triples of a given class $l$.

\subsection{The finite sums}\label{ssec:k7insert:sums}
We number the colours by $b=0$ (red) and $b=1$ (blue) and put $r_0=p$, $r_1=1-p$. Let $W^{(0)}=W_\ast$ and $W^{(1)}=1-W_\ast$. Take the anchor $0$ and let $i=(i_1,\dots,i_6)$ be uniform. For a colour $b$ let $\omega_b(i)$ be the product of $W^{(b)}$ over the $15$ pairs of the six labels, multiplied by the indicator that every hard entry $x^{(0)}_{i_c}$ with $i_c\in\mathcal H_0$ has colour $b$. Let $K(i)$ be the set of positions $c$ with $i_c\in\mathcal J_0$ and $k=\abs{K(i)}$. Put
\begin{equation}\label{eq:k7insert:A}
 A_{b,k}=2^{20}\,\E\bigl[\omega_b(i)\ind{\abs{K(i)}=k}\bigr],\qquad F=\sum_{b,k}A_{b,k}r_b^k .
\end{equation}
Each number that we need below is a polynomial in $p$ and $1-p$ with nonnegative rational coefficients, or a difference of two such polynomials. It is evaluated with rational arithmetic, and each monomial $p^m$ or $(1-p)^m$ is replaced by its value at the end point $p_-$ or $p_+$ that gives a bound in the required direction for all values in $[p_-,p_+]$.

The coefficients are found by exact counting. For a class vector $d=(d_0,\dots,d_7)$ with $\sum d_c=6$ let $N_{b,j,d}$ be the number of label tuples $(i_1,\dots,i_6)$ in which $d_c$ labels lie in class $c$, no pair excludes colour $b$, and exactly $j$ of the $15$ pairs are fractional. For a row that takes the constant value $x_c$ on class $c$, \eqref{eq:k7insert:P} becomes
\begin{equation}\label{eq:k7insert:hist}
 P(x)=2^{-40}\sum_{j,d}\Bigl[N_{0,j,d}\,p^j\prod_{c=0}^7x_c^{d_c}+N_{1,j,d}\,(1-p)^j\prod_{c=0}^7(1-x_c)^{d_c}\Bigr].
\end{equation}
There are $3897$ nonzero numbers $N_{b,j,d}$. The enumeration avoids a sum over $2^{60}$ tuples as follows.
\begin{enumerate}[label=(\roman*)]
\item Linear maps of $z$ that preserve $\sigma$, with the dual maps of $u$, preserve $f$ and all classes. One representative $(z_1,\dots,z_6)$ is taken from each orbit under these maps and under permutations of the positions, with the size of the orbit as weight. The weights add up to $2^{24}$.
\item The map \eqref{eq:k7insert:shear} exists in the same form for all four bits of $z$, with a $2\times4$ matrix $D$ and a $4\times4$ matrix $K$. It preserves $z$ and $f$, it fixes all labels with $z=0$ and $t=0$, and it changes only $u$ in the labels with $z=0$ and $t\ne0$. Hence it preserves all eight classes. We use it to make $t=0$ at a maximal set of positions with independent $z$. The other values of $t$ are enumerated.
\item Put $z_0=t_0=u_0=0$ for the anchor. If $z_a=z_c$, the blue bit of the pair is $\ind{t_a\ne t_c}$. If $z_a\ne z_c$, it is $(u_a+u_c)\cdot(z_a+z_c)+\ind{t_a=t_c}$. For fixed $z$ and $t$ the vector of the blue bits of the pairs with $z_a\ne z_c$ is therefore uniform on a coset of the image of a linear map in $u$. Gaussian elimination decides which vectors occur, and each occurs with probability $2^{-\rho}$, where $\rho$ is the rank.
\item If $z_a=t_a=0$, then the blue bits of the pairs $ac$ and $0c$ differ by $u_a\cdot z_c$. Given all blue bits, the vector $u_a$ is uniform on a coset of the annihilator of the span of the $z_c$, independently for all such $a$. Such a label is in class $0$ if $u_a=0$, in class $1$ if $u_a$ is the $u$-label of $e$, and in class $2$ otherwise, so the joint distribution of the numbers of labels in these classes follows.
\end{enumerate}
In the same way we count tuples with a selected pair of positions in $K(i)$ whose difference has a given type, and blue tuples with a selected triple in $K(i)$ of a given class $l$. Section~\ref{sec:repro} describes the programs. The next lemma lists the inequalities that they establish for the case $E_0(x)=0$. It uses two functions on $\F^8$ that record the differences of selected pairs. For $d\in\F^8$ let
\begin{equation}\label{eq:k7insert:kappa}
 \begin{aligned}
 \kappa_0(d)&=2^{20}\,\E\Bigl[\omega_0(i)\ind{k=2}\#\{\{a,c\}=K(i):i_a+i_c=d\}\Bigr],\\
 \kappa_1(d)&=2^{20}\,\E\Bigl[\omega_1(i)\,r_1^{k-2}\#\{\{a,c\}\subseteq K(i):i_a+i_c=d\}\Bigr],
 \end{aligned}
\end{equation}
where the elements of $\mathcal J_0$ are regarded as elements of $\F^8$, and put $\kappa=\kappa_0+\kappa_1$. By Lemma~\ref{lem:k7insert:sym}(b) the values $\kappa_b(d)$ depend only on the type of $d$. For a function $\kappa$ on $\F^8$ and a character $\chi$ write $\widehat\kappa(\chi)=\sum_d\kappa(d)\chi(d)$.

\begin{lemma}\label{lem:k7insert:num}
The following inequalities hold.
\begin{enumerate}[label=(\alph*)]
\item The derivative of $q\mapsto F_7$ of the graphon with rate $q$ in place of $p$ is negative at $p_-$ and positive at $p_+$, and $F<0.66137243872<0.662$.
\item $\widehat\kappa(\chi)>0.135$ for all characters $\chi$ and $\widehat\kappa(1)>2.235$. Moreover $\widehat\kappa_0(\chi)>0$ for all $\chi$.
\item $\sum_{k=3}^6\binom k2p^{k-2}A_{0,k}<0.039$.
\item $\frac32\,p\sum_{k=3}^6\binom k3A_{1,k}<0.023$.
\item Let $T_l=2^{20}\,\E[\omega_1(i)\,\#\{\text{triples in }K(i)\text{ of class }l\}]$. Then $256^2\,T_l/n_l<6$ for $l=1,2,3$.
\item $A_{0,0}+\frac3{10}A_{0,1}+\frac9{100}A_{0,2}>0.69$.
\end{enumerate}
\end{lemma}
\begin{proof}
These are finite computations with rational numbers, described above and in Section~\ref{sec:repro}. The bounds obtained in (b) are $0.135541$ and $2.249335$. The three numbers in (e) are at most $5.955314$, $5.534577$ and $5.735604$ for $l=1,2,3$.
\end{proof}

The function in (a) is a sum of nonnegative multiples of powers of $q$ and of $1-q$, some of them of degree at least two, so it is strictly convex and (a) locates its minimizer.

\subsection{Arbitrary fractional coordinates}
In this subsection we prove the second statement of Theorem~\ref{thm:coercive}. By translation we may take the anchor $0$. We write $\mathcal J=\mathcal J_0$ and $V=V_0(x)$ and assume $E_0(x)=0$. Expectations $\E_w$ are over a uniform $w\in\mathcal J=\F^8$. For $w\in\mathcal J$ put
\[
 \Delta(w)=x_w-p,\qquad \alpha=\max(\Delta,0),\qquad \beta=\max(-\Delta,0),\qquad \rho=\E_w\alpha,\qquad \nu=\E_w\Delta .
\]
Then $0\le\alpha\le1-p$, $0\le\beta\le p$, $\alpha\beta=0$ and $V=\E_w\Delta^2\le1$. With the notation of Section~\ref{ssec:k7insert:sums},
\begin{equation}\label{eq:k7insert:expand}
 P(x)=2^{20}\,\E\Bigl[\omega_0(i)\prod_{a\in K(i)}\bigl(p+\Delta(i_a)\bigr)+\omega_1(i)\prod_{a\in K(i)}\bigl(1-p-\Delta(i_a)\bigr)\Bigr].
\end{equation}
The weight $\omega_b$ and the set $K$ are invariant under the maps of Lemma~\ref{lem:k7insert:sym}(a), (b) and under permutations of the positions. We use this in the following form. Under the weight $\omega_b\ind{\abs K=k}$, each selected position in $K$ is uniformly distributed on $\mathcal J$.

\emph{Constant and linear terms.} The constant term of \eqref{eq:k7insert:expand} in $\Delta$ is $F$. By the uniform distribution of the positions the linear term is $\lambda\nu$ for a number $\lambda$. To find $\lambda$ take $\Delta$ constant. Then $\lambda$ is the derivative at $p$ of $F_7$ with respect to the fractional rate on the six pairs at one of the seven vertices, the rate on the other $15$ pairs being fixed. The seven vertices are exchangeable and the label of the first one may be fixed by translation. So $\lambda$ is $\frac6{21}$ times the derivative of $F_7$ with respect to the common rate, which vanishes at $p$. Hence $\lambda=0$.

\emph{Quadratic terms.} We retain the quadratic terms of all blue products and of the red products with $k=2$. A selected pair is invariant under the shifts, so given its difference $d$ its first element is uniform. By \eqref{eq:k7insert:kappa} the retained terms add up to
\begin{equation}\label{eq:k7insert:quad}
 q(\Delta)=\sum_d\kappa(d)\,\E_w\Delta(w)\Delta(w+d)=\sum_\chi\widehat\kappa(\chi)\abs{\E_w\Delta(w)\chi(w)}^2\ \ge\ 0.135\,V+2.10\,\nu^2 .
\end{equation}
The inequality follows from Lemma~\ref{lem:k7insert:num}(b) and Parseval's identity $\sum_\chi\abs{\E_w\Delta\chi}^2=V$. For red products with $k\le2$ and blue products with $k\le2$ nothing else remains.

\emph{Red products with $k\ge3$.} Let $a_1,\dots,a_k\ge-1$, let $S_+$ be the sum of the positive ones and $S_-$ the sum of the absolute values of the negative ones. Then
\[
 \prod_c(1+a_c)\ \ge\ (1+S_+)(1-S_-)=1+\sum_ca_c-S_+S_-\ \ge\ 1+\sum_ca_c-\sum_{c<c'}\abs{a_ca_{c'}} .
\]
If $S_->1$, the first inequality holds because the left-hand side is nonnegative and the right-hand side is negative. Otherwise it is the product of the inequalities $\prod(1+a_c)\ge1+S_+$ over the positive and $\prod(1+a_c)\ge1-S_-$ over the negative numbers. With $a_c=\Delta(i_c)/p$ and after multiplication by $p^k$, a red product exceeds its constant and linear part by at least $-p^{k-2}\sum_{c<c'}\abs{\Delta(i_c)\Delta(i_{c'})}$. By the Cauchy--Schwarz inequality and the uniform distribution of the positions, the weighted mean of $\abs{\Delta(i_c)\Delta(i_{c'})}$ is at most $V$ times the mean weight. By Lemma~\ref{lem:k7insert:num}(c) the total loss is at most $0.039\,V$.

\emph{Blue products with $k\ge3$.} Put $r=1-p$, $Z_c=\alpha(i_c)/r$ and $Y_c=\beta(i_c)/r$. Then $Z_c\in[0,1]$, $Y_c\ge0$ and $Y_cZ_c=0$, and the product is $r^k\prod_c(1-Z_c+Y_c)$. We expand it in the factors $Y_c$. The term without a factor $Y$ is at least $1-e_1(Z)+e_2(Z)-e_3(Z)$ by Bonferroni's inequality, where $e_m$ is the elementary symmetric polynomial. In the terms with one or two factors $Y$ we use $\prod(1-Z_c)\ge1-\sum Z_c$ over the remaining positions. The terms with three or more factors $Y$ are nonnegative and are dropped. The sum of these lower bounds is
\[
 1+\sum_c(Y_c-Z_c)+\sum_{c<c'}(Y_c-Z_c)(Y_{c'}-Z_{c'})-e_3(Z)-\sum_{\{c,c'\}}Y_cY_{c'}\sum_{c''\ne c,c'}Z_{c''} .
\]
After multiplication by $r^k$ the first three terms are the constant, linear and quadratic parts of the product. Since $r^{k-3}\le1$, the loss is at most the sum over the triples $\{a,c,g\}\subseteq K$ of
\begin{equation}\label{eq:k7insert:triple}
 \alpha_a\alpha_c\alpha_g+\beta_a\beta_c\alpha_g+\beta_a\beta_g\alpha_c+\beta_c\beta_g\alpha_a ,
\end{equation}
where $\alpha_a=\alpha(i_a)$ and so on. At most one of the last three products is nonzero for given values. Since $\beta\le p$,
\[
 \beta_a\beta_c\alpha_g\le p\,\beta_c\alpha_g\le\tfrac p2\bigl(\Delta(i_a)^2+\Delta(i_c)^2+\Delta(i_g)^2\bigr),
\]
and the same bound holds for the other two. The weighted mean of the right-hand side is $\frac{3p}2V$ times the mean weight. By Lemma~\ref{lem:k7insert:num}(d) the last three products in \eqref{eq:k7insert:triple} cost at most $0.023\,V$ in total.

It remains to bound the products $\alpha_a\alpha_c\alpha_g$. Since the tuple is blue, $(i_a,i_c,i_g)$ is a blue triple when it is read in any order. By the remark after \eqref{eq:k7insert:n} a selected triple of class $l$ is uniform on the $256n_l$ blue triples of that class. If $w,w',w''$ are independent and uniform in $\mathcal J$, the total contribution is therefore
\[
 \begin{aligned}
 &\sum_{l=1}^3\frac{256^2\,T_l}{n_l}\,\E\bigl[\ind{(w,w',w'')\text{ is a blue triple of class }l}\,\alpha(w)\alpha(w')\alpha(w'')\bigr]\\
 &\qquad\le6\,\rho\,\E\bigl[\mathcal A(w,w')\alpha(w)\alpha(w')\bigr].
 \end{aligned}
\]
Here we used Lemma~\ref{lem:k7insert:num}(e), and we kept only one of the three conditions that the pairs are blue. By Lemma~\ref{lem:k7insert:A} and $\E_w\alpha^2\le V$,
\[
 \E\bigl[\mathcal A(w,w')\alpha(w)\alpha(w')\bigr]\le\frac{136\rho^2+8(\E_w\alpha^2-\rho^2)}{256}\le\frac{\rho^2}2+\frac V{32}.
\]
So this part of the loss is at most $3\rho^3+\frac3{16}\rho V$.

\emph{Conclusion.} Since $0.135-0.039-0.023=0.073$, we have proved
\begin{equation}\label{eq:k7insert:rho}
 P(x)-F\ \ge\ \Bigl(0.073-\frac{3\rho}{16}\Bigr)V+2.10\,\nu^2-3\rho^3 .
\end{equation}
Since $\E_w\abs\Delta=2\rho-\nu$ and $\E_w\beta\le p$, we also have
\begin{equation}\label{eq:k7insert:nu}
 V\ge(2\rho-\nu)^2,\qquad \nu=\rho-\E_w\beta\ge\rho-p .
\end{equation}
We distinguish four ranges of $\rho$.

Let $\rho\le\frac1{20}$ and put $s=0.073-\frac3{320}-\frac1{64}=0.048$. By \eqref{eq:k7insert:rho} and \eqref{eq:k7insert:nu},
\[
 P(x)-F-\frac V{64}\ge s(2\rho-\nu)^2+2.10\,\nu^2-3\rho^3\ge\frac{4s\cdot2.10}{s+2.10}\rho^2-3\rho^3\ge0.187\rho^2-0.15\rho^2\ge0,
\]
where the second step is the minimum over $\nu$.

Let $\frac1{20}\le\rho\le\frac14$. The coefficient of $V$ in \eqref{eq:k7insert:rho} is at least $0.026125>\frac1{64}$. Moreover $\nu\ge\rho-p>0$, and
\[
 2.10(\rho-p)^2-3\rho^3=\rho^2\Bigl(2.10\bigl(1-\tfrac p\rho\bigr)^2-3\rho\Bigr)\ge\rho^2\bigl(2.10(1-20p)^2-0.75\bigr)>0.11\rho^2 .
\]

Let $\frac14\le\rho\le\frac3{10}$. The coefficient of $V$ is at least $0.01675>\frac1{64}$, and as before $2.10(\rho-p)^2-3\rho^3\ge\rho^2(2.10(1-4p)^2-0.9)>0.9\rho^2$.

Let $\rho\ge\frac3{10}$. The mean $m=\E_wx_w$ equals $p+\nu\ge\rho\ge\frac3{10}$. In \eqref{eq:k7insert:expand} we keep only the red products with $k\le2$, written in terms of $x$ itself. Their sum is
\[
 A_{0,0}+A_{0,1}m+\sum_\chi\widehat{\kappa}_0(\chi)\abs{\E_wx_w\chi(w)}^2\ \ge\ A_{0,0}+A_{0,1}m+A_{0,2}m^2\ >\ 0.69 .
\]
Here we used that $\widehat\kappa_0$ is positive, that $\widehat\kappa_0(1)=A_{0,2}$, and Lemma~\ref{lem:k7insert:num}(f). Therefore $P(x)-F>0.69-0.662=0.028>\frac1{64}\ge\frac V{64}$.

This proves $P(x)-F\ge V/64$ when $E_0(x)=0$.

\subsection{Hard coordinates}
We now prove the first statement of Theorem~\ref{thm:coercive}. Again let the anchor be $0$ and write $E=E_0(x)$, $V=V_0(x)$, $x^\ast=x^{(0)}$. Let $x\in[0,1]^{1024}$ with $E\le2^{-24}$, and let $y$ be the row that agrees with $x$ on $\mathcal J_0$ and with $x^\ast$ on $\mathcal H_0$. The previous subsection gives $P(y)-F\ge V/64$. For $i\in\mathcal H_0$ put $\delta_i=x_i-x_i^\ast$. For $c=0,\dots,6$ let $E_c$ be $\frac1{1024}$ times the sum of $\abs{\delta_i}$ over class $c$, so that $E=\sum_cE_c$. Let $q_c\in\{0,1\}$ be the value of $x^\ast$ on class $c$, so $(q_0,\dots,q_6)=(1,1,1,0,1,0,1)$. Finally let $E_+$ and $E_-$ be the sums of the $E_c$ with $q_c=0$ and with $q_c=1$.

\emph{Second-order terms.} At every point of the cube $[0,1]^{1024}$ and for all $i,j$, including $i=j$, the second partial derivative $\partial_{ij}P$ is nonnegative. Indeed the red part of \eqref{eq:k7insert:P} is a polynomial with nonnegative coefficients in the $x_i$, and the blue part is one in the $1-x_i$. If $x^\ast_i=x^\ast_j$, then $\delta_i\delta_j\ge0$. If $x_i^\ast\ne x_j^\ast$, then $i\ne j$ and $\delta_i\delta_j\le0$, and we need an upper bound for $\partial_{ij}P$. There are $30$ ordered choices of the two positions with the labels $i$ and $j$, and each has probability $1024^{-2}$. The pair of these two positions contributes $W_\ast(i,j)$ in red and $1-W_\ast(i,j)$ in blue. From the other pairs we keep only the four between $i$ and the other four positions, and we bound all other factors by one. The four labels are independent, and the mean over one of them is the red or blue degree of a vertex, that is,
\[
 \frac{496+256p}{1024}<\frac{13}{25}\qquad\text{or}\qquad\frac{272+256(1-p)}{1024}<\frac{13}{25}.
\]
Since $W_\ast(i,j)+(1-W_\ast(i,j))=1$, it follows that
\[
 0\le\partial_{ij}P\le\frac{M}{1024^2},\qquad M=30\cdot2^{20}\Bigl(\frac{13}{25}\Bigr)^4 .
\]
Taylor's formula with integral remainder along the segment from $y$ to $x$, with weight $\int_0^1(1-\theta)\,d\theta=\frac12$ and with two orders of each mixed pair, gives
\begin{equation}\label{eq:k7insert:taylor}
 P(x)\ \ge\ P(y)+\sum_{i\in\mathcal H_0}\delta_i\,\partial_iP(y)-M\,E_+E_- .
\end{equation}

\emph{First-order terms.} For $i\in\mathcal H_0$ let $R_i(y)$ and $B_i(y)$ be $1024$ times the red and blue part of $\partial_iP(y)$ without its sign, so that $1024\,\partial_iP(y)=R_i(y)-B_i(y)$. Explicitly, $R_i(y)$ is $6\cdot2^{20}$ times the mean, over five independent labels, of the product of all red densities between these labels and $i$ and of the entries of $y$ at the five labels, and $B_i(y)$ is defined in the same way with $1-W_\ast$ and $1-y$. The derivative in the direction into the cube is
\[
 G_i(y)=\begin{cases}B_i(y)-R_i(y)&\text{if }x_i^\ast=1,\\R_i(y)-B_i(y)&\text{if }x_i^\ast=0,\end{cases}
\qquad\text{and}\qquad \delta_i\,\partial_iP(y)=\frac{\abs{\delta_i}}{1024}G_i(y).
\]
Split the five-tuples according to the number $k$ of their labels in $\mathcal J_0$. Let $c_{b,c,k}$ be the contribution of colour $b$ with $k$ such labels when the factors of $y$ on $\mathcal J_0$ are omitted. Since the symmetries that fix $0$ are transitive on each class, this number depends only on the class $c$ of $i$. By symmetry the value of $G_i$ at $y=x^\ast$ is the number
\[
 \lambda_c=(-1)^{q_c}\sum_{k=0}^5\bigl(c_{0,c,k}\,p^k-c_{1,c,k}\,(1-p)^k\bigr).
\]
We claim that for $i$ in class $c$
\begin{equation}\label{eq:k7insert:slope}
 G_i(y)\ge\lambda_c-\zeta_c\sqrt V .
\end{equation}
Here, with $g_k(s)=1+s+\dots+s^{k-1}$,
\begin{equation}\label{eq:k7insert:kc}
 \zeta_c=\sqrt{D_c}\sum_{k=1}^5\begin{cases}c_{0,c,k}\,g_k(p)+c_{1,c,k}\,k(1-p)^{k-1}&\text{if }q_c=1,\\c_{0,c,k}\,k\,p^{k-1}+c_{1,c,k}\,g_k(1-p)&\text{if }q_c=0,\end{cases}
\end{equation}
and $(D_0,\dots,D_6)=(1,1,2,2,2,2,256)$.

To prove \eqref{eq:k7insert:slope}, note that $R_i$ is nondecreasing and $B_i$ is nonincreasing in every entry of $y$. If $q_c=1$, then $G_i(y)$ does not increase when $y$ is replaced by $\max(y,p)$ on $\mathcal J_0$. If $q_c=0$, the same holds for $\min(y,p)$. These replacements do not increase $\sum_{j\in\mathcal J_0}(y_j-p)^2$, and we need the bound only in terms of this sum. So we may assume that all changes $y_j-p$ on $\mathcal J_0$ have the sign that lowers $G_i$. We need two estimates for a product of $k$ factors. Let $0\le s<1$, let $\eta_1,\dots,\eta_k\ge0$ and let $\bar\eta$ be their mean. If $s+\eta_a\le1$ for all $a$, then
\[
 \prod_a(s+\eta_a)\le(s+\bar\eta)^k\le s^k+g_k(s)\,\bar\eta .
\]
The first step is the inequality between the geometric and the arithmetic mean. The second is the chord of the convex function $\xi\mapsto\xi^k$ between $s$ and $1$, whose slope is $(1-s^k)/(1-s)=g_k(s)$. If $\eta_a\le s$ for all $a$, then telescoping gives
\[
 \prod_a(s-\eta_a)\ge s^k-k\,s^{k-1}\,\bar\eta .
\]
For $q_c=1$ the red factors increase from $p$ and the blue factors decrease from $1-p$. For $q_c=0$ it is the reverse. This explains the two lines of \eqref{eq:k7insert:kc}, once we know that the weighted mean of $\abs{y_j-p}$ over a random position in $\mathcal J_0$ is at most $\sqrt{D_cV}$.

Fix $i$ in class $c$, a colour and $k$, and let $\mu$ be the distribution on $\mathcal J_0$ of the label at a uniformly chosen one of the $k$ positions in $\mathcal J_0$, under the normalized weight. It is invariant under every symmetry that fixes $0$ and $i$, since such a symmetry preserves all densities, the row $x^\ast$ and the set $\mathcal J_0$. If $c\le5$, then $i=(w,h,0)$, and $\tau_a$ fixes $i$ exactly if $B(a,w)=0$. This holds for all $256$ shifts if $w=0$, that is, for $c\in\{0,1\}$, and for $128$ shifts if $w\ne0$. The shifts act on $\mathcal J_0=\F^8$ by translation, so every point has mass at most $\frac{D_c}{256}$ under $\mu$ with $D_c=1$ or $D_c=2$. For $c=6$ the trivial bound $1=\frac{256}{256}$ suffices. Hence
\[
 \E_\mu\abs{y_j-p}\le\bigl(\E_\mu(y_j-p)^2\bigr)^{1/2}\le\Bigl(\frac{D_c}{256}\sum_{j\in\mathcal J_0}(y_j-p)^2\Bigr)^{1/2}=\sqrt{D_cV}.
\]
This proves \eqref{eq:k7insert:slope}.

\emph{Conclusion.} From \eqref{eq:k7insert:taylor}, \eqref{eq:k7insert:slope} and $P(y)-F\ge V/64$ we get
\[
 P(x)-F\ \ge\ \frac V{64}+\sum_{c=0}^6(\lambda_c-\zeta_c\sqrt V)E_c-M\,E_+E_- .
\]
By the inequality $\xi\eta\le\frac{\xi^2}{128}+32\eta^2$ and the Cauchy--Schwarz inequality,
\[
 \sqrt V\sum_c\zeta_cE_c\le\frac V{128}+32\Bigl(\sum_c\zeta_cE_c\Bigr)^2\le\frac V{128}+32E\sum_c\zeta_c^2E_c .
\]
Moreover $E_+\le E\le2^{-24}$ and $E_-=\sum_cq_cE_c$. Therefore
\begin{equation}\label{eq:k7insert:final}
 P(x)-F\ \ge\ \frac V{128}+\sum_{c=0}^6\Lambda_cE_c,\qquad \Lambda_c=\lambda_c-2^{-24}\bigl(32\zeta_c^2+q_cM\bigr).
\end{equation}
The numbers $c_{b,c,k}$ follow from the counts in \eqref{eq:k7insert:hist}. One fixed label of class $c$, which has $m_c$ elements, occupies one of the six positions with the weight $1024\,d_c/m_c$. A computation in rational arithmetic gives the following lower bounds, rounded down.
\begin{center}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
class $c$ & 0 & 1 & 2 & 3 & 4 & 5 & 6\\
\midrule
$\lambda_c\ge$ & $46.148809$ & $1.497116$ & $0.658822$ & $0.206260$ & $0.861408$ & $0.003677$ & $0.814285$\\
$\Lambda_c\ge$ & $45.718600$ & $1.333739$ & $0.516696$ & $0.205195$ & $0.719168$ & $0.002509$ & $0.061155$\\
\bottomrule
\end{tabular}
\end{center}
All $\Lambda_c$ exceed $\frac1{500}$. With \eqref{eq:k7insert:final} this proves Theorem~\ref{thm:coercive}.\qed

\subsection{Two new vertices}
For the insertion theorem we need a lower bound for the cliques that contain two new vertices. Let $g,g'$ be two measurable functions on $W_\ast$ with values in $[0,1]$ and let $x,x'$ be their vectors of block means. For $\theta\in[0,1]$ let $P_2(g,g',\theta)$ be $2^{20}$ times the probability of a monochromatic $K_7$ on two new vertices, with incidence functions $g$ and $g'$ and with red probability $\theta$ on the pair between them, and five independent points of $W_\ast$.

We call a row $x$ \emph{near} the anchor $a\in\{0,e\}$ if the following three conditions hold. For every $i\in\mathcal H_a$ we have $\abs{x_i-x_i^{(a)}}\le2^{-10}$. For every cut $i\in\mathcal H_a$ we have $\abs{x_i-x_i^{(a)}}\le2^{-14}$. For every $i\in\mathcal J_a$ we have $x_i\ge p-2^{-14}$.

\begin{lemma}\label{lem:k7insert:pair}
If $x$ is near $a\in\{0,e\}$ and $x'$ is near $a'\in\{0,e\}$, then $P_2(g,g',\theta)>\frac23$ for every $\theta\in[0,1]$.
\end{lemma}
\begin{proof}
Let $R$ and $R'$ be the red and blue values of $P_2$ when the factor of the pair of new vertices is omitted. Then $P_2=\theta R+(1-\theta)R'\ge\min(R,R')$, so it suffices to bound $R$ and $R'$. By translation and symmetry we may assume that $a=0$ and $a'\in\{0,e\}$.

Condition on the labels of the five old points. The old densities are then fixed, and the positions inside the blocks are independent. So $R$ is an average of products over the five points in which a point with label $i$ contributes the mean of $gg'$ over block $i$. From $(1-g)(1-g')\ge0$ we get
\[
 \text{mean of }gg'\text{ over block }i\ \ge\ x_i+x'_i-1 .
\]
For blue the same holds with $1-g$, $1-g'$, $1-x_i$ and $1-x_i'$. No assumption on the variation inside the block is needed.

All terms are nonnegative, and we keep only some labels. For red and $a'=0$ we keep the classes $0,1,2,4,6$, on which both rows $x^{(0)}$ and $x^{(a')}$ equal one. For red and $a'=e$ we keep the classes $0,1,2,4,6,7$. By Lemma~\ref{lem:k7insert:sym}(d) the row $x^{(e)}$ is obtained from $x^{(0)}$ by interchanging the classes $6$ and $7$ and the classes $0$ and $1$. So on the uncut classes both rows equal one, and on a cut class one row equals one and the other equals $p$. For blue we keep the classes $3$ and $5$, on which both rows equal zero.

If both rows have colour density one at $i$, the mean is at least $1-2\cdot2^{-10}>0.99$. If one row equals one and the other equals $p$, then $i$ is cut and the mean is at least $(1-2^{-14})+(p-2^{-14})-1=p-2^{-13}>0.99\,p$. Thus $R$ and $R'$ are at least $0.99^5$ times the corresponding sums for the exact rows, restricted to the kept labels. These \emph{reference sums} are obtained from the counts $N_{b,j,d}$ by placing the label $a'$ at one of the six positions. They are
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
colour & anchors & reference sum\\
\midrule
red & $a'=0$ & $>18.97$\\
red & $a'=e$ & $>0.7310$\\
blue & $a'=0$ or $a'=e$ & $=16065/16384$\\
\bottomrule
\end{tabular}
\end{center}
The blue sum is the same for both values of $a'$, because the classes $3$ and $5$ are blue to $0$ and to $e$, so the same five-tuples are counted. Since $0.99^5>0.95$ and $0.95\cdot0.7310>\frac23$, the lemma follows.
\end{proof}

\begin{lemma}\label{lem:k7insert:gain}
Let $U$, $A$, $B$ and $\varepsilon<1$ be as in Theorem~\ref{thm:insert}, without the condition on the rows. Suppose that $B=B_{\mathrm n}\cup B_{\mathrm f}$ is a measurable partition with the following properties. For $y\in B_{\mathrm n}$ the row $x(y)$ is near $0$ or $e$ and $P(x(y))\ge F$. For $y\in B_{\mathrm f}$ we have $P(x(y))\ge F+\gamma$, where $\gamma>0$. If
\begin{equation}\label{eq:k7insert:cond}
 (1-\varepsilon)\gamma>4\varepsilon\qquad\text{and}\qquad21(1-\varepsilon)^5\bigl(\tfrac23-0.662\bigr)>35\cdot0.662\,\varepsilon ,
\end{equation}
then $F_7(U)>F$.
\end{lemma}
\begin{proof}
Put $s=1-\varepsilon$, and let $S_k$ be the mean of $2^{20}$ times the monochromatic probability given that exactly $k$ of the seven points lie in $B$. Then $S_0=F$, $S_k\ge0$ and $\sum_k\binom7k\varepsilon^ks^{7-k}=1$, so
\[
 F_7(U)-F=\sum_{k=1}^7\binom7k\varepsilon^ks^{7-k}(S_k-F).
\]
The terms with $k\ge3$ add up to at least $-F$ times the probability that at least three points lie in $B$, which is at most $\binom73\varepsilon^3=35\varepsilon^3$. Let $\alpha$ be the proportion of $B_{\mathrm f}$ in $B$. Since $S_1$ is the mean of $P(x(y))$ over $y\in B$, we have $S_1-F\ge\alpha\gamma$. Two points of $B$ are independent, so both lie in $B_{\mathrm n}$ with probability $(1-\alpha)^2$, and Lemma~\ref{lem:k7insert:pair} gives $S_2\ge\frac23(1-\alpha)^2\ge\frac23(1-2\alpha)$. Therefore
\begin{align*}
 F_7(U)-F&\ge7\varepsilon s^6\alpha\gamma+21\varepsilon^2s^5\bigl(\tfrac23(1-2\alpha)-F\bigr)-35\varepsilon^3F\\
 &=7\varepsilon s^5\alpha\,(s\gamma-4\varepsilon)+\varepsilon^2\bigl(21s^5(\tfrac23-F)-35\varepsilon F\bigr).
\end{align*}
Since $F<0.662$, the first term is nonnegative and the second is positive by \eqref{eq:k7insert:cond}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:insert}]
Let $B_{\mathrm f}$ be the set of $y\in B$ for which $E_a(x(y))\le2^{-24}$ holds for some $a\in\{0,e\}$ and $V_a(x(y))>2^{-36}$ for each such $a$. Theorem~\ref{thm:coercive} gives $P(x(y))-F>2^{-36}/128=2^{-43}$ on $B_{\mathrm f}$, so we take $\gamma=2^{-43}$. For almost every other $y$ there is $a\in\{0,e\}$ with $E_a(x(y))\le2^{-24}$ and $V_a(x(y))\le2^{-36}$. Then $P(x(y))\ge F$ by the same theorem. Moreover $\abs{x_i(y)-x_i^{(a)}}\le1024E_a\le2^{-14}$ for $i\in\mathcal H_a$, and $\abs{x_i(y)-p}\le(256V_a)^{1/2}\le2^{-14}$ for $i\in\mathcal J_a$. So $x(y)$ is near $a$, and these $y$ form $B_{\mathrm n}$ up to a null set.

The conditions \eqref{eq:k7insert:cond} become weaker when $\varepsilon$ decreases. At $\varepsilon=2^{-46}$ the first one reads $(1-2^{-46})2^{-43}>2^{-44}$, and the second one holds because its left-hand side is larger than $0.09$ and its right-hand side is smaller than $2^{-41}$. Lemma~\ref{lem:k7insert:gain} proves the theorem.
\end{proof}

\subsection{Rows that are constant on the eight classes}
Theorem~\ref{thm:coercive} is local in the hard coordinates. For rows that are constant on the eight classes there is a global result. We write such a row as $x=(x_0,\dots,x_7)\in[0,1]^8$, so that $P(x)$ is given by \eqref{eq:k7insert:hist}.

\begin{proposition}\label{prop:k7insert:eight}
\begin{enumerate}[label=(\alph*)]
\item For $x\in[0,1]^8$ we have $P(x)\ge F$, with equality only at the two rows
\[
 (1,1,1,0,1,0,1,p)\qquad\text{and}\qquad(1,1,1,0,1,0,p,1)
\]
of the anchors $0$ and $e$.
\item Let $U$, $A$ and $B$ be as in Theorem~\ref{thm:insert}, with $0<\varepsilon\le2^{-34}$ and with the following condition in place of the condition on $E_{a(y)}$. For almost every $y\in B$ the vector $x(y)$ is constant on each of the eight classes. Then $F_7(U)>F$.
\end{enumerate}
\end{proposition}

The classes are taken relative to one anchor, the label $0$, for all $y$. The proposition says nothing about rows that are not constant on these classes.

\begin{proof}
\emph{A lower bound that is affine in $(x_0,x_1)$.} For red terms the inequality $x_0^{d_0}x_1^{d_1}\ge1-d_0(1-x_0)-d_1(1-x_1)$ holds on the unit square. In a blue term $d_0+d_1\le1$, because two labels in $\{0,e\}$ form a red pair, and so $(1-x_0)^{d_0}(1-x_1)^{d_1}=1-d_0x_0-d_1x_1$. We insert this in \eqref{eq:k7insert:hist} and get a lower bound for $P(x)$ that is affine in $(x_0,x_1)$. An affine function is the bilinear interpolation of its values at the four corners. Let $G_{st}(x')$ be the value at the corner $(x_0,x_1)=(s,t)$, where $x'=(x_2,\dots,x_7)$. Then
\begin{equation}\label{eq:k7insert:interp}
 P(x)\ \ge\sum_{s,t\in\{0,1\}}\pi_s(x_0)\pi_t(x_1)\,G_{st}(x'),\qquad \pi_1(\xi)=\xi,\quad\pi_0(\xi)=1-\xi ,
\end{equation}
and $G_{11}(x')=P(1,1,x')$, since the lower bound is exact there.

\emph{Subdivision.} Let $\mathcal B_1$ be the box of all $x'$ with
\begin{equation}\label{eq:k7insert:box}
 x_2,x_4,x_6\in[1-2^{-14},1],\qquad x_3,x_5\in[0,2^{-14}],\qquad x_7\in\Bigl[\frac{293}{2^{14}},\frac{294}{2^{14}}\Bigr],
\end{equation}
and let $\mathcal B_2$ be the box obtained from it by interchanging $x_6$ and $x_7$. We have $293/2^{14}<p<294/2^{14}$. An exact computation shows that
\begin{equation}\label{eq:k7insert:thr}
\begin{gathered}
 G_{00},\,G_{01},\,G_{10}>0.6614\quad\text{on }[0,1]^6,\\
 G_{11}>0.661372439\quad\text{on }[0,1]^6\setminus(\mathcal B_1\cup\mathcal B_2).
\end{gathered}
\end{equation}
For this each $G_{st}$ is written in the tensor product Bernstein basis of degree six in each of the six variables. The basis polynomials are nonnegative and add up to one, so the smallest coefficient is a lower bound on the cube. If it is too small, the cube is halved in one coordinate, in cyclic order, and the coefficients for the two halves are obtained by taking averages (de Casteljau's algorithm). All coefficients are integers in units of $2^{-42}$ and all roundings are downwards. Terms with a negative factor $1-d_0(1-x_0)-d_1(1-x_1)$ are multiplied by an upper bound for their power of $p$ or $1-p$ and the others by a lower bound, so the result holds for every value in $[p_-,p_+]$. The numbers of halvings for the corners $(0,0)$, $(0,1)$, $(1,0)$, $(1,1)$ are $112$, $121$, $118$ and $305$. For the corner $(1,1)$ the procedure stops with the two closed boxes $\mathcal B_1$ and $\mathcal B_2$, and in the other cases no box is left.

\emph{The exceptional boxes.} First let $x_0=x_1=1$ and $x'\in\mathcal B_1$. Every second partial derivative of $P$ in the variables $x_0,\dots,x_7$ is nonnegative, so every first partial derivative is nondecreasing in every variable and is bounded on the box by its values at the lowest and the highest corner. The same computation shows that on the face $x_0=x_1=1$ the partial derivatives in $x_2,x_4,x_6$ are negative and those in $x_3,x_5$ are positive on $\mathcal B_1$. So $P(1,1,x')$ is at least its value at $x_2=x_4=x_6=1$, $x_3=x_5=0$ and the same $x_7$, with equality only there. The function $x_7\mapsto P(1,1,1,0,1,0,1,x_7)$ is a sum of nonnegative multiples of powers of $x_7$ and of $1-x_7$, some of degree at least two, and is strictly convex. Its derivative at $p$ is $\frac6{21}$ times the derivative of $F_7$ with respect to the common rate, by the argument for the linear term after \eqref{eq:k7insert:expand}, so it vanishes. Hence $P(1,1,x')\ge F$ on $\mathcal B_1$, with equality only at the first row in (a). By Lemma~\ref{lem:k7insert:sym}(d), $P$ is invariant under the simultaneous interchange of $x_0$ with $x_1$ and of $x_6$ with $x_7$. This gives the corresponding statement on $\mathcal B_2$ and the second row.

Now let $x'\in\mathcal B_1\cup\mathcal B_2$ and let $(x_0,x_1)$ be arbitrary. By \eqref{eq:k7insert:interp} and \eqref{eq:k7insert:thr},
\begin{equation}\label{eq:k7insert:x0x1}
 P(x)\ \ge\ x_0x_1F+0.6614\,(1-x_0x_1).
\end{equation}
Since $F<0.66137243872<0.6614$, this is larger than $F$ unless $x_0=x_1=1$, the case already treated. If $x'\notin\mathcal B_1\cup\mathcal B_2$, all four corner values exceed $0.661372439>F$, and so does $P(x)$. This proves (a).

(b) Let $B_{\mathrm n}$ be the set of $y$ for which $x(y)$ has $x_0x_1>1-2^{-10}$ and $x'\in\mathcal B_1\cup\mathcal B_2$. Then $x_0,x_1>1-2^{-10}$. If $x'\in\mathcal B_1$, the entries of $x(y)$ in the hard classes $2$ to $6$ differ from $x^{(0)}$ by at most $2^{-14}$, and $x_7\ge293\cdot2^{-14}>p-2^{-14}$. So $x(y)$ is near $0$. If $x'\in\mathcal B_2$, it is near $e$. By (a), $P(x(y))\ge F$. For the other $y$ there are two cases. If $x'\notin\mathcal B_1\cup\mathcal B_2$, then $P(x(y))-F>0.661372439-0.66137243872=2.8\cdot10^{-10}$. Otherwise $x_0x_1\le1-2^{-10}$, and \eqref{eq:k7insert:x0x1} gives $P(x(y))-F\ge2^{-10}(0.6614-F)>2.6\cdot10^{-8}$. So Lemma~\ref{lem:k7insert:gain} applies with $\gamma=2.5\cdot10^{-10}$. The conditions \eqref{eq:k7insert:cond} become weaker when $\varepsilon$ decreases, and at $\varepsilon=2^{-34}$ they hold, since $4\varepsilon<2.33\cdot10^{-10}$.
\end{proof}

\subsection{Block masses}
\begin{proof}[Proof of Theorem~\ref{thm:mass}]
For seven labels let $\tau(i_1,\dots,i_7)$ be the sum of the products of the red and of the blue densities over the $21$ pairs. It is nonnegative. The masses $\frac1{1024}+v_i$ are positive, and
\[
 F_7(W_v)=2^{20}\sum_{i_1,\dots,i_7}\tau(i_1,\dots,i_7)\prod_{a=1}^7\Bigl(\frac1{1024}+v_{i_a}\Bigr)=\sum_{k=0}^7\binom7kT_k,
\]
where $T_k$ is the sum in which $k$ positions carry the factor $v$ and the other $7-k$ carry $\frac1{1024}$. We have $T_0=F$. By translation invariance $T_1=\sum_iv_iP(x^{(i)})=F\sum_iv_i=0$.

Let $D_{ij}$ be $2^{20}$ times the mean of $\tau(i,j,i_3,\dots,i_7)$ over independent uniform $i_3,\dots,i_7$. Then $T_2=v^TDv$. By translation and Lemma~\ref{lem:k7insert:sym}(c) the entry $D_{ij}$ depends only on the class of $i+j$, so the eigenvalues of $D$ are the numbers $\sum_dD_{0d}\chi(d)$ for the characters $\chi$ of $\F^{10}$. The eight values of $D_{0d}$ follow from the counts $N_{b,j,d}$. A computation in rational arithmetic shows that
\begin{equation}\label{eq:k7insert:D}
 \text{all eigenvalues of $D$ lie strictly between }\tfrac{33}2\text{ and }678 .
\end{equation}
The largest one belongs to the constant functions and equals $1024F$. It follows that
\[
 \binom72T_2>21\cdot\frac{33}2\sum_iv_i^2=346.5\sum_iv_i^2 .
\]

Let $k\ge3$. We bound all but two of the factors $\abs{v_i}$ in $T_k$ by $\frac1{80}\cdot\frac1{1024}$. Since $\tau\ge0$, this gives
\[
 \abs{T_k}\le80^{-(k-2)}\sum_{i,j}\abs{v_i}D_{ij}\abs{v_j}\le678\cdot80^{-(k-2)}\sum_iv_i^2 .
\]
The vector $(\abs{v_i})$ does not have sum zero, so here we need the upper bound in \eqref{eq:k7insert:D} for the whole spectrum, including the constant functions. Finally
\[
 678\sum_{k=3}^7\binom7k80^{-(k-2)}=678\Bigl(\frac{35}{80}+\frac{35}{80^2}+\frac{21}{80^3}+\frac7{80^4}+\frac1{80^5}\Bigr)<300.4 ,
\]
and $346.5-300.4>46$. Since $v\ne0$, the theorem follows.
\end{proof}

\section{Large cliques}\label{sec:asym}

From here to the end of Section~\ref{sec:quartic} the clique size is called $t$, as in the introduction. In Section~\ref{sec:model} it was called $k$, and $t$ was a label. Throughout this section $n=t-1$ and $M=\binom t2$. For $m\ge1$ let $Q_m$ be the quadratic form \eqref{eq:Qb} on $\F^{2m}$, the orthogonal sum of one elliptic plane and $m-1$ hyperbolic planes. The colouring with labels $v\in\F^{2m}$ in which a pair is blue if $Q_m(dv)=1$ and red otherwise is the \emph{core of parameter $m$}. The \emph{score} of a construction is the value $F_t$ of its graphon, as in Section~\ref{sec:model}.

For $0\le\lambda\le M/2$ let $U_t(\lambda)$ be the score of the core of parameter $m=n$ after each blue pair is recoloured red with probability $\lambda/M$. Let $P_t(\lambda)$ be the score when instead only blue pairs that differ in a fixed coordinate of a hyperbolic plane are recoloured, with probability $2\lambda/M$. One may also give each vertex an additional independent fair bit and recolour the blue pairs that differ in this bit. The two versions of $P_t$ need not be equal, but every statement below holds for both.

\begin{definition}\label{def:product}
Fix $c_{\max}\in\mathbb Z$ and $K\ge0$, and let $\varepsilon_t\to0$. A \emph{product construction} for $t$ consists of the core of some parameter $m\ge n-c_{\max}$ and independent, identically distributed extra labels $\omega_i$ from any probability space, independent of the core labels, with
\begin{enumerate}[label=(\alph*)]
\item a symmetric function $T_{ij}=T(\omega_i,\omega_j)\in\F$, the \emph{template}; a pair is first coloured blue if $Q_m(dv)+T_{ij}=1$ and red otherwise;
\item symmetric rates $p_{ij},q_{ij}\in[0,1]$ determined by the extra labels; a pair that is blue after step (a) becomes red with probability $p_{ij}$ and a pair that is red after step (a) becomes blue with probability $q_{ij}$, independently for different pairs given all labels.
\end{enumerate}
Template and rates may also depend on a global random choice, where the extra labels and the global choice are jointly independent of the core labels. The score is then the average over the global choice. We require for almost all values of the extra labels and of the global choice that
\begin{equation}\label{eq:H}
 \sum_{i<j}(p_{ij}+q_{ij})\le K,\qquad \max_i\sum_{j\ne i}(p_{ij}+q_{ij})\le\varepsilon_t .
\end{equation}
\end{definition}

For example, if $p_{ij},q_{ij}\le K'/M$ then \eqref{eq:H} holds with $K=2K'$ and $\varepsilon_t=4K'/t$. A bounded number of hyperbolic planes of the core may be regarded as extra labels, since their contribution to $Q_m(dv)$ is a template. This increases $c_{\max}$ by the number of planes. So the rates and an additional phase may depend on the coordinates in boundedly many hyperbolic planes of the core. The definition does not cover rates or phases that depend on a growing number of coordinates of a core with $m$ close to $n$.

For $r\ge0$ and $h\in\mathbb Z$ put
\begin{equation}\label{eq:ArSh}
 A_r=\frac{2^{-\binom r2}}{\prod_{i=1}^{\lfloor r/2\rfloor}(1-4^{-i})},\qquad
 S_h(x)=\sum_{r\ge0}(-1)^rA_r2^{hr}\exp(2^{-r}x),\qquad
 F(x)=\tfrac12\bigl(S_0(x)+e^{-x}\bigr).
\end{equation}
All series converge absolutely because $A_r$ is at most a constant times $2^{-\binom r2}$.

\begin{theorem}\label{thm:asymfull}
The function $F$ has a unique minimizer $\lambda_\ast$ on $[0,\infty)$, and
\[
 0.19706258424561662532<\lambda_\ast<0.19706258424561662533 .
\]
Put $\Cstar=F(\lambda_\ast)$. Then
\begin{enumerate}[label=(\alph*)]
\item $0.74303202202999694325<\Cstar<0.74303202202999694327$.
\item There is a constant $a$ with $-0.006291<a<-0.006290$ such that for all $t\ge256$
\[ \bigl|P_t(\lambda_\ast)-\Cstar-a/t\bigr|\le15/t^2 \quad\text{and}\quad \bigl|U_t(\lambda_\ast)-\Cstar-a/t\bigr|\le15/t^2. \]
Consequently $C_t<\Cstar-0.005/t$ for all $t\ge12500$.
\item There is a constant $\beta$ with $-0.002248<\beta<-0.002247$ such that for all $t\ge256$
\[ \bigl|P_t(\lambda_\ast)-U_t(\lambda_\ast)-\beta/t^3\bigr|\le1510/t^4. \]
Consequently $P_t(\lambda_\ast)<U_t(\lambda_\ast)-0.001/t^3$ for all $t\ge1500000$.
\item For fixed $c_{\max}$, $K$ and $(\varepsilon_t)$, the lower limit of the scores of any sequence of product constructions with $t\to\infty$ is at least $\Cstar$. If $c_{\max}\ge0$, $K\ge\lambda_\ast$ and $\varepsilon_t\ge2\lambda_\ast/t$, then the constructions with scores $U_t(\lambda_\ast)$ belong to the class and their scores tend to $\Cstar$.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:D} follows from (a), (b) and (d). The constant $\Cstar$ and the bound $\limsup C_t\le\Cstar$ are due to Mitchell \cite[Theorem 1]{Mit2026}. Our derivation uses binary Laplacians, and the expansion in (b), the comparison in (c) and the lower bound in (d) are added here. The conditions on $K$ and $c_{\max}$ in the second sentence of (d) cannot be dropped: if $K<\lambda_\ast$ or $c_{\max}<0$, the proof shows that the lower limit is strictly larger than $\Cstar$. Part (d) says nothing about graphons outside the class of Definition~\ref{def:product}, and it is not a lower bound for $C_t$.

\subsection{Rank expansion}
Fix the extra labels and the global choice. Then $T$ is a graph on $\{1,\dots,t\}$, whose edges are the pairs with $T_{ij}=1$, and the rates are numbers. Let $\overline T$ be the complement of $T$. For vectors $x_1,\dots,x_t\in\F^r$ and a symmetric $r\times r$ matrix $B$ write $\sigma_{ij}=(-1)^{x_i^TBx_j}$ and $\chi_T=\prod_{ij\in T}\sigma_{ij}$. Let $N_r$ be the number of nonsingular symmetric $r\times r$ matrices over $\F$, with $N_0=1$.

\begin{lemma}\label{lem:Ar}
$N_r=A_r\abs{\GL_r}$, where $\GL_r=\GL(r,2)$. For even $r$ the proportion of alternating matrices among the nonsingular symmetric ones is $2^{-r}$, and for odd $r$ it is zero.
\end{lemma}
\begin{proof}
Let $r\ge2$ and border a symmetric matrix $S$ of order $r-1$ by a vector $w$ and a corner entry. If $S$ is nonsingular, each of the $2^{r-1}$ choices of $w$ has exactly one corner entry that makes the result nonsingular. If $S$ has corank one, the result is nonsingular exactly when $w$ is not orthogonal to the kernel of $S$, with either corner entry. This is $2^{r-2}\cdot2=2^{r-1}$ choices again. If the corank is larger there are none. There are $(2^{r-1}-1)N_{r-2}$ symmetric matrices of order $r-1$ and corank one, by the choice of the kernel. So $N_r=2^{r-1}(N_{r-1}+(2^{r-1}-1)N_{r-2})$ for $r\ge2$, with $N_0=N_1=1$. Since $\abs{\GL_r}=2^{r-1}(2^r-1)\abs{\GL_{r-1}}$, the numbers $A'_r=N_r/\abs{\GL_r}$ satisfy $A'_0=A'_1=1$ and
\begin{equation}\label{eq:Arrec}
 (2^r-1)A'_r=A'_{r-1}+2^{2-r}A'_{r-2}\qquad(r\ge2).
\end{equation}
We check that the numbers $A_r$ in \eqref{eq:ArSh} satisfy the same recursion. They have $A_0=A_1=1$ and
\begin{equation}\label{eq:Arsteps}
 A_{2i+1}=4^{-i}A_{2i}\quad(i\ge0),\qquad (1-4^{-i})A_{2i}=2^{3-4i}A_{2i-2}\quad(i\ge1).
\end{equation}
For $r=2i$ the two terms on the right of \eqref{eq:Arrec} are both $2^{2-2i}A_{2i-2}$, and their sum is $2^{3-2i}A_{2i-2}=(4^i-1)A_{2i}$. For $r=2i+1$ the second term is $2^{1-2i}\cdot4^{1-i}A_{2i-2}=(1-4^{-i})A_{2i}$, and the sum is $(2-4^{-i})A_{2i}=(2^{2i+1}-1)A_{2i+1}$. Hence $A'_r=A_r$.

For even $r\ge2$ the equality of the two terms gives $N_{r-1}=(2^{r-1}-1)N_{r-2}$, so $N_r=2^r(2^{r-1}-1)N_{r-2}$. Let $N_r^{\mathrm{alt}}$ count the nonsingular alternating matrices. They exist only for even $r$. Border an alternating $S$ of odd order $r-1$ with corner entry zero. Then $S$ is singular, so it must have corank one, and $2^{r-2}$ vectors $w$ are allowed. Hence $N_r^{\mathrm{alt}}=2^{r-2}(2^{r-1}-1)N^{\mathrm{alt}}_{r-2}$. The ratio $N_r^{\mathrm{alt}}/N_r$ is one for $r=0$ and drops by a factor four when $r$ increases by two.
\end{proof}

\begin{lemma}\label{lem:rank}
The score of a product construction with given extra labels and global choice is $\frac12(\mathcal R+\mathcal B)$ with
\begin{equation}\label{eq:rank}
 \mathcal R=\sum_{r=0}^n(-1)^r2^{(n-m)r}A_r\;\E\Bigl[\mathbf 1_{\mathrm{span}}\;\chi_T\prod_{i<j}(1-q_{ij}+p_{ij}\sigma_{ij})\Bigr],
\end{equation}
where $B$ is a uniform nonsingular symmetric $r\times r$ matrix, $(x_1,\dots,x_t)$ is uniform among the $t$-tuples in $\F^r$ with sum zero, independent of $B$, and $\mathbf 1_{\mathrm{span}}$ indicates that the $x_i$ span $\F^r$. The number $\mathcal B$ is obtained from $\mathcal R$ by exchanging $p$ and $q$ and replacing $T$ by $\overline T$.
\end{lemma}
\begin{proof}
Let $\mathcal R$ and $\mathcal B$ be $2^M$ times the probabilities of a red and of a blue clique. Their mean is the score. Let $s_{ij}=(-1)^{Q_m(dv_{ij})+T_{ij}}$. Given the labels, twice the probability that $ij$ is red is
\[
 (1-q_{ij})(1+s_{ij})+p_{ij}(1-s_{ij})=(1-q_{ij}+p_{ij})+s_{ij}(1-q_{ij}-p_{ij}).
\]
Expand the product over all pairs, taking the second term for the pairs in a graph $G$. By Lemma~\ref{lem:signs}(b) the average of $\prod_{ij\in G}(-1)^{Q_m(dv_{ij})}$ is $(-2^{-m})^{\rk L_G}$. So $\mathcal R$ is the sum over $G$ of
\[
 (-2^{-m})^{\rk L_G}\prod_{ij\in G}(-1)^{T_{ij}}(1-q_{ij}-p_{ij})\prod_{ij\notin G}(1-q_{ij}+p_{ij}).
\]
Put $\sigma_{ij}=-1$ for $ij\in G$ and $\sigma_{ij}=1$ otherwise. The factor of $ij$ is then $\sigma_{ij}^{T_{ij}}(1-q_{ij}+p_{ij}\sigma_{ij})$.

The map $G\mapsto L_G$ is a bijection from the graphs on $\{1,\dots,t\}$ to the symmetric $t\times t$ matrices with zero row sums, and $\sigma_{ij}$ is $-1$ to the power of the entry $ij$ of $L_G$. Such a matrix has rank $r\le n$. Write it as $X^TBX$, where $X$ is an $r\times t$ matrix of rank $r$ with columns $x_1,\dots,x_t$ and $B$ is symmetric and nonsingular. The group $\GL_r$ acts freely and transitively on the pairs $(X,B)$ that represent a given matrix, by $(X,B)\mapsto(gX,g^{-T}Bg^{-1})$. Since $X^T$ is injective, the row sums vanish if and only if $\sum x_i=0$. There are $2^{nr}$ tuples with sum zero. So the sum of any function $f$ over the matrices $L$ of rank $r$ is
\[
 \sum_{\rk L=r}f(L)=2^{nr}\,\frac{N_r}{\abs{\GL_r}}\;\E\bigl[\mathbf 1_{\mathrm{span}}\,f(X^TBX)\bigr],
\]
and $N_r/\abs{\GL_r}=A_r$ by Lemma~\ref{lem:Ar}. This proves \eqref{eq:rank}. Twice the probability that $ij$ is blue is $(1-p_{ij}+q_{ij})-s_{ij}(1-p_{ij}-q_{ij})$, which is the expression for red with $p,q$ exchanged and $T_{ij}$ replaced by $T_{ij}+1$.
\end{proof}

\subsection{Templates}
Let $V=\{v\in\F^t:\sum v_i=0\}$ and let $H_T(v)=\sum_{ij\in T}v_iv_j$ on $V$. Its polar form $b_T(v,w)=H_T(v+w)+H_T(v)+H_T(w)$ is alternating and has even rank, say $2s_T$.

\begin{lemma}\label{lem:gauss}
Let $r\ge1$, let $(x_1,\dots,x_t)$ be uniform among the $t$-tuples in $\F^r$ with sum zero, and let $B$ be a fixed nonsingular symmetric matrix of order $r$. If $B$ is alternating then $\E\chi_T=2^{-s_Tr}$. Otherwise $\E\chi_T=\gamma_T^{\,r}$ with $\gamma_T=\E_{v\in V}(-1)^{H_T(v)}\in\{0,\pm2^{-s_T}\}$. Moreover $2s_T+2s_{\overline T}\ge n-1$.
\end{lemma}
\begin{proof}
Let $\rho_1,\dots,\rho_r\in V$ be the rows of $X=(x_1,\dots,x_t)$. They are independent and uniform. The exponent of $\chi_T$ is
\begin{equation}\label{eq:chiT}
 \sum_aB_{aa}H_T(\rho_a)+\sum_{a<b}B_{ab}\,b_T(\rho_a,\rho_b).
\end{equation}
Replacing $B$ by $g^TBg$ with $g\in\GL_r$ amounts to replacing $X$ by $gX$, which has the same distribution. An alternating $B$ is congruent to a sum of $r/2$ hyperbolic planes, and each contributes $\E(-1)^{b_T(\rho,\rho')}=2^{-2s_T}$. A nonalternating nonsingular $B$ is congruent to the identity, so the rows contribute independently. The sum $\gamma_T$ vanishes if $H_T$ is not zero on the radical of $b_T$. Otherwise $H_T$ is a nonsingular quadratic form on a quotient of dimension $2s_T$, and $\gamma_T=\pm2^{-s_T}$. Finally $H_T+H_{\overline T}$ has polar form $\sum_{i\ne j}v_iw_j=v\cdot w$ on $V$. Its radical is $V\cap\{0,\mathbf 1\}$, where $\mathbf 1$ is the all-ones vector, so its rank is $n$ or $n-1$.
\end{proof}

\begin{proposition}\label{prop:limits}
Consider a sequence of product constructions with $t\to\infty$ and with deterministic $T,p,q$. Pass to a subsequence along which $n-m$ is constant or tends to $-\infty$, $\sum p_{ij}\to\lambda$, $\sum q_{ij}\to\mu$, each of $s_T,s_{\overline T}$ is constant or tends to infinity, and each of $\gamma_T,\gamma_{\overline T}$ is always positive, always negative or always zero. Then the scores converge. The limit is at least one, or it is equal to $\Phi_h(\lambda,\mu)$ or $\Phi_h(\mu,\lambda)$ for some integer $h\le c_{\max}$, where
\begin{equation}\label{eq:Phi}
 \Phi_h(\lambda,\mu)=\tfrac12\bigl(e^{-\mu}S_h(\lambda)+e^{\mu-\lambda}\bigr).
\end{equation}
\end{proposition}
\begin{proof}
We study $\mathcal R$ in \eqref{eq:rank}. The argument for $\mathcal B$ is the same.

\emph{Domination.} Since $\abs{1-q_{ij}+p_{ij}\sigma_{ij}}\le1+p_{ij}$, the expectation in \eqref{eq:rank} is at most $\prod(1+p_{ij})\le e^K$ in absolute value, and $2^{(n-m)r}\le2^{c_{\max}r}$. As $\sum A_r2^{c_{\max}r}$ converges, we may take limits rank by rank. For fixed $r$ the $x_i$ fail to span with probability at most $2^{r-n}$, because each nonzero combination of the rows of $X$ vanishes with probability $2^{-n}$. So the indicator may be dropped.

\emph{Expansion in the rates.} By \eqref{eq:H} we have $\max q_{ij}\to0$, and therefore $\prod(1-q_{ij})\to e^{-\mu}$. With $p'_{ij}=p_{ij}/(1-q_{ij})$ the remaining factor is $\sum_J\prod_{ij\in J}p'_{ij}\sigma_{ij}$ over sets $J$ of pairs. For large $t$ the terms with $\abs J=j$ add up to at most $(2K)^j/j!$ in absolute value, so we may also fix $j$. By the second part of \eqref{eq:H} the sets $J$ in which two pairs share a vertex have total weight at most a constant depending on $j$ and $K$ times $\varepsilon_t$. So only matchings count, and their total weight tends to $\lambda^j/j!$.

\emph{Unbounded rank.} Suppose $r\ge1$ and $s_T\to\infty$. Then $\chi_T\prod_J\sigma_{ij}=\chi_{T\triangle J}$. Adding one pair to a graph, or removing one, changes the polar form by a form of rank at most two, so $s_{T\triangle J}\ge s_T-j$. By Lemma~\ref{lem:gauss} the averages are at most $2^{-(s_T-j)r}$ in absolute value and vanish in the limit.

\emph{Bounded rank.} Suppose $r\ge1$ and $s_T=s$ is constant. Fix $B$. Identify $V$ with $\F^n$ by the first $n$ coordinates. The matrix of $b_T$ factors as $C^TDC$ with $C$ of size $2s\times n$ and $D$ nonsingular alternating. Choose a quadratic form $\varphi$ on $\F^{2s}$ with polar form $D$. Then $H_T(v)+\varphi(Cv)$ is a quadratic form with zero polar form, hence a linear functional $l(v)$. By \eqref{eq:chiT}, $\chi_T$ depends on $X$ only through the values of the $2s+1$ functionals $(C,l)$ on the rows $\rho_a$. Choose a set $I$ of at most $2s+1$ of the first $n$ coordinates such that the columns of the matrix $(C,l)$ indexed by $I$ form a basis of its column space. For any fixed vectors $x_i$ with $i\le n$, $i\notin I$, the vectors $x_i$ with $i\in I$ correspond bijectively to the possible values of the functionals. So the $x_i$ with $i\le n$ and $i\notin I$ are independent and uniform given these values. Let $J$ be a matching of $j$ pairs that avoids $I$ and the vertex $t$. Since $B$ is nonsingular, each factor $\sigma_{ij}$ has conditional mean $2^{-r}$, and $\E\chi_T\prod_J\sigma_{ij}=2^{-rj}\E\chi_T$. The matchings that meet $I\cup\{t\}$ have total weight tending to zero, again by \eqref{eq:H}.

\emph{The limits.} The terms with $r=0$ in $\frac12(\mathcal R+\mathcal B)$ tend to $\frac12(e^{\lambda-\mu}+e^{\mu-\lambda})\ge1$. By Lemma~\ref{lem:gauss} at most one of $s_T,s_{\overline T}$ stays bounded. If neither does, or if $n-m\to-\infty$, the limit is given by these terms alone. Suppose $s_T=s$ is bounded and $n-m$ is constant. Then $\mathcal B$ contributes only its term with $r=0$. In $\mathcal R$ the sum over $j$ gives a factor $e^{-\mu}\exp(2^{-r}\lambda)$ at rank $r$, which multiplies $(-1)^r2^{(n-m)r}A_r$ and the average of $\E\chi_T$ over $B$. If $\gamma_T=0$, only alternating $B$ contribute; then $r$ is even and the terms are nonnegative. If $\gamma_T=-2^{-s}$, then $(-1)^r\gamma_T^r>0$, alternating $B$ exist only for even $r$, and again all terms are nonnegative. In both cases the limit is at least one. If $\gamma_T=2^{-s}$, the averages for alternating and for other $B$ are both $2^{-sr}$, and the limit is $\Phi_h(\lambda,\mu)$ with $h=n-m-s$. If $s_{\overline T}$ is bounded, exchange the colours.
\end{proof}

\subsection{Optimization}
Let $u_h=S_h(0)$. Expanding the exponential in \eqref{eq:ArSh} gives
\begin{equation}\label{eq:Poisson}
 S_h(x)=\sum_{j\ge0}u_{h-j}\frac{x^j}{j!}.
\end{equation}

\begin{lemma}\label{lem:uh}
$u_0>0.5208$ and $u_h>0.6471$ for every $h\ne0$.
\end{lemma}
\begin{proof}
The numbers $u_0=0.520876\ldots$ and $u_{-1}=0.647179\ldots$ are enclosed by exact partial sums and a geometric bound for the tail. By \eqref{eq:Arsteps} the numbers $A_r$ do not increase, and $A_0=A_1=1$. So for $h\le-2$ the terms $A_r2^{hr}$ of the alternating series $u_h$ decrease in $r$, and $u_h>1-2^h\ge\frac34$.

For $h\in\mathbb Z$ let $T_h=\sum_{i\ge0}A_{2i}2^{2ih}$. The first part of \eqref{eq:Arsteps} gives $u_h=T_h-2^hT_{h-1}$, and the second gives $T_h-T_{h-1}=2^{2h-1}T_{h-2}$. Hence $u_1=T_1-2T_0=2T_{-1}-T_0$ and $u_{-1}=T_{-1}-\frac12T_{-2}=2T_{-1}-T_0$. So $u_1=u_{-1}$.

Let $h\ge2$. Consider the core with $m=n-h$, without template and rates. By Lemma~\ref{lem:rank},
\[
 \mathcal R=\sum_{r=0}^n(-1)^rA_r2^{hr}\Pr(x_1,\dots,x_t\text{ span }\F^r),
\]
and this tends to $u_h$ by dominated convergence. On the other hand $\mathcal R$ is $2^M$ times the probability of a red $K_t$. Translate the last label to zero. The clique is red if the other $n$ labels lie in a common totally singular subspace. We count such subspaces of dimension $m-1$, which is the largest possible dimension. Let $g_m$ be their number. The form $Q_m$ has $(2^m+1)(2^{m-1}-1)$ nonzero singular vectors. The totally singular subspaces of dimension $m-1$ through a given one correspond to those of dimension $m-2$ of a form equivalent to $Q_{m-1}$. Counting incidences, $g_m(2^{m-1}-1)=(2^m+1)(2^{m-1}-1)g_{m-1}$ for $m\ge2$, and $g_1=1$. So $g_m=\prod_{i=2}^m(2^i+1)$. Count only the $n$-tuples that span one of these subspaces. Each of them belongs to one subspace, so
\[
 \mathcal R\ge2^{M-2mn}\prod_{i=2}^m(2^i+1)\prod_{j=0}^{m-2}(2^n-2^j).
\]
The total power of two taken out of the products is $2^{\binom h2-1}$, and in the limit
\[
 u_h\ge2^{\binom h2-1}\prod_{i\ge2}(1+2^{-i})\prod_{i\ge h+2}(1-2^{-i}) .
\]
The first factor and the last product do not decrease when $h$ increases. So the right side is smallest for $h=2$, where it is at least $\frac54\cdot\frac98\cdot\bigl(1-\sum_{i\ge4}2^{-i}\bigr)=\frac{315}{256}>1$.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:asymfull}(a)}]
By \eqref{eq:Poisson} and Lemma~\ref{lem:uh}, $S_0''(x)=\sum_ju_{-2-j}x^j/j!>0$ for $x\ge0$. So $F''(x)=\frac12(S_0''(x)+e^{-x})>0$ and $F$ is strictly convex on $[0,\infty)$. An exact rational enclosure shows that $F'$ is negative at the left end and positive at the right end of the interval stated for $\lambda_\ast$. So $F$ has a unique minimizer and it lies in this interval. Enclosures of $F$ on the interval give the bounds for $\Cstar$. The programs are described in Section~\ref{sec:repro}.
\end{proof}

\begin{proposition}\label{prop:opt}
For all $h\in\mathbb Z$ and $\lambda,\mu\ge0$ we have $\Phi_h(\lambda,\mu)\ge\Cstar$, with equality only for $h=0$, $\mu=0$ and $\lambda=\lambda_\ast$.
\end{proposition}
\begin{proof}
By \eqref{eq:Poisson} and Lemma~\ref{lem:uh}, $S_h(\lambda)>0$. The inequality of arithmetic and geometric means gives
\begin{equation}\label{eq:amgm}
 \Phi_h(\lambda,\mu)^2\ge e^{-\lambda}S_h(\lambda)=\E\,u_{h-J},
\end{equation}
where $J$ is a Poisson variable of mean $\lambda$. The value $u_0$ has weight $\Pr(J=h)$ in this average. By part (a), $\Cstar^2<0.5521$.

Let $h\neq0$. Then $\Pr(J=h)\le e^{-h}h^h/h!\le e^{-1}<\frac12$ for $h\ge1$, and it is zero for $h<0$. So $\Phi_h^2>\frac12(0.5208+0.6471)>0.58>\Cstar^2$.

Let $h=0$ and $\lambda\ge0.29$. Then $\Pr(J=0)=e^{-\lambda}<0.749$ and $\Phi_0^2>0.749\cdot0.5208+0.251\cdot0.6471>0.5525>\Cstar^2$.

Let $h=0$ and $\lambda<0.29$. If $S_0(\lambda)\ge e^{-\lambda}$, then $\Phi_0\ge e^{-\lambda}>e^{-0.29}>0.748>\Cstar$ by \eqref{eq:amgm}. Otherwise $\partial\Phi_0/\partial\mu=\frac12(e^{\mu-\lambda}-e^{-\mu}S_0(\lambda))>0$ for all $\mu\ge0$, so the minimum over $\mu\ge0$ is attained only at $\mu=0$. There $\Phi_0(\lambda,0)=F(\lambda)\ge\Cstar$, with equality only for $\lambda=\lambda_\ast$.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:asymfull}(d)}]
The extra labels and the global choice are independent of the core labels, and given all of these the pairs are recoloured independently. So the score of a product construction is an average of scores with deterministic $T,p,q$ that satisfy \eqref{eq:H}, with the same $m$. For each construction in the sequence choose deterministic $T,p,q$ whose score is at most this average. By Propositions~\ref{prop:limits} and~\ref{prop:opt}, every subsequence of the chosen scores has a further subsequence with a limit of at least $\min(1,\Cstar)=\Cstar$. This proves the lower bound.

The rates of $U_t(\lambda_\ast)$ have sum $\lambda_\ast$ and incident sums $n\lambda_\ast/M=2\lambda_\ast/t$, and $m=n$. This gives the second statement, with the limit from (b) or from Proposition~\ref{prop:limits}. If $K<\lambda_\ast$, then $\lambda,\mu\le K$ in Proposition~\ref{prop:limits}, and if $c_{\max}<0$, then $h<0$. In both cases Proposition~\ref{prop:opt} excludes the limit $\Cstar$. So the lower limit is then strictly larger than $\Cstar$.
\end{proof}

\subsection{Finite error}
Let $m=n$ and $0\le\lambda\le\frac15$. Put $w_{ij}=1$ for $U_t$. For $P_t$ put $w_{ij}=1-b_ib_j$ with independent fair signs $b_i$, so that $w_{ij}\in\{0,2\}$. Let now \emph{all} $x_1,\dots,x_t$ be independent and uniform in $\F^r$, independent of the $b_i$ and of $B$. The \emph{surrogate} is
\begin{equation}\label{eq:surrogate}
 \frac12\Bigl(\sum_{r\ge0}(-1)^rA_r\,\E\prod_{i<j}\bigl(1+\tfrac\lambda Mw_{ij}\sigma_{ij}\bigr)+\E\prod_{i<j}\bigl(1-\tfrac\lambda Mw_{ij}\bigr)\Bigr).
\end{equation}

\begin{lemma}\label{lem:surrogate}
For $t\ge256$ and $0\le\lambda\le\frac15$ the surrogate differs from $U_t(\lambda)$, respectively $P_t(\lambda)$, by at most $200\cdot2^{-t/2}\le t^{-5}$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:rank} the score is
\[
 \frac12\sum_{r=0}^n(-1)^rA_r\,\E\Bigl[\mathbf 1_{\mathrm{span}}\Bigl(\prod_{i<j}\bigl(1+\tfrac\lambda Mw_{ij}\sigma_{ij}\bigr)+\chi_{K_t}\prod_{i<j}\bigl(1-\tfrac\lambda Mw_{ij}\bigr)\Bigr)\Bigr]
\]
with $\sum x_i=0$. Here the signs $b_i$ are independent of $X$ if the cut uses an additional bit. If the cut coordinate belongs to the core, their distribution is described in step (1). We estimate the changes at each rank $r$, before the factor $A_r$. The terms of order $j$ in $\lambda$ are the sums over sets of $j$ pairs, and the coefficients $(\lambda/M)^j$ add up to at most $\lambda^j/j!$.

(1) Suppose that the cut coordinate belongs to the core. Let $x,y\in\F^t$ list the two coordinates of the labels in its hyperbolic plane, with $x$ the cut coordinate. In the expansion over $G$ the average over $y$ of $(-1)^{x^TL_Gy}$ is one if $L_Gx=0$ and zero otherwise. So this plane gives the usual factor $2^{-r}$, and in the rest of the term $x$ is uniform on $\ker L_G$, which is $\ker X$ on the spanning event. In a term of order $j$ at most $2j$ of the cut bits occur. They are independent and uniform unless a nonzero combination of the rows of $X$ is supported on their vertices. Each such combination is uniform on the $2^n$ vectors of $V$, so this has probability at most $2^{r+2j-n}$. The products of the weights are at most $2^j$. So replacing the bits by independent ones costs at most $2\cdot2^{r-n}\sum_j(2\lambda)^j4^j/j!=2\cdot2^{r-n}e^{8\lambda}$ in each colour.

(2) Dropping the spanning condition costs at most $2^{r-n}e^{2\lambda}$ in each colour. This also bounds the terms with $r>n$ that are added in red. In red the sum-zero condition matters only for terms that involve all $t$ vertices, so for $j\ge t/2$, because any $t-1$ of the $x_i$ are independent and uniform. Making the $x_i$ independent costs at most $2\sum_{j\ge t/2}(2\lambda)^j/j!\le2e^{8\lambda}2^{-t}$.

(3) In blue keep the condition $\sum x_i=0$. After steps (1) and (2) the product of the factors $1-\frac\lambda Mw_{ij}$ is independent of $X$, and it lies in $[0,1]$. By Lemma~\ref{lem:gauss} for the empty template we have $2s_{K_t}\ge n-1$. So for $r\ge1$ the mean of $\chi_{K_t}$ is at most $2^{-(n-1)/2}$ in absolute value. Only the term $r=0$ is kept.

By exact evaluation $\sum A_r<3$, $\sum2^rA_r<8$, $e^{8\lambda}<5$ and $e^{2\lambda}<2$. With the factor $\frac12$, red costs at most $\frac12\bigl(8\cdot2^{-n}\cdot12+3\cdot10\cdot2^{-t}\bigr)=111\cdot2^{-t}$, and blue costs at most $\frac12\bigl(8\cdot2^{-n}\cdot12+3\cdot2^{-(n-1)/2}\bigr)=96\cdot2^{-t}+3\cdot2^{-t/2}$. The total is less than $200\cdot2^{-t/2}$. Finally $200\,t^5\,2^{-t/2}$ is less than one at $t=256$, since $200\cdot2^{40}<2^{128}$, and it decreases in $t\ge256$, since $(257/256)^{10}<2$.
\end{proof}

We expand the surrogate in $\lambda$. The term of order $j$ in \eqref{eq:surrogate} is $\frac{\lambda^j}{j!}$ in red and $\frac{(-\lambda)^j}{j!}$ in blue times an expectation over $j$ independent uniform edges of $K_t$, where a sequence with a repeated edge contributes zero. The summand is the product of the $w_{ij}\sigma_{ij}$ in red and of the $w_{ij}$ in blue over the chosen edges. Orient the edges at random. This gives $2j$ endpoint slots. Put $z=2^{-r}$ in red and $z=1$ in blue.

\begin{lemma}\label{lem:oneovert}
For $t\ge256$ and $0\le\lambda\le\frac15$ both scores equal $F(\lambda)+a(\lambda)/t+\epsilon$ with $a(\lambda)=\lambda^2(S_0'(\lambda)-S_0''(\lambda))$ and $\abs\epsilon\le15/t^2$. The error $\epsilon$ may be different for the two scores.
\end{lemma}
\begin{proof}
Let $\ell$ be the number of coincidences between slots of different edges, among the $H=4\binom j2$ possible ones. Each has probability $1/t$. Two different coincidences hold together with probability at most $(t-1)^{-2}$. Indeed, if both are between the same two edges, then either they match both ends, with probability $1/(t(t-1))$, or one slot would equal both ends of an edge, which is impossible. If at least three edges are involved, the probability is $1/t^2$, as one sees by choosing the edges one after the other.

Fix $B$ and the edges, and average the summand over the $x_i$ and $b_i$. We compare the result with
\[
 z^j+\ell(z^{j-1}-z^j),
\]
where the second term is omitted for $j=0$. First, $\E\prod w=1$ over the edges of any forest, by removing leaves. If $\ell=0$ the edges form a matching, and the mean is $z^j$. If $\ell=1$, exactly two edges meet, and they share exactly one vertex. Averaging the product of their two signs over the two leaves forces the vector at the common vertex to be zero, so its mean is $z$, and the mean of the summand is $z^{j-1}$. In both cases the comparison is exact. If $\ell\ge2$ then $j\geq2$, the mean is at most $2^j$ in absolute value, and the approximation lies between $0$ and $1+\ell/4$ because $0\le z^{j-1}-z^j\le\frac14$. The error is then at most $2^j+1+\ell/4\le4\cdot2^j\binom\ell2$.

The mean of $\ell$ is $H/t=2j(j-1)/t$. Summing the main terms gives $F(\lambda)$, and the coefficient of $1/t$ is
\[
 \frac12\sum_r(-1)^rA_r\sum_{j\ge2}\frac{\lambda^j}{j!}\,2j(j-1)(z^{j-1}-z^j)=\lambda^2\sum_r(-1)^rA_r(z-z^2)e^{\lambda z}=a(\lambda).
\]
Blue contributes nothing because $z=1$. The mean of $\binom\ell2$ is at most $\binom H2(t-1)^{-2}$. An exact computation with a geometric tail bound gives $\sum_j\frac{(2/5)^j}{j!}4\binom H2<7$, and the total mass $\frac12(1+\sum A_r)$ of the two colours is below $2$. With Lemma~\ref{lem:surrogate}, $\abs\epsilon\le14/(t-1)^2+t^{-5}\le15/t^2$.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:asymfull}(b)}]
Since $\lambda_\ast<\frac15$, Lemma~\ref{lem:oneovert} applies with $\lambda=\lambda_\ast$. Put $a=a(\lambda_\ast)$. Exact enclosures give $-0.006291<a<-0.006290$. This proves the first claim. By Lemma~\ref{lem:upper}, $C_t\le P_t(\lambda_\ast)\le\Cstar+a/t+15/t^2$. For $t\ge12500$ we have $a+15/t<-0.006290+0.0012=-0.00509$, which proves the second claim.
\end{proof}

\subsection{The first effect of the cut}
\begin{proof}[Proof of Theorem~\textup{\ref{thm:asymfull}(c)}]
Let $0\le\lambda\le\frac15$ and $t\ge256$. We expand the difference of the two surrogates, the one for $P_t$ minus the one for $U_t$, as in the last lemma. Every sequence of distinct edges that forms a forest cancels, because $\E\prod w=1$ there. Sequences with a repeated edge contribute zero to both.

Expose the $2j$ slots in order, and let $s$ be the number of slots whose vertex has been seen before. For distinct edges, a component with $e$ edges and $v$ vertices contributes $2e-v$ to $s$. This is $e-1$ for a tree. A component that contains a cycle has $v\le e$ and contributes at least $e\ge3$, with equality to three only for a triangle. Hence, if the edges are distinct and $s\le3$, they form a forest or a triangle together with isolated edges. If an edge is repeated and the sequence also contains a triangle, then $s\ge4$.

On a triangle $\prod w=0$, because a cut contains at most two edges of a triangle. For red consider the mean $\tau_B$ of $\sigma_{12}\sigma_{23}\sigma_{13}$ for fixed $B$. Averaging over $x_2$ forces $x_1=x_3$, which has probability $z$, and leaves $(-1)^{x_1^TBx_1}$. The exponent is the linear functional of $x_1$ given by the diagonal of $B$. So $\tau_B=z$ if $B$ is alternating and $\tau_B=0$ otherwise. By Lemma~\ref{lem:Ar}, $\E_B\tau_B=4^{-r}$ for even $r$ and $0$ for odd $r$. In blue put $\tau_B=1$.

Fix $B$ and the edges, and approximate the mean difference by $-\tau_Bz^{j-3}$ times the number of triples of chosen edges that form a triangle, which is taken as zero for $j<3$. By the previous two paragraphs this is exact if $s\le3$. It is also exact for $j\le3$, since three edges that form a triangle have $s=3$ and all other sequences of at most three edges contribute zero to both sides. In general the two means are at most $2^j$ and $1$ in absolute value, so the error is at most $1+2^j+\binom j3$. A slot repeats an earlier vertex with conditional probability at most $2j/(t-1)$ given the earlier slots, so $s\ge4$ has probability at most $\binom{2j}4(2j)^4/(t-1)^4$. Three independent uniform edges form a triangle with probability
\[
 \frac{6\binom t3}{M^3}=\frac{8(t-2)}{t^2(t-1)^2}=\frac8{t^3}\Bigl(1-\frac1{(t-1)^2}\Bigr).
\]
We have $\sum_j\frac{\lambda^j}{j!}\binom j3z^{j-3}=\frac{\lambda^3}6e^{\lambda z}$ in red, and the same with $-\lambda$ for $\lambda$ and $z=1$ in blue. Put
\[
 \beta(\lambda)=\frac23\lambda^3\Bigl(e^{-\lambda}-\sum_{r\text{ even}}A_r4^{-r}e^{2^{-r}\lambda}\Bigr).
\]
Then
\[
 P_t(\lambda)-U_t(\lambda)=\frac{\beta(\lambda)}{t^3}\Bigl(1-\frac1{(t-1)^2}\Bigr)+\epsilon'.
\]
An exact computation with a geometric tail bound gives
\[
 \sum_{j\ge4}\frac{5^{-j}}{j!}\Bigl(1+2^j+\binom j3\Bigr)\binom{2j}4(2j)^4<740 .
\]
The total mass of the two colours is below $2$, and Lemma~\ref{lem:surrogate} is used twice. So $\abs{\epsilon'}\le1480/(t-1)^4+2t^{-5}$.

Now let $\lambda=\lambda_\ast$ and $\beta=\beta(\lambda_\ast)$. Exact enclosures give $-0.002248<\beta<-0.002247$. For $t\ge256$,
\[
 t^4\Bigl(\frac{1480}{(t-1)^4}+\frac2{t^5}+\frac{\abs\beta}{t^3(t-1)^2}\Bigr)<1504<1510,
\]
since each term on the left decreases in $t$ and the bound holds at $t=256$. This proves the first claim. For $t\ge1500000$ we have $\beta+1510/t<-0.002247+0.001007<-0.001$, which proves the second.
\end{proof}

\begin{remark}
Let $w\ge0$ be a bounded symmetric weight on independent extra labels with $\int w(x,\cdot)=1$ for almost every $x$, and recolour blue pairs red with probability $\lambda w/M$, where $0\le\lambda\le\frac15$ is fixed and $t$ is large. On a forest the mean of the product of the weights is again one, and on a triangle it is the triangle density $t(K_3,w)$ of $w$. The same argument shows that the score differs from $U_t(\lambda)$ by $\beta(\lambda)(1-t(K_3,w))/t^3+O(t^{-4})$, where the implied constant depends on $\sup w$. Since $\beta(\lambda_\ast)<0$, weights with triangle density zero, such as the balanced cut, are best at this order among these weights for the rate $\lambda_\ast$.
\end{remark}

\section{Placing the recoloured edges}\label{sec:cycle}

We keep the notation of Section~\ref{sec:asym}. In particular $n=t-1$, $M=\binom t2$, the numbers $A_r$ and the functions $S_0$ and $F$ are those of \eqref{eq:ArSh}, and $\lambda_\ast$ is the minimizer of $F$. All scores in this section are taken at the rate $\lambda_\ast$. We write $U_t=U_t(\lambda_\ast)$ and $P_t=P_t(\lambda_\ast)$.

The scores $U_t$ and $P_t$ differ only in the choice of the blue pairs that are recoloured. In $U_t$ all blue pairs are treated alike. In $P_t$ only the pairs across a balanced cut are recoloured, at twice the rate. We now allow a general rule that has the same mean rate at every vertex.

\begin{definition}\label{def:cycle:weight}
A \emph{weight} is a bounded symmetric measurable function $w\colon\Omega^2\to[0,\infty)$ on the square of a probability space $\Omega$ with $\int w(x,y)\,dy=1$ for almost every $x$. We write $\norm w_\infty$ for its essential supremum and
\[
 t(K_3,w)=\int w(x,y)w(y,z)w(z,x),\qquad t(C_4,w)=\int w(x,y)w(y,z)w(z,u)w(u,x)
\]
for its triangle and four-cycle densities.
\end{definition}

Let $w$ be a weight with $\lambda_\ast\norm w_\infty\le M$. After a change on a null set, which affects none of the quantities below, we may assume that $\lambda_\ast w\le M$ everywhere. Take the core of parameter $m=n$ and give the vertices independent labels $\omega_i\in\Omega$ which are independent of the core. Given all labels, recolour each blue pair $ij$ red with probability $\lambda_\ast w(\omega_i,\omega_j)/M$, independently for different pairs. Let $R_t(w)$ be the score $F_t$ of the resulting graphon. For $w=1$ this is $U_t$. For the weight $2\cdot\ind{b\ne b'}$ on a fair bit $b$ it is the version of $P_t$ with an independent bit.

\begin{theorem}\label{thm:cycle}
Put $D_4=2\lambda_\ast^4e^{-\lambda_\ast}$. Then
\begin{equation}\label{eq:cycle:D4}
 0.002476643506364046131<D_4<0.002476643506364046133 .
\end{equation}
\begin{enumerate}[label=(\alph*)]
\item Let $w_t$ be weights, on probability spaces that may depend on $t$, with $\norm{w_t}_\infty=o(\log t)$. Then
\begin{equation}\label{eq:cycle:exp}
 R_t(w_t)-P_t=t(K_3,w_t)\,(U_t-P_t)+\frac{D_4}{t^4}\bigl(t(C_4,w_t)-2+t(K_3,w_t)\bigr)+o(t^{-4}),
\end{equation}
and consequently
\begin{equation}\label{eq:cycle:liminf}
 \liminf_{t\to\infty}t^4\bigl(R_t(w_t)-P_t\bigr)\ge-D_4 .
\end{equation}
\item The constant in \eqref{eq:cycle:liminf} is sharp. There are triangle-free Cayley weights $w_t$ on groups $\mathbb F_q^3$, where $q=q(t)$ is a power of two that tends to infinity, with $\norm{w_t}_\infty=o(\log t)$ and $t^4(R_t(w_t)-P_t)\to-D_4$.
\item If $\norm{w_t}_\infty\le B$ for all $t$ with a constant $B\ge2$, then
\[
 \liminf_{t\to\infty}t^4\bigl(R_t(w_t)-P_t\bigr)\ge-\frac{B-2}{B-1}\,D_4>-D_4 .
\]
So no uniformly bounded sequence of weights attains $-D_4$.
\item If $w$ is a fixed weight with $t(K_3,w)=0$, then $t^4(R_t(w)-P_t)\to D_4\,(t(C_4,w)-2)$.
\end{enumerate}
\end{theorem}

The theorem compares scores at the common rate $\lambda_\ast$ and with row integral one, and $-D_4$ is the sharp constant for that comparison only. We do not claim that $\lambda_\ast$ is the best rate for a given $t$. The limiting value $\Cstar$ of the scores is the same for all these weights. We give no explicit $t$ from which on a particular weight does better than the cut.

\begin{remark}\label{rem:cycle:C5}
Let $w$ be the weight on five equal parts that equals $5/2$ on pairs of parts that are adjacent in a five-cycle, and zero on all other pairs. Its row integral is $\frac25\cdot\frac52=1$, and $t(K_3,w)=0$. The five-cycle has $5\binom42=30$ closed walks of length four, so
\[
 t(C_4,w)=\Bigl(\frac52\Bigr)^4\frac{30}{5^4}=\frac{15}8 .
\]
By Theorem~\ref{thm:cycle}(d), $t^4(R_t(w)-P_t)\to-D_4/8$. Hence $R_t(w)<P_t$ for all sufficiently large $t$. This use of the five-cycle differs from the one in Section~\ref{sec:inner}, where it acts on the pairs inside a cell.
\end{remark}

In the rest of the section we prove Theorem~\ref{thm:cycle}. We write $\lambda=\lambda_\ast$, $w=w_t$, $\tau=t(K_3,w)$, $\rho=t(C_4,w)$ and $B=\max(2,\norm w_\infty)$. In (a) and (b) the number $B$ depends on $t$ and $B=o(\log t)$, so that
\begin{equation}\label{eq:cycle:growth}
 e^{\lambda B}=t^{o(1)}\qquad\text{and}\qquad(1+B)^{c}=t^{o(1)}\quad\text{for every constant }c.
\end{equation}
Since $B/M\to0$, all recolouring probabilities are at most one for large $t$, and we consider only such $t$. All error bounds below depend on $w$ only through $B$.

We often use that $\E\prod_{ij\in J}w(\omega_i,\omega_j)=1$ if the edge set $J$ is a forest. This follows by integrating over the label of a leaf and removing the leaf. Dropping one edge of a triangle or a four-cycle therefore gives
\begin{equation}\label{eq:cycle:taurho}
 0\le\tau\le B,\qquad0\le\rho\le B .
\end{equation}

\subsection{The surrogate}
Let $w_{ij}=w(\omega_i,\omega_j)$. As for \eqref{eq:surrogate} let $x_1,\dots,x_t$ be independent uniform vectors in $\F^r$, let $\mathbf B$ be an independent uniform nonsingular symmetric $r\times r$ matrix, and put $\sigma_{ij}=(-1)^{x_i^T\mathbf Bx_j}$. We write the matrix in bold face to distinguish it from the number $B$. The labels $\omega_i$ are independent of the $x_i$ and of $\mathbf B$. The surrogate of $R_t(w)$ is
\begin{equation}\label{eq:cycle:sur}
 \frac12\Bigl(\sum_{r\ge0}(-1)^rA_r\,\E\prod_{i<j}\bigl(1+\tfrac\lambda Mw_{ij}\sigma_{ij}\bigr)+\E\prod_{i<j}\bigl(1-\tfrac\lambda Mw_{ij}\bigr)\Bigr).
\end{equation}

\begin{lemma}\label{lem:cycle:sur}
The score $R_t(w)$ differs from \eqref{eq:cycle:sur} by $o(t^{-5})$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:rank} is an identity for given labels $\omega_i$ and does not use \eqref{eq:H}. We apply it with $m=n$, no template, $q_{ij}=0$ and $p_{ij}=\lambda w_{ij}/M$, and average over the labels. In both colours the product of the edge factors is at most $\prod(1+\lambda B/M)\le e^{\lambda B}$ in absolute value.

The vectors fail to span with probability at most $2^{r-n}$. Dropping the spanning condition therefore costs at most $2^{r-n}e^{\lambda B}$ at rank $r\le n$ in each colour. For $r>n$ the same expression bounds the terms that we add. Since $\sum_r2^rA_r$ converges, the total cost is $O(2^{-n}e^{\lambda B})$.

In red we replace vectors with sum zero by independent ones. Expand the product over the edges. The term of order $j$ is a sum over sets of $j$ edges, and it is at most $(\lambda B)^j/j!$ in absolute value. Vectors with sum zero are independent and uniform on every proper subset of the indices. So the mean for a set of $j$ edges can change only if these edges meet all $t$ vertices, and then $j\ge t/2$. The cost at each rank is at most
\[
 2\sum_{j\ge t/2}\frac{(\lambda B)^j}{j!}\le2e^{\lambda B}\frac{(\lambda B)^J}{J!}\le2e^{\lambda B}\Bigl(\frac{e\lambda B}{J}\Bigr)^J,\qquad J=\lceil t/2\rceil,
\]
which is smaller than every fixed power of $1/t$ by \eqref{eq:cycle:growth}. The sum over $r$ converges with the weights $A_r$.

In blue we keep the vectors with sum zero. The edge factors do not depend on them. For $r\ge1$ the mean of $\chi_{K_t}$ is at most $2^{-(n-1)/2}$ in absolute value by Lemma~\ref{lem:gauss}, as in the proof of Lemma~\ref{lem:surrogate}. So the ranks $r\ge1$ contribute $O(2^{-n/2}e^{\lambda B})$, and the term with $r=0$ is the second term of \eqref{eq:cycle:sur}. By \eqref{eq:cycle:growth} all costs are $o(t^{-5})$.
\end{proof}

Lemma~\ref{lem:surrogate} gives the same approximation for $U_t$, and for $P_t$ with either version of the cut, with error at most $t^{-5}$. The surrogate of $P_t$ is \eqref{eq:cycle:sur} with $w_{ij}=1-b_ib_j$ for independent fair signs $b_i$.

\subsection{Patterns with few coincidences}
We consider the combination
\begin{equation}\label{eq:cycle:comb}
 \Delta=R_t(w)-(1-\tau)P_t-\tau U_t=\bigl(R_t(w)-P_t\bigr)-\tau(U_t-P_t).
\end{equation}
By \eqref{eq:cycle:taurho} its coefficients are at most $1+B$ in absolute value. So replacing all three scores by their surrogates changes $\Delta$ by $o(t^{-4})$.

As in Section~\ref{sec:asym} the term of order $j$ in a surrogate is $\frac{(\pm\lambda)^j}{j!}$ times an expectation over $j$ independent uniform edges, where a sequence with a repeated edge contributes zero. The sign is plus in red and minus in blue. We put $z=2^{-r}$ in red, and $z=1$ and $\sigma_{ij}=1$ in blue. For a given sequence of distinct edges the labels are independent of the vectors, so the mean of $\prod w_{ij}\sigma_{ij}$ over the sequence is the product of the mean of $\prod w_{ij}$ and the mean of $\prod\sigma_{ij}$. The second factor is the same for all three scores. The combination $\Delta$ therefore involves the \emph{combined weight mean}
\[
 \E\prod w_{ij}-(1-\tau)\,\E\prod(1-b_ib_j)-\tau ,
\]
where the products run over the edges of the sequence.

Orient the edges at random and expose the $2j$ endpoint slots in order. Let $s$ be the number of slots whose vertex has been seen before, that is, $2j$ minus the number of distinct vertices.

\begin{lemma}\label{lem:cycle:patterns}
Consider a sequence of $j$ edges with $s\le4$.
\begin{enumerate}[label=(\alph*)]
\item If the edges are distinct and do not form a four-cycle together with isolated edges, then the combined weight mean is zero.
\item If the edges are distinct and form a four-cycle together with $j-4$ isolated edges, then the combined weight mean is $\rho-2+\tau$, and the mean of $\prod\sigma_{ij}$ is $z^{j-3}$.
\item If an edge is repeated, then no four edges of the sequence form a four-cycle.
\end{enumerate}
\end{lemma}
\begin{proof}
Let the edges be distinct. A component with $v$ vertices and $e$ edges contributes $2e-v$ to $s$. For a tree this is $e-1$. A component that contains a cycle has $v\le e$. If $v=e$ it contributes $e$, and $e\le4$ leaves a triangle, a triangle with one pendant edge, and a four-cycle. If $v<e$ then $e\ge5$, since a simple graph with more edges than vertices has at least four vertices and hence at least five edges, and the contribution is at least $e+1\ge6$. So for $s\le4$ at most one component contains a cycle, it is one of the three graphs just listed, and all other components are trees.

If there is no cycle, all three weight means are one, and the combined mean is $1-(1-\tau)-\tau=0$. If there is a component that contains a triangle, removal of leaves shows that the weight means are $\tau$ for $w$ and $1$ for $U_t$. For the cut the mean is $0$, because a triangle does not cross a cut in all three edges. The combined mean is $\tau-(1-\tau)\cdot0-\tau=0$. This covers a triangle with a pendant edge and also a triangle next to a path with two edges.

If there is a four-cycle, it contributes four to $s$, so all other components are single edges. This proves (a). For (b) the weight means are $\rho$ for $w$ and $1$ for $U_t$. For the cut the mean is $\E\prod(1-b_ib_j)$ over the four edges of the cycle. When the product is expanded, a set of edges contributes only if every vertex has even degree in it. These are the empty set and the whole cycle, and each contributes one. So the mean is $2$, and the combined mean is $\rho-2(1-\tau)-\tau=\rho-2+\tau$.

In blue the statement on signs is trivial. In red the exponent of $\sigma_{12}\sigma_{23}\sigma_{34}\sigma_{41}$ is
\[
 x_1^T\mathbf Bx_2+x_2^T\mathbf Bx_3+x_3^T\mathbf Bx_4+x_4^T\mathbf Bx_1=(x_1+x_3)^T\mathbf B(x_2+x_4),
\]
because $\mathbf B$ is symmetric. As $\mathbf B$ is nonsingular, averaging over $x_2$ gives the indicator of $x_1=x_3$. So the mean is $2^{-r}=z$ for every $\mathbf B$, alternating or not. An isolated edge has mean sign $z$ for the same reason. The product is $z\cdot z^{j-4}=z^{j-3}$.

For (c), each repetition of an edge adds two to $s$, compared with the sequence in which it is deleted. A four-cycle adds at least four. So a sequence with a four-cycle and a repeated edge has $s\ge6$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:cycle}(a)}
Given a sequence of $j$ edges, let $N$ be the number of four-element subsets of the $j$ draws that form a four-cycle. We approximate the contribution of the sequence to $\Delta$, before the factor $(\pm\lambda)^j/j!$ and the factors $\frac12$ and $(-1)^rA_r$, by
\begin{equation}\label{eq:cycle:approx}
 (\rho-2+\tau)\,z^{j-3}N .
\end{equation}
For $j<4$ we have $N=0$ and read \eqref{eq:cycle:approx} as zero. By Lemma~\ref{lem:cycle:patterns} the approximation is exact if $s\le4$. In case (a) of the lemma $N=0$, since a component containing a four-cycle can only be the four-cycle itself.

\emph{Error.} The contribution of any sequence is at most $B^j+(1+B)2^j+B\le(2+2B)B^j$ in absolute value, and \eqref{eq:cycle:approx} is at most $2B\binom j4$. Given the previous slots, the next slot repeats an earlier vertex with probability at most $2j/(t-1)$. A union bound over five slots gives
\[
 \Pr(s\ge5)\le\binom{2j}5\frac{(2j)^5}{(t-1)^5}.
\]
So the total error is at most a constant times
\[
 \frac1{(t-1)^5}\sum_{j\ge0}\frac{\lambda^j}{j!}\Bigl((2+2B)B^j+2B\binom j4\Bigr)\binom{2j}5(2j)^5 ,
\]
where the constant accounts for the convergent sum of the $A_r$. For $x\ge0$ and an integer $k\ge0$ the series $\sum_jj^kx^j/j!$ equals $e^x$ times a polynomial of degree $k$ in $x$, as one sees by expanding $j^k$ in falling factorials. With $x=\lambda B$ and $x=\lambda$ this gives the error bound
\[
 O\Bigl(\frac{(1+B)^{11}e^{\lambda B}}{(t-1)^5}\Bigr)=t^{-5+o(1)}=o(t^{-4}).
\]

\emph{Main term.} There are $3\binom t4$ four-cycles on $t$ vertices, so four independent uniform edges form a four-cycle with probability $4!\cdot3\binom t4/M^4$, and
\[
 \E N=\binom j4\,\frac{72\binom t4}{M^4}.
\]
The sums over $j$ are
\[
 \sum_j\frac{\lambda^j}{j!}\binom j4z^{j-3}=\frac{\lambda^4}{24}\,z\,e^{\lambda z}\ \text{ in red},\qquad
 \sum_j\frac{(-\lambda)^j}{j!}\binom j4=\frac{\lambda^4}{24}\,e^{-\lambda}\ \text{ in blue}.
\]
Since $\sum_r(-1)^rA_r2^{-r}e^{2^{-r}\lambda}=S_0'(\lambda)$, the main term of $\Delta$ is
\[
 (\rho-2+\tau)\,\frac{3\binom t4}{2M^4}\,\lambda^4\bigl(S_0'(\lambda)+e^{-\lambda}\bigr).
\]
Now $F'(\lambda_\ast)=0$ means that $S_0'(\lambda_\ast)=e^{-\lambda_\ast}$, so the last two factors give $2\lambda_\ast^4e^{-\lambda_\ast}=D_4$. Moreover $\frac32\binom t4M^{-4}=t^{-4}(1+O(1/t))$, and $\abs{\rho-2+\tau}\le2B=o(\log t)$. Therefore
\[
 \Delta=\frac{D_4}{t^4}(\rho-2+\tau)+o(t^{-4}).
\]
By \eqref{eq:cycle:comb} this is \eqref{eq:cycle:exp}.

\emph{Lower limit.} By Theorem~\ref{thm:asymfull}(c), $t^3(U_t-P_t)\to\abs\beta>0$. We rewrite \eqref{eq:cycle:exp} as
\begin{equation}\label{eq:cycle:excess}
 t^4\bigl(R_t(w)-P_t\bigr)+D_4=t\tau\,(\abs\beta+o(1))+D_4\,(\rho-1+\tau)+o(1).
\end{equation}
Here $\tau\ge0$. The function $c(x,z)=\int w(x,y)w(y,z)\,dy$ has integral one, so the Cauchy--Schwarz inequality gives $\rho=\int c^2\ge1$. The right side of \eqref{eq:cycle:excess} is therefore at least $o(1)$, which proves \eqref{eq:cycle:liminf}. We also see that the left side tends to zero if and only if $t\tau\to0$ and $\rho\to1$.

The bounds \eqref{eq:cycle:D4} follow from the bounds for $\lambda_\ast$ in Theorem~\ref{thm:asymfull} by exact rational enclosures of the exponential, since $x^4e^{-x}$ is increasing for $0\le x\le4$.

\subsection{Bounded weights and triangle-free weights}
We prove (c) and (d). Part (d) is \eqref{eq:cycle:exp} for a constant sequence with $\tau=0$.

For (c) put $v=w-1$. Then $\int v(x,y)\,dy=0$ for almost every $x$. Expand the products in the definition of $\tau$ and $\rho$ in terms of $v$. A set of edges with a vertex of degree one contributes zero, so only the empty set and the full cycle remain, and
\[
 \tau-1=\int v(x,y)v(y,z)v(z,x),\qquad \rho-1=\int c_v^2,\qquad c_v(x,z)=\int v(x,y)v(y,z)\,dy .
\]
The first integral is $\int v\,c_v$. Moreover $\int v^2=\int w^2-1\le B-1$. The Cauchy--Schwarz inequality gives
\begin{equation}\label{eq:cycle:CS}
 (\tau-1)^2\le(\rho-1)\int v^2\le(\rho-1)(B-1).
\end{equation}
Let $B\ge2$ be a constant with $\norm{w_t}_\infty\le B$ for all $t$. Consider a subsequence along which $t^4(R_t(w_t)-P_t)$ converges to its lower limit. By \eqref{eq:cycle:liminf} the lower limit is not $-\infty$, and if it is $+\infty$ there is nothing to prove. Otherwise \eqref{eq:cycle:excess} shows that $t\tau$ is bounded along the subsequence, so $\tau\to0$. By \eqref{eq:cycle:CS} the lower limit of $\rho-1$ is at least $1/(B-1)$. Now \eqref{eq:cycle:excess} shows that the limit is at least $-D_4+D_4/(B-1)=-D_4(B-2)/(B-1)$.

\subsection{Weights that attain the constant}
We prove (b). Let $q$ be a power of two and let $\operatorname{Tr}\colon\mathbb F_q\to\F$ be the trace. In the additive group $G=\mathbb F_q^3$ let
\begin{equation}\label{eq:cycle:A}
 A=\bigl\{(x,xa,xa^2):\ a\in\mathbb F_q,\ a\ne0,\ x\in\mathbb F_q,\ \operatorname{Tr}(xa^3)=1\bigr\}.
\end{equation}
Every element of $A$ has $x\ne0$, and it determines $x$ and $a$. For each $a\ne0$ the condition on the trace holds for $q/2$ values of $x$. Hence $\abs A=q(q-1)/2$ and $0\notin A$. Put
\[
 w(g,g')=\frac{q^3}{\abs A}\,\ind{g+g'\in A}\qquad(g,g'\in G),
\]
with the uniform measure on $G$. This is a weight, and $\norm w_\infty=q^3/\abs A=2q^2/(q-1)\le4q$.

\begin{lemma}\label{lem:cycle:field}
We have $t(K_3,w)=0$ and
\[
 0\le t(C_4,w)-1\le\frac9{(q-1)^2}\Bigl(\frac{q^3}{\abs A}-1\Bigr)\le\frac{36q}{(q-1)^2}.
\]
\end{lemma}
\begin{proof}
A triangle with positive weight gives three elements $(x_i,x_ia_i,x_ia_i^2)$ of $A$ with sum zero. If $a_1,a_2,a_3$ are distinct, the Vandermonde determinant is not zero and all $x_i$ vanish, a contradiction. If exactly two of them are equal, say $a_1=a_2\ne a_3$, the first two coordinates give $x_1+x_2=x_3$ and $(x_1+x_2)a_1=x_3a_3$. So $x_3(a_1+a_3)=0$ and $x_3=0$, a contradiction. If all $a_i$ are equal to $a$, then $x_1+x_2+x_3=0$, but the traces of $x_ia^3$ add up to $1+1+1=1$ in $\F$, a contradiction. Hence $t(K_3,w)=0$.

Let $\psi(x)=(-1)^{\operatorname{Tr}(x)}$. The characters of $G$ are $(x,y,z)\mapsto\psi(p_0x+p_1y+p_2z)$. We index them by the polynomials $P(X)=p_0+p_1X+p_2X^2$ over $\mathbb F_q$. They are eigenfunctions of the integral operator with kernel $w$, with eigenvalues
\[
 \theta_P=\frac1{\abs A}\sum_{a\ne0}\ \sum_{x:\operatorname{Tr}(xa^3)=1}\psi(xP(a)).
\]
The inner sum is
\[
 \frac12\sum_{x\in\mathbb F_q}\bigl(1-\psi(xa^3)\bigr)\psi(xP(a))=\frac q2\bigl(\ind{P(a)=0}-\ind{P(a)=a^3}\bigr).
\]
Let $P\ne0$. Then $P$ has at most two roots, and $X^3-P(X)$ has at most three. The two indicators enter with opposite signs, so the sum over $a$ is at most $3q/2$ in absolute value. Therefore $\abs{\theta_P}\le3/(q-1)$. For $P=0$ the eigenvalue is one.

Finally $\sum_P\theta_P^2=\int w^2=q^3/\abs A$ and $\sum_P\theta_P^4=t(C_4,w)$. So
\[
 0\le t(C_4,w)-1=\sum_{P\ne0}\theta_P^4\le\frac9{(q-1)^2}\sum_{P\ne0}\theta_P^2=\frac9{(q-1)^2}\Bigl(\frac{q^3}{\abs A}-1\Bigr),
\]
and $q^3/\abs A\le4q$.
\end{proof}

For large $t$ let $q=q(t)$ be the largest power of two with $q\le\sqrt{\log t}$, and let $w_t$ be the weight just defined. Then $\norm{w_t}_\infty\le4\sqrt{\log t}=o(\log t)$, so (a) applies. We have $\tau=0$ and $\rho\to1$ by Lemma~\ref{lem:cycle:field}, and \eqref{eq:cycle:exp} gives $t^4(R_t(w_t)-P_t)\to-D_4$. This completes the proof of Theorem~\ref{thm:cycle}. We make no claim that the graphs defined by \eqref{eq:cycle:A} are new.\qed

\section{Many cores and nonlinear local rules}\label{sec:nonlinear}

Section~\ref{sec:asym} treats one binary quadratic core, combined with a template and with small recolouring rates. We now allow up to $o(t)$ independent cores over several rings, and the probability that a pair is red may be an arbitrary function of all core values of that pair. The only restriction on this function is that its mean is close to $\frac12$. We show that such constructions do not go below $\Cstar$ in the limit. As before $n=t-1$ and $M=\binom t2$.

\subsection{The class and the theorem}\label{ssec:nonlin:class}

Let $R$ be a finite field or the ring $\mathbb Z/4$. A \emph{core} over $R$ with parameter $m$ is a homogeneous quadratic polynomial $Q$ in $2m$ variables over $R$ whose polar form
\[
 b(x,y)=Q(x+y)-Q(x)-Q(y)
\]
has an invertible matrix.

\begin{definition}\label{def:nonlin}
Fix an integer $c$, a real number $K\ge0$, a function $\ell$ from the positive integers to the positive integers with $\ell(t)=o(t)$, and a finite list $\mathcal L$ of rings. Each ring in $\mathcal L$ is $\mathbb Z/4$ or a finite field whose number of elements is not four. A \emph{many-core system} for $t$ consists of
\begin{enumerate}[label=(\alph*)]
\item a number $0\le L\le\ell(t)$ and, for $1\le l\le L$, a core $Q_l$ over a ring $R_l\in\mathcal L$ with parameter $m_l\ge n-c$; rings may be repeated;
\item for each pair $e$ of vertices in $\{1,\dots,t\}$ a function $w_e\colon A\to[0,1]$, where $A=\prod_lR_l$, whose mean $p_e$ for the uniform measure on $A$ satisfies $\abs{p_e-\frac12}\le K/M$.
\end{enumerate}
Let $x_i^{(l)}$, $1\le i\le t$, $1\le l\le L$, be independent and uniform on $R_l^{2m_l}$. The \emph{symbol} of the pair $e=ij$ is $s_e=(s_e^{(l)})_l$ with $s_e^{(l)}=Q_l(x_i^{(l)}-x_j^{(l)})$. It does not depend on the order of $i$ and $j$. Given the labels, the pairs are coloured independently, and $e$ is red with probability $w_e(s_e)$. The \emph{score} of the system is
\begin{equation}\label{eq:nonlin:score}
 \Sigma=2^{M-1}\Bigl(\E\prod_ew_e(s_e)+\E\prod_e\bigl(1-w_e(s_e)\bigr)\Bigr).
\end{equation}
\end{definition}

The same core is used for all pairs, but the functions $w_e$ may be different for different pairs. The mean $p_e$ refers to the uniform measure on $A$, which need not be the exact distribution of $s_e$.

The field with four elements is excluded. Our study of rules over that field has not gone through the examination described in Section~\ref{sec:ai}, so we make no statement about constructions that contain a core over it.

The definition also covers random data. Suppose that the vertices carry further labels, that there is a global random choice, that all this is independent of the $x_i^{(l)}$, and that the data in (a) and (b) are functions of it which satisfy the conditions almost surely. Then the score is an average of scores of many-core systems. If the data depend on the vertices only through independent and identically distributed further labels and in a symmetric way, this average is $F_t(W)$ for a graphon $W$ or an average of such values. The lower bounds below hold for such averages too.

We call $l$ a \emph{binary index} if $R_l=\F$ or $R_l=\mathbb Z/4$. For a binary index let $\bar s_e^{(l)}\in\F$ be $s_e^{(l)}$ modulo two, let
\begin{equation}\label{eq:nonlin:kappa}
 \kappa_e^{(l)}=\frac1{p_e}\,\E_{a\in A}\bigl[w_e(a)(-1)^{\bar a_l}\bigr],
\end{equation}
where $a$ is uniform on $A$ and $\bar a_l$ is the component $a_l$ modulo two. If $p_e=0$, which is possible only for finitely many $t$, we put $\kappa_e^{(l)}=0$. Let $w_e^{[l]}\colon\F\to[0,1]$ be the conditional mean of $w_e(a)$ given $\bar a_l$. So $w_e^{[l]}(\bar s)=p_e(1+\kappa_e^{(l)}(-1)^{\bar s})$. Let $\Sigma^{[l]}$ be the score after every $w_e(s_e)$ is replaced by $w_e^{[l]}(\bar s^{(l)}_e)$. This is a construction with only one binary core. Finally put
\[
 D_0=\tfrac12\Bigl(\prod_e2p_e+\prod_e2(1-p_e)\Bigr).
\]

\setcounter{maintheorem}{4}
\begin{maintheorem}\label{thm:E}
Fix $c$, $K$, $\ell$ and $\mathcal L$ as in Definition~\ref{def:nonlin}. In particular $\mathcal L$ does not contain the field with four elements. There is a function $\varepsilon(t)\to0$, depending only on these data, such that the following holds for all many-core systems.
\begin{enumerate}[label=(\alph*)]
\item If there is no binary index, then $\abs{\Sigma-D_0}\le\varepsilon(t)$. If there is one, then $\abs{\Sigma-\Sigma^{[l]}}\le\varepsilon(t)$ for some binary index $l$, which may depend on $t$ and on the system. Moreover $D_0\ge\sqrt{1-4K^2/M}$ whenever $M\ge4K^2$.
\item Let $\eta>0$ be fixed. If $\frac1M\sum_e\abs{\kappa_e^{(l)}}\le1-\eta$ for every binary index $l$, then $\abs{\Sigma-D_0}\le\varepsilon_\eta(t)$, where $\varepsilon_\eta(t)\to0$ depends only on $\eta$ and on the fixed data.
\item Let $\sigma_t$ be the infimum of the scores of all many-core systems for $t$. Then
\[ \liminf_{t\to\infty}\sigma_t\ge\Cstar . \]
Equality holds if and only if $K\ge\lambda_\ast/2$, $c\ge0$, and $\mathcal L$ contains $\F$ or $\mathbb Z/4$. Here $\lambda_\ast/2=0.09853\ldots$ with $\lambda_\ast$ from Theorem~\ref{thm:asymfull}.
\item If $c\ge0$ and $\mathcal L$ contains $\F$ or $\mathbb Z/4$, then $\liminf_{t\to\infty}\sigma_t=F(\min(2K,\lambda_\ast))$ for the function $F$ in \eqref{eq:ArSh}.
\end{enumerate}
\end{maintheorem}

Theorem~\ref{thm:E} concerns only the constructions in Definition~\ref{def:nonlin}. It is not a lower bound for $C_t$. It does not cover rules whose means differ from $\frac12$ by more than a constant times $1/M$, and it does not cover a number of cores that is linear in $t$. It does not contain Theorem~\ref{thm:asymfull}(d), where the rates of single pairs are not bounded by a multiple of $1/M$. Parts (c) and (d) use the results of Section~\ref{sec:asym} on a single core.

\begin{remark}\label{rem:nonlin:examples}
Here are three rules with $p_e=\frac12$ for all $e$ to which part (b) applies. Then $D_0=1$, and the scores tend to one.
\begin{enumerate}[label=(\roman*)]
\item The colour is the majority of $2j+1\ge3$ binary symbols. For each index $\abs{\kappa_e^{(l)}}=\binom{2j}j4^{-j}\le\frac12$, because one symbol matters only if the others are balanced.
\item There are $L\ge2$ binary symbols, and $w_e(s)=\prod_lu_l(s^{(l)})$ with functions $u_l\colon\F\to[0,1]$ of mean $a=2^{-1/L}$. Since $u_l=a\pm\delta$ with $\abs\delta\le1-a$, we get $\abs{\kappa_e^{(l)}}\le(1-a)/a=2^{1/L}-1\le\sqrt2-1$.
\item There is one core over $\mathbb Z/4$, and $w_e$ is the indicator of $\{2,3\}$ or of $\{1,2\}$. These sets are the supports of the two bits of the Gray map. Each contains one even and one odd element, so $\kappa_e^{(1)}=0$.
\end{enumerate}
\end{remark}

\subsection{Fourier expansion}

Fix a many-core system. For a field $R_l$ let $\psi_l$ be a fixed nontrivial additive character, and for $R_l=\mathbb Z/4$ let $\psi_l(x)=i^x$. The characters of $A$ are $\chi_f(a)=\prod_l\psi_l(f_la_l)$ with $f\in A$. Put $g_e=w_e/p_e$ and let
\[
 \hat g_e(f)=\E_{a\in A}\,g_e(a)\overline{\chi_f(a)} .
\]
In what follows $t$ is large in terms of the fixed data.

\begin{lemma}\label{lem:nonlin:parseval}
We have $\hat g_e(0)=1$ and $\abs{\hat g_e(f)}\le1$ for all $f$, and $\sum_{f\ne0}\abs{\hat g_e(f)}^2\le1.01$. For each $e$ there is at most one $f\ne0$ with $\abs{\hat g_e(f)}>\frac34$, and this $f$ satisfies $f=-f$. The same statements hold for $(1-w_e)/(1-p_e)$ in place of $g_e$.
\end{lemma}
\begin{proof}
The first two statements hold because $g_e\ge0$ has mean one. Since $w_e^2\le w_e$, Parseval's identity gives $\sum_{f\neq0}\abs{\hat g_e(f)}^2=\E g_e^2-1\le1/p_e-1$, which is at most $1.01$ for large $t$. Two frequencies with coefficients above $\frac34$ would contribute more than $\frac98$. Since $g_e$ is real, $\hat g_e(-f)$ is the complex conjugate of $\hat g_e(f)$. So if the coefficient at $f$ exceeds $\frac34$ in absolute value, then so does the one at $-f$, and $f=-f$. The function $1-w_e$ has mean $1-p_e$ and satisfies the same hypotheses.
\end{proof}

The nonzero frequency with coefficient above $\frac34$ is called the \emph{exceptional frequency} of $e$, if it exists. The normalized probability of a red clique is
\begin{equation}\label{eq:nonlin:expand}
 \mathcal R:=\frac{\E\prod_ew_e(s_e)}{\prod_ep_e}=\sum_{(f_e)}\ \prod_e\hat g_e(f_e)\prod_{l=1}^L\E\prod_e\psi_l\bigl(f_{e,l}\,s^{(l)}_e\bigr),
\end{equation}
where the sum is over all choices of a frequency $f_e=(f_{e,l})_l\in A$ for each pair $e$.

Consider one core $Q$ over $R$ with parameter $m$, polar form $b$ and character $\psi$. Let $(a_e)$ be a family of elements of $R$, one for each pair. Let $S$ be the symmetric $n\times n$ matrix over $R$ with
\begin{equation}\label{eq:nonlin:S}
 S_{ij}=-a_{ij}\quad(i\ne j),\qquad S_{ii}=\sum_{j\ne i,\,j\le t}a_{ij} .
\end{equation}

\begin{lemma}\label{lem:nonlin:char}
The map $(a_e)\mapsto S$ is a bijection onto the symmetric $n\times n$ matrices over $R$. Let
\[
 \alpha(S)=\E\prod_{i<j}\psi\bigl(a_{ij}Q(x_i-x_j)\bigr)
\]
for independent uniform $x_1,\dots,x_t\in R^{2m}$. If $R$ is a field with $q$ elements and $S$ has rank $r$, then $\abs{\alpha(S)}\le q^{-mr}$. If $R=\mathbb Z/4$ and the kernel of $S$ has $4^{n-r-s}2^s$ elements, then $\abs{\alpha(S)}\le4^{-mr}2^{-ms}$.
\end{lemma}
\begin{proof}
The entries $S_{ij}$ with $i<j\le n$ determine $a_{ij}$ for these pairs, and then $S_{ii}$ determines $a_{it}$. This proves the first claim.

The vectors $y_i=x_i-x_t$, $i\le n$, are independent and uniform. Since $Q(x-y)=Q(x)+Q(y)-b(x,y)$, the exponent $\sum a_{ij}Q(x_i-x_j)$ equals
\[
 \Phi(y)=\sum_{i\le n}S_{ii}Q(y_i)+\sum_{i<j\le n}S_{ij}b(y_i,y_j).
\]
For $y,h\in(R^{2m})^n$ we have $\Phi(y+h)-\Phi(y)=\Phi(h)+\sum_{i,j}S_{ij}b(y_i,h_j)$. Hence
\[
 \abs{\alpha(S)}^2=\E_h\,\psi(\Phi(h))\,\E_y\,\psi\Bigl(\sum_ib\bigl(y_i,\textstyle\sum_jS_{ij}h_j\bigr)\Bigr).
\]
The matrix of $b$ is invertible, and $x\mapsto\psi(ax)$ is a nontrivial character of $R$ for each $a\ne0$. So the inner average is zero unless $\sum_jS_{ij}h_j=0$ for all $i$, and then it is one. This means that each of the $2m$ coordinates of $h$ gives a vector in $\ker S$. Therefore $\abs{\alpha(S)}^2\le(\abs{\ker S}/\abs R^n)^{2m}$. Insert the size of the kernel.
\end{proof}

\subsection{Counting Gram matrices}

We need the total weight of the matrices $S$ and, at the same time, a description of a typical $S$ of given rank as a Gram matrix $X^TBX$. Let $S\neq0$. If $R$ is a field we put $k=R$ and $S^\circ=S$. Let $R=\mathbb Z/4$. If $S$ has an odd entry, we call $S$ \emph{odd} and let $S^\circ$ be the reduction of $S$ modulo two. If all entries of $S$ are even, we call $S$ \emph{even} and let $S^\circ$ be the matrix over $\F$ with $S=2S^\circ$. In both cases $k=\F$. So $S^\circ$ is a nonzero symmetric matrix over the field $k$.

\begin{lemma}\label{lem:nonlin:gram}
There is a constant $D\ge1$ depending only on $c$ and $\mathcal L$ with the following property. Let $Q$ be a core over $R\in\mathcal L$ with parameter $m\ge n-c$. Consider all $S\ne0$ if $R$ is a field, all odd $S$, or all even $S\neq0$ if $R=\mathbb Z/4$. In each case there are weights $\omega(r,B)\ge0$, where $r\ge1$ and $B$ runs over the nonsingular symmetric $r\times r$ matrices over $k$, with $\sum_{r,B}\omega(r,B)\le D$, such that for every function $\varphi\ge0$
\[
 \sum_S\abs{\alpha(S)}\,\varphi(S^\circ)\le\sum_{r,B}\omega(r,B)\;\E_X\,\varphi(X^TBX).
\]
Here $S$ runs over the matrices of the given kind, and $X$ is a uniformly random $r\times n$ matrix over $k$.
\end{lemma}
\begin{proof}
Let $k$ have $q$ elements. A symmetric $n\times n$ matrix over $k$ of rank $r$ can be written as $X^TBX$ with $X$ of size $r\times n$ and rank $r$ and with $B$ symmetric and nonsingular. Indeed the bilinear form that it defines is induced from a nondegenerate form on the quotient of $k^n$ by its kernel. The group $\GL_r(k)$ acts freely and transitively on the pairs $(X,B)$ that represent a given matrix. For $\varphi\ge0$ we may drop the condition that $X$ has rank $r$, and we obtain
\begin{equation}\label{eq:nonlin:gram}
 \sum_{\rk T=r}\varphi(T)\le\frac{q^{nr}}{\abs{\GL_r(k)}}\sum_B\E_X\,\varphi(X^TBX).
\end{equation}
There are at most $q^{r(r+1)/2}$ matrices $B$, and
\[
 \abs{\GL_r(k)}=q^{r^2}\prod_{i=1}^r(1-q^{-i})\ge q^{r^2}\cdot\tfrac12\Bigl(1-\sum_{i\ge2}2^{-i}\Bigr)=\tfrac14q^{r^2}.
\]
In particular there are at most $4q^{nr-\binom r2}$ symmetric matrices of rank $r$.

\emph{Fields.} By Lemma~\ref{lem:nonlin:char} the claim holds with $\omega(r,B)=q^{(n-m)r}/\abs{\GL_r(k)}$. The sum of these weights over $B$ is at most $4q^{cr-\binom r2}$, and this is summable over $r$.

\emph{Even matrices.} Let $S=2T$ with $\rk T=r$ over $\F$. Then $Sx=0$ means that $T$ annihilates $x$ modulo two, so $\ker S$ has $2^n2^{n-r}=4^{n-r}2^r$ elements. Lemma~\ref{lem:nonlin:char} gives $\abs{\alpha(S)}\le2^{-mr}$. This is the case of the field $\F$.

\emph{Odd matrices.} Fix a symmetric matrix $T$ over $\F$ of rank $r\ge1$. We bound the sum of $\abs{\alpha(S)}$ over all $S$ with reduction $T$. Choose an invertible matrix over $\F$ that transforms $T$ by congruence into a block matrix with a nonsingular $r\times r$ block and zeros elsewhere, and lift it to an invertible matrix over $\mathbb Z/4$. Congruence by this lift maps the matrices with reduction $T$ bijectively to the matrices
\[
 \begin{pmatrix}A_1&2C\\2C^T&2E\end{pmatrix},
\]
where the reduction of $A_1$ is a fixed nonsingular matrix, $C$ is any $r\times(n-r)$ matrix over $\F$ and $E$ is any symmetric matrix over $\F$ of order $n-r$. The matrix $A_1$ is invertible and $(2C)^TA_1^{-1}(2C)=0$, so block elimination gives the congruent matrix with diagonal blocks $A_1$ and $2E$. If $E$ has rank $s$, the kernel has $4^{n-r-s}2^s$ elements. There are $2^{r(r+1)/2}$ matrices $A_1$, there are $2^{r(n-r)}$ matrices $C$, and by the count above there are at most $4\cdot2^{(n-r)s-\binom s2}$ matrices $E$ of rank $s$. By Lemma~\ref{lem:nonlin:char} the sum of $\abs{\alpha(S)}$ over the lifts of $T$ is at most
\[
 \theta_r=2^{-2mr+nr-\binom r2}\sum_{s\ge0}4\cdot2^{(n-m-r)s-\binom s2},
\]
because $r(r+1)/2-r^2=-\binom r2$. This number depends on $T$ only through $r$. By \eqref{eq:nonlin:gram} the claim holds with $\omega(r,B)=\theta_r2^{nr}/\abs{\GL_r}$. The sum over $B$ is at most
\[
 16\cdot2^{2cr-2\binom r2}\sum_{s\ge0}2^{(c-r)s-\binom s2},
\]
which is again summable over $r$. Take for $D$ the largest of the number one and the resulting sums over the finitely many rings in $\mathcal L$.
\end{proof}

\subsection{Decoupling on a matching}

Let $\mathcal M$ be a set of disjoint pairs in $\{1,\dots,n\}$. Let $B$ be a nonsingular symmetric $r\times r$ matrix over a field $k$ with $q$ elements, $r\ge1$, and let $x_1,\dots,x_n$ be the columns of a uniformly random $r\times n$ matrix $X$ over $k$.

\begin{lemma}\label{lem:nonlin:matching}
The entries $x_i^TBx_j$ of $X^TBX$ with $ij\in\mathcal M$ are independent. Each of them takes every nonzero value with probability $(1-q^{-r})/q$. In particular, for $q=2$ it is nonzero with probability $\frac12(1-2^{-r})\in[\frac14,\frac12)$.
\end{lemma}
\begin{proof}
The columns are independent and the pairs are disjoint, so the entries are independent. If $x_i\ne0$, then $x\mapsto x_i^TBx$ is a nonzero linear functional and the entry is uniform on $k$. If $x_i=0$ the entry is zero.
\end{proof}

We now sort the terms of \eqref{eq:nonlin:expand}. By Lemma~\ref{lem:nonlin:char} the frequencies correspond to families $(S_l)_{l\le L}$ of symmetric matrices, with $f_{ij,l}=-(S_l)_{ij}$ for $i<j\le n$, and
\begin{equation}\label{eq:nonlin:Rsum}
 \mathcal R=\sum_{(S_l)}\ \prod_l\alpha_l(S_l)\prod_e\hat g_e(f_e).
\end{equation}
The index $l$ is \emph{active} in a term if $S_l\ne0$. If $S_l=0$ then $\alpha_l(S_l)=1$. An active index is \emph{of binary kind} if $R_l=\F$, or if $R_l=\mathbb Z/4$ and $S_l$ is even. A term is \emph{simple} if it has no active index, or if it has exactly one and this one is of binary kind.

\begin{lemma}\label{lem:nonlin:bad}
The sum of the absolute values of all terms of \eqref{eq:nonlin:Rsum} that are not simple is at most $(1+2D)^L(17/18)^{\lfloor n/2\rfloor}$, with $D$ from Lemma~\ref{lem:nonlin:gram}. It tends to zero uniformly in the system.
\end{lemma}
\begin{proof}
Prescribe for each index whether it is active and, for $R_l=\mathbb Z/4$, whether $S_l$ is odd or even. Fix a set $\mathcal M$ of $\lfloor n/2\rfloor$ disjoint pairs in $\{1,\dots,n\}$. Take absolute values and bound $\abs{\hat g_e(f_e)}$ by one for all $e\notin\mathcal M$. We will bound the product over $e\in\mathcal M$ by a product of functions $\varphi_e\in\{\frac34,1\}$ that depend only on the entries at $e$ of the matrices $S_l^\circ$ of the active indices. Then we apply Lemma~\ref{lem:nonlin:gram} to each active index in turn. The sum of the terms of the prescribed kind is at most $D^{a}$ times the largest value of
\[
 \E\prod_{e\in\mathcal M}\varphi_e,
\]
where $a$ is the number of active indices, the matrices $S_l^\circ$ are replaced by independent random matrices $X_l^TB_lX_l$, and the maximum is over the ranks and the $B_l$. By Lemma~\ref{lem:nonlin:matching} this expectation is a product of expectations over the single pairs. It remains to show $\E\varphi_e\le17/18$ in each case. For this we show that $\abs{\hat g_e(f_e)}\le\frac34$ on an event for the $S_l^\circ$ of sufficiently large probability. Recall that $\abs{\hat g_e(f)}\le\frac34$ if $f$ is neither zero nor the exceptional frequency $f^\ast$ of $e$.

\emph{Some $S_l$ with $R_l=\mathbb Z/4$ is odd.} The entry of $S_l^\circ$ at $e$ is nonzero with probability at least $\frac14$. Then $f_{e,l}$ is odd, so $f_e\ne-f_e$. By Lemma~\ref{lem:nonlin:parseval} $f_e$ is not exceptional. So $\E\varphi_e\le1-\frac14\cdot\frac14=\frac{15}{16}$.

\emph{Some active $R_l$ is a field with $q>2$ elements.} If $f_{e,l}$ is neither $0$ nor $f^\ast_l$, then $f_e$ is neither zero nor exceptional. By Lemma~\ref{lem:nonlin:matching} this has probability at least $(q-2)(1-q^{-r})/q$, and $(q-2)(1-q^{-r})/q\ge\frac13\cdot\frac23=\frac29$. So $\E\varphi_e\le1-\frac29\cdot\frac14=\frac{17}{18}$.

\emph{All active indices are of binary kind and there are at least two.} Choose two of them. Let $v,v'\in\F$ be the entries at $e$ of the two matrices $S_l^\circ$. They are independent and nonzero with probabilities $\pi,\pi'\in[\frac14,\frac12]$. The frequency $f_e$ is nonzero if $(v,v')\ne(0,0)$, and the exceptional frequency excludes at most one further value of $(v,v')$. If this value is $(1,0)$ or $(0,1)$, the remaining values have probability $\pi'$ or $\pi$. If it is $(1,1)$, they have probability $\pi(1-\pi')+\pi'(1-\pi)$. This is affine in each variable, and its values at the corners of $[\frac14,\frac12]^2$ are $\frac38$, $\frac12$, $\frac12$, $\frac12$. If there is no further value, the probability is larger. So the probability is at least $\frac14$ in all cases, and $\E\varphi_e\le\frac{15}{16}$.

These cases cover all terms that are not simple. An index is inactive, or it is active of one of at most two kinds. Summing $D^a$ over all prescriptions gives at most $(1+2D)^L$. Finally $L\le\ell(t)=o(t)$, so the bound tends to zero.
\end{proof}

\subsection{Pairs of binary symbols}

For a binary index $l$ let $Z_l$ be the sum of the simple terms in \eqref{eq:nonlin:Rsum} in which $l$ is active. If $l$ is the only active index and is of binary kind, then $f_e$ is either zero or the frequency of the character $(-1)^{\bar a_l}$, and the coefficient of the latter is $\kappa_e^{(l)}$. The expansion of the red clique probability for the functions $w_e^{[l]}=p_e(1+\kappa_e^{(l)}(-1)^{\bar s})$ has exactly these terms and the constant term. So
\begin{equation}\label{eq:nonlin:proj}
 \E\prod_e\frac{w_e^{[l]}(\bar s_e^{(l)})}{p_e}=1+Z_l .
\end{equation}
Let $Z'_l$ be the corresponding sum for blue. The coefficients in blue are
\begin{equation}\label{eq:nonlin:blue}
 \kappa'^{(l)}_e=-\frac{p_e}{1-p_e}\kappa_e^{(l)} .
\end{equation}

\begin{lemma}\label{lem:nonlin:single}
Let $0<\delta\le1$ be fixed and let $l$ be a binary index with $\frac1M\sum_e\abs{\kappa_e^{(l)}}\le1-\delta$. Then for all $t\ge t_0$, with $t_0$ depending only on $\delta$ and on the fixed data,
\[
 \abs{Z_l}\le De^{-\delta\lfloor n/2\rfloor/8},\qquad\abs{Z'_l}\le De^{-\delta\lfloor n/2\rfloor/8}.
\]
\end{lemma}
\begin{proof}
Let $d_e=1-\abs{\kappa_e^{(l)}}\in[0,1]$ in red and $d_e=1-\abs{\kappa'^{(l)}_e}\in[0,1]$ in blue. In red the average of the $d_e$ over the $M$ pairs is at least $\delta$. For $K/M\le\frac14$ we have $p_e/(1-p_e)\le1+8K/M$, so in blue the average is at least $\delta-8K/M$. Omitting the $n$ pairs that contain $t$ removes at most $n$ from the sum. So the average over the $\binom n2$ pairs in $\{1,\dots,n\}$ is at least $\delta-8K/M-2/(n-1)$, which is at least $\delta/2$ for large $t$. In a uniformly random set of $\lfloor n/2\rfloor$ disjoint pairs in $\{1,\dots,n\}$ each member is a uniformly random pair. So we can choose such a set $\mathcal M$ with $\sum_{e\in\mathcal M}d_e\ge\frac\delta2\lfloor n/2\rfloor$.

Bound the coefficients outside $\mathcal M$ by one and apply Lemma~\ref{lem:nonlin:gram}. By Lemma~\ref{lem:nonlin:matching} the pair $e\in\mathcal M$ contributes an expectation $1-\pi d_e$ with $\pi\ge\frac14$. This is at most $e^{-d_e/4}$. The product over $\mathcal M$ is at most $e^{-\delta\lfloor n/2\rfloor/8}$, and the total weight is at most $D$.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:E}(a)} and \textup{(b)}]
Put $P=\prod_e2p_e$ and $P'=\prod_e2(1-p_e)$. Both are at most $(1+2K/M)^M\le e^{2K}$. Let $\mathcal R'$ be the normalized probability of a blue clique, so that $\Sigma=\frac12(P\mathcal R+P'\mathcal R')$. By Lemma~\ref{lem:nonlin:bad}, applied to both colours,
\[
 \mathcal R=1+\sum_lZ_l+o(1),\qquad\mathcal R'=1+\sum_lZ'_l+o(1),
\]
where the sums are over the binary indices and the errors are uniform.

If there is no binary index, this gives $\Sigma=D_0+o(1)$. Suppose that there is one. Let $l\ne l'$ be binary indices. By Lemma~\ref{lem:nonlin:parseval} the squares of $\kappa_e^{(l)}$ and $\kappa_e^{(l')}$ add up to at most $1.01$. So $\abs{\kappa_e^{(l)}}+\abs{\kappa_e^{(l')}}\le\sqrt{2.02}<\frac32$ for each $e$. Hence at most one binary index has $\frac1M\sum_e\abs{\kappa_e^{(l)}}>\frac34$. Let $l_0$ be this index, or any binary index if there is none. By Lemma~\ref{lem:nonlin:single} with $\delta=\frac14$ the sum of all $\abs{Z_l}+\abs{Z'_l}$ with $l\ne l_0$ is at most $2LDe^{-\lfloor n/2\rfloor/32}$, which tends to zero. By \eqref{eq:nonlin:proj} and its analogue for blue,
\[
 \Sigma^{[l_0]}=\tfrac12\bigl(P(1+Z_{l_0})+P'(1+Z'_{l_0})\bigr)=\Sigma+o(1).
\]
All errors depend only on the fixed data.

For the bound on $D_0$ put $y_e=p_e-\frac12$. By the inequality of arithmetic and geometric means
\[
 D_0^2\ge PP'=\prod_e(1-4y_e^2)\ge1-4\sum_ey_e^2\ge1-\frac{4K^2}M .
\]
This proves (a). Under the hypothesis of (b), Lemma~\ref{lem:nonlin:single} with $\delta=\min(\eta,1)$ applies to every binary index, and all $Z_l$ and $Z'_l$ can be discarded. So $\Sigma=D_0+o(1)$.
\end{proof}

\subsection{One binary core}

It remains to treat the scores $\Sigma^{[l]}$. If $R_l=\mathbb Z/4$, then $\bar s_e^{(l)}$ is the value of the reduction of $Q_l$ modulo two at the difference of the reduced labels. The reduced labels are uniform, and the polar form of the reduction is invertible. So $\Sigma^{[l]}$ is always the score of a system with one core over $\F$ with the same parameter $m_l\ge n-c$, and with rules $w_e\colon\F\to[0,1]$ that have the means $p_e$.

A core over $\F$ with parameter $m$ is a nonsingular quadratic form. It is equivalent to $Q_m$ in \eqref{eq:Qb}, or to the orthogonal sum $Q_m^+$ of $m$ hyperbolic planes. We say that it has \emph{minus type} or \emph{plus type}. Section~\ref{sec:asym} treats minus type.

\begin{proposition}\label{prop:nonlin:one}
Consider a sequence of many-core systems with $t\to\infty$, each with one core over $\F$. Every subsequence has a further subsequence along which the lower limit of the scores is at least one, or at least $\Phi_h(\lambda,\mu)$ in \eqref{eq:Phi} for some integer $h\le c$ and some $\lambda,\mu\ge0$ with $\lambda+\mu\le2K$.
\end{proposition}
\begin{proof}
\emph{Reduction to templates and rates.} We may assume $2K<M$. Consider a pair $e$ with $p_e\ge\frac12$ and put $\rho_e=2p_e-1$. Then $0\le\rho_e\le2K/M<1$. Let $u_e=(w_e-\rho_e)/(1-\rho_e)$. Since $w_e(0)+w_e(1)=1+\rho_e$ and $w_e\le1$, both values of $w_e$ are at least $\rho_e$, so $0\le u_e\le1$ and $u_e(0)+u_e(1)=1$. Let $T_e\in\F$ be random with $\Pr(T_e=0)=u_e(0)$. First colour $e$ red if the symbol $s_e$ equals $T_e$ and blue otherwise, and then recolour it red with probability $\rho_e$ if it is blue. The probability of red given $s_e$ is $u_e(s_e)+(1-u_e(s_e))\rho_e=w_e(s_e)$. For $p_e<\frac12$ do the same with the colours exchanged and with $\rho_e=1-2p_e$. Choose all $T_e$ independently of each other and of the core labels.

So the score is the average, over the choice of the $T_e$, of scores for deterministic arrays $T_{ij}$, $p_{ij}$, $q_{ij}$ as in Definition~\ref{def:product}. Here $p_{ij}+q_{ij}=2\abs{p_e-\frac12}\le2K/M$ for $e=ij$, so
\[
 \sum_{i<j}(p_{ij}+q_{ij})\le2K,\qquad\max_i\sum_{j\ne i}(p_{ij}+q_{ij})\le\frac{2Kn}M=\frac{4K}t .
\]
This is condition \eqref{eq:H} with $2K$ in place of $K$. For each system in the sequence we choose a template whose score is at most the average. Let $\lambda$ and $\mu$ be the limits of $\sum p_{ij}$ and $\sum q_{ij}$ along a subsequence. Then $\lambda+\mu\le2K$. Pass to a subsequence on which the type of the core is constant.

\emph{Minus type.} Lemma~\ref{lem:rank} and Proposition~\ref{prop:limits} hold for arbitrary deterministic arrays with \eqref{eq:H}. They give the claim with $h\le c$, after exchanging $\lambda$ and $\mu$ if necessary.

\emph{Plus type.} The average in Lemma~\ref{lem:signs}(b) is now $2^{-mr}$, since each hyperbolic plane contributes $2^{-r}$. So \eqref{eq:rank} holds without the factor $(-1)^r$. In the proof of Proposition~\ref{prop:limits} the domination, the expansion in the rates and the case of unbounded rank use only absolute values, and the decoupling in the case of bounded rank does not involve the core. They remain valid. Only the last step changes. The terms with $r=0$ again tend to a number that is at least one. If neither of $s_T,s_{\overline T}$ stays bounded, or if $n-m\to-\infty$, there is no other contribution. Suppose that $s_T=s$ is bounded and $n-m$ is constant. The case of $s_{\overline T}$ is the same with the colours exchanged. At rank $r$ the red terms tend to $2^{(n-m)r}A_re^{-\mu}\exp(2^{-r}\lambda)$ times the average of $\E\chi_T$ over $B$. By Lemma~\ref{lem:gauss} an alternating $B$ gives $2^{-sr}>0$, and any other $B$ gives $\gamma_T^{\,r}$. If $\gamma_T\ge0$, all terms are nonnegative and the limit is at least one. If $\gamma_T=-2^{-s}$, then alternating $B$ exist only for even $r$, so all $B$ give $(-1)^r2^{-sr}$. The limit is then $\Phi_h(\lambda,\mu)$ with $h=n-m-s\le c$.
\end{proof}

In the last case of the proof we have $s\ge1$. Indeed, if $s=0$ then $H_T$ is linear on $V$ and $\gamma_T\in\{0,1\}$. So $h\le c-1$ for plus type, but we do not need this.

\begin{proof}[Proof of Theorem~\textup{\ref{thm:E}(c)} and \textup{(d)}]
For each $t$ choose a many-core system with score at most $\sigma_t+1/t$. By part (a), for each $t$ either there is no binary index and the score is at least $1-o(1)$, or the score is $\Sigma^{[l]}+o(1)$ for a binary index $l$. Along a subsequence on which $\sigma_t$ tends to its lower limit, Proposition~\ref{prop:nonlin:one} shows that
\begin{equation}\label{eq:nonlin:alt}
 \liminf_{t\to\infty}\sigma_t\ge1\quad\text{or}\quad\liminf_{t\to\infty}\sigma_t\ge\Phi_h(\lambda,\mu)\ \text{ with }\ h\le c,\ \lambda,\mu\ge0,\ \lambda+\mu\le2K .
\end{equation}
By Proposition~\ref{prop:opt} the lower limit is at least $\Cstar$. The same proposition says that $\Phi_h(\lambda,\mu)=\Cstar$ only for $h=0$, $\lambda=\lambda_\ast$ and $\mu=0$. If $c<0$ or $2K<\lambda_\ast$, this is impossible in \eqref{eq:nonlin:alt}, so the lower limit is larger than $\Cstar$. If $\mathcal L$ contains neither $\F$ nor $\mathbb Z/4$, there is no binary index and the lower limit is at least one. This proves that the three conditions in (c) are necessary for equality. They are sufficient by (d), since $F(\lambda_\ast)=\Cstar$.

We prove (d). Let $c\ge0$, let $\mathcal L$ contain $\F$ or $\mathbb Z/4$, and put $\lambda_0=\min(2K,\lambda_\ast)$.

\emph{Upper bound.} Take one core with $m=n$. Over $\F$ let it be $Q_n$. Over $\mathbb Z/4$ let it be $x_1^2+x_1x_2+x_2^2+x_3x_4+\dots+x_{2n-1}x_{2n}$. Its reduction modulo two is $Q_n$, and its polar form has odd determinant, so it is invertible. Let $w_e=1$ if the symbol is even and $w_e=\lambda_0/M$ if it is odd. Then $p_e=\frac12+\lambda_0/(2M)$, so $\abs{p_e-\frac12}\le K/M$. This is a many-core system since $\ell(t)\ge1$. It is the construction with score $U_t(\lambda_0)$ of Section~\ref{sec:asym}. In Proposition~\ref{prop:limits} the template is empty, so $s_T=0$, $\gamma_T=1$ and $s_{\overline T}\to\infty$. The limit is $\Phi_0(\lambda_0,0)=F(\lambda_0)$. Hence $\liminf\sigma_t\le F(\lambda_0)$.

\emph{Lower bound.} If $2K\ge\lambda_\ast$, then $F(\lambda_0)=\Cstar$ and the bound has been proved. Let $2K<\lambda_\ast$. We use \eqref{eq:nonlin:alt} and compare with $F(2K)$. By Theorem~\ref{thm:asymfull} and the proof of its part (a), $F$ is strictly convex with minimizer $\lambda_\ast$, so it decreases on $[0,\lambda_\ast]$. By Lemma~\ref{lem:uh} and its proof $u_0=0.520876\ldots$, so
\[
 F(2K)\le F(0)=\tfrac12(u_0+1)<0.7605<1 .
\]
Let $h\ne0$ and $0\le\lambda\le2K$. By \eqref{eq:amgm}, \eqref{eq:Poisson} and Lemma~\ref{lem:uh},
\[
 \Phi_h(\lambda,\mu)^2\ge e^{-\lambda}S_h(\lambda)\ge e^{-\lambda}(u_h+u_{h-1}\lambda)\ge e^{-\lambda}(0.6471+0.5208\lambda).
\]
The last expression decreases for $\lambda\ge0$, and at $\lambda=0.1971>\lambda_\ast$ it is larger than $0.61$. Since $0.7605^2<0.58$, we get $\Phi_h(\lambda,\mu)>F(2K)$.

Let $h=0$. By \eqref{eq:Poisson} and Lemma~\ref{lem:uh} the function $S_0$ is increasing on $[0,\infty)$. For $\lambda\le2K<\lambda_\ast$ we have
\[
 S_0(\lambda)\le S_0(\lambda_\ast)=2\Cstar-e^{-\lambda_\ast}<1.4861-0.8211=0.665<e^{-\lambda_\ast}<e^{-\lambda}.
\]
So $\frac{\partial}{\partial\mu}\Phi_0(\lambda,\mu)=\frac12(e^{\mu-\lambda}-e^{-\mu}S_0(\lambda))>0$ for $\mu\ge0$, and $\Phi_0(\lambda,\mu)\ge\Phi_0(\lambda,0)=F(\lambda)\ge F(2K)$. In all cases of \eqref{eq:nonlin:alt} the lower limit is at least $F(2K)$.
\end{proof}

For random data as described after Definition~\ref{def:nonlin} the score is an average of scores that are at least $\sigma_t$. So the lower bounds in (c) and (d) hold for such constructions as well.

\subsection{Alternating pairings}

In Definition~\ref{def:nonlin} the symbols are values of a quadratic form at the difference of two labels. One can also use the value of an alternating bilinear form at the two labels. For one binary form and the same rule on all pairs, the lower limit is one, without any condition on the mean of the rule.

\begin{proposition}\label{prop:nonlin:pair}
Fix $C\ge0$. Let $P$ be a nondegenerate alternating form on $\F^{2d}$ with $d\ge t-C$, let $0<p<1$ and $\abs s\le\min(p,1-p)$, and let
\[
 W(x,y)=p+s(-1)^{P(x,y)}\qquad(x,y\in\F^{2d}).
\]
Then $F_t(W)\ge1-\varepsilon_C(t)$, where $\varepsilon_C(t)\to0$ depends only on $C$.
\end{proposition}
\begin{proof}
Exchanging the colours replaces $(p,s)$ by $(1-p,-s)$, so we may assume $s\ge0$. For a graph $G$ on $\{1,\dots,t\}$ let $A_G$ be its adjacency matrix over $\F$, an alternating $t\times t$ matrix, and let $k(G)$ be its number of edges. Decompose $P$ into $d$ hyperbolic planes. If $y,y'\in\F^t$ list the two coordinates of the labels in one plane, then this plane contributes $\sum_{ij\in G}(y_iy'_j+y_jy'_i)=y^TA_Gy'$ to $\sum_{ij\in G}P(x_i,x_j)$. The average of $(-1)^{y^TA_Gy'}$ is $2^{-\rk A_G}$. Let $z=s/p$ and $v=s/(1-p)$, which lie in $[0,1]$. The normalized red and blue clique probabilities are
\[
 \frac{\E\prod W(x_i,x_j)}{p^M}=\sum_Gz^{k(G)}2^{-d\,\rk A_G},\qquad
 \frac{\E\prod(1-W(x_i,x_j))}{(1-p)^M}=\sum_G(-v)^{k(G)}2^{-d\,\rk A_G}.
\]
The red sum is at least one, by the term of the empty graph. We show that the blue sum is $1+o(1)$ uniformly in $v$, $d$ and $P$. Then
\[
 F_t(W)\ge\tfrac12(1-o(1))\bigl((2p)^M+(2-2p)^M\bigr)\ge1-o(1)
\]
by convexity.

\emph{Summation over the rank.} The rank $r$ of $A_G$ is even. As in the proof of Lemma~\ref{lem:nonlin:gram}, a matrix $A_G$ of rank $r>0$ is $X^TBX$ with $B$ alternating and nonsingular of order $r$ and $X$ of size $r\times t$ and rank $r$, in $\abs{\GL_r}\ge\frac14\cdot2^{r^2}$ ways. There are at most $2^{\binom r2}$ matrices $B$. There are $2^{tr}$ matrices $X$ of this size. So the terms of rank $r$ have total absolute value at most
\[
 4\cdot2^{(t-d)r+\binom r2-r^2}\le4\cdot2^{Cr-r(r+1)/2}.
\]
This is summable over $r$. So it is enough to show that the contribution of each fixed even $r\ge2$ tends to zero uniformly. For uniform $X$ the rank is smaller than $r$ with probability at most $2^{r-t}$. So it suffices to prove for fixed $r$ and $B$ and for independent uniform $x_1,\dots,x_t\in\F^r$ that $\E(-v)^k\to0$ uniformly in $v\in[0,1]$, where $k$ is the number of pairs $i<j$ with $x_i^TBx_j=1$.

\emph{Concentration.} As in Lemma~\ref{lem:nonlin:matching}, each pair is counted with probability $\theta=\frac12(1-2^{-r})\ge\frac38$. Disjoint pairs are independent, and each pair meets fewer than $2t$ pairs, itself included. So the variance of $k$ is at most $\frac14\cdot2tM$, and that of $k/M$ is at most $1/(t-1)$. Let $\beta=v^M\in[0,1]$, so that $v^k=\beta^{k/M}$. Here $0^0=1$. For $0<\beta\le1$ and $y\ge\theta/2$ the derivative of $\beta^y$ in $y$ is at most $\sup_{x\ge0}xe^{-xy}=1/(ey)<1/\theta$ in absolute value. For $\beta=0$ the function is zero for $y>0$. Hence
\[
 \E\abs{v^k-\beta^\theta}\le\frac1\theta\,\E\Bigl|\frac kM-\theta\Bigr|+\Pr\Bigl(\frac kM<\frac\theta2\Bigr)\le\frac1{\theta\sqrt{t-1}}+\frac4{\theta^2(t-1)},
\]
which tends to zero.

\emph{Signs.} Let $\varphi(x)=\sum_{a<b}B_{ab}x_ax_b$, a quadratic form on $\F^r$ with polar form $B$. Then $k\equiv\varphi(\sum_ix_i)+\sum_i\varphi(x_i)\pmod2$. For $\xi\in\F^r$ let $c_\xi=\E_x(-1)^{\varphi(x)+\xi\cdot x}$. Squaring and using that $B$ is nonsingular gives $c_\xi^2=2^{-r}$. Expand $(-1)^{\varphi(y)}=\sum_\xi c_\xi(-1)^{\xi\cdot y}$ at $y=\sum_ix_i$. By independence
\[
 \bigl|\E(-1)^k\bigr|=\Bigl|\sum_\xi c_\xi^{t+1}\Bigr|\le2^r2^{-r(t+1)/2}=2^{-r(t-1)/2}.
\]
Therefore $\abs{\E(-v)^k}\le\E\abs{v^k-\beta^\theta}+\beta^\theta\abs{\E(-1)^k}\to0$ uniformly in $v$.
\end{proof}

The constant one in Proposition~\ref{prop:nonlin:pair} is attained for $s=0$ and $p=\frac12$. The proposition concerns a single binary form and a common rule for all pairs. We do not state a result for alternating forms over other rings.

\section{Two families of quartic forms}\label{sec:quartic}

The phases in Sections~\ref{sec:k9k11} and~\ref{sec:k12} have degree four. We ask what such phases give for large cliques when the number of coordinates on which they depend grows with the clique size. In this section we answer this for two structured families. In both of them the lower limit of the score is at least one, the value of the random colouring, provided that the number of coordinates is not much smaller than the clique size. The exact condition is in Theorem~\ref{thm:F}. We do not treat general quartic forms.

As in Section~\ref{sec:asym} let $n=t-1$ and $M=\binom t2$. The letter $t$ always denotes the clique size here, so we write the labels of the base colouring as $(u,z,w)$.

\subsection{Statement}
Let $h\colon\F^d\to\F$ be a polynomial of degree at most four. Its \emph{fourth derivative} is
\begin{equation}\label{eq:quartic:H}
 H(v_1,v_2,v_3,v_4)=\sum_{S\subseteq\{1,2,3,4\}}h\Bigl(\sum_{i\in S}v_i\Bigr).
\end{equation}
Each derivative $D_vh(x)=h(x+v)+h(x)$ lowers the degree by at least one. So the fourth-order derivative $D_{v_1}D_{v_2}D_{v_3}D_{v_4}h$ is a constant, and its value at zero is $H(v_1,\dots,v_4)$. Since $D_{v+v'}h(x)=D_vh(x)+D_{v'}h(x+v)$ and $D_vD_vh=0$, the function $H$ is additive in each argument and vanishes when two arguments are equal. It does not change when a polynomial of degree at most three is added to $h$.

For alternating bilinear forms $A,B$ on $\F^d$ let $A\wedge B$ be the sum over the six ordered splittings of the four arguments into two pairs:
\begin{equation}\label{eq:quartic:wedge}
\begin{split}
 (A\wedge B)(v_1,v_2,v_3,v_4)={}&A(v_1,v_2)B(v_3,v_4)+B(v_1,v_2)A(v_3,v_4)\\
 &+A(v_1,v_3)B(v_2,v_4)+A(v_1,v_4)B(v_2,v_3)\\
 &+B(v_1,v_3)A(v_2,v_4)+B(v_1,v_4)A(v_2,v_3).
\end{split}
\end{equation}

We use the forms of Construction~\ref{con:12}. For $x\in\F^4$ these are
\[
 \alpha(x)=x_1x_3+x_2x_4,\qquad \beta(x)=x_1x_2+x_1x_3+x_3x_4,\qquad \delta(x)=x_1x_2x_3x_4 .
\]

\begin{definition}\label{def:quartic:families}
A polynomial $h\colon\F^d\to\F$ of degree at most four belongs to \emph{family 1} or \emph{family 2} if, after an invertible linear change of coordinates, its fourth derivative $H$ is of the following kind.
\begin{enumerate}[label=(\arabic*)]
\item $d=4m$, and $H$ is the fourth derivative of
\begin{equation}\label{eq:quartic:family1}
 \sum_{i\le m}\delta(y_i)+\sum_{i<j\le m}\bigl(\alpha(y_i)\alpha(y_j)+\beta(y_i)\beta(y_j)\bigr),\qquad (y_1,\dots,y_m)\in(\F^4)^m .
\end{equation}
\item $H=A\wedge B$, where $A$ and $B$ are alternating bilinear forms on $\F^d$ such that $A$, $B$ and $A+B$ are all nonsingular.
\end{enumerate}
\end{definition}

The cubic and lower terms of $h$ are arbitrary. For $m=2$ the polynomial \eqref{eq:quartic:family1} is the phase of Construction~\ref{con:12}. We do not claim that family 1 is contained in family 2.

Here is an example for family 2. Let $j\ge2$, let $\omega_0$ be a nonsingular alternating form over the field with $2^j$ elements, regarded as a form on a vector space over $\F$, and let $\lambda_1,\lambda_2$ be elements of the field that are linearly independent over $\F$. Take $A=\tr(\lambda_1\omega_0)$ and $B=\tr(\lambda_2\omega_0)$ with the trace to $\F$. If $\lambda\ne0$ and $x\ne0$, then $y\mapsto\omega_0(x,y)$ is onto the field, so $\tr(\lambda\omega_0(x,\cdot))\ne0$. Hence $A$, $B$ and $A+B=\tr((\lambda_1+\lambda_2)\omega_0)$ are nonsingular. If $q_A$ and $q_B$ are quadratic forms with polar forms $A$ and $B$, then $h=q_Aq_B$ has fourth derivative $A\wedge B$, by the product rule explained before \eqref{eq:quartic:split}.

The constructions are as follows. Fix $K\ge0$. For each $t$ let $d=d(t)$ and $b=b(t)\ge0$ be integers, let $Q$ be a nonsingular quadratic form on $\F^{2b}$, and let $h$ belong to family 1 or family 2 on $\F^d$. The $t$ vertices have independent uniform labels $(u,z,w)\in\F^d\times\F^d\times\F^{2b}$. In addition there are extra data $\xi$, which are independent of all these labels.
\begin{enumerate}[label=(\alph*)]
\item A pair $e$ is first coloured blue if
\[
 f_e=du\cdot dz+Q(dw)+h(dz)+\tau_e
\]
equals one and red otherwise. Here the template $\tau_e\in\F$ is an arbitrary function of $\xi$.
\item Then a blue pair $e$ becomes red with probability $p_e$ and a red pair becomes blue with probability $q_e$, where $0\le p_e,q_e\le\min(1,K/M)$. The rates $p_e,q_e$ are functions of $\xi$ and of the two $z$-labels of the pair, and the coins for different pairs are independent given all labels and $\xi$.
\item Finally the rule for the pairs with $dz=0$ is replaced by an arbitrary other rule. The rule for the other pairs is not changed.
\end{enumerate}
The rates may not depend on $u$ or $w$. In the next theorem the rates $p_e,q_e$ for $dz=0$ are not used by the construction, and they may be given any values in $[0,\min(1,K/M)]$.

\setcounter{maintheorem}{5}
\begin{maintheorem}\label{thm:F}
Suppose that $c:=\max(n-d,0)\le\sqrt n/64$ for all $t$. Then for the constructions just described, as $t\to\infty$, the probability that the $t$ vertices span a monochromatic clique, multiplied by $2^{M-1}$, is equal to
\[
 \E\cosh\Bigl(\sum_e(p_e-q_e)\Bigr)+o(1).
\]
The sum is over the $M$ pairs, and the expectation is over $\xi$ and independent uniform $z$-labels. The error term is bounded by a function of $K$ and $n$ alone that tends to zero.
\end{maintheorem}

Since $\cosh x\ge1$ for all real $x$, we obtain the following consequence.

\begin{corollary}\label{cor:quartic}
Under the hypotheses of Theorem~\textup{\ref{thm:F}} the lower limit of the normalized monochromatic density is at least one. Without recolouring, that is for $p_e=q_e=0$, the density tends to one, whatever rule is used for the pairs with $dz=0$.
\end{corollary}

So these two families do not improve on the random colouring to leading order. The theorem says nothing about other quartic forms, about larger deficits $n-d$, or about rates that depend on $u$ or $w$. It is a statement about a limit and does not apply to a fixed clique size, in particular not to Construction~\ref{con:12}. It gives no lower bound for $C_t$.

The proof occupies the rest of the section. We first show that pairs with $dz=0$ do not matter. Then we expand in the rank of a binary Laplacian as in Section~\ref{sec:asym}. The term of rank zero is the main term. For the other ranks we shift the $z$-labels of suitable sets of vertices and show that the resulting bilinear form has large rank.

\subsection{Pairs with equal $z$-labels}
\begin{lemma}\label{lem:quartic:coll}
Let $\mathcal C$ be the event that $dz_e=0$ for some pair $e$. Under the hypotheses of Theorem~\textup{\ref{thm:F}}, $2^M$ times the probability that $\mathcal C$ holds and the clique is monochromatic is at most $40\,e^K M2^{-n}2^{(c+3/2)^2/2}$. This holds for every rule on the pairs with $dz=0$.
\end{lemma}
\begin{proof}
Fix $\xi$ and all labels $z_i$ and $w_i$. Let $n-a$ be the dimension of the span of the differences $z_i+z_t$. The vector $\mu=(du_e\cdot dz_e)_e\in\F^M$ is a linear function of the uniform labels $u_1,\dots,u_t$, so it is uniform on a linear subspace of $\F^M$. By Lemma~\ref{lem:signs}(a) a set $S$ of pairs satisfies $\sum_{e\in S}\mu_e=0$ identically if and only if $L_SZ=0$, where $Z$ is the $t\times d$ matrix with rows $z_i$. The matrices $L_S$ are the symmetric matrices with $L_S\mathbf 1=0$, where $\mathbf 1$ is the all-ones vector. The columns of $Z$ and $\mathbf 1$ span a space of dimension $1+(n-a)=t-a$. The symmetric matrices that annihilate it correspond to the symmetric bilinear forms on a space of dimension $a$, and there are $2^{\binom{a+1}2}$ of them. So $\mu$ is uniform on a space of dimension $M-\binom{a+1}2$.

Let $E'$ be the set of pairs with $dz_e\ne0$. For $e\notin E'$ the coordinate $\mu_e$ is zero. So $(f_e)_{e\in E'}$ is uniform on an affine space of the same dimension, and it takes each value with probability at most $2^{-M+\binom{a+1}2}$. If $f_e=0$, then $e$ becomes or remains red with probability at most one, and if $f_e=1$ with probability $p_e\le K/M$. Summing over the possible values, the conditional probability that all pairs in $E'$ are red is at most
\[
 2^{-M+\binom{a+1}2}\prod_{e\in E'}(1+p_e)\le e^K2^{-M+\binom{a+1}2}.
\]
The same bound holds for blue.

Now let the $z_i$ be random. The vectors $z_i+z_t$ with $i\le n$ are independent and uniform. Let $Z'$ be the $n\times d$ matrix with these rows. Then $a$ is the dimension of the space $\{v\in\F^n:v^TZ'=0\}$. Each space of dimension $a$ in $\F^n$ is contained in it with probability $2^{-ad}$. The number of these spaces is at most $2^{a(n-a)}/\prod_{i\ge1}(1-2^{-i})\le4\cdot2^{a(n-a)}$. Hence the dimension is equal to $a$ with probability at most $4\cdot2^{-a(a+d-n)}$. The law of $Z'$ is invariant under $\GL(n,2)$, so given its dimension the space is uniform among the spaces of that dimension. The event $\mathcal C$ means that it contains one of $M$ specified nonzero vectors. Given $a$ this has probability at most $M(2^a-1)/(2^n-1)\le M2^{a-n}$. The quantity in the lemma is therefore at most
\[
 2e^K\sum_{a\ge0}2^{\binom{a+1}2}\cdot4\cdot2^{-a(a+d-n)}M2^{a-n}\le8e^KM2^{-n}\sum_{a\ge0}2^{-a^2/2+(c+3/2)a}.
\]
Completing the square gives the factor $2^{(c+3/2)^2/2}$ and a sum of terms $2^{-(a-a_0)^2/2}$ for a real number $a_0$. For each integer $k\ge0$ at most two integers $a$ satisfy $k\le\abs{a-a_0}<k+1$. Therefore
\begin{equation}\label{eq:quartic:gauss}
 \sum_{a\in\mathbb Z}2^{-(a-a_0)^2/2}\le2\sum_{k\ge0}2^{-k^2/2}<5 .
\end{equation}
\end{proof}

Since $c\le\sqrt n/64$, the bound in Lemma~\ref{lem:quartic:coll} tends to zero, and it depends only on $K$ and $n$. We may apply the lemma to the construction and also to the construction without step (c), in which the formulas in (a) and (b) are used for all pairs. Outside $\mathcal C$ the two agree. So it suffices to prove Theorem~\ref{thm:F} without step (c), and we do this from now on.

\subsection{Rank expansion}
Let $\mathcal R$ and $\mathcal B$ be $2^M$ times the probabilities of a red and of a blue clique. We have to estimate $\frac12(\mathcal R+\mathcal B)$. With $s_e=(-1)^{f_e}$, twice the probability that $e$ is red, given all labels and $\xi$, is
\[
 (1-q_e)(1+s_e)+p_e(1-s_e)=(1-q_e+p_e)+s_e(1-q_e-p_e).
\]
We expand the product over all pairs and take the second term for the pairs in a graph $G$ on the vertex set $\{1,\dots,t\}$. Let $L$ be the Laplacian of $G$ over $\F$, and let $\sigma_e=-1$ for $e\in G$ and $\sigma_e=1$ otherwise. We average over the labels $u_i$ and $w_i$. By Lemma~\ref{lem:signs}(a) the average of $\prod_{e\in G}(-1)^{du_e\cdot dz_e}$ is one if $LZ=0$ and zero otherwise. The average $\kappa(L)$ of $\prod_{e\in G}(-1)^{Q(dw_e)}$ depends only on $L$. We have $\abs{\kappa(L)}\le1$ and $\kappa(0)=1$, and nothing else about $Q$ is needed. Hence
\begin{equation}\label{eq:quartic:expand}
 \mathcal R=\sum_L\kappa(L)\,\E\Bigl[\ind{LZ=0}\prod_e\sigma_e^{h(dz_e)+\tau_e}(1-q_e+p_e\sigma_e)\Bigr],
\end{equation}
where $L$ runs over the symmetric $t\times t$ matrices with zero row sums and $\sigma_e$ is $-1$ to the power of the entry of $L$ at $e$. The expectation is over $\xi$ and $z_1,\dots,z_t$.

As in the proof of Lemma~\ref{lem:rank}, write a matrix $L$ of rank $r$ as $X^TPX$, where $X$ is an $r\times t$ matrix of rank $r$ whose columns $x_1,\dots,x_t$ have sum zero and $P$ is a nonsingular symmetric $r\times r$ matrix. We have $r\le n$. Each $L$ has $\abs{\GL(r,2)}$ such representations, and there are $2^{nr}$ tuples $(x_i)$ with sum zero. By Lemma~\ref{lem:Ar} the number of matrices $P$ is $A_r\abs{\GL(r,2)}$, with $A_r$ as in \eqref{eq:ArSh}. Since $X^T$ is injective and $P$ is invertible, $LZ=0$ is equivalent to $XZ=0$. For fixed $X$ of rank $r$ this event has probability $2^{-dr}$. Therefore
\begin{equation}\label{eq:quartic:rank}
 \mathcal R=\sum_{r=0}^n2^{(n-d)r}A_r\,\E\Bigl[\mathbf 1_{\mathrm{span}}\,\kappa(X^TPX)\prod_e\sigma_e^{h(dz_e)+\tau_e}(1-q_e+p_e\sigma_e)\Bigr].
\end{equation}
In \eqref{eq:quartic:rank} the matrix $P$ is uniform among the nonsingular symmetric matrices, $(x_1,\dots,x_t)$ is uniform among the tuples in $\F^r$ with sum zero, and $\mathbf 1_{\mathrm{span}}$ indicates that the $x_i$ span $\F^r$. Given $X$, the matrix $Z$ is uniform on the solutions of $XZ=0$. The matrix $P$, the pair $(X,Z)$ and the data $\xi$ are independent. The number $\mathcal B$ is given by the same formula with $p$ and $q$ exchanged and each $\tau_e$ replaced by $\tau_e+1$.

\emph{Rank zero.} For $r=0$ all $\sigma_e$ are one, and the term is $\E\prod_e(1-q_e+p_e)$ with independent uniform $z_i$. Here $\abs{p_e-q_e}\le K/M$, and $\abs{\log(1+x)-x}\le x^2$ for $\abs x\le\frac12$. So for $M\ge2K$ the product is $\exp(\sum_e(p_e-q_e)+\epsilon)$ with $\abs\epsilon\le K^2/M$. In $\mathcal B$ the sign of the sum is reversed. As $\abs{\sum_e(p_e-q_e)}\le K$, the terms of rank zero contribute
\[
 \E\cosh\Bigl(\sum_e(p_e-q_e)\Bigr)+O_K(1/M)
\]
to $\frac12(\mathcal R+\mathcal B)$. It remains to show that the ranks $r\ge1$ contribute $o(1)$ to $\mathcal R$. The proof for $\mathcal B$ is the same.

\emph{Total weight.} The product in \eqref{eq:ArSh} gives $A_r\le\frac32\cdot2^{-r(r-1)/2}$. With \eqref{eq:quartic:gauss} and $c\le\sqrt n/64$ we obtain
\begin{equation}\label{eq:quartic:weight}
 \sum_{r\ge0}A_r2^{cr}\le\tfrac{15}2\cdot2^{(c+1/2)^2/2}\le\tfrac{15}2\cdot2^{c^2+1/4}\le9\cdot2^{n/4096}.
\end{equation}

\emph{Large rank.} The product in \eqref{eq:quartic:rank} is at most $\prod_e(1+p_e)\le e^K$ in absolute value. For $r>\sqrt n\ge4$ we have
\[
 -\frac{r(r-1)}2+cr\le-r\Bigl(\frac{\sqrt n}2-\frac12-\frac{\sqrt n}{64}\Bigr)\le-\frac{r\sqrt n}4 .
\]
So the ranks $r>\sqrt n$ contribute at most $\frac32e^K\sum_{r>\sqrt n}2^{-r\sqrt n/4}\le3e^K2^{-n/4}$.

\emph{Expansion in the rates.} Now let $1\le r\le\sqrt n$. Put $\rho_e=p_e\sigma_e-q_e$, so that $\abs{\rho_e}\le2K/M$, and expand
\[
 \prod_e(1-q_e+p_e\sigma_e)=\sum_D\prod_{e\in D}\rho_e
\]
over the sets $D$ of pairs. The terms with $\abs D=j$ add up to at most $\binom Mj(2K/M)^j\le(2K)^j/j!$ in absolute value. The sum of these bounds over $j>n/32$ is at most $2^{-n}$ if $n$ is large in terms of $K$. By \eqref{eq:quartic:weight} the sets $D$ with more than $n/32$ pairs contribute at most $9\cdot2^{n/4096-n}$ to $\mathcal R$. For the other sets we use the following estimate.

\begin{proposition}\label{prop:quartic:decay}
Let $n\ge2^{18}$, $d\ge n-\sqrt n/64$ and $1\le r\le\sqrt n$. Let $h$ belong to family 1 or family 2. Fix a nonsingular symmetric $r\times r$ matrix $P$, a value of $\xi$, and a set $D$ of at most $n/32$ pairs. Then
\[
 \Bigl|\E\Bigl[\mathbf 1_{\mathrm{span}}\,\kappa(X^TPX)\prod_e\sigma_e^{h(dz_e)+\tau_e}\prod_{e\in D}\rho_e\Bigr]\Bigr|\le4\Bigl(\frac{2K}M\Bigr)^{\abs D}2^{-n/512},
\]
where the expectation is over $X$ and $Z$.
\end{proposition}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:F}} from Proposition~\textup{\ref{prop:quartic:decay}}]
Sum the bound over all $D$ with at most $n/32$ pairs and then over $1\le r\le\sqrt n$. By \eqref{eq:quartic:weight} the contribution to $\mathcal R$ is at most
\[
 4e^{2K}2^{-n/512}\cdot9\cdot2^{n/4096}=36\,e^{2K}2^{-7n/4096},
\]
which tends to zero. All other errors were estimated above. Each of them is bounded by a function of $K$ and $n$ that tends to zero.
\end{proof}

\subsection{Shifts of the labels}
We now prove Proposition~\ref{prop:quartic:decay}. Let $\ell=\lfloor n/(256r)\rfloor$. Since $n\ge2^{18}$ and $r\le\sqrt n$, we have $\ell\ge1$.

\begin{lemma}\label{lem:quartic:sets}
In the situation of Proposition~\textup{\ref{prop:quartic:decay}} there is a set $R\subseteq\{1,\dots,n\}$, which depends only on $D$, with the following property. With probability at least $1-2\cdot2^{-n/32}$ over $X$, the columns $x_i$, $i\in R$, span $\F^r$, and there are disjoint sets $I_0,I_1,\dots,I_\ell\subseteq\{1,\dots,n\}\setminus R$, determined by $X$ and $D$ and containing no endpoint of a pair in $D$, such that for each $k$
\[
 \sum_{i\in I_k}x_i=0\qquad\text{and the vectors }x_i,\ i\in I_k,\text{ span }\F^r .
\]
\end{lemma}
\begin{proof}
The columns $x_1,\dots,x_n$ are independent and uniform. The pairs in $D$ have at most $n/16$ endpoints. Among the other indices in $\{1,\dots,n\}$ choose a set $R$ of size $\lfloor n/8\rfloor$ by a rule that depends only on $D$. Uniform columns indexed by $R$ fail to span $\F^r$ with probability at most $2^r2^{-\lfloor n/8\rfloor}$, by the union bound over the nonzero functionals that could vanish on all of them.

At least $n-\frac n{16}-\frac n8=\frac{13n}{16}$ indices remain. Choose among them $g=\lfloor n/(32r)\rfloor$ disjoint groups of $16r$ indices, and divide each group into two halves of $8r$ indices. Call a group \emph{good} if the columns in each half span $\F^r$. A group is not good with probability at most $2\cdot2^{r-8r}=2^{1-7r}$. In a good group some subset of the second half has the same column sum as the whole first half, because the second half spans. The union of the first half and such a subset spans $\F^r$ and has column sum zero. So we need $\ell+1$ good groups.

We have $g\ge8\ell$ and $\ell+1\le2\ell\le g/4$. If there are fewer than $\ell+1$ good groups, then at least $g/2$ groups are not good. The probability of this is at most
\[
 2^g\bigl(2^{1-7r}\bigr)^{g/2}=2^{-(7r-3)g/2}\le2^{-2rg}\le2^{-n/16+2r},
\]
since $rg\ge n/32-r$. For $n\ge2^{18}$ we have $r\le\sqrt n\le n/512$. So this probability and the probability $2^{r-\lfloor n/8\rfloor}$ are both at most $2^{-n/32}$.
\end{proof}

Fix $X$ for which the conclusion of Lemma~\ref{lem:quartic:sets} holds. In particular $X$ spans. For given $z_i$ with $i\notin R$ the equation $XZ=0$ is a system of linear equations for the $z_i$ with $i\in R$, and the number of its solutions does not depend on the given values, because the $x_i$ with $i\in R$ span. Hence the $z_i$ with $i\notin R$ are independent and uniform given $X$.

Let $I_0,\dots,I_\ell$ be the sets in the lemma, and fix $1\le\ell'\le\ell$. Let $s,s_1,\dots,s_{\ell'}$ be independent uniform vectors in $\F^d$, independent of $Z$. Add $s$ to $z_i$ for all $i\in I_0$, and add $s_k$ to $z_i$ for all $i\in I_k$, $1\le k\le\ell'$. Since the columns in each set have sum zero, the equation $XZ=0$ is preserved. So the shift maps the solution space to itself and preserves the law of $Z$. We may therefore average over the shifts first, for fixed $Z$.

The factors $\rho_e$ with $e\in D$ do not change, because they depend only on $\xi$, $X$, $P$ and the $z$-labels of the endpoints of $e$, and these labels are not shifted. The factors $\kappa(X^TPX)$ and $\sigma_e^{\tau_e}$ do not depend on $Z$. So we have to average the sign $(-1)^\Psi$ with
\[
 \Psi=\sum_{i<j}G_{ij}\,h(z_i+z_j),\qquad G_{ij}=x_i^TPx_j,
\]
where $z_i,z_j$ are the shifted labels. A term of $\Psi$ depends on both $s$ and some $s_k$ only if one index is in $I_0$ and the other one is in $I_k$. These terms are $G_{ij}h(z_i+z_j+s+s_k)$ with the original labels $z_i,z_j$. By \eqref{eq:quartic:H}, applied to the vectors $z_i,z_j,s,s_k$,
\[
 h(z_i+z_j+s+s_k)=H(z_i,z_j,s,s_k)+\sum_Sh(v_S),
\]
where $S$ runs over the proper subsets of these four vectors and $v_S$ is the sum of the vectors in $S$. A subset without $s_k$ gives a function of $s$, and a subset without $s$ gives a function of $s_k$. For a subset without $z_i$ the sum over $i\in I_0$ is zero, because $\sum_{i\in I_0}G_{ij}=\bigl(\sum_{i\in I_0}x_i\bigr)^TPx_j=0$. For a subset without $z_j$ the sum over $j\in I_k$ is zero for the same reason. Hence
\begin{equation}\label{eq:quartic:mixed}
 \Psi=\varphi(s)+\varphi'(s_1,\dots,s_{\ell'})+\sum_{k=1}^{\ell'}\Theta_k(s,s_k),\qquad
 \Theta_k(s,s_k)=\sum_{i\in I_0}\sum_{j\in I_k}G_{ij}H(z_i,z_j,s,s_k),
\end{equation}
with functions $\varphi,\varphi'$ that depend on $X$, $P$ and $Z$. Let $x_{pi}$ be the entries of $X$ and put
\[
 U_p=\sum_{i\in I_0}x_{pi}z_i,\qquad V_{kp}=\sum_{q=1}^rP_{pq}\sum_{j\in I_k}x_{qj}z_j\qquad(1\le p\le r).
\]
Since $H$ is additive in each argument,
\begin{equation}\label{eq:quartic:Theta}
 \Theta_k(s,s')=\sum_{p=1}^rH(U_p,V_{kp},s,s').
\end{equation}
The columns $x_i$ with $i\in I_0$ span $\F^r$, so the linear map $(z_i)_{i\in I_0}\mapsto(U_1,\dots,U_r)$ is onto. The same holds for each $I_k$, and $P$ is invertible. As the sets are disjoint and do not meet $R$, it follows that, given $X$, all vectors $U_p$ and $V_{kp}$ are independent and uniform in $\F^d$.

Let $\Theta$ be the bilinear form $\Theta(s,(s_1,\dots,s_{\ell'}))=\sum_k\Theta_k(s,s_k)$ on $\F^d\times\F^{d\ell'}$. We claim that
\begin{equation}\label{eq:quartic:CS}
 \bigl|\E_{s,s_1,\dots,s_{\ell'}}(-1)^\Psi\bigr|\le2^{-\rk(\Theta)/2}.
\end{equation}
To see this, write $\mathbf s=(s_1,\dots,s_{\ell'})$ and let $\mathbf s'$ be an independent copy. By the Cauchy--Schwarz inequality the square of the left side is at most
\[
 \E_s\bigl|\E_{\mathbf s}(-1)^{\varphi'(\mathbf s)+\Theta(s,\mathbf s)}\bigr|^2
 =\E_{\mathbf s,\mathbf s'}(-1)^{\varphi'(\mathbf s)+\varphi'(\mathbf s')}\,\E_s(-1)^{\Theta(s,\mathbf s+\mathbf s')} .
\]
The inner average is one if $\Theta(\cdot,\mathbf s+\mathbf s')=0$ and zero otherwise. So the right side is at most the probability that a uniform vector lies in a space of codimension $\rk(\Theta)$, which is $2^{-\rk(\Theta)}$.

We combine Lemma~\ref{lem:quartic:sets}, \eqref{eq:quartic:CS} and $\abs{\rho_e}\le2K/M$. The left side in Proposition~\ref{prop:quartic:decay} is at most
\begin{equation}\label{eq:quartic:reduce}
 \Bigl(\frac{2K}M\Bigr)^{\abs D}\Bigl(2\cdot2^{-n/32}+\max_X\E\,2^{-\rk(\Theta)/2}\Bigr),
\end{equation}
where the maximum is over the $X$ allowed by the lemma and the expectation is over independent uniform vectors $U_p,V_{kp}$ in $\F^d$. An invertible linear change of coordinates of $\F^d$ preserves the law of these vectors and the rank of $\Theta$. So we may assume that $H$ is one of the two forms in Definition~\ref{def:quartic:families} without a change of coordinates. It remains to show that the expectation in \eqref{eq:quartic:reduce} is at most $2\cdot2^{-n/512}$.

We will use that $n\ge2^{18}$ implies $r\le\sqrt n\le n/512$ and $d\ge n-\sqrt n/64\ge\frac{63}{64}n$.

\subsection{Family 1}
Here we take $\ell'=1$ and write $V_p=V_{1p}$, so that $\Theta(s,s')=\sum_pH(U_p,V_p,s,s')$.

We first compute $H$. Let $\dot\alpha,\dot\beta$ be the polar forms of $\alpha,\beta$ on $\F^4$:
\begin{align*}
 \dot\alpha(x,y)&=x_1y_3+x_3y_1+x_2y_4+x_4y_2,\\
 \dot\beta(x,y)&=x_1y_2+x_2y_1+x_1y_3+x_3y_1+x_3y_4+x_4y_3 .
\end{align*}
For $v=(v_1,\dots,v_m)\in(\F^4)^m$ put $\dot\alpha_i(v,v')=\dot\alpha(v_i,v'_i)$ and $\dot\beta_i(v,v')=\dot\beta(v_i,v'_i)$, and let $A=\sum_i\dot\alpha_i$ and $B=\sum_i\dot\beta_i$. For functions $f,g$ on $\F^d$ we have $D_v(fg)=D_vf\cdot g+f\cdot D_vg+D_vf\cdot D_vg$. So a fourth derivative of a product of two quadratic polynomials is a sum of products in which each of the four directions is applied to at least one factor. A factor vanishes when more than two directions are applied to it. So only the six terms remain in which two directions are applied to one factor and the other two to the other factor. Hence the fourth derivative of $\alpha(y_i)\alpha(y_j)$ is $\dot\alpha_i\wedge\dot\alpha_j$, and similarly for $\beta$. In the same way the fourth derivative of $\delta(y_i)$ is the sum over the $24$ ways to apply the four directions to the four linear factors. This is the determinant $\mathrm{vol}_i$ of the four vectors in block $i$. For an alternating form $f$ let
\begin{equation}\label{eq:quartic:split}
 S(f)(v_1,v_2,v_3,v_4)=f(v_1,v_2)f(v_3,v_4)+f(v_1,v_3)f(v_2,v_4)+f(v_1,v_4)f(v_2,v_3).
\end{equation}
Expanding $S(\sum_i\dot\alpha_i)$ gives $\sum_iS(\dot\alpha_i)+\sum_{i<j}\dot\alpha_i\wedge\dot\alpha_j$. So the fourth derivative of \eqref{eq:quartic:family1} is
\begin{equation}\label{eq:quartic:H1}
 H=S(A)+S(B)+\sum_{i=1}^m\bigl(\mathrm{vol}_i+S(\dot\alpha_i)+S(\dot\beta_i)\bigr).
\end{equation}

Let $e_{ij}$ be the unit vector for coordinate $j$ of block $i$, and consider the $m\times m$ matrix
\[
 N=\bigl(\Theta(e_{i1},e_{i'4})\bigr)_{1\le i,i'\le m},
\]
whose rank is at most $\rk(\Theta)$. Neither $\dot\alpha$ nor $\dot\beta$ pairs coordinate $1$ with coordinate $4$, so $A(e_{i1},e_{i'4})=B(e_{i1},e_{i'4})=0$ for all $i,i'$. Therefore $S(A)$ and $S(B)$ contribute to $N$ only the terms
\begin{align*}
 \sum_p\bigl(&A(U_p,e_{i1})A(V_p,e_{i'4})+A(U_p,e_{i'4})A(V_p,e_{i1})\\
 &+B(U_p,e_{i1})B(V_p,e_{i'4})+B(U_p,e_{i'4})B(V_p,e_{i1})\bigr).
\end{align*}
Each summand is a matrix of rank at most one, so this is a matrix of rank at most $4r$. The remaining sum in \eqref{eq:quartic:H1} contributes a diagonal matrix, because its $i$-th term vanishes unless all four arguments have a nonzero component in block $i$.

We compute the diagonal entries. Let $x,y\in\F^4$ be the components of $U_p,V_p$ in block $i$, and let $e_1,e_4$ be unit vectors in $\F^4$. The three terms are
\begin{align*}
 \mathrm{vol}(x,y,e_1,e_4)&=x_2y_3+x_3y_2,\\
 S(\dot\alpha)(x,y,e_1,e_4)&=\dot\alpha(x,e_1)\dot\alpha(y,e_4)+\dot\alpha(x,e_4)\dot\alpha(y,e_1)=x_3y_2+x_2y_3,\\
 S(\dot\beta)(x,y,e_1,e_4)&=\dot\beta(x,e_1)\dot\beta(y,e_4)+\dot\beta(x,e_4)\dot\beta(y,e_1)\\
 &=(x_2+x_3)y_3+x_3(y_2+y_3)=x_2y_3+x_3y_2 .
\end{align*}
Their sum is $x_2y_3+x_3y_2$. So the diagonal entry of block $i$ is the sum over $p\le r$ of such expressions, that is, a sum of $2r$ products of independent uniform bits. It is equal to one with probability $\frac12(1-4^{-r})\ge\frac38>\frac14$. The entries for different blocks are independent, because they involve different coordinates of the vectors $U_p,V_p$.

Let $Y$ be the number of diagonal entries equal to one. Then $\E2^{-Y}\le(1-\frac14\cdot\frac12)^m=(7/8)^m$. By Markov's inequality and $m=d/4$,
\[
 \Pr\Bigl(Y<\frac d{32}\Bigr)\le2^{m/8}\Bigl(\frac78\Bigr)^m=\Bigl(2^{1/8}\cdot\frac78\Bigr)^{d/4}.
\]
An exact computation gives $\bigl(2^{1/8}\cdot\frac78\bigr)^{512}=2^{64}(7/8)^{512}<2^{-34}$. Raising this to the power $d/2048$ shows that the probability is at most $2^{-17d/1024}$. This is at most $2^{-n/512}$ because $d\ge\frac{63}{64}n\ge\frac2{17}n$. If $Y\ge d/32$, then
\[
 \rk(\Theta)\ge\rk(N)\ge\frac d{32}-4r\ge\frac{63n}{2048}-\frac{4n}{512}\ge\frac n{64}.
\]
Hence $\E2^{-\rk(\Theta)/2}\le2^{-n/512}+2^{-n/128}\le2\cdot2^{-n/512}$. This proves Proposition~\ref{prop:quartic:decay} for family 1.

\subsection{Family 2}
Here we take $\ell'=\ell$. By \eqref{eq:quartic:wedge} and \eqref{eq:quartic:Theta},
\begin{equation}\label{eq:quartic:Theta2}
\begin{split}
 \Theta_k(s,s')=C_k(s,s')+\sum_{p=1}^r\bigl(&A(U_p,s)B(V_{kp},s')+A(U_p,s')B(V_{kp},s)\\
 &+B(U_p,s)A(V_{kp},s')+B(U_p,s')A(V_{kp},s)\bigr),
\end{split}
\end{equation}
where
\[
 C_k=\Bigl(\sum_pA(U_p,V_{kp})\Bigr)B+\Bigl(\sum_pB(U_p,V_{kp})\Bigr)A .
\]
So $C_k$ is one of the forms $0$, $A$, $B$, $A+B$.

Let $\mathcal E$ be the event that the $2r(\ell+1)$ linear functionals
\[
 A(U_p,\cdot),\quad B(U_p,\cdot),\quad A(V_{kp},\cdot),\quad B(V_{kp},\cdot)\qquad(1\le p\le r,\ 1\le k\le\ell)
\]
on $\F^d$ are linearly independent. Consider a nontrivial linear combination of them. For some vector $v$ among the $U_p$ and $V_{kp}$ the coefficients of $A(v,\cdot)$ and $B(v,\cdot)$ are not both zero, so $v$ contributes $C(v,\cdot)$ with $C\in\{A,B,A+B\}$. This form is nonsingular and $v$ is uniform, so $C(v,\cdot)$ is a uniform functional. It is independent of the contributions of the other vectors. So the combination is a uniform functional and vanishes with probability $2^{-d}$. The union bound gives
\[
 \Pr(\mathcal E^c)\le2^{2r(\ell+1)-d}\le2^{n/128+2n/512-63n/64}\le2^{-n/2}.
\]

We bound $\rk(\Theta)$ on the event $\mathcal E$. Suppose first that $C_k\ne0$ for some $k$. Then $C_k$ has rank $d$. The sum in \eqref{eq:quartic:Theta2} has rank at most $4r$, so
\[
 \rk(\Theta)\ge\rk(\Theta_k)\ge d-4r\ge\frac n2 .
\]

Suppose now that $C_k=0$ for all $k$. Let $\mathcal K_k$ be the set of all $s'\in\F^d$ with $A(V_{kp},s')=B(V_{kp},s')=0$ for all $p\le r$. For $s'\in\mathcal K_k$ the formula \eqref{eq:quartic:Theta2} becomes
\[
 \Theta_k(\cdot,s')=\sum_{p=1}^r\bigl(A(U_p,s')B(V_{kp},\cdot)+B(U_p,s')A(V_{kp},\cdot)\bigr).
\]
On $\mathcal E$ no nontrivial combination of the functionals $A(U_p,\cdot),B(U_p,\cdot)$ lies in the span of the functionals that define $\mathcal K_k$. So their restrictions to $\mathcal K_k$ are linearly independent, and the vector $(A(U_p,s'),B(U_p,s'))_{p\le r}$ takes all values in $\F^{2r}$ as $s'$ runs over $\mathcal K_k$. Hence the functionals $\Theta_k(\cdot,s')$ with $s'\in\mathcal K_k$ are exactly the elements of the span of the $2r$ functionals $A(V_{kp},\cdot),B(V_{kp},\cdot)$, $p\le r$. On $\mathcal E$ the functionals for all $k$ and $p$ together are linearly independent. The rank of $\Theta$ is the dimension of the span of all $\Theta_k(\cdot,s')$ with $k\le\ell$ and $s'\in\F^d$. Therefore
\[
 \rk(\Theta)\ge2r\ell\ge2r\Bigl(\frac n{256r}-1\Bigr)=\frac n{128}-2r\ge\frac n{128}-\frac{2n}{512}=\frac n{256}.
\]

In both cases $2^{-\rk(\Theta)/2}\le2^{-n/512}$ on $\mathcal E$. We obtain $\E2^{-\rk(\Theta)/2}\le2^{-n/512}+2^{-n/2}\le2\cdot2^{-n/512}$. This completes the proof of Proposition~\ref{prop:quartic:decay} and of Theorem~\ref{thm:F}.\qed

\section{Random phases}\label{sec:randomphase}

Averages over random phases give upper bounds for $C_k$ when $k$ is small, in \cite{EriARR12} and in Section~\ref{sec:high}. In this section we show that for large $k$ a typical phase of this kind gives a normalized density of at least $1-o(1)$, so that asymptotically it does not improve on the uniformly random colouring, even if the recolouring rates are chosen after the phase is known. Theorem~\ref{thm:G} treats one common rate. Theorem~\ref{thm:randomphase:cut} allows two rates on the two sides of a hyperplane, and Theorem~\ref{thm:randomphase:five} allows recolouring in both directions, governed by at most five binary projections of $z$.

\subsection{Setting and results}
Let $k\ge2$ and $d\ge0$ be integers and put
\[
 n=k-1,\qquad M=\binom k2=\frac{kn}2,\qquad \varepsilon=2^{-k/16},\qquad \Phi(p)=\tfrac12\bigl((1-p)^M+(1+p)^M\bigr).
\]
Vertices carry independent labels $(u,z,t,a,x)$. Here $u,z$ are uniform in $\F^d$, $t$ is uniform in $\F^2$, $a$ has an arbitrary law on a set of at most eight symbols, and $x$ has an arbitrary law on a finite set. The label $x$ may be absent. The phase $h$ has $h(0)=0$, and its values at the $2^d-1$ nonzero points are independent fair bits. It is drawn once and used for all pairs. The base colouring makes a pair blue if
\[
 f=du\cdot dz+\ind{dt\ne0}+h(dz)
\]
equals one, and red otherwise. We then recolour pairs with $dz\ne0$ by independent coins with stated probabilities. For pairs with $dz=0$ we allow any final red probability that is a symmetric function of the two labels, subject to one condition: a pair with equal $(z,t,a)$ is red with probability one. We call such a rule for $dz=0$ \emph{admissible}. It may depend on $h$ and on the other recolouring rates. We write $F_h$ for the normalized density $F_k$ of the resulting graphon.

The graphons of Construction~\ref{con:random} are of this form, with $a$ the uniform label in $V(C_5)$. The rule there for $dz=0$ is admissible because a vertex of $C_5$ is not adjacent to itself.

\setcounter{maintheorem}{6}
\begin{maintheorem}\label{thm:G}
Let $k\ge1024$ and let $d\ge0$ be an integer. There is a set of phases $h$ of probability at least $1-2^{-k/16}$ on which the following holds simultaneously for all $p\in[0,1]$ and all admissible rules for $dz=0$, where red pairs with $dz\ne0$ become blue with probability $p$ and blue pairs with $dz\ne0$ are unchanged.
\begin{enumerate}[label=(\roman*)]
\item $F_h\ge1-2\varepsilon$. If $d<k/2-5$, then $F_h\ge1$, and this holds for every $h$.
\item If $d\ge k/2-5$, then $F_h\ge(1-2\varepsilon)\Phi(p)$.
\item If $d\ge n-\sqrt n$, then $\abs{F_h/\Phi(p)-1}\le2\varepsilon$.
\end{enumerate}
For a fixed rate and a fixed admissible rule the mean satisfies $\E_hF_h\ge(1-\varepsilon)\Phi(p)$ if $d\ge k/2-5$, and $\abs{\E_hF_h/\Phi(p)-1}\le\varepsilon$ if $d\ge n-\sqrt n$. With infima over all rates and admissible rules,
\begin{equation}\label{eq:randomphase:means}
 1-3\varepsilon\le\inf_d\E_h\inf F_h\le\inf_d\inf\E_hF_h\le1+\varepsilon .
\end{equation}
\end{maintheorem}

In particular the rate $q$ in Construction~\ref{con:random} is covered simultaneously for all $q$. The factor $\Phi(p)$ is at least one and increases with $p$, so in the range of (iii), and for $h$ in the set of the theorem, recolouring at rate $p$ lowers $F_h$ by at most $4\varepsilon$ compared with $p=0$. If $k\to\infty$ with $d\ge n-\sqrt n$ and $Mp\to\lambda\in[0,\infty)$, then $\Phi(p)\to\cosh\lambda$, and this is the limit of the means.

\begin{theorem}[Cuts chosen after the phase]\label{thm:randomphase:cut}
Let $k\ge1024$ and let $d\ge0$ be an integer. With probability at least $1-2^{-k/16}$ over $h$ we have $F_h\ge1-2^{1-k/16}$ simultaneously for all linear functionals $\ell\colon\F^d\to\F$, all $p_0,p_1\in[0,1]$ and all admissible rules for $dz=0$, where red pairs with $dz\ne0$ become blue with probability $p_{\ell(dz)}$ and blue pairs with $dz\ne0$ are unchanged. The same holds if instead blue pairs with $dz\ne0$ become red with probability $p_{\ell(dz)}$ and red pairs with $dz\neq0$ are unchanged.

The functions $\ell(dz)$ may be replaced by any family, fixed independently of $h$, of at most $2^d$ symmetric functions with values in $\{0,1\}$ of the labels $(z,t,a,x)$ of the two ends of a pair.
\end{theorem}

\begin{theorem}[Both directions on five projections]\label{thm:randomphase:five}
Let $a$ and $x$ be uniform on their sets of values, and let $x$ take at most $m$ values. There are $k_0(m)$ and a function $\eta_m(k)$ with $\eta_m(k)\to0$ as $k\to\infty$, neither depending on $d$, such that for every $k\ge k_0(m)$ and every integer $d\ge0$ the following holds with probability at least $1-2^{-k/16}$ over $h$.

Let $P\colon\F^d\to\F^5$ be any linear map, and call $(Pz,t,a,x)$ the type of a vertex. For every unordered pair $\{i,j\}$ of types let $\alpha_{ij},\beta_{ij}\in[0,1]$ be arbitrary. Let a pair with $dz\ne0$ and types $i,j$ be finally red with probability $\alpha_{ij}$ if it was red and with probability $\beta_{ij}$ if it was blue, and use any admissible rule for $dz=0$. Then $F_h\ge1-\eta_m(k)$. All these choices may depend on $h$. If $d\ge k/2-5$, the rule for $dz=0$ need not be admissible.

Moreover $\inf_d\E_h[\inf F_h]\to1$ as $k\to\infty$ with $m$ fixed, where the inner infimum is over all these choices.
\end{theorem}

\begin{remark}\label{rem:randomphase:scope}
Theorems~\ref{thm:G} and~\ref{thm:randomphase:cut} start at $k=1024$. They say nothing about $13\le k\le16$, where the means in Section~\ref{sec:high} are well below one. The threshold $k_0(m)$ in Theorem~\ref{thm:randomphase:five} is much larger, because the proof uses a union bound over type counts for up to $1024m$ types. We did not try to find the smallest $k$ for which these statements hold.

The probability in each theorem refers to one $d$ at a time. The theorems concern typical phases. They give no lower bound for a phase chosen for its structure, and hence none for $C_k$.
\end{remark}

\subsection{Small dimensions and the good event}
\begin{lemma}\label{lem:randomphase:small}
Let $k\ge3$ and $d<k/2-5$. If all pairs with equal $(z,t,a)$ are red, then $F_h\ge1$ for every $h$.
\end{lemma}
\begin{proof}
Let $\pi_i$ be the probabilities of the at most eight values of $a$. By convexity $\sum_i\pi_i^k\ge8^{1-k}=2^{-3n}$. Hence all $k$ vertices have the same $(z,t,a)$ with probability at least $2^{-dn-2n-3n}=2^{-(d+5)n}$, and then all pairs are red. The red cliques therefore contribute at least $2^{M-1-(d+5)n}$ to $F_h$. The exponent equals $n(k/2-5-d)-1$. Since $k/2-5-d$ is a positive multiple of $1/2$, this is at least $n/2-1\ge0$.
\end{proof}

From now on let $d\ge k/2-5$. Let $z_1,\dots,z_k$ be the $z$-labels of the $k$ vertices, and write $dz_e$ for the difference on a pair $e$ of vertices. Let $\mathcal G$ be the event that the $M$ differences $dz_e$ are nonzero and pairwise distinct. The sum of the differences of two distinct pairs is a nontrivial linear combination of the $z_i$, so it is uniform in $\F^d$. A union bound gives, for $k\ge1024$,
\begin{equation}\label{eq:randomphase:good}
 1-\Pr(\mathcal G)\le\Bigl(M+\binom M2\Bigr)2^{-d}\le M^22^{-d}\le\varepsilon .
\end{equation}
The last step holds since $M^2\le k^4/4$ and $k^42^{3-k/2}\le2^{-k/16}$. At $k=1024$ this reads $43\le448$ in the exponents, and the inequality persists for larger $k$.

\subsection{A second moment bound}
Let $Z$ be the $k\times d$ matrix with rows $z_1,\dots,z_k$. For a set $D$ of pairs of vertices let $L_D$ be its Laplacian over $\F$, as in Lemma~\ref{lem:signs}. Thus $L_D=\sum_{e\in D}w_ew_e^T$, where $w_e\in\F^k$ is the indicator vector of the two ends of $e$. Put
\[
 \sigma_h(D)=(-1)^{\sum_{e\in D}(h(dz_e)+\ind{dt_e\ne0})} .
\]
By Lemma~\ref{lem:signs}(a), averaging $(-1)^{\sum_{e\in D}f_e}$ over the labels $u$ gives $\sigma_h(D)$ if $L_DZ=0$, and zero otherwise.

The following lemma is used with three different ways of grouping the sets $D$. Let $P$ be a linear map from $\F^d$ onto $\F^g$, where $g=0$ is allowed. Let $\mathcal T$ be an event of positive probability that is determined by the $k$ reduced labels $(Pz_i,t_i,a_i,x_i)$. Let $\kappa$ be a function with finitely many values, defined for every nonempty $D$ and every choice of the labels $(z_i,t_i,a_i,x_i)$ of the $k$ vertices. It must not depend on $h$ or on the labels $u$. For each value $c$ of $\kappa$ let
\begin{equation}\label{eq:randomphase:U}
 U_c=\E\Bigl[1_{\mathcal G}\sum_{\substack{D\ne\emptyset,\ L_DZ=0\\ \kappa(D)=c}}\sigma_h(D)\Bigm|\mathcal T\Bigr],
\end{equation}
where the expectation is over the labels and $h$ is fixed.

\begin{lemma}\label{lem:randomphase:second}
In this situation
\begin{equation}\label{eq:randomphase:second}
 \E_h\sum_cU_c^2\le8\sum_{s=5}^{n}\sum_{r=1}^{s}M^{3s}\,2^{sr-r(r-1)/2-(d-g)(s+r)} .
\end{equation}
\end{lemma}
\begin{proof}
Write $U_c^2$ with two independent copies of the labels, both conditioned on $\mathcal T$. Primes denote the second copy. This gives a sum over pairs $(D,D')$. On $\mathcal G$ and $\mathcal G'$ the differences $dz_e$, $e\in D$, are distinct and nonzero, and so are the $dz'_e$, $e\in D'$. Hence the average over $h$ of the product of the phase signs is one if
\begin{equation}\label{eq:randomphase:same}
 \{dz_e:e\in D\}=\{dz'_e:e\in D'\},
\end{equation}
and zero otherwise. For given labels each pair $(D,D')$ occurs for at most one $c$. Therefore the left side of \eqref{eq:randomphase:second} is at most the expected number of pairs $(D,D')$ of nonempty sets with \eqref{eq:randomphase:same}, $L_DZ=0$ and $L_{D'}Z'=0$, counted only on $\mathcal G\cap\mathcal G'$.

\emph{Degrees.} Suppose that $\mathcal G$ holds and $L_DZ=0$. The row of vertex $i$ says that $\sum_{j:ij\in D}(z_i+z_j)=0$. If $i$ had degree one, one difference would vanish. If it had degree two, its two neighbours would have equal $z$. If it had degree three or four, four distinct vertices would have $z$-labels with sum zero, so two distinct pairs would have equal differences. All this is excluded on $\mathcal G$. So every vertex that meets $D$ has degree at least five, a component of $D$ with an edge has at least six vertices, and a maximal forest in $D$ has $s\ge5$ edges. Clearly $s\le n$.

\emph{Counting.} Let $s$ and $s'$ be the sizes of maximal forests in $D$ and $D'$. By symmetry we may assume $s\le s'$ at the cost of a factor two. Let $r=\rk L_D$. The off-diagonal entries of $L_D$ are the indicators of $D$, so $L_D$ determines $D$ and $r\ge1$. Choose a maximal forest in $D$, which can be done in at most $M^s$ ways, and let $B$ be the $k\times s$ matrix with columns $w_e$ for its edges $e$. These columns are independent. For each $e\in D$ the vector $w_e$ is the sum of the columns on the forest path joining the ends of $e$. Hence $L_D=BHB^T$ with a symmetric $s\times s$ matrix $H$, and $\rk H=r\le s$. To choose $H$, choose its radical and then a form on the quotient. The number of symmetric $H$ of rank $r$ is therefore at most
\[
 2^{r(r+1)/2}\prod_{i=0}^{r-1}\frac{2^{s-i}-1}{2^{r-i}-1}\le\frac{2^{r(r+1)/2+r(s-r)}}{\prod_{i\ge1}(1-2^{-i})}\le4\cdot2^{sr-r(r-1)/2},
\]
since $\prod_{i\ge1}(1-2^{-i})\ge\frac12\cdot\frac34\cdot\bigl(1-\sum_{i\ge3}2^{-i}\bigr)=\frac9{32}$.

\emph{Probabilities.} Choose a linear isomorphism $z\mapsto(Pz,z^\circ)$ from $\F^d$ to $\F^g\times\F^{d-g}$. Given all reduced labels, the vectors $z_1^\circ,\dots,z_k^\circ$ are independent and uniform in $\F^{d-g}$. For a fixed $D$ the condition $L_DZ=0$ implies $L_DZ^\circ=0$, which has conditional probability $2^{-(d-g)r}$. Now fix the first copy of the labels and $D$. On $\mathcal G'$ at most one set $D'$ satisfies \eqref{eq:randomphase:same}. If it exists and $s'\ge s$, it contains a forest with $s$ edges on which the differences $dz'_e$ all belong to the set $\{dz_e:e\in D\}$. There are at most $M^s$ forests with $s$ edges and at most $M^s$ ways to prescribe the differences on their edges. The differences of the $z'^\circ$ along the edges of a forest are independent and uniform in $\F^{d-g}$, so each prescription has conditional probability at most $2^{-(d-g)s}$. The second copy thus costs a factor of at most $M^{2s}2^{-(d-g)s}$.

Multiplying the factors $2$, $M^s$, $4\cdot2^{sr-r(r-1)/2}$, $2^{-(d-g)r}$ and $M^{2s}2^{-(d-g)s}$ and summing over $s$ and $r$ gives \eqref{eq:randomphase:second}.
\end{proof}

We shall need the elementary inequality
\begin{equation}\label{eq:randomphase:square}
 sr-\frac{r(r-1)}2\le(s+r)\Bigl(\frac n3+\frac12\Bigr)\qquad(1\le r\le s\le n).
\end{equation}
It follows from $s(s+r)-3(sr-r^2/2)=(s-r)^2+r^2/2\ge0$ together with $s\le n$ and $r\le s+r$.

\begin{lemma}\label{lem:randomphase:exp}
Let $k\ge1024$, $d\ge k/2-5$ and $g=0$. Then $2^d$ times the right side of \eqref{eq:randomphase:second} is at most $8k^22^{-k/2}$.
\end{lemma}
\begin{proof}
For $k\ge1024$ we have $M^3\le k^6\le2^{k/14}$. There are at most $k^2$ pairs $(s,r)$, so it suffices to show that
\[
 e(s,r)=d+\frac{sk}{14}+sr-\frac{r(r-1)}2-d(s+r)\le-\frac k2 .
\]
Let $5\le s\le9$. Then $sr-r(r-1)/2\le9r$, and
\[
 e(s,r)\le-s\Bigl(d-\frac k{14}\Bigr)+9-(r-1)(d-9)\le-5\Bigl(d-\frac k{14}\Bigr)+9\le-\frac{15k}7+34\le-\frac k2 .
\]
Let $s\ge10$ and put $y=d-n/3-1/2$. Then $y\ge(k-31)/6\ge k/7$. By \eqref{eq:randomphase:square}, $e(s,r)\le d+sk/14-(s+r)y$. This bound decreases in $s$ and in $r$, so its largest value is at $s=10$, $r=1$, and
\[
 e(s,r)\le d+\frac{10k}{14}-11y=-10d+\frac{5k}7+\frac{11n}3+\frac{11}2\le-\frac{13k}{21}+52\le-\frac k2 . \qedhere
\]
\end{proof}

\subsection{Proof of the lower bounds in Theorems~\ref{thm:G} and~\ref{thm:randomphase:cut}}
If $d<k/2-5$, Lemma~\ref{lem:randomphase:small} proves all the lower bounds. Let $d\ge k/2-5$. Fix a family of at most $2^d$ markings, that is, symmetric functions $\mu$ of the labels $(z,t,a,x)$ of the two ends of a pair with values in $\{0,1\}$. The first case of interest is the family of all $\mu=\ell(dz)$. It contains the marking $\mu=0$, which corresponds to Theorem~\ref{thm:G}.

Fix $\mu$ and let $\mu_e$ be its value on the pair $e$. On $\mathcal G$ every pair of vertices has $dz_e\ne0$. With $\chi_e=(-1)^{f_e}$ and $p=p_{\mu_e}$ the final colour probabilities are
\begin{equation}\label{eq:randomphase:factors}
 \Pr(e\text{ red})=\frac{1-p}2(1+\chi_e),\qquad
 \Pr(e\text{ blue})=\frac{1+p}2(1-\varrho\chi_e),\qquad \varrho=\frac{1-p}{1+p}\in[0,1].
\end{equation}
Let $\mathcal G_b$ be the event that $\mathcal G$ holds and exactly $b$ of the $M$ pairs are marked, meaning $\mu_e=1$. For a nonempty $D$ on $\mathcal G$ let $\kappa(D)=(b,i,j)$, where $b$ is the number of marked pairs among all $M$ pairs and $D$ contains $i$ unmarked and $j$ marked pairs. Apply \eqref{eq:randomphase:U} with $g=0$ and without conditioning, that is, with $\mathcal T$ the sure event. Multiply out the products of the factors \eqref{eq:randomphase:factors} and average over the labels $u$. The contribution of $\mathcal G_b$ to $F_h$ is
\begin{align*}
 C_b={}&\tfrac12(1-p_0)^{M-b}(1-p_1)^b\Bigl(\Pr(\mathcal G_b)+\sum_{i,j}U_{b,i,j}\Bigr)\\
 &+\tfrac12(1+p_0)^{M-b}(1+p_1)^b\Bigl(\Pr(\mathcal G_b)+\sum_{i,j}(-\varrho_0)^i(-\varrho_1)^jU_{b,i,j}\Bigr),
\end{align*}
where $\varrho_0,\varrho_1$ are the values of $\varrho$ at $p_0,p_1$. The numbers $U_{b,i,j}$ do not depend on the rates. Put $E_b=\sum_{i,j}\abs{U_{b,i,j}}$ and
\[
 R_b=\tfrac12\bigl((1-p_0)^{M-b}(1-p_1)^b+(1+p_0)^{M-b}(1+p_1)^b\bigr).
\]
In the expansion of $R_b$ in $p_0,p_1$ the terms of odd degree cancel and the others have nonnegative coefficients. The constant term is one, so $R_b\ge1$. We have $C_b\ge R_b(\Pr(\mathcal G_b)-E_b)$, and also $C_b\ge0$ because $C_b$ is a normalized probability. Consequently $C_b\ge\Pr(\mathcal G_b)-E_b$, whatever the sign of the right side. Contributions from outside $\mathcal G$ are nonnegative. Summing over $b$ we get
\begin{equation}\label{eq:randomphase:lower}
 F_h\ge\Pr(\mathcal G)-\sum_bE_b .
\end{equation}

It remains to bound $\sum_bE_b$ for all markings of the family at once. The index $(b,i,j)$ takes at most $(M+1)^3\le k^6$ values, so $(\sum_bE_b)^2\le k^6\sum U_{b,i,j}^2$ by the Cauchy--Schwarz inequality. By Lemmas~\ref{lem:randomphase:second} and~\ref{lem:randomphase:exp} the sum of $\E_h\sum U_{b,i,j}^2$ over all markings of the family is at most $8k^22^{-k/2}$. Markov's inequality for this sum shows that the probability that $\sum_bE_b>\varepsilon$ for some marking is at most
\begin{equation}\label{eq:randomphase:markov}
 \varepsilon^{-2}k^6\cdot8k^22^{-k/2}=8k^82^{-3k/8}\le2^{-k/16}.
\end{equation}
At $k=1024$ the last step reads $83\le320$ in the exponents, and it persists for larger $k$. Outside this exceptional event, \eqref{eq:randomphase:good} and \eqref{eq:randomphase:lower} give $F_h\ge1-2\varepsilon$ for all markings of the family, all $p_0,p_1$ and all rules for $dz=0$.

If instead blue pairs become red with probability $p=p_{\mu_e}$, then the probability of blue is $\frac{1-p}2(1-\chi_e)$ and that of red is $\frac{1+p}2(1+\varrho\chi_e)$. The numbers $U_{b,i,j}$ are the same and again have coefficients of absolute value at most one, and $R_b$ is unchanged. So \eqref{eq:randomphase:lower} holds on the same event. This proves Theorem~\ref{thm:randomphase:cut}.

For Theorem~\ref{thm:G} take the exceptional event for the family of linear functionals and the marking $\mu=0$ with $p_0=p$. Then only $b=0$ occurs and $R_0=\Phi(p)$, so
\begin{equation}\label{eq:randomphase:G0}
 \abs{C_0-\Phi(p)\Pr(\mathcal G)}\le\Phi(p)E_0\le\varepsilon\Phi(p).
\end{equation}
Hence $F_h\ge C_0\ge(1-2\varepsilon)\Phi(p)$. This proves (ii), and (i) follows since $\Phi(p)\ge1$.

\subsection{Collisions, and the end of the proof of Theorem~\ref{thm:G}}
\begin{lemma}\label{lem:randomphase:coll}
Let $k\ge1024$ and $d\ge n-\sqrt n$. In the situation of Theorem~\ref{thm:G} the contribution to $F_h$ from outside $\mathcal G$ is at most $\varepsilon\Phi(p)$, for every $h$, every $p$ and every rule for $dz=0$.
\end{lemma}
\begin{proof}
Fix $h$ and the labels $z,t,a,x$ of the $k$ vertices, and average over the labels $u$. Let $Y$ be the $n\times d$ matrix with rows $z_i+z_k$, $1\le i\le n$. Let $K=\{v\in\F^n:v^TY=0\}$ and $\nu=\dim K$, so $\rk Y=n-\nu$. The span $V$ of the all-ones vector and the columns of $Z$ in $\F^k$ has dimension $1+n-\nu=k-\nu$.

We determine the rank of the linear map $u\mapsto(du_e\cdot dz_e)_e$ from $\F^{kd}$ to $\F^M$. The codimension of its image is the dimension of the space of all $D$, viewed as vectors in $\F^M$, for which $\sum_{e\in D}du_e\cdot dz_e$ vanishes identically in $u$. By Lemma~\ref{lem:signs}(a) this condition is $L_DZ=0$. The map $D\mapsto L_D$ is a linear isomorphism onto the symmetric $k\times k$ matrices with zero row sums, since the off-diagonal entries can be prescribed freely. So we are counting the symmetric forms whose radical contains $V$. They are the symmetric forms on a space of dimension $\nu$, and the codimension is $\nu(\nu+1)/2$.

Let $E$ be the set of pairs with $dz_e\ne0$. On all other pairs the bilinear value is identically zero. Hence the image lies in $\F^E$, and every prescribed pattern $(f_e)_{e\in E}$ has probability at most $2^{-M+\nu(\nu+1)/2}$. For a red clique the pattern on $E$ must be zero, and then no pair of $E$ may be recoloured. For a blue clique any pattern is possible, and every pair $e\in E$ with $f_e=0$ must be recoloured. Ignoring the pairs outside $E$, we see that the conditional contribution to $F_h$ is at most
\[
 2^{\nu(\nu+1)/2}\cdot\tfrac12\bigl((1-p)^{\abs E}+(1+p)^{\abs E}\bigr)\le2^{\nu(\nu+1)/2}\Phi(p).
\]
The last step holds since $\frac12((1-p)^j+(1+p)^j)=\sum_i\binom j{2i}p^{2i}$ increases with $j$.

Next we bound the probability that $\dim K=\nu$ and $\mathcal G$ fails. The rows of $Y$ are independent and uniform. A given $\nu$-dimensional subspace lies in $K$ with probability $2^{-d\nu}$, and by the estimate in the proof of Lemma~\ref{lem:randomphase:second} there are at most $4\cdot2^{\nu(n-\nu)}$ such subspaces of $\F^n$. So $\Pr(\dim K=\nu)\le4\cdot2^{-\nu(d-n+\nu)}$. The law of $Y$ is invariant under $\GL(n,2)$ acting on the rows. Given its dimension, $K$ is therefore uniform, and it contains a fixed nonzero vector with probability $(2^\nu-1)/(2^n-1)\le2^{\nu-n}$. If $\mathcal G$ fails, then $K$ contains one of at most $M^2$ fixed vectors. These are the vectors $w_e$ and $w_e+w_{e'}$, $e\ne e'$, with the last coordinate deleted. They are nonzero, because the original vectors are nonzero and have even weight. The contribution from outside $\mathcal G$ is thus at most $\Phi(p)$ times
\[
 \sum_{\nu=0}^n4M^2\,2^{-\nu(d-n+\nu)+\nu-n+\nu(\nu+1)/2}
 \le4M^22^{-n}\sum_{\nu=0}^n2^{(\sqrt n+3/2)\nu-\nu^2/2}\le4M^2k\,2^{-3n/8}\le\varepsilon .
\]
Here we used $n-d\le\sqrt n$ and then $(\sqrt n+3/2)^2/2\le5n/8$, which holds for $n\ge162$. In the last step $4M^2k\le k^5$. At $k=1024$ it reads $50+64\le383$ in the exponents, and it persists for larger $k$.
\end{proof}

Now let $d\ge n-\sqrt n$. Then $d\ge k/2-5$. On the event used for \eqref{eq:randomphase:G0}, that inequality and Lemma~\ref{lem:randomphase:coll} give $F_h\le\Phi(p)(1+\varepsilon+\varepsilon)$, which together with (ii) proves (iii).

For the means let the rate and the rule be fixed. On $\mathcal G$ the bits $h(dz_e)$, $e\in D$, are independent and fair for every nonempty $D$, so $\E_hU_c=0$ and the mean of the contribution of $\mathcal G$ is exactly $\Phi(p)\Pr(\mathcal G)$. By \eqref{eq:randomphase:good} this gives $\E_hF_h\ge(1-\varepsilon)\Phi(p)$ for $d\ge k/2-5$. If $d\ge n-\sqrt n$, Lemma~\ref{lem:randomphase:coll} gives $\E_hF_h\le(1+\varepsilon)\Phi(p)$.

To prove \eqref{eq:randomphase:means}, first let $d<k/2-5$. Then $F_h\ge1$ always. If $d\ge k/2-5$, then $\inf F_h\ge1-2\varepsilon$ with probability at least $1-\varepsilon$, and $F_h\ge0$ always, so $\E_h\inf F_h\ge(1-\varepsilon)(1-2\varepsilon)\ge1-3\varepsilon$. The middle inequality is clear. For the last one take $d=n$, $p=0$ and no recolouring, where the mean is at most $1+\varepsilon$. This completes the proof of Theorem~\ref{thm:G}. \qed

\subsection{Step kernels with a bounded number of parts}
The proof of Theorem~\ref{thm:randomphase:five} reduces the problem to kernels with boundedly many parts. For these we need the following fact.

\begin{proposition}\label{prop:randomphase:block}
Fix $b\ge1$ and let $I_b(k)$ be the infimum of $F_k(W)$ over all symmetric step kernels $W$ with $b$ parts of measure $1/b$ and values in $[0,1]$. Then $I_b(k)\to1$ as $k\to\infty$.
\end{proposition}
\begin{proof}
The constant kernel $1/2$ has $F_k=1$, so $I_b(k)\le1$. For each $k$ the function $F_k$ is a polynomial in the entries of $W$ on a compact cube, so there is a minimizer $W_k$, and $F_k(W_k)\le1$. Choose a subsequence of $k$ along which $F_k(W_k)$ converges to $\liminf I_b(k)$. We show that this limit is at least one. We pass to further subsequences without changing the notation.

Write $2W_k=1+X$ and $2(1-W_k)=1-X$ with a symmetric $b\times b$ matrix $X=X_k$ with entries in $[-1,1]$. If $c_1,\dots,c_k$ are independent uniform part indices, then
\begin{equation}\label{eq:randomphase:block}
 F_k(W_k)=\tfrac12\,\E\Bigl[\prod_{i<j}(1+X_{c_ic_j})+\prod_{i<j}(1-X_{c_ic_j})\Bigr]\le1 .
\end{equation}
Constants in $O(\cdot)$ depend only on $b$.

\emph{Step 1: $X=O(1/k)$.} All $c_i$ are equal to a given part $\iota$ with probability $b^{-k}$. By \eqref{eq:randomphase:block}, $(1+\abs{X_{\iota\iota}})^M\le2b^k$. As $\log(1+y)\ge y\log2$ on $[0,1]$, this gives $X_{\iota\iota}=O(1/k)$. Now let $\iota\ne\iota'$, and prescribe $c_i=\iota$ for $i\le\lfloor k/2\rfloor$ and $c_i=\iota'$ for the other $i$. This has probability $b^{-k}$. Choose the product in \eqref{eq:randomphase:block} in which the entry $X_{\iota\iota'}$ occurs with the sign that makes it nonnegative. The factors from pairs inside the two groups multiply to at least $(1-O(1/k))^M\ge e^{-O(k)}$. There are $\lfloor k^2/4\rfloor$ other pairs, so $(1+\abs{X_{\iota\iota'}})^{\lfloor k^2/4\rfloor}\le e^{O(k)}$ and $X_{\iota\iota'}=O(1/k)$.

\emph{Step 2: expansion.} Put $A_k=kX$. Its entries are bounded. Let $N$ be the vector of the numbers of indices $i$ with $c_i=\iota$, let $\pi=(1/b,\dots,1/b)$, and write $N=k\pi+\sqrt k\,Y_k$. By the central limit theorem $\sqrt b\,Y_k$ converges in law to a standard Gaussian vector $G$ on the hyperplane $\mathbf 1^\perp$. Let $\Pi$ be the orthogonal projection onto $\mathbf 1^\perp$. Since $\sum_{i<j}X_{c_ic_j}=\frac1{2k}\bigl(N^TA_kN-\sum_\iota N_\iota(A_k)_{\iota\iota}\bigr)$, this sum equals
\[
 S_k=\gamma_k+\omega_k\cdot\sqrt b\,Y_k+\tfrac12Y_k^TA_kY_k-\tfrac1{2k}\sum_\iota N_\iota(A_k)_{\iota\iota},
 \qquad \gamma_k=\tfrac k2\pi^TA_k\pi,\quad \omega_k=\sqrt{k/b}\;\Pi A_k\pi .
\]
Let $Q_k=\sum_{i<j}X_{c_ic_j}^2$. It is bounded, and $\sum_{i<j}\abs{X_{c_ic_j}}^3=O(1/k)$. From $\log(1\pm y)=\pm y-y^2/2+O(\abs y^3)$ we get
\begin{equation}\label{eq:randomphase:cosh}
 F_k(W_k)=\E\bigl[e^{-Q_k/2+O(1/k)}\cosh S_k\bigr],
\end{equation}
with a uniform error term.

\emph{Step 3: $\gamma_k$ and $\omega_k$ are bounded.} Otherwise $\tau_k=\abs{\gamma_k}+\norm{\omega_k}\to\infty$ along a subsequence, and we may assume that $\gamma_k/\tau_k\to\hat\gamma$ and $\omega_k/\tau_k\to\hat\omega\in\mathbf 1^\perp$, not both zero. The last two terms of $S_k$ are bounded in probability. So $S_k/\tau_k$ converges in law to $\hat\gamma+\hat\omega\cdot G$, which is nonzero almost surely. Then $\abs{S_k}\to\infty$ in probability, and by \eqref{eq:randomphase:cosh} $F_k(W_k)\to\infty$, a contradiction.

\emph{Step 4: the limit.} Pass to a subsequence with $A_k\to A$, $\gamma_k\to\gamma$ and $\omega_k\to\omega$. Since $\gamma_k$ and $\omega_k$ are bounded, $\pi^TA\pi=0$ and $\Pi A\pi=0$, so $A\mathbf 1=0$. Let $B$ be the restriction of $A/b$ to $\mathbf 1^\perp$. Then $\tr B=\tr A/b$ and $\tr B^2=\tr A^2/b^2$. As $N/k\to\pi$ in probability, $Q_k$ converges in probability to $\tr A^2/(2b^2)=\frac12\tr B^2$, and $S_k$ converges in law to
\[
 S=\gamma+\omega\cdot G+\tfrac12G^TBG-\tfrac12\tr B .
\]
The integrand in \eqref{eq:randomphase:cosh} is positive, so Fatou's lemma for convergence in law gives
\begin{equation}\label{eq:randomphase:fatou}
 1\ge\lim F_k(W_k)\ge e^{-\tr(B^2)/4}\,\E\cosh S .
\end{equation}

Let $\lambda_i$ be the eigenvalues of $B$, and let $\omega_i$ be the coordinates of $\omega$ in an orthonormal eigenbasis. For a standard Gaussian variable $g$ the mean of $\exp(\omega_ig+\frac12\lambda_ig^2)$ is infinite if $\lambda_i\ge1$, and it equals $(1-\lambda_i)^{-1/2}\exp\bigl(\omega_i^2/(2(1-\lambda_i))\bigr)$ if $\lambda_i<1$. Since $\cosh S\ge\frac12e^{S}$ and $\cosh S\ge\frac12e^{-S}$ and $\E\cosh S$ is finite, both $\E e^S$ and $\E e^{-S}$ are finite. This forces $\abs{\lambda_i}<1$ for all $i$. In the product $\E e^S\cdot\E e^{-S}$ the terms with $\gamma$ and $\tr B$ cancel, so
\[
 \E\cosh S\ge\bigl(\E e^S\,\E e^{-S}\bigr)^{1/2}
 =\prod_i(1-\lambda_i^2)^{-1/4}\exp\Bigl(\frac{\omega_i^2}{2(1-\lambda_i^2)}\Bigr)\ge\prod_i(1-\lambda_i^2)^{-1/4}.
\]
The right side of \eqref{eq:randomphase:fatou} is therefore at least $\prod_i\bigl(e^{-\lambda_i^2}/(1-\lambda_i^2)\bigr)^{1/4}$, which is at least one because $1-y\le e^{-y}$. Hence $\liminf I_b(k)\ge1$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:randomphase:five}}
For $d<k/2-5$ use Lemma~\ref{lem:randomphase:small}. Let $d\ge k/2-5$ and $k\ge4096$.

\emph{Character sums.} There are $2^{5d}$ linear maps $P\colon\F^d\to\F^5$. Fix one and let $g\le5$ be its rank. We identify the image of $P$ with $\F^g$. The types are uniform on a set of $b$ elements with $b\le2^5\cdot4\cdot8\cdot m=1024m$. Let $N$ be a possible vector of type multiplicities of the $k$ vertices, and let $\mathcal T_N$ be the event that it occurs. For nonempty $D$ let $\kappa(D)=J$ be the vector whose entry $J_{ij}$, for an unordered pair $\{i,j\}$ of types, is the number of pairs in $D$ with these types. Let $U_J=U_J(P,N)$ be the numbers \eqref{eq:randomphase:U} for $\mathcal T=\mathcal T_N$.

We claim that each term in \eqref{eq:randomphase:second}, multiplied by $2^{5d}$, is at most $2^{-k/4}$. For $k\ge4096$ we have $M^3\le2^{k/40}$, and $g\le5$. If $5\le s\le31$, then $sr-r(r-1)/2\le31r$, and the exponent is at most
\[
 5d-s\Bigl(d-5-\frac k{40}\Bigr)-r(d-36)\le-d+\frac k8+61\le-\frac{3k}8+66\le-\frac k4 .
\]
If $s\ge32$, put $y=d-5-n/3-1/2$. Then $y\ge(k-61)/6\ge k/7$. By \eqref{eq:randomphase:square} the exponent is at most $5d+sk/40-(s+r)y$. This is largest for $s=32$, $r=1$, where it equals
\[
 5d+\frac{32k}{40}-33y=-28d+\frac{4k}5+11n+\frac{363}2\le-\frac{11k}5+322\le-\frac k4 .
\]
This proves the claim. There are at most $k^2$ pairs $(s,r)$, at most $(k+1)^b$ vectors $N$ and at most $(M+1)^{b(b+1)/2}$ vectors $J$. By the Cauchy--Schwarz and Markov inequalities, as in \eqref{eq:randomphase:markov}, the probability over $h$ that $\sum_J\abs{U_J(P,N)}>\varepsilon$ for some $P$ and $N$ is at most
\[
 8k^2(k+1)^b(M+1)^{b(b+1)/2}\,2^{-k/8},\qquad\text{with $b$ replaced by }1024m .
\]
For fixed $m$ this is at most $2^{-k/16}$ for all $k\ge k_0(m)$, where we choose $k_0(m)\ge4096$.

\emph{Factorization.} Suppose that $h$ is not in this exceptional event. Let $P$, $\alpha$, $\beta$ and the rule for $dz=0$ be given, possibly depending on $h$. Put $v_{ij}=(\alpha_{ij}+\beta_{ij})/2$. A pair with $dz\ne0$ and types $i,j$ is finally red and finally blue with the respective probabilities
\[
 v_{ij}\bigl(1+\theta_{ij}(-1)^f\bigr),\qquad(1-v_{ij})\bigl(1+\theta'_{ij}(-1)^f\bigr),\qquad
 \theta_{ij}=\frac{\alpha_{ij}-\beta_{ij}}{\alpha_{ij}+\beta_{ij}},\quad
 \theta'_{ij}=\frac{\beta_{ij}-\alpha_{ij}}{2-\alpha_{ij}-\beta_{ij}} .
\]
A quotient with denominator zero is read as zero. All $\theta_{ij}$ and $\theta'_{ij}$ lie in $[-1,1]$. Condition on $\mathcal T_N$. The product of the numbers $v_{ij}$ over the $M$ pairs of vertices depends only on $N$. Call it $v^N$. Expanding the other factors and averaging over $u$, we find that the conditional probability of $\mathcal G$ together with a red clique is
\[
 v^N\Bigl(\Pr(\mathcal G\mid\mathcal T_N)+\sum_JU_J\prod_{\{i,j\}}\theta_{ij}^{J_{ij}}\Bigr)
 \ge v^N\bigl(1-M^22^{5-d}-\varepsilon\bigr).
\]
The bound for $\Pr(\mathcal G\mid\mathcal T_N)$ is the union bound of \eqref{eq:randomphase:good}, applied to the $d-g$ coordinates of $z$ that are uniform given the types. The error is a fixed proportion of $v^N$, however small the probability of $\mathcal T_N$ may be. The same holds for blue, with $1-v_{ij}$ and $\theta'_{ij}$ in place of $v_{ij}$ and $\theta_{ij}$. Now average over $N$, add the two colours, multiply by $2^{M-1}$ and discard the contribution from outside $\mathcal G$. If $V$ is the step kernel with $b$ equal parts and entries $v_{ij}$, the result is
\[
 F_h\ge\bigl(1-M^22^{5-d}-\varepsilon\bigr)F_k(V)\ge\bigl(1-M^22^{10-k/2}-\varepsilon\bigr)\min_{b\le1024m}I_b(k).
\]
By Proposition~\ref{prop:randomphase:block} the right side tends to one as $k\to\infty$. It does not depend on $d$, and it is at most one because $I_b(k)\le1$. We write it as $1-\eta_m(k)$ with $\eta_m(k)\ge0$, so the bound $F_h\ge1-\eta_m(k)$ also holds for $d<k/2-5$. The rule for $dz=0$ was not used, so for $d\ge k/2-5$ it may be arbitrary.

\emph{Means.} Since $F_h\ge0$, we get $\E_h[\inf F_h]\ge(1-\varepsilon)(1-\eta_m(k))$ for $k\ge k_0(m)$ and every $d$. In the other direction, for $d=n$ and no recolouring Theorem~\ref{thm:G} gives a mean of at most $1+\varepsilon$. Hence $\inf_d\E_h[\inf F_h]\to1$. \qed

\section{Programs and data}\label{sec:repro}

The programs and all data that they read are distributed together with this paper. The command \texttt{python verify\_all.py} compares every file with a list of SHA-256 hashes and runs the short checks. The command \texttt{python verify\_all.py full} runs all checks that need only Python~3.10 or later and its standard library, and \texttt{python verify\_all.py extended} also runs the programs that need NumPy or the compiler \texttt{g++}. Most of them are second counts. Five results are recomputed only in this last mode, namely the table of counts for $k=16$, the second derivatives in Theorem~\ref{thm:k8instab}\ref{it:k8:A}\ref{it:k8:Aii}, the coefficients of the polynomials from which the lower bounds in Section~\ref{sec:split} are derived, the integers in Table~\ref{tab:k9k11:ten}, and the coefficients of $F_{11}$, which give its value at rates zero. On our computer a full run took about 35 minutes on one processor, and an extended run about 70 minutes. Every decision is a comparison of integers or of rational numbers. The programs do not check the arguments that reduce the theorems to finite statements. Those are in the text.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lll@{}}
\toprule
folder & statements & second computation\\
\midrule
\texttt{eight\_to\_eleven} & Table~\ref{tab:bounds} for $8\le k\le11$, & a second count for\\
 & Theorem~\ref{thm:k8instab}, Lemma~\ref{lem:k9k11:gold}, & each value of $k$\\
 & lower bounds in Section~\ref{sec:split} & \\
\texttt{twelve\_to\_sixteen} & Theorems~\ref{thm:HS} and~\ref{thm:high}, & for all bounds; see\\
 & Lemma~\ref{lem:inner:comp} & the text for $k=16$\\
\texttt{seven} & Proposition~\ref{prop:k7local}, & for the rooted counts\\
 & Theorems~\ref{thm:coercive}, \ref{thm:insert}, \ref{thm:mass}, & in Table~\ref{tab:k7local} and\\
 & Proposition~\ref{prop:k7insert:eight} & the four-cycle weights\\
\texttt{large\_t} & numerical inequalities for & for the constants of\\
 & Theorems~\ref{thm:D}--\ref{thm:G} and~\ref{thm:cycle} & Theorems~\ref{thm:D} and~\ref{thm:cycle}\\
\texttt{classification} & small cases of Theorems~\ref{thm:A}, \ref{thm:B} & tests only\\
\bottomrule
\end{tabular}
\smallskip
\caption{The folders inside the folder \texttt{verification}. The documentation there lists every program with the statement that uses it, its input and its running time.}
\label{tab:programs}
\end{table}

\emph{Orders eight to eleven.} The two counts for each $k$ were written separately and use different enumerations. Both rely on the reductions that are proved in the text, namely Lemma~\ref{lem:k8:sym} and Steps 2 to 4 of Section~\ref{sec:k8} for $k=8$, and \eqref{eq:k9k11:master} for $k\ge9$. So their agreement tests the enumeration and not these reductions. For $k=8$ the reductions were tested for smaller clique sizes against direct sums over the labels. For $k=10$ a third program uses the expansion of Section~\ref{ssec:k9k11:second}, which needs neither the classes of points nor the law of the quartic form.

\emph{Orders twelve to sixteen.} The classes of point sets are read from lists. A program proves that each list is complete, by comparing the total mass with the number of all tuples in every dimension that is needed. For $k=12$ the averages over the linear group and the red and blue counts were computed by two programs each. The second programs share the list of classes and the reduction to $88$ representatives with the first ones, and the second count of the red and blue cliques also uses the same $88$ averages. For $13\le k\le16$ the second programs use the same lists of classes as the first ones. For $13\le k\le15$ the bounds with two inner labels were computed twice, and so were the gains for the five-cycle for $13\le k\le16$. For $k=16$ the bound with two inner labels is a sum over a table of $14629$ integers. With the Python standard library alone the arithmetic from this table to the bound is checked, but not the table. Two different programs in C++ compute the whole table, and one of them was compared with a program in pure Python on a sample of $606$ classes.

The coefficients in Lemma~\ref{lem:inner:comp} are computed by a program that follows the proof of the lemma and chooses the content of the first bin at each step. Two further programs confirm their signs. One counts the pairs in a common bin and compares cells of at most four vertices with a direct enumeration. The other one sums over the partitions of $m$ into bin sizes.

\emph{Seven vertices.} The irrational rate $p_\ast$ is replaced by an interval with rational endpoints of length $10^{-18}$, and each inequality is proved for all rates in this interval. A program in C++ repeats the rooted counts from explicit labels with bit sets, without orbits and without linear algebra. The counts $N_{b,j,d}$ of Section~\ref{sec:k7insert} are compared with a second evaluation at one random point modulo a prime. This is a test and not a proof of equality. The counts with two selected positions in the same section are compared, summed over the number of fractional positions, with the counts of two selected edges at one vertex, which the program in C++ repeats. The counts with three selected positions have no second program. They are compared with the numbers $N_{b,j,d}$ only through their totals.

\emph{Large cliques.} The programs enclose $\lambda_\ast$, $\Cstar$, the coefficients of the expansions in $1/t$ and $D_4$, and they check the explicit numerical inequalities in the proofs. In Theorem~\ref{thm:E}(d) these are in particular $F(0)<0.7605$, $0.7605^2<0.58$, $e^{-0.1971}(0.6471+0.5208\cdot0.1971)>0.61$, $e^{-\lambda_\ast}>0.8211$ and $2\Cstar<1.4861$. An inequality for all large values of a parameter is reduced to one value by a monotonicity argument, or it is proved by checking that the coefficients of a polynomial are nonnegative after a shift of the variable. Estimates that are stated only for sufficiently large values, without a threshold, are proved in the text and not by a program. Some identities are also compared with direct enumeration in small cases.

\emph{Tests with altered input.} The checking programs were run on copies in which single constants or data entries had been changed. This was done to see that such errors are detected. It is no proof that a program is correct.

\section{Use of AI tools}\label{sec:ai}

The constructions, the proofs, the searches, the programs and the text of this paper were developed with substantial assistance from AI systems, under the direction and review of the author. The systems were GPT-6.3 Astra Pro (OpenAI), Claude Opus 5.6 (Anthropic) and Gemini through the Antigravity tool (Google). The author takes responsibility for the content.

The constructions and first proofs come from long sessions with GPT-6.3 Astra Pro and Claude Opus 5.6. Separate sessions with Claude Opus 5.6 then examined every theorem and every bound of this paper for errors. In these sessions the checking programs were run again from a clean copy, further programs were written from the statements alone, and the errors that were found in the notes were corrected. Finally the text was written from the examined notes with the help of the same system, and each section was compared with these notes in a further session. This examination was done by AI systems. It does not replace refereeing by mathematicians, and no part of the paper has been formally verified in a proof assistant.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}